\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[margin=1.25in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{booktabs,array,float}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\cO}{\mathcal O}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sel}{\operatorname{Sel}}
\DeclareMathOperator{\Sha}{Sha}
\newcommand{\Jac}{\operatorname{Jac}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\vp}{\varphi}
\newcommand{\p}{\mathfrak p}
\newcommand{\q}{\mathfrak q}
\newcommand{\eps}{\varepsilon}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\im}{\operatorname{im}}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\SL}{\operatorname{SL}}
 \newcommand{\GL}{\operatorname{GL}}
\newcommand{\aug}{\operatorname{Aug}}

\newcommand{\cH}{\mathcal H}
\newcommand{\cU}{\mathcal U}
\newcommand{\cX}{\mathcal X}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\Fp}{\F_{13}}
\newcommand{\FpTwo}{\F_{13^2}}
\newcommand{\calD}{\mathcal D}

\hypersetup{pdfauthor={Devendra Tiwari}}
\hypersetup{pdftitle={Rational Points on Triangular Modular Curves}}
\title[Rational points on triangular modular curves]{Rational Points on Triangular Modular Curves}
\author{Devendra Tiwari}
\address{Statistics and Mathematics Department, Indian Statistical Institute, Bangalore 560 059, India}
\email{devendra9.dev@gmail.com}

\begin{document}

\begin{abstract}
Triangular modular curves come from congruence subgroups of hyperbolic triangle groups. We study their rational points in the nonarithmetic case. Over $\Q(\sqrt5)$ the marked split Cartan normalizer curve of genus $21$ at eleven has exactly four rational points. We determine them by mapping divisors to a genus-three curve whose Jacobian has no nonzero quotient of rank zero. A polarized descent and a partial determination of the index of the cusp lattice suffice. The endpoint line cover at eleven has six rational points. In the minus family the line cover has four rational points at every level $11^n$ for either coefficient prime above eleven. Of the two rational branches at infinity on the pair cover at eleven, only the branch of width one lifts rationally to level $121$. The pair covers have exactly three rational points at every level $11^n$ with $n\geq2$.

We determine the fields and traces of parabolic branches and relate them to the orders of individual cusp differences in Jacobian quotients. At thirteen the folded line curve over the real cubic field of conductor seven has a geometrically simple Jacobian of rank three. At the three places above $43$ simultaneous logarithms isolate the three known rational points of the genus-twelve pair curve in their respective product residue discs. The global point sets of this curve and its genus-thirty double cover remain open.
\end{abstract}
\maketitle
\enlargethispage{2pt}
\section{Introduction and main results}\label{common:intro}
\subsection{Triangular modular curves and the point problem}
A rational point on a classical modular curve can record a Galois-stable subgroup of the torsion of an elliptic curve. For a family of abelian varieties with real multiplication, one can ask when a rank-two constituent of the torsion has a stable line or a stable unordered pair of lines. Such restrictions on the Galois image arise in Darmon's programme for generalized Fermat equations \cite[Conjecture 4.3 and Lemma 4.4]{Dar}. For the role of modularity in the study of these equations, see the lectures collected in \cite{CRM849}.

A triangular modular curve is obtained by compactifying the quotient of the upper half-plane by a congruence subgroup of a hyperbolic triangle group. The groups $\Delta(5,5,\infty)$ and $\Delta(7,7,\infty)$ underlying the endpoint examples at eleven and thirteen are nonarithmetic \cite[Theorem 3]{Takeuchi}. In this setting, where both groups have cusps, nonarithmeticity means that neither is commensurable, up to conjugacy, with $\mathrm{PSL}_2(\mathbf Z)$. Their congruence covers nevertheless admit models over number fields. To ask which rational points describe a given torsion representation, we must identify the arithmetic model and the map to the parameter line.

We use the incidence correspondence of \cite[Proposition 6.1]{T3} between lines and unordered pairs of lines, and the Jacobian quotients studied in \cite{EisWind}. A rational pair gives a rational divisor of degree two even if neither line is rational. Thus we can study a curve of genus $21$ over $K=\Q(\sqrt5)$ using a genus-three Jacobian. Four $K$-points are evident. How much of the integral Mordell--Weil group of this Jacobian do we need to exclude a fifth? At thirteen the same construction isolates the known points locally but leaves many other residue classes to consider.

Write $\Delta(a,b,c)$ for the orientation-preserving hyperbolic triangle group, where $1/a+1/b+1/c<1$ and $1/\infty=0$. Clark and Voight \cite{CV,CVerr} start with an integral realization in a quaternion algebra and take its projective reduction at an admissible split place. The inverse image of a subgroup of the finite reduction gives a congruence subgroup and a cover of the genus-zero triangle quotient. For examples of small genus see \cite{DRV}. We use stabilizers of lines and unordered pairs of lines, together with specified quadratic changes of the base parameter. A pullback of a Hecke system need not give a faithful inclusion of triangle groups.

For a smooth parameter of a real multiplication family, a stable line of a rank-two torsion constituent gives a rational point of its line cover. At prime level, a Galois-stable unordered pair of distinct lines gives a rational point of the split Cartan normalizer cover, even when Galois exchanges its members. At higher levels the two lines must have distinct residual lines. At a branch value the situation is different: the geometric points on the compact normalization are inertia orbits, not individual sheets. Arithmetic rationality there is the stability of an inertia orbit under the induced Galois action. A marking includes the coefficient place, the parameter and the ordered branch data. These distinctions already matter for the two conjugate places over eleven, where a marked Frobenius calculation assigns the two conjugate equations to the actual torsion constituents. The integral representations and parameter changes in \cite{T1,T2,T3} supply the geometric and arithmetic setting for the examples below. We will not identify covers merely because their ramification partitions agree.

There are two different abelian varieties in this problem. The torsion of a varying fibre defines the level cover; it is the Jacobian of the resulting fixed cover whose arithmetic we study. Let $Y/F$ be the line curve and let $P_t+P_t'$ be the effective divisor on $Y$ associated to a rational point of its normalized unordered-pair cover. If $D_0$ is a fixed rational divisor of degree two, the pair above a parameter $t$ necessarily satisfies
\[
             [P_t+P'_t-D_0]\in J(Y)(F).
\]
The two terms at a boundary point are interpreted by the normalized incidence correspondence with its ramification multiplicities. The image of the pair curve in $J(Y)$ can be constrained by the arithmetic of $J(Y)(F)$ even if the Mordell--Weil group of the larger curve's Jacobian is unknown. We will need both the rational span of distinguished divisor classes and particular integral information about their index. Conversely, we can reverse incidence and divide the pair Jacobian by the image of the line Jacobian. What remains of an individual difference of cusps on that quotient? This second question leads to a general order theorem which does not depend on a rational-point calculation.

For the geometric order statements we use \cite[Propositions 7.3 and 9.6, \S10.6]{EisWind}. Here we determine the arithmetic of the branches, including the rational lifts at infinity and the traces of mixed parabolic branches.

\subsection{Classical motivation and effective Jacobian arithmetic}
On a classical congruence modular curve the Manin--Drinfeld theorem makes every degree-zero divisor supported on cusps torsion in the Jacobian \cite{Manin,Drinfeld}. The actual cusp relations, as in Ogg's calculations \cite{Ogg}, are useful in determining the rational group. Mazur and Tate's proof for $X_1(13)$ \cite{MT} shows especially clearly how a rational-point question leads to the study of finite Galois kernels on a Jacobian. Duality and the local conditions for a pair of isogenies bound the possible rational classes. This is the closest classical model for our descent arguments. In our examples a polarization on a Prym and its complementary isogeny give the two finite kernels. Their Galois structures differ, so the two local calculations cannot simply be identified with one another.

The arithmetic of Jacobian quotients in Mazur's work on the Eisenstein ideal and rational isogenies \cite{Mazur,Maz78}, and the use of winding quotients by Merel and Darmon--Merel \cite{Mer,DM}, suggest a second question: which maps from a curve retain enough arithmetic information to be effective for rational points? A rank-zero quotient is especially useful in the classical arguments. The two line Jacobians in Part~I have no nonzero rank-zero quotient over the coefficient field. Nevertheless their explicit positive-rank arithmetic controls the points on the curves themselves and, by incidence, on the larger pair curve. We do not assume that the normalized finite correspondences on a triangular curve form a prime-indexed arithmetic Hecke algebra, or that the relevant Jacobian quotients have a classical winding interpretation. The distinction is part of the motivation for treating their arithmetic directly.

\subsection{The two line covers and the split-normalizer curve at eleven}
Put $K=\Q(\sqrt5)$ and $\alpha=(\sqrt5-1)/2$. The two coefficient places are
\[
 \mathfrak p_1=(11,\alpha-3),\qquad \mathfrak p_2=(11,\alpha-7).
\]
The line covers studied in Part~I can be described by two quadratic pullbacks of one elliptic Belyi map of degree twelve. Write $E$ for the elliptic curve, $s=1/u$ for its Belyi function and $G$ for the generator of $E(K)$ in \eqref{l11:eq:E}. The elliptic source, its conjugate pair and its integral generator are due to Jaswal \cite[Propositions 7.4, 7.7 and 7.8]{Jas}. His rational-value theorem \cite[Proposition 7.9]{Jas} concerns the function on $E$; the parameters on the two pullbacks here range over $K$. The two equations are
\[
 \begin{array}{lll}
 X:& w^2=1-u,&s=1/(4t(1-t)),\\
 Y:& w^2=(u-1)/u,&s=4T(1-T).
 \end{array}
\]
The displayed $X$, of genus two, belongs to the endpoint marking $\mathfrak p_1$. The displayed $Y$, of genus three, belongs to the minus Tautz--Top--Verberkmoes (TTV) family \cite{TTV} at $\mathfrak p_2$. For the other place in each family one takes the conjugate model. The minus pullback and the endpoint pullback have different ordered ramification data. They must not be interchanged. Let $Y_s$ be the normalized cover of unordered pairs of distinct lines on $Y$ over the $T$-line. Its degree is $66$ and its genus is $21$.

\noindent\emph{The point theorem at eleven (Theorems~\ref{l11:thm:points} and \ref{l11:thm:mainsplit}).}
For these marked curves,
\[
             \#X(K)=6,\qquad \#Y(K)=4,\qquad \#Y_s(K)=4.
\]
Of the six points of $X$, two are cusps and four lie above smooth parameters in $K\setminus\Q$. The four points of $Y$ are its two parabolic branches over each of $T=0,1$. The four points of $Y_s$ comprise one mixed cusp of width eleven at each of these values and two branches of widths one and five at infinity. The lists are complete at both coefficient places, with the specified conjugation. In particular, the last two point theorems exclude stable lines and split pairs for smooth parameters of the minus family over $K$. They do not exclude nonsplit pairs. The precise residual-image consequences for the endpoint and minus families are developed in Section~\ref{l11:sec:application}.

The common elliptic source makes the arithmetic of the two line curves accessible, but their quadratic maps have different branch loci. Write $q$ for either map to $E$. For $X$ the connected kernel of $q_*$ is an elliptic curve $A$; for $Y$ it is a surface $P$. Theorem~\ref{l11:thm:arith} proves that both Pryms have rank one, trivial rational torsion and vanishing two-torsion in their Tate--Shafarevich groups. The surface is absolutely simple with geometric endomorphism ring $\Z$, and its restricted polarization $\lambda:P\to P^\vee$ has type $(1,2)$. Its complementary isogeny $\mu:P^\vee\to P$ satisfies $\mu\lambda=[2]$. The computation in Section~\ref{l11:sec:descent} bounds the two Selmer groups separately, using the actual branch-field action on each kernel. The rational-kernel term in the isogeny Selmer sequence is needed to convert these bounds into the rank and the assertion on $\Sha[2]$. Thus the rank computation is an unconditional descent, not a prediction from heights or special values.

Here the cusp classes play a different role from classical cuspidal torsion. On $Y$ let $P_i,Q_i$ be the branches of widths $11,1$ above $T=i$, for $i=0,1$, and put
\[
 D=[P_0-P_1],\qquad H=[Q_0-P_0].
\]
The base function supplies the weighted relation
\[
       \divi(T/(T-1))=11P_0+Q_0-11P_1-Q_1.
\]
The difference of the reduced fibres therefore has class $-10D$, which has infinite order. The two indicated classes generate the cuspidal subgroup $C_Y=\Z H\oplus\Z D$, and this subgroup spans the rational Mordell--Weil space of $J(Y)$. In fact both $J(X)(K)$ and $J(Y)(K)$ are isomorphic to $\Z^2$. The rank of $J(Y)(K)$ is smaller than its dimension, so its rational cusp span determines an annihilating differential. This is already enough for the logarithmic part of the point calculation.

For the larger curve $Y_s$, let $M_s:J(Y_s)\to J(Y)$ be the incidence map and $M_s^t$ its transpose. The normalized flag correspondence gives $M_sM_s^t=[10]$. Consequently the pullback of the annihilating differential is nonzero on the pair curve. In this application, however, the rational span alone does not dispose of every residue disc. The elliptic norm sieve leaves six possibilities at the place $(19,\varphi-15)$, where $\varphi=1+\alpha$: the four boundary discs and two ordinary discs above $T=5,15\bmod 19$. The latter have the same unordered image on $E$. We must use information in the Prym which the norm has lost.

\noindent\emph{The integral cusp index (Theorem~\ref{l11:thm:index}).}
The norm on rational points of $J(Y)$ surjects onto $E(K)$. If $m=[P(K):\Z D]$, then
\[
 J(Y)(K)/C_Y\simeq\Z/(8m)\Z,
 \qquad m\text{ odd},\qquad 7\nmid m.
\]
There are further prime exclusions in \eqref{l11:eq:excluded}, but the full odd index $m$ remains undetermined. To see the significance of seven, consider a primitive generator $S$ of $P(K)$, so $D=\pm mS$. At the indicated place over $19$ the Prym has $266=7\cdot38$ points and the reduction of $D$ is killed by $38$. The possible failure of this condition on the entire group is detected at a second place over $41$, where $286\bar D\ne0$ and the group order is $7\cdot286$. If seven divided $m$, multiplication by $286$ would kill the reduction of $D$ at the second place. Thus $7\nmid m$, and $38$ kills the reduction of the whole rational Prym at the first place. Testing the anti-invariant part of the incidence divisor against this condition excludes the two remaining ordinary discs. The annihilating differential and the separate local branch calculations give uniqueness in the boundary discs. This is why the point theorem requires more than the rank, yet does not require a complete determination of the integral Mordell--Weil basis.

\subsection{Exact orders of individual cusp classes}
The preceding arithmetic uses incidence from pairs to lines. In the other direction incidence gives a natural connected quotient of the pair Jacobian. The complete-fibre results of \cite[Theorem 10.5]{T3} determine the orders of certain cuspidal classes and their position with respect to old levels. The question for one particular branch is different. A function pulled back from the parameter line relates whole fibres, with ramification weights; it does not isolate the difference of two individual branches.

Let $p\geq5$, $R_n=\Z/p^n\Z$, and consider a compatible marked system on the projective line with three branch values and full geometric image $\PSL_2(R_n)$ at each level. Assume two of its meridians are primitive projective unipotents. Let $B_n$ be the line curve and $S_n$ the unordered complementary-pair curve. A line means a free rank-one summand of $R_n^2$; two lines are complementary if their reductions modulo $p$ differ. The ordered flag cover, which selects one of the two members of a pair, gives transpose incidence $I_n=M_n^t:J(B_n)\to J(S_n)$.

At either parabolic value $i=0,1$, write $Q_{n,i}$ for the branch of the axis of the integral unipotent, and $C_{n,i}$ for the branch of pairs consisting of that axis and a complementary line. We call the former the exact fixed line and the latter the distinguished mixed cusp. Other width-one line branches can occur at higher powers, so the word exact is important. Set
\[
 \begin{gathered}
 d_n=[Q_{n,0}-Q_{n,1}],\qquad c_n=[C_{n,0}-C_{n,1}],\\
 C_n^{\rm ab}=J(S_n)/I_nJ(B_n),\qquad y_n=c_n\bmod I_nJ(B_n).
 \end{gathered}
\]
At the specified flag the projection to lines has ramification index $p^n$, while the projection to pairs has degree one locally. Hence $I_nd_n=p^n c_n$. This proves $p^n y_n=0$, but gives no lower bound on its order. In particular, the rational image of incidence on homology is not enough to answer the question. If $H_n=H_1(S_n,\Z_p)$ and $V_n=H_1(B_n,\Z_p)$, the $p$-adic completion of the period lattice of the connected quotient is
\[
 \Lambda_n=H_n/\bigl((I_nV_n\otimes\Q_p)\cap H_n\bigr).
\]
Here the rational span is taken in $H_n\otimes\Q_p$. One must prove nondivisibility in this lattice, even if the image on integral homology is not saturated.

\noindent\emph{Individual cusp order and geometric norms} (Theorem~\ref{tow:thm:main-order}, \cite[Proposition 9.6]{EisWind}).
Under the above hypotheses, for every $n\geq1$,
\[
 \operatorname{ord}(y_n)=p^n,\qquad
 \nu(y_{n+1})=y_n,\qquad
 \varprojlim_\nu\langle y_n\rangle\simeq\Z_p.
\]
The norm $\nu$ and the transfer $P$ on the connected incidence quotients satisfy $\nu P=[p^2]$. No prime-to-$p$ condition on the third projective inertia is imposed. If the tower comes from an actual compatible projective representation over a fixed number field $F$ and the two marked parabolic values are individually rational over $F$, the branches, classes and maps in the theorem are defined over $F$.

The fixed-axis argument in \cite[Proposition 9.6]{EisWind} detects the individual class even after saturation. The distinction between a geometric norm and an arithmetic trace is already visible in the coefficient of this class. A chosen rational branch maps to its predecessor with coefficient one. A trace instead collects the conjugates of the branch, and its value depends on the field of definition.

\subsection{Arithmetic branches, transitions and point counts in the tower}
Exact order does not by itself specify the arithmetic distribution of the cusps. Theorem~\ref{tow:thm:dist-intro} describes their widths, residue fields and traces. For example, in a chart $[1:y]$ about the exact axis, a nonzero line label of depth $k=v_p(y)$, $1\leq k<n$, has width $p^{\max(n-2k,0)}$. Under the marked arithmetic hypotheses its field of definition is $F(\zeta_{p^{\min(k,n-k)}})$. The calculation also distinguishes two types of pair branches: affine gaps, whose cyclotomic labels are taken modulo sign, and mixed branches containing a near-axis line. Each pair branch above these two values has width $p^n$. The zero mixed label, defined by the exact axis, is rational; the nonzero mixed labels of depth $k$ have fields $F(\zeta_{p^{n-k}})$. These formulas account for the extra geometric branches without identifying all of them with rational ones.

There are $p$ branches above each pair branch at the next level. Each has relative ramification index $p$. Under full mod-$p$ cyclotomic image, a matched difference $r_{n+1}$ of branches with nonzero mixed labels above the two branches with $z=0$ satisfies
\[
 \Tr_{F(\zeta_p)/F}(r_{n+1})=\widehat c_n-c_{n+1}
 \quad\text{in }J(S_{n+1}).
\]
The hat sums the geometric points above the indicated divisor once each, without the ramification factor $p$ in pullback. For restricted cyclotomic image one sums the traces from the actual orbits. This is a field trace on one upper Jacobian; the norm $\nu$ is a map between different quotient Jacobians. They are not the same operation.

Even the complete-fibre difference and the individual class behave differently under geometric norm. Write $e_n$ for the class in $J(S_n)$ of the difference of the two complete reduced parabolic fibres (each geometric branch counted once). By \cite[Theorem 10.5]{T3} its order is $p^n$. The two systems of cyclic groups have transitions
\[
 \begin{array}{ll}
 \pi_*e_{n+1}=p e_n,&\displaystyle\varprojlim_{\pi_*}\langle e_n\rangle=0,\\[3pt]
 \nu(y_{n+1})=y_n,&\displaystyle\varprojlim_\nu\langle y_n\rangle\simeq\Z_p.
 \end{array}
\]
The factor in the first line counts all branches above the given point; in the second line a specified rational branch pushes down with coefficient one. Under the arithmetic hypotheses the Kummer maps give a canonical injection of the latter copy of $\Z_p$ into the inverse limit of the $p$-adic Selmer modules of $C_n^{\rm ab}/F$ (Section~\ref{tow:sec:norms}). The field is fixed and the varieties vary. It is in this precise sense that the norm system has a cohomological interpretation, not as a Selmer module of a fixed abelian variety over an arithmetic $\Z_p$-extension.

These branch calculations combine with the fixed-level point theorem for the two coefficient places over eleven. The minus genus-two family is
\[
        Y_0^2=X_0^5-5X_0^3+5X_0+2-4T.
\]
Its ordered unipotent matrices generate the full geometric projective special linear image at every eleven-power level, as shown in Section~\ref{tow:sec:ttv}. Any higher-level rational point forgets to a rational point at level one. For the line covers, the residue-field calculation leaves precisely the affine and exact fixed branches at $0,1$. For the pair covers it also leaves the question of the two rational branches at infinity. A different argument is needed there, since the local inertia has order five.

After a change of the characteristic-zero parameter, the family at infinity acquires the good limiting curve $Y^2=X^5-4$. The fifth-root rotation on its Jacobian has four integral rank-one eigenspaces at eleven. The self-adjoint real multiplication and polarization identify the two marked rank-two constituents as the pairs of opposite rotation characters. Over $\Q(\zeta_5)$ the diagonal-character ratio has full image $\Z_{11}^{\times}$. These facts determine the arithmetic action on the actual branches of the normalized pair covers. The unordered exact eigenpair is rational at every level; the width-five rational branch at level one has no rational lift at level $121$. Neither this argument nor the parabolic field calculation requires the higher-level saturation theorems.

\noindent\emph{Uniform rational points (Theorem~\ref{tow:thm:points-intro}).}
At both coefficient primes of the minus family over $K$,
\[
 \#B_n(K)=4\quad(n\geq1),\qquad
 \#S_n(K)=\begin{cases}4,&n=1,\\3,&n\geq2.\end{cases}
\]
The three pair points at higher levels are the two distinguished mixed cusps and the width-one branch at infinity. In addition, the compatible line and mixed cusp differences give classes of infinite order on the full Jacobians, with the primitivity statements in Section~\ref{tow:sec:ttv}. It is the image $y_n$ of the mixed difference $c_n$ in the quotient by $I_nJ(B_n)$ that has exact order $p^n$.

\subsection{Removing the preceding pair level}
One can go further and divide out the pullback from the preceding pair curve. Put
\[
 A_n=J(S_n)/(\pi^*J(S_{n-1})+I_nJ(B_n)),\qquad n\geq2,
\]
and write $x_n$ for the image of $y_n$. This further connected quotient has a different integral lattice. The ordinary geometric norm does not descend to compatible successive maps on nonzero $A_n$: on the old image, norm composed with transfer is multiplication by $p^2$. Thus neither an exact-order assertion in $C_n^{\rm ab}$ nor its inverse-limit theorem settles the order of $x_n$.

\noindent\emph{Orders at levels $p^2$ and $p^3$} (Theorem~\ref{tow:thm:new-intro}, \cite[Proposition 7.3 and \S10.6]{EisWind}).
At level $121$ in either marked minus tower, $x_2$ has order $121$. The reduced lifts $\delta,\eta$ of the specified lower-level divisors are of order eleven, and $11x_2,\delta,\eta$ are independent over $\F_{11}$. In particular
\[
       \langle x_2,\delta,\eta\rangle
       \simeq\Z/121\Z\oplus(\Z/11\Z)^2.
\]
In the general prime-field system above, suppose the third projective inertia group at level $p^3$ has order prime to $p$. If $\Delta_3$ denotes the image of the complete reduced parabolic fibre difference in $A_3$, then $x_3$ has exact order $p^3$ and $p^2x_3,\Delta_3$ are independent. Hence
\[
       \langle x_3,\Delta_3\rangle\simeq\Z/p^3\Z\oplus\Z/p\Z.
\]
The cube conclusion is geometric; the classes are rational under the marked arithmetic hypotheses. These results specify subgroups rather than the full torsion groups of the respective quotients.

At the square the image on integral homology is saturated at $p$ under the hypotheses of \cite[Theorem 15.1]{T3}. At the tame cube one must also account for the divided paths of \cite[Theorem 6.1]{EisWind}. Section~\ref{tow:sec:square} describes the arithmetic of the reduced lifts and transports the marked calculation to the conjugate coefficient prime. Section~\ref{tow:sec:cube} uses the order of $x_3$ to determine the order of an arithmetic trace.

\subsection{Arithmetic at thirteen: simultaneous logarithms}
The example at thirteen presents another obstacle to a point theorem. The marked endpoint family has signature $(7,7,\infty)$, with only one parabolic base value. Thus it lies outside the hypotheses of Theorem~\ref{tow:thm:main-order}. Let
\[
 F=\Q(\lambda),\qquad\lambda=2\cos(\pi/7),\qquad
 \mathfrak l=(13,\lambda-3).
\]
For this marking let $H$ and $R$ be the line and pair curves over the folded parameter $s=1/(4t(1-t))$, and $X$ and $S$ their quadratic pullbacks to the endpoint parameter $t$. Their genera are respectively $2,12,5,30$. The line curve has degree fourteen over its parameter line. To use its Jacobian for an arithmetic calculation, it is not enough to reconstruct a curve with the required passport. Theorem~\ref{l13:thm:model} gives an explicit sextic and Belyi function over $F$ and identifies the arithmetic cover at $\mathfrak l$ by ordered inertia and marked Frobenius. This identification is what makes subsequent divisor and local calculations applicable to the given torsion representation.

Write $B=J(H)$, and let $A,B_0$ be the branches above the folded parabolic value, of widths thirteen and one. The divisor $[B_0-A]$ is divisible by fourteen in $B(F)$: the construction supplies a point $G$ with $14G=[B_0-A]$. Two further explicit classes $I,Q$ are needed to account for its arithmetic. The even-degree two-descent has a scalar ambiguity. Square classes modulo scalars alone can lose a true cohomological kernel direction, so the dimension of this quotient is not a sufficient rank bound. Section~\ref{l13:sec:descent} accounts for the missing direction, imposes the actual local conditions, and supplies three independent rational classes.

\noindent\emph{The lower Jacobian (Theorem~\ref{l13:thm:rank}).}
The surface $B$ is geometrically simple, and
\[
 \rk B(F)=3,\qquad \Sel^{(2)}(B/F)\simeq\F_2^3,
 \qquad \Sha(B/F)[2]=0,\qquad |B(F)_{\tors}|\mid3.
\]
The classes $G,I,Q$ form a basis modulo two and generate a subgroup of finite index modulo torsion, with the prime exclusions in that theorem. The complementary threefold Prym of $X\to H$ is also geometrically simple. Its polarization has type $(1,2,2)$. The explicit bigonal construction and complementary isogeny give the bounds of Theorem~\ref{l13:thm:prym}, including rank at most eight, rather than an exact rank. The information on the two factors is therefore of different strengths.

Since $\dim B=2$ and $\rk B(F)=3$, the ordinary single-place rank inequality for Chabauty fails on this lower Jacobian. The number field supplies another possibility \cite{Siksek}. At the three places above the completely split prime $43$, one obtains six logarithmic coordinates for one global vector of three Mordell--Weil coefficients. The same coefficients must serve at all three places. Incidence maps the pair curve $R$ into $H^{(2)}$ and, after subtracting a fixed degree-two divisor, into $B$. Annihilating the common logarithmic span gives three equations in the three local parameters on a product of discs. The codimension of the logarithmic span equals the dimension of the product of discs. The rank of the actual tangent matrix and estimates for the higher terms therefore matter. At a collision of lines the local trace has to be computed on the normalized branch, not by independently counting coincident sheets.

\noindent\emph{Points on specified fibres and local isolation (Theorems~\ref{l13:thm:special} and \ref{l13:thm:points}).}
On the three distinguished fibres of $R$ over $s=0,1,\infty$ there are precisely three $F$-points, denoted $R_0,R_1,R_\infty$. There are exactly four $F$-points of $S$ above these fibres; at the smooth half fibre $t=1/2$ the marked projective image is the full split normalizer of order $24$, with the pair ordered over $F(i)$. For the map $j(r)=[i_R(r)-(A+B_0)]$, where $i_R$ is normalized incidence, one has
\[
 j(R_0)=0,\qquad j(R_1)=-32G-2I,\qquad j(R_\infty)=-12G.
\]
The simultaneous logarithmic equations show that the three known points are the only rational points in their respective product residue discs, with rational points embedded diagonally in the three completions. The corresponding lifts to $S$ are exactly the four specified points. It is not a global point determination. The finite tests of Sections~\ref{l13:sec:sieve}--\ref{l13:sec:local} restrict $138624$ possible reduction tuples to a set of $132350$ possible reduction tuples. Necessary quadratic-lifting conditions leave $20444$ possible image tuples for $S(F)$, including the three known ones. The remaining tuples are not established rational points. Further arithmetic control, for example through the complementary Prym, is needed for the global problem.

\subsection{Scope and organization}
The exact-order and distribution results give a concrete geometric norm system. In the constructions of Ribet and Wiles \cite{Rib,Wil}, congruences yield arithmetic Galois extensions with specified local ramification; field-norm transitions are essential in cyclotomic Iwasawa theory \cite{Iwa,MW}. Here the field is fixed and the Jacobians vary. The work in preparation \cite{CyclotomicCusps} relates the marked individual cusp classes to arithmetic Kummer parameters by pairing them with dual complete-fibre classes. A different comparison of hypergeometric Tate lattices at a fixed fibre gives arithmetic Selmer modules in a cyclotomic extension \cite{HyperIw}; the constrained adjoint deformations are studied in \cite{AdjointSelmer}. None of these comparisons identifies the geometric norm with corestriction in Galois cohomology. Section~\ref{tow:sec:arithmetic} establishes the bounded-field obstruction on a fixed target and the finiteness of smooth CM parameters of the specified minus family by nonspeciality and Andr\'e--Oort. These restrictions matter in considering analogues of the CM and Heegner-point methods of \cite{CW,Rub,GZ,Kol}. Section~\ref{common:outlook} discusses these arithmetic comparisons and the questions that they leave open.

There are three principal reading routes. For the complete point theorems at eleven, Section~\ref{common:geometry} gives the common incidence convention and Sections~\ref{l11:sec:intro}--\ref{l11:sec:descent} give the marked models and descent. Sections~\ref{l11:sec:xpoints}--\ref{l11:sec:ypoints} determine the line points, and Sections~\ref{l11:sec:index}--\ref{l11:sec:split} supply the extra integral test for pairs. Sections~\ref{l11:sec:application} and~\ref{l11:sec:questions} discuss the residual images and the remaining nonsplit case.

For the point counts in the towers, read the branch calculation in Section~\ref{tow:sec:distribution} and then Section~\ref{tow:sec:ttv}, using Part~I for the first level. The exact orders of cusp classes are independent of that argument. Sections~\ref{tow:sec:order}--\ref{tow:sec:norms} concern incidence alone, while Sections~\ref{tow:sec:square}--\ref{tow:sec:cube} also remove the preceding pair level.

For the level-thirteen arithmetic one may start with Section~\ref{common:geometry} and Sections~\ref{l13:sec:intro}--\ref{l13:sec:descent}; Sections~\ref{l13:sec:incidence}--\ref{l13:sec:local} use the rank theorem for $B$ to obtain the local and finite point restrictions. The complementary Prym calculation in Section~\ref{l13:sec:prym} is additional arithmetic information, not a completed solution to the point problem. Appendices A--D give selected calculations at eleven, E--G concern the towers, and H--L give the equations and selected calculations at thirteen. The principal statements in the individual parts give the full hypotheses and the arithmetic markings for each of these routes.

\tableofcontents

\section{Marked covers and incidence}\label{common:geometry}
A marking fixes the coefficient place, the base parameter and the ordered branch data on the arithmetic torsion construction. We use the smooth projective normalization of each cover. At a branch value the geometric points correspond to inertia orbits on the generic sheets. The width of an orbit is its length. For a map of such covers the relative ramification index is the ratio of widths. In particular, counting geometric points in the inverse image of a branch need not compute its pullback as a divisor.

\subsection{The full unordered-pair correspondence}

Let $Y\to\mathbf P^1$ be a finite cover of degree $n=p+1$ over a number field $F_0$, where $p$ is an odd prime, and $Y$ is smooth, projective and geometrically connected. On the \'etale locus of the base take the off-diagonal fibre product and its quotient by the switch. Denote their smooth projective normalizations by $W_1$ and $Y_s$ respectively (allowing disconnected curves). The ordinary unordered-pair locus has a map to the symmetric square $Y^{(2)}$ sending a pair to its sum. It is an isomorphism onto that ordinary locus in the symmetric square, since the support of the divisor recovers its common base value. The map extends by properness. At every point of the closure the base value is recovered from the support, even at a collision, so the fibres of the extended map are finite. It is therefore the normalization of the reduced closure. Its divisor at a boundary point is the sum of the two geometric limiting centres with their multiplicities. Distinct normalized branches can have the same divisor. Geometric connectedness is equivalent to transitivity of the geometric monodromy on unordered two-element sets. In particular the natural action containing $\PSL_2(\F_p)$ has connected pair cover.

Let $a:W_1\to Y$ select the first member and $b:W_1\to Y_s$ omit the selection. On Jacobians put $M=a_*b^*$. If $b$ has one ramification point over a pair branch, the selected centre is counted twice, exactly as in the limiting incidence divisor. Let $d_0$ be a rational degree-two Picard class and write $j_s(r)=[i(r)]-d_0$. A rational effective divisor representing $d_0$ is sufficient but not necessary; a rational point of the Picard scheme suffices. Without such a reference the natural target is a Picard torsor. A local origin alone is not a rational Mordell--Weil condition.

\begin{proposition}\label{l13:prop:gram}
For the full unordered-pair correspondence,
\begin{equation}\label{l13:eq:gram}
 MM^{\mathsf t}=[p-1]\quad\text{on }J(Y).
\end{equation}
The map $M$ is surjective and its transpose has finite kernel killed by $p-1$. For connected $Y_s$ the pullback of invariant differentials on $J(Y)$ by $j_s$ is injective in characteristic zero. At good reduction it is also injective if the residue characteristic does not divide $p-1$.
\end{proposition}
\begin{proof}
On ordinary sheets the incidence matrix between singleton labels and all unordered pairs has Gram matrix $(n-2)I+\mathbf1\mathbf1^{\mathsf t}$. The second correspondence factors through the Jacobian of the parameter line and vanishes there. Moving degree-zero divisors away from the branch values proves \eqref{l13:eq:gram} on compact Jacobians. The transpose, for the canonical polarizations, induces the indicated identity on invariant forms after composing with $M$. Identifying invariant forms with curve forms proves the assertions on pullbacks. Over the integers away from $p-1$ the same identity gives a direct splitting on the Tate modules; over characteristic zero one uses the rational projector $(p-1)^{-1}M^{\mathsf t}M$.
\end{proof}

\noindent\begin{minipage}{\linewidth}
\subsection{Scope and notation}
In \eqref{l13:eq:gram} the scalar is ten for twelve lines and twelve for fourteen. Over $\Z/p^n$ the two lines must span the free module of rank two, so their reductions must be distinct. Section~\ref{tow:sec:geometry} computes the flag multiplicities.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Setting & Line and pair curves & Jacobians or quotients\\
\midrule
I, endpoint & $X$ & elliptic Prym $A$\\
I, minus & $Y,\ Y_s$ & surface Prym $P$\\
II, general & $B_n,\ S_n$ & $C_n^{\rm ab}$, then $A_n$ for $n\ge2$\\
III, folded & $H,\ R$ & $B=J(H)$\\
III, endpoint & $X,\ S$ & threefold Prym $P$\\
\bottomrule
\end{tabular}
\end{center}
The symbols in the table are local to the indicated part. In Part~I, $X$ is the genus-two endpoint line curve and $P$ is the surface Prym of $Y$; in Part~III, $X$ is the genus-five endpoint line curve and $P$ its threefold Prym. At the matching minus marking $B_1=Y$ and $S_1=Y_s$. The class $H$ in Part~I becomes $H_1^{\rm cusp}$ in Part~II. In Part~III the letter $H$ denotes a curve. For a homomorphism of Jacobians we take the quotient by its connected image. On integral periods this requires intersecting the rational image with the ambient lattice. This convention will be important even for a torsion class specified by just one relative path.\end{minipage}

\clearpage
\part{Rational points and cuspidal arithmetic at eleven}

\section{Two quadratic pullbacks at eleven}{}\label{l11:sec:intro}
The two covers at eleven can be compared on one elliptic curve. We begin with their equations, since the quadratic functions determine which divisors on that curve can lift. The arithmetic of the second pullback will also supply the initial level of Part~II.

\subsection{The two marked covers}\label{l11:sub:auto4}
Set $K=\Q(\sqrt5)$, $\vp=(1+\sqrt5)/2$, $\alpha=\vp-1$, and let $\sigma$ denote conjugation. Put $\p_1=(11,\alpha-3)$, $\p_2=(11,\alpha-7)$. Use the elliptic curve and point
\begin{equation}\label{l11:eq:E}
 E:\ y^2+y=h(x)=x^3-\vp x^2+(2-\vp)x+\vp,
 \qquad G=(6-3\vp,16-11\vp).
\end{equation}
By \cite[Proposition 7.8]{Jas}, $E(K)=\Z G$. Write $O$ for the origin and $s=\beta=1/u$ for the Belyi function (the coefficients are in \eqref{l11:eq:ufn} and Table~\ref{l11:tab:u}). We write $B$ for a point of $E$ in these original coordinates. Define smooth projective curves by the quadratic extensions
\begin{equation}\label{l11:eq:extensions}
 \begin{array}{lll}
 X: & w^2=1-u, & s=1/(4t(1-t)),\\
 Y: & w^2=(u-1)/u, & s=4T(1-T),
 \end{array}
\end{equation}
where $w=1-2t$ or $1-2T$ in the respective row. The displayed $X$ belongs to the endpoint coefficient prime $\p_1$ and the displayed $Y$ to the TTV coefficient prime $\p_2$. For the other prime in each family all coefficients are conjugated. This assignment matters for the residual representations, not merely for the equations as abstract curves.

\begin{theorem}[Borel points over $K$]\label{l11:thm:points}
For the displayed markings the following lists are complete:
\begin{center}
\begin{tabular}{lll}
\toprule
Curve & $B$ & Parameter values above $B$ \\
\midrule
$X$ & $O,8G$ & $t=\infty$ (one at each) \\
$X$ & $-G$ & $(112\vp-151)/25,\ (176-112\vp)/25$ \\
$X$ & $9G$ & $(16\vp+33)/625,\ (592-16\vp)/625$ \\
$Y$ & $O,8G$ & $T=0,1$ (two at each) \\
\bottomrule
\end{tabular}
\end{center}
In particular $\#X(K)=6$ and $\#Y(K)=4$. The widths at the points over $O,8G$ are $11,1$, respectively, for both families. At the other coefficient primes the lists are conjugated.
\end{theorem}
Over the smooth parameter locus the TTV line cover has twelve sheets, each representing a residual line. The split-normalizer curve $Y_s$ parametrizes unordered pairs of distinct sheets above the same parameter; it is the smooth projective normalization of the parameter line in the function field of that unordered off-diagonal fibre square. It has degree 66 and genus 21 (Section~\ref{l11:sec:split}).
\begin{theorem}[Split-normalizer points]\label{l11:thm:mainsplit}
At both coefficient primes above eleven, $Y_s(K)$ consists of precisely four points: one above each of $T=0,1$, of width eleven, and two above $T=\infty$, of ramification indices one and five. In particular there is no point above a smooth parameter.
\end{theorem}
Section~\ref{l11:sec:split} gives the proof, including the arithmetic descent of the branch of ramification index five. The resulting classification of residual images is stated in Theorems~\ref{l11:thm:endimages} and \ref{l11:thm:ttvimages}: the four exceptional endpoint parameters give full projective Borels and the exact normalized linear groups, whereas the only remaining proper projective image types for a smooth TTV parameter are subgroups of a nonsplit normalizer and the exceptional type $S_4$. The latter is a group-theoretic possibility, not an assertion of arithmetic occurrence.
\subsection{Cusps and Pryms}\label{l11:sub:auto40}
Let $q$ denote the quadratic map to $E$ on either curve, with deck involution $\tau$. Write $q_*$ for pushforward of divisor classes and $q^*$ for pullback. Put $A=\ker(q_*:J(X)\to E)^0$ and $P=\ker(q_*:J(Y)\to E)^0$. On $X$ write $P_{11},P_1$ for the ramified cusps above $O,8G$. On $Y$ write $P_i,Q_i$ for the cusps above $O,8G$ with $T=i$. Set
\[
 \Delta=[P_1-P_{11}],\qquad D=[P_0-P_1],\qquad H=[Q_0-P_0].
\]
Let $C_X,C_Y$ be the images in the respective Jacobians of degree-zero divisors supported on the parabolic cusps just listed.
\begin{theorem}[Cuspidal and Jacobian arithmetic]\label{l11:thm:arith}
With the above conventions,
\begin{align}
 \Delta&=q^*(4G), & C_X&=\Z\Delta,\label{l11:eq:cx}\\
 C_Y&=\Z H\oplus\Z D, & \divi(T/(T-1))&=11P_0+Q_0-11P_1-Q_1.\label{l11:eq:cy}
\end{align}
The displayed principal relation generates the full principal lattice on the four cusps of $Y$; the principal lattice on the two cusps of $X$ is zero. Both $J(X)(K)$ and $J(Y)(K)$ are isomorphic to $\Z^2$. The elliptic Prym $A$ has rank one, trivial torsion and $\Sha(A/K)[2]=0$. The surface $P$ is absolutely simple, with $\End_{\overline K}(P)=\Z$, induced polarization $\lambda$ of type $(1,2)$, and
\begin{equation}\label{l11:eq:rankP}
 P(K)\simeq\Z,\qquad \Sha(P/K)[2]=0,\qquad D\notin2P(K).
\end{equation}
In particular neither Jacobian has a nonzero $K$-abelian quotient of rank zero: by Poincar\'e reducibility every simple $K$-isogeny factor has positive rank.
\end{theorem}

\begin{theorem}[Integral cusp index]\label{l11:thm:index}
The norm $J(Y)(K)\to E(K)$ is onto. If $m=[P(K):\Z D]$, then $m$ is odd and
\[
 J(Y)(K)/C_Y\simeq\Z/(8m)\Z.
\]
The primes in \eqref{l11:eq:excluded} do not divide $m$. The remaining odd index $m$ is undetermined.
\end{theorem}

The proof of \eqref{l11:eq:rankP} uses the polarization $\lambda:P\to P^\vee$ and its complementary isogeny $\mu:P^\vee\to P$ with $\mu\lambda=[2]$. The two kernels have different Galois structures: in the complementary descent a permutation module split by $K(\sqrt{-11})$ leads to seven independent local equations on an eight-dimensional square-class space. A rational-kernel term in the isogeny Selmer sequence is essential.

The two Borel point proofs use this arithmetic in different ways. On $X$ the two elliptic factors provide independent logarithmic equations at the two places above 19; at the cusps the quadratic term is needed. On $Y$ the cusp classes span the rational Mordell--Weil space, and two first-order Picard computations give the same reduction of an exact annihilating differential. The incidence identity $M_sM_s^t=[10]$ of Proposition~\ref{l13:prop:gram} (see also \cite[Proposition 6.1]{T3}){} gives a nonzero pullback of that form to $Y_s$. Here integral information is needed as well: the degree-two elliptic norm sieve leaves six discs, and the exclusion of seven from $m$ makes the finite Prym test strong enough to eliminate the two ordinary discs. The pulled-back differential isolates the four boundary points. Full saturation is not required.

\subsection{Mathematical background and organization}\label{l11:sub:auto71}
The Borel markings use the integral lattice with real multiplication (RM) and Hecke pullback of \cite[\S\S3--5]{T1}, and the faithful $(5,5,\infty)$ realization and arithmetic descent of \cite[\S\S4--5]{T2}. The integral boundary framework of \cite{T3} motivates the cusp computation. On $Y$ the difference of the reduced fibres at $T=0,1$ has class $-10D$, of infinite order, although the weighted difference is principal. This is a mixed-width Borel example, distinct from the uniform-width torsion theorems in \cite{T3}. Related analytic criteria for cuspidal torsion appear in \cite{Bur,BM}. Our descent treats a specified $(1,2)$-polarized Prym over a real quadratic field; compare the broader family studied by Laga \cite{Laga}. The identity $M_sM_s^t=[10]$ on $J(Y)$ gives an injective pullback on invariant differentials to $J(Y_s)$ (Proposition~\ref{l13:prop:gram}){}. The contribution here is the arithmetic of these marked examples and the use of that arithmetic in a point calculation on the larger curve. We do not claim a generalization of the classical Hecke or winding-quotient theory to all nonarithmetic triangular levels.

The fixed-cover point theorems here complement the varying-fibre results of \cite{Hyper}. For smooth rational parameters of the minus Dickson pencil, the latter restrict nonsplit-normalizer images at eleven to the locus
\[
 T=\frac{x^{11}}{2z^5},\qquad x^{11}+y^{11}=2z^5,
\]
with the primitiveness and parity conditions in that theorem. They also prove full linear image at both coefficient primes on the primitive untwisted Frey locus. These conclusions use additional local and residual-character arguments, not just the exclusion of split-normalizer images proved here. The displayed Diophantine condition is necessary but need not suffice. The nonsplit point problem over $K$ remains open.

After identifying the covers in Section~\ref{l11:sec:mark}, we develop the cuspidal and Prym arithmetic in Sections~\ref{l11:sec:genus2}--\ref{l11:sec:descent}. The endpoint argument is completed in Section~\ref{l11:sec:xpoints}; Sections~\ref{l11:sec:ypoints}--\ref{l11:sec:split} develop the Borel annihilator, integral index and its application to the pair curve. Section~\ref{l11:sec:application} treats the residual images. Section~\ref{l11:sec:questions} gives the remaining questions. Appendices A--D give the methods and selected numerical data.

\section{The elliptic source and its markings}\label{l11:sec:mark}
\subsection{Belyi data}\label{l11:sub:auto83}
The explicit source in \eqref{l11:eq:E} is from \cite[Proposition 7.4]{Jas}. Its Belyi map is given by
\begin{equation}\label{l11:eq:ufn}
 u=\frac{a_E(x)+b_E(x)y}{8000(x-49+29\vp)},\qquad \beta=1/u.
\end{equation}
\begin{table}[htbp]
\centering
\begin{tabular}{rll}
\toprule
Power of $x$ & $a_E$ & $b_E$\\
\midrule
6 & $-836\vp-517$ & $0$\\
5 & $1137\vp+654$ & $-322\vp-199$\\
4 & $1736\vp+4042$ & $-741\vp-452$\\
3 & $-55853\vp+78434$ & $3552\vp+2219$\\
2 & $-100380\vp+167790$ & $12013\vp-19434$\\
1 & $-61795\vp+107025$ & $101136\vp-172353$\\
0 & $17124\vp-32172$ & $21933\vp-30319$\\
\bottomrule
\end{tabular}
\caption{Coefficients of $a_E,b_E$ in $u=1/\beta$.}\label{l11:tab:u}
\end{table}
At removable values cancel common zeros in the local ring before evaluating the function. The fibre divisors of $\beta$ at $0,1,\infty$ are $11(O)+(8G)$, twice a divisor of six distinct points, and $5B_1+5B_2+B_3+B_4$. The four abscissas at infinity are the roots of
\begin{align}\label{l11:eq:branch}
 f_1&=x^2+(24\vp-40)x+27-17\vp,\\
 f_2&=x^2+(52\vp-80)x+3451-2129\vp.\label{l11:eq:f2}
\end{align}
The corresponding ordinates are $-a_E/b_E$. The quadratic splitting fields over $K$ are $K(\sqrt{11(2+\vp)})$ and $\Q(\zeta_5)$, respectively. For the verification of the fibre multiplicities use $\Nm(a+by)=a^2-ab-hb^2$ in $K(E)/K(x)$; the norm of the numerator of $u$ is a nonzero constant times $(x-49+29\vp)f_1^5 f_2$, and the norm of the numerator of $u-1$ is a constant times $(x-49+29\vp)$ times a square. Resolving the removable denominator gives the stated divisors. The pole at $O$ has order eleven. The listed indices account for all ramification by Riemann--Hurwitz.

For $X$ the odd valuations of $1-u$ occur at $O,8G$; its map to $t$ has types $(5,5,1,1)$ at $0,1$, and $(11,1)$ at $\infty$. For $Y$ the odd valuations of $(u-1)/u$ occur at $B_1,\ldots,B_4$; its map to $T$ has types $(11,1)$ at $0,1$ and $(5,5,1,1)$ at infinity. Riemann--Hurwitz applied to the degree-two maps to $E$ gives genera two and three. In particular the endpoint pullback is associated with the faithful index-two inclusion of $\Delta(5,5,\infty)$ in $\Delta(2,5,\infty)$; the TTV pullback is a different quadratic parameter change, ramified also at the odd-order elliptic value. We use triangular level terminology for the latter in its marked Hecke-pullback sense, not to assert a faithful orbifold inclusion of the same kind. For the definitions and low-genus enumeration of congruence triangle levels see \cite{CV,CVerr,DRV}.

\subsection{Coefficient-prime assignment}\label{l11:sub:auto114}
\begin{proposition}\label{l11:prop:mark}
The marked normalized pullbacks have the following assignments over $K$:
\begin{center}
\begin{tabular}{llll}
\toprule
Coefficient prime & TTV source & Endpoint source & Clark--Voight prime\\
\midrule
$\p_1$ & $(E,\beta)^\sigma$ & $(E,\beta)$ & $\q_2$\\
$\p_2$ & $(E,\beta)$ & $(E,\beta)^\sigma$ & $\q_1$\\
\bottomrule
\end{tabular}
\end{center}
Here $\q_1=(11,\lambda_5-3)$, $\q_2=(11,\lambda_5-7)$; the Clark--Voight generator $\lambda_5=2\cos(2\pi/5)$ takes residues $3,7$ at $\q_1,\q_2$; the trace-field identification in the endpoint marking sends $\lambda_5$ to $-1-\alpha$.
\end{proposition}
\begin{proof}
The unordered pair of elliptic covers is identified by \cite[Proposition 7.7 and Lemma 7.5(b)]{Jas}, including the two order-five classes. To distinguish these candidates take $T=3$ and compute Frobenius at the good place $(41,\vp-7)$, where $s=4T(1-T)=-24\equiv17\pmod{41}$. This place of residue characteristic 41 is separate from the coefficient primes above eleven that label the constituents. At this place the displayed and conjugate equations give zero and two rational points above $17$, respectively, with the removable value at $-8G$ resolved. The specialization retains the degree-twelve map: the two branch quadratics and the degree-six polynomial over $s=1$ have disjoint separable centres in their respective fibres and the leading pole coefficient at $O$ is a unit. The TTV symmetric rotation has eigenvalue $\zeta_5+\zeta_5^{-1}=\alpha$ on the $dX/Y$ constituent; it is the inverse character pair $\{3,7\}$ for the exponent vector $(1,9,1)$ of \cite[\S2.1, (21)--(22), and \S5, (81)]{T1}. Choose a primitive tenth root $\zeta_{10}$ in characteristic zero with $\zeta_{10}^2+\zeta_{10}^{-2}=\alpha$. At the auxiliary place reduce $\zeta_{10}$ to $6^4$ in $\F_{41}$, where $6$ is primitive and $\alpha$ reduces to $6$. The two coefficient reductions of $\zeta_{10}$ to $7,2$ in $\F_{11}$ give $\alpha$ modulo the respective primes as $3,7$. For nonzero arguments of $x(1-x)^9(1-3x)$ let $k$ be the discrete logarithm to base 6. The inverse-deck character sum $-\sum\zeta_{10}^{-3k}$ gives the trace of arithmetic Frobenius in the covariant convention; its reductions at the respective coefficient primes are $5,10$. With determinant 41 the discriminants are $4,2$, giving two lines and no lines, respectively. Thus the displayed model belongs to $\p_2$ for TTV. The good fibre is used to label two already identified geometric candidates.

Upstairs at the TTV order-five value the squared traces are $9,5$ at $\p_1,\p_2$. The TTV parameter change ramifies to order two at infinity, so the upstairs inertia generator is the square of one downstairs. For a determinant-one lift of trace $t_{\rm tr}$ its square has trace $t_{\rm tr}^2-2$, and $(9-2)^2=5$, $(5-2)^2=9$ modulo eleven. The downstairs classes are thus $5,9$. The endpoint parameter is unramified there, with both finite squared traces $9$ at $\p_1$ and $5$ at $\p_2$ by \cite[Proposition 5.3 and Corollary 5.5]{T2}. This reverses the assignment of the elliptic source. The same trace-field comparison exchanges $\q_1,\q_2$. The natural transitive line action of $\PSL_2(\F_{11})$ has trivial centralizer: the stabilizer of a line fixes only that line. Consequently a marked geometric isomorphism between these $K$-covers is unique and descends. This proves the arithmetic, not just geometric, identification.
\end{proof}

On the smooth parameter locus these degree-twelve fibres are the finite schemes of lines in the relevant two-dimensional residual constituent. A $K$-point of such a fibre is equivalent to a Galois-stable line. This interpretation concerns the Borel quotient, and does not identify the constant field of a regular labelled Galois closure with the field of definition of the quotient.

\section{The genus-two curve and its elliptic Prym}\label{l11:sec:genus2}
\subsection{The cusp divisor and the square class}\label{l11:sub:auto138}
The norm of $\Delta$ is $8G$. Write $\divi(1-u)=(O)+(8G)+2M$ on $E$, where $M$ is a $K$-divisor. Then $\divi(w)=P_{11}+P_1+q^*M$ and $q^*(O)=2P_{11}$, hence $\Delta=q^*[-M-(O)]$. Writing $L_0=[-M-(O)]$, we obtain $2L_0=8G$. Since $E(K)[2]=0$, $L_0=4G$ and $\Delta=q^*(4G)$ has infinite order by its norm. Independently, the orders $22,29$ at $(19,\vp-5),(31,\vp-13)$ exclude rational torsion by prime-to-residue-characteristic specialization. Thus no nonzero degree-zero divisor supported on the two cusps is principal.

Translate by $-4G$, writing $U=B-4G$. Set
\begin{equation}\label{l11:eq:sextic}
 x_0=3\vp+2=x(4G),\quad c=\frac{1941-1432\vp}{1600},\quad F(x)=4h(x)+1.
\end{equation}
The functions $1-u$ and $x(B-4G)-x_0$ have the same divisor modulo two. The ratio $(1-u)/(x(B-4G)-x_0)$ has even divisor; its half has class in $E(K)[2]=0$ and is principal over $K$. Thus the ratio is a rational square times a constant. Evaluation at $B=G$ fixes the remaining square class by
\[
 \frac{1-u(G)}{x(3G)-x_0}=c.
\]
Thus a sextic equation for $X$ over $K$ is
\begin{equation}\label{l11:eq:X}
 V^2=F(x_0+cz^2),\qquad U=(x_0+cz^2,(V-1)/2).
\end{equation}
The two elliptic quotients will provide the two logarithmic conditions in Section~\ref{l11:sec:xpoints}. The maps are the quotients by $(z,V)\mapsto(-z,V)$ and $(z,V)\mapsto(-z,-V)$. For the latter use $r=z^2,v=zV$ to get $v^2=rF(x_0+cr)$ with origin $(0,0)$. Both degree-two maps ramify; their pullbacks are injective since a nontrivial pullback kernel would give an intermediate \'etale double cover. The hyperelliptic involution acts by $-1$ on $J(X)$, so the second pullback is anti-invariant for the deck involution of the first map. It lies in $A$ and injectivity and dimension identify it with $A$. Its polarization induced from $J(X)$ is twice the principal elliptic polarization.

\subsection{Arithmetic of the elliptic factors}\label{l11:sub:auto155}
Inverting $r$ gives Weierstrass coordinates before minimization $X_o=F(x_0)/z^2$, $Y_o=F(x_0)V/z^3$. Their coefficients are $a_2=cF'(x_0)$, $a_4=c^2 F''(x_0)F(x_0)/2$, $a_6=4c^3 F(x_0)^2$, $a_1=a_3=0$. With
\[
 u_0=(37\vp-32)/40,\qquad r_0=(31203\vp+9503)/1600,
\]
the change $X_o=u_0^2 X_a+r_0$, $Y_o=u_0^3Y_a$ gives a global minimal equation
\begin{equation}\label{l11:eq:A}
 A:\quad Y_a^2=X_a^3+X_a^2+(40\vp-13)X_a+1400\vp+943.
\end{equation}
The invariant $j=(8814592\vp-14262272)/11$ and the local reduction data in Table~\ref{l11:tab:badA} follow by exact calculation.
\begin{table}[htbp]
\centering
\begin{tabular}{lrrrr}
\toprule
Place & $v(\Delta_{\min})$ & Kodaira type & Conductor exponent & Tamagawa number\\
\midrule
$(2)$ & 8 & IV$^*$ & 2 & 3\\
$(\sqrt5)$ & 6 & I$_0^*$ & 2 & 1\\
$\p_1$ & 3 & III & 2 & 2\\
$\p_2$ & 1 & I$_1$ & 1 & 1\\
\bottomrule
\end{tabular}
\caption{Reduction data for the displayed endpoint Prym.}\label{l11:tab:badA}
\end{table}
In particular its conductor is $(2)^2(\sqrt5)^2\p_1^2\p_2$, of norm $532400$.
\begin{proposition}\label{l11:prop:A}
$A(K)$ is torsion-free of rank one, with $\Sha(A/K)[2]=0$. The point $R=(1-4\vp,-14-24\vp)$ on \eqref{l11:eq:A} has infinite order. Hence $J(X)(K)\simeq\Z^2$.
\end{proposition}
\begin{proof}
The number-field torsion calculation and algebraic $2$-descent in Appendix~\ref{l11:app:cert} give $A(K)_{\tors}=0$ and $|\Sel_2(A/K)|=2$. The point $R$ is nonzero and hence has infinite order. The Kummer sequence gives equality and the assertion about $\Sha[2]$. The independent descent on $E$ also gives $|\Sel_2(E/K)|=2$; we use Jaswal's stronger integral assertion for its generator. The norm on $J(X)$ has connected kernel $A$ and torsion maps to torsion, so the torsion of $J(X)(K)$ vanishes. The rational isogeny decomposition into $E,A$ gives the rank. No claim about full odd saturation of $R$ is needed.
\end{proof}

\section{The genus-three curve and its surface Prym}\label{l11:sec:genus3}
\subsection{A marked quartic}\label{l11:sub:auto188}
Translate now by $G$, writing $U=B+G$. Define
\begin{equation}\label{l11:eq:a}
 \begin{split}
 a(x)&=72\vp-167+(448-288\vp)x+(64-16\vp)x^2,\\
 m_0&=144\vp-312,\qquad h_0=(a+m_0y)/121.
 \end{split}
\end{equation}
The kernel of evaluation of $1,x,x^2,y$ at the four translated branch points is one-dimensional; substitution using \eqref{l11:eq:branch} gives the numerator in \eqref{l11:eq:a}, normalized by $h_0(G)=1$. It has exactly these four simple zeros and pole of order four at the origin. The divisor modulo two agrees with that of $(u-1)/u$ in the original coordinate. As $E(K)[2]=0$ the quotient is a square times a constant, and evaluation at $B=O$ fixes the constant square class to be trivial. The smooth projective curve is therefore the plane quartic
\begin{equation}\label{l11:eq:Y}
 (121z^2-a)^2+m_0(121z^2-a)=m_0^2 h(x),
 \qquad y=(121z^2-a)/m_0.
\end{equation}
It is geometrically integral from its quadratic function field. Its arithmetic genus equals its geometric genus three, which proves smoothness after homogenization of degree four. In particular it is nonhyperelliptic. We choose the sign so that $P_0,P_1$ are $(U,z)=(G,1),(G,-1)$. The width-one points have $U=9G$, $z=\pm(16\vp+13)/55$ where $Q_1$ has $z=(16\vp+13)/55$. The sign is verified by the divisor logarithm in Section~\ref{l11:sec:ypoints} and the principal cusp relation. The deck involution is $z\mapsto-z$.

The ramified norm has connected kernel $P$ by injectivity of pullback and duality. The intersection with $q^*E$ is $q^*E[2]$, since $q_*q^*=[2]$. By duality the annihilator of $P$ in the principally polarized $J(Y)$ is $q^*E$. The restricted polarization therefore has kernel $P\cap q^*E=q^*E[2]$, of order four, and type $(1,2)$. In particular $J(Y)\sim_K E\times P$.
\subsection{Torsion and cuspidal classes}\label{l11:sub:auto204}
\begin{proposition}\label{l11:prop:tors}
The rational torsion of $P$ is zero, and $D$ has infinite order.
\end{proposition}
\begin{proof}
Point counts for $E,Y$ at two good places and their quadratic residue extensions give Table~\ref{l11:tab:frob}. Good reduction follows from the nonsingular quartic or the smooth tame double cover after removing even valuations. The branch discriminant and the elliptic discriminant are units at the indicated places (see Section~\ref{l11:sec:descent}). Subtracting the counts on $Y$ from those on $E$ yields the traces on $P$ of the first two powers of Frobenius; Newton's identity and duality give the quartics $W_{29},W_{31}$ below.
\begin{table}[htbp]
\centering
\begin{tabular}{lrrrrr}
\toprule
$(p,\vp\bmod p)$ & $\#E(k)$ & $\#Y(k)$ & $\#E(k_2)$ & $\#Y(k_2)$ & $\#P(k)$\\
\midrule
$(29,6)$ & 36 & 30 & 864 & 916 & 706\\
$(31,13)$ & 29 & 28 & 1015 & 986 & 916\\
\bottomrule
\end{tabular}
\caption{Good-reduction data; $k_2/k$ is quadratic.}\label{l11:tab:frob}
\end{table}
\begin{align}\label{l11:eq:weil}
 W_{29}(x)&=x^4-6x^3+44x^2-174x+841,\\
 W_{31}(x)&=x^4-x^3-14x^2-31x+961.\label{l11:eq:w31}
\end{align}
Since $\gcd(706,916)=2$ and neither residue characteristic divides the other order, torsion can have order at most two.

Write $R_i$ for the ramification points above $B_i$ of the double cover. For an even subset $S$ of the four indices choose a divisor class $A_S$ on $E_{\overline K}$ with $2A_S\sim\sum_{i\in S} B_i$. The class $[\sum_{i\in S}R_i]-q^*A_S$ belongs to $P[2]$. The four choices of the half differ by $q^*E[2]$. Two subsets give equal classes modulo $q^*E[2]$ only if equal or complementary: after correcting by a pullback the difference is a principal invariant divisor. Its function $f$ satisfies $\tau(f)/f\in\{1,-1\}$ because this quotient is constant and $\tau^2=1$. An even eigenfunction descends to $E$ and has even valuation at the ramification points; an odd eigenfunction differs from $w$ by a function on $E$ and has odd valuation at all four. This proves the assertion by parity. The four resulting cosets of $q^*E[2]$, each of size four, exhaust $P[2](\overline K)$. The complement relation follows from the ramification divisor of $w$ after removing pullbacks.

The two distinct quadratic branch fields allow the independent transpositions $(12)$ and $(34)$. The only nonzero invariant even partition modulo complements is represented by $\{1,2\}$. This subset itself is invariant. A rational lift would, by injectivity of $q^*$, give a rational half of $B_1+B_2$ on $E$ (using the origin to identify degree-one divisor classes). The secant obtained by reducing $-a_E/b_E$ modulo $f_1$ gives $B_1+B_2=3G=(\vp+1,\vp+1)$. This has no rational half: at $(29,\vp-6)$, $[18]G=(25,14)$ is nonzero of order two in a group of order 36, so $[18](3G)=[18]G\ne0$ whereas $[18](2U)=0$ for every $U$ in that group. The other possible rational torsion would lie in $q^*E[2](K)=0$. Thus $P(K)_{\tors}=0$. Finally $D\in P(K)$ is nonzero, since a function with divisor $P_0-P_1$ would give a degree-one map of a genus-three curve to the line. It therefore has infinite order.
\end{proof}

The function $T/(T-1)$ has the divisor in Theorem~\ref{l11:thm:arith}. It follows that $[Q_0-Q_1]=-11D$ and $[Q_1-P_0]=H+11D$. Thus the entire cuspidal group is generated by $H,D$; their norms $8G,0$ and the nontorsion of $D$ show independence. With coefficients $a_0,b_0,c_0,d_0$ in the order $P_0,P_1,Q_0,Q_1$, a principal degree-zero divisor is characterized by $c_0+d_0=0$ and $-b_0+11d_0=0$. This is exactly the primitive relation stated in the theorem. The same kernel holds over $\overline K$ for divisors on these four rational points, since a rational Jacobian class remains nonzero after extension. Every function with divisor supported on the four cusps is consequently a nonzero constant times an integral power of $T/(T-1)$.

\subsection{Geometric simplicity}\label{l11:sub:auto235}
\begin{proposition}\label{l11:prop:simple}
$\End_{\overline K}(P)=\Z$ and $P$ is absolutely simple.
\end{proposition}
\begin{proof}
The two Weil polynomials \eqref{l11:eq:weil} are irreducible over $\Q$. The ratio resultant $\Res_x(W_p(x),z^4W_p(x/z))$ has the factor $(z-1)^4$ and all other irreducible factors are noncyclotomic, as verified by exact factorization (Appendix~\ref{l11:app:cert}). Hence distinct roots have no root-of-unity ratio. Every positive power of Frobenius has a four-dimensional centralizer on the rational Tate module. Every geometric endomorphism of the reduction is defined over a finite extension. By finite generation choose a common positive Frobenius power for a basis of the rational geometric endomorphism algebra. Its Tate-module injection after scalar extension into this centralizer gives dimension at most four, while the algebra contains the quartic Frobenius field. Thus the algebra equals that field.

 The real traces $x+p/x$ satisfy $z^2-6z-14$ and $z^2-z-76$ respectively. Their real quadratic subfields are $\Q(\sqrt{23})$ and $\Q(\sqrt{305})$. The quartic polynomials have discriminant square classes $173,545$ respectively; neither field is biquadratic, hence each has a unique quadratic subfield. The distinct quadratic subfields also exclude isomorphic quartics. Injectivity of good-reduction specialization embeds $\End^0_{\overline K}(P)$ into each of these fields. Their only possible common subfield up to isomorphism is $\Q$. Thus the rational geometric endomorphism algebra is $\Q$, an order in $\Q$ is $\Z$, and Poincar\'e reducibility gives absolute simplicity.
\end{proof}

\section{Descent via the polarization and complementary isogeny}\label{l11:sec:descent}
\subsection{Kernels and the branch torsor}\label{l11:sub:auto246}
The elliptic factor has rank one. The cusp class $D\in P(K)$ has infinite order. To determine the remaining rank of $J(Y)(K)$, we compute $\Sel_2(P/K)$. The descent uses two degree-four maps, the polarization and complementary isogeny,
\[
 P\xrightarrow{\lambda}P^\vee\xrightarrow{\mu}P,\qquad \mu\lambda=[2].
\]
Put $J=J(Y)$. Duality identifies $P^\vee=J/q^*E$. Restricting the quotient to $P$ gives $\lambda:P\to P^\vee$ with kernel $q^*E[2]$. The map $1-\tau$ descends to $\mu:P^\vee\to P$, with $\mu\lambda=[2]$. The two maps have degree four, and $\mu=2\lambda^{-1}$ in the rational homomorphism space is a positive symmetric polarization under the biduality identification. The nondegenerate alternating commutator pairings identify each kernel with its Cartier dual. For the $\lambda$-kernel this is the elliptic pairing on $E[2]$ under pullback: the kernels of the restrictions to the two complementary subvarieties are glued by an anti-isometry in the principally polarized $J$. Taking the inverse does not change this pairing because its values lie in $\mu_2$. Local Tate duality makes each local Kummer image its own orthogonal complement for the induced pairing (compare \cite{Laga}).
\begin{lemma}\label{l11:lem:N}
Let $N=\ker\mu$. As a Galois module $N$ is the module of even subsets of the four branch points modulo complementation. In the basis $13|24,14|23$ it is the induced $G_K$-module $\operatorname{Ind}_{G_L}^{G_K}\F_2$, with $L=K(\pi)$, $\pi^2=-11$, and trivial action on the inducing module. In particular
\[
 H^1(K,N)\simeq L^\times/L^{\times2}.
\]
The connecting class of $D$ is the nonzero class of $d=11(2+\vp)$.
\end{lemma}
\begin{proof}
Represent an even sum of ramification points, corrected to degree zero by a pullback, in $J/q^*E$. Its double is a pullback, and it lies in the kernel of $1-\tau$. Parity of an invariant principal divisor gives the same distinction between subsets modulo complements as in Proposition~\ref{l11:prop:tors}. Four classes result, exhausting $N$. In this basis either individual transposition exchanges the two basis vectors, while $(12)(34)$ fixes them. The exchange character is the product of the two quadratic branch characters; the product of their discriminant classes is $-11$. Shapiro's lemma and Kummer theory give the isomorphism. The four preimages of $D$ under $\mu$ are represented by $P_0-R_i$: applying $1-\tau$ sends each to $D$. The image of $G_L$ on the four lifts is generated by the simultaneous transposition $(12)(34)$, translating by the invariant vector of $N$. Its character is the restriction to $G_L$ of the quadratic character of $K(\sqrt d)/K$, where $d=11(2+\vp)$ and $K(\sqrt d)$ is the field of definition of the two branch centres of ramification index five. The two branch fields are distinct, so this restriction is nontrivial.
\end{proof}
In the permutation basis the two basis elements pair crosswise. Consequently for $a,b$ in the local Shapiro space the induced local cohomology pairing is the sign
\begin{equation}\label{l11:eq:pairing}
 \prod_{w\mid v}(a,\sigma_L b)_w,
\end{equation}
where $\sigma_L$ is the nontrivial automorphism of $L/K$ and $(\ ,\ )_w$ is the quadratic Hilbert symbol. This follows by the cup product in the two components and corestriction; at a split place $\sigma_L$ exchanges the two local factors and the pairing is crosswise.

\subsection{The finite set of bad places}\label{l11:sub:auto268}
The cover has good reduction away from the finite places above $2,5,11$. In \eqref{l11:eq:a} the branch abscissa polynomial is $B_a=a^2-m_0 a-m_0^2h$. The norms of $m_0$, the leading coefficient of $a$, and the discriminant of $B_a$ have prime supports in $2,3,5,11$ (their exact valuations are in Appendix~\ref{l11:app:cert}). At odd places outside these primes the elliptic model is good, the radicand has no vertical odd divisor, and the distinct branch sections give a smooth tame double cover. At $3$ the original branch polynomial $f_1 f_2$ has discriminant a unit; the radicand in the translated coordinates is a generic unit and has value one at $G$. Translation preserves disjointness of the branch sections and the tame model is again smooth. Thus the claimed containment follows. No detailed stable reduction at the dyadic place is required for the rank proof.

\subsection{Descent for \texorpdfstring{$\lambda$}{lambda}}\label{l11:sub:auto271}
The norm of $J(K)$ contains $3G$ from $R_1+R_2-2P_0$ and $2G$ from pullback, hence contains $G$. For $j\in J(K_v)$ choose $U$ with $2U=q_*j$. The image of $j$ in $P^\vee(K_v)$ has a geometric $\lambda$-preimage $j-q^*U$, so its Kummer class is the elliptic Kummer class of $q_*j$ under $q^*$ (the sign is immaterial). A local lift of an elliptic point with translated coordinate $U_1$, minus $P_0$, has norm $U_1-G$; adding the rational class of norm $G$ gives $U_1$. Thus it suffices to verify that such norms realize the elliptic Kummer image.

At $2$ the radicand $h_0$ is $1$ modulo $8$ for integral elliptic points, so they lift. Points in the origin disc lie in the formal subgroup; adding $G$, with finite reduction, expresses them as differences of two integral points. At each place over $11$ the local elliptic quotient modulo two has order two, since there is one rational nonzero point of order two and an open pro-eleven subgroup. For $\vp\equiv4$ use $x=16,y\equiv27\pmod{121}$, and for $\vp\equiv8$ use $x=1,y\equiv57\pmod{121}$. Hensel lifting gives points with square radicand. The abscissa duplication polynomials have no roots modulo $11^3$ and $11^4$, respectively. These polynomials are monic integral, so neither point has a local half; they realize the nonzero elliptic class.

At $\sqrt5$ the cubic for $E[2]$ is locally irreducible, so $H^1(K_v,E[2])=0$ by the local Euler characteristic formula and duality. At the real places complex conjugation is a transposition on the three nonzero points, with image and kernel of $1+\mathrm{conj}$ equal, so $H^1$ again vanishes. At good odd places both local images are the unramified subgroup. The containment at $2$ and $11$ is equality by self-annihilation of both Kummer images. Therefore
\begin{equation}\label{l11:eq:sellambda}
 \Sel_\lambda(P/K)=\Sel_2(E/K),\qquad |\Sel_\lambda(P/K)|=2.
\end{equation}
The last equality is the certified elliptic descent. The nonzero class is realized by a rational point of $P^\vee$ using the norm computation above.

\subsection{An evaluation lemma for \texorpdfstring{$\mu$}{mu}}\label{l11:sub:auto282}
The following explicit formula supplies local Kummer witnesses without requiring an addition algorithm on a principally polarized model.
\begin{lemma}[Shapiro evaluation]\label{l11:lem:eval}
Let $v$ be a place and let $Z$ be a rational divisor of degree zero on the local curve such that $q_*Z=\divi(F_0)$ on the elliptic source. Move supports so that the evaluations $F_i=F_0(B_i)$ are nonzero and finite. After restriction to a field where all the $B_i$ are defined the crossing coordinate of the connecting class of $[Z]$ for $\mu$ is represented by $F_1F_3$. In a chosen factor $L_w$ of $L\otimes_K K_v$, use the crossing fixed by the corresponding stabilizer. Galois may exchange the two products $F_1F_3,F_2F_4$ for that crossing. The coordinate can be evaluated by
\begin{equation}\label{l11:eq:eval}
 F_1F_3+F_2F_4+2s_0,\qquad s_0^2=\prod_{i=1}^4F_i.
\end{equation}
Changing the sign of $s_0$ changes this representative by the class of $d$ if the two products are exchanged by the quadratic character, and hence does not change local image tests in the presence of the known class of $D$. At a split place one common sign is used in both components. Evaluations in \eqref{l11:eq:eval} are taken only when nonzero.
\end{lemma}
\begin{proof}
Choose a degree-zero $W$ representing a geometric $\mu$-preimage and a function $H_0$ with $\divi(H_0)=Z-(1-\tau)W$. Its norm is $H_0\tau H_0=c_1 q^*F_0$ for a scalar $c_1$. After removing auxiliary supports the values $u_i=H_0(R_i)/\sqrt{c_1}$ are square roots of $F_i$.

To compute the connecting cocycle, write the Galois difference of $W$ as an even ramification subset corrected by a pullback and a principal divisor $\divi(k)$. The invariant terms disappear under $1-\tau$. At a ramification point the ratio $k/\tau k$ in a deck-odd local parameter gives the sign $(-1)^{\operatorname{ord}_{R_i}(k)}$; the reciprocal gives the same sign. The normalization by $\sqrt{c_1}$ contributes only one common scalar sign. These parities recover the even subset modulo complements. Their product is positive, so $s_0=\prod_i u_i$ is invariant.

The crossing character reads the sign on $u_1u_3$ or $u_2u_4$. Over the stabilizer of the crossing these products may be permuted, but their connecting signs agree because the subset is even. For the sign $s_0=\prod_i u_i$ the sum transforms by the crossing character; its square is \eqref{l11:eq:eval}. Reversing $s_0$ replaces the sum by the difference, with the additional quadratic exchange character. Over $L$ that character is the simultaneous-transposition character $d$ of Lemma~\ref{l11:lem:N}. At a split place use a common product sign for the two expressions, so the ambiguity is the single known local class of $D$. If all centres are defined use $F_1F_3$ with the chosen crossing. This gives the claimed local image test.
\end{proof}

For the tests use $F_0=x(U-A_0)-k_0$, whose pole divisor $2(A_0)$ is the pushforward of $q^*(A_0)$. Lift its zeros individually or over their quadratic \'etale algebra. In the latter case if $h_*$ is the radicand in that algebra, a square norm $r_*^2$ and a nonzero square $\Tr(h_*)\pm 2r_*$ give the square root $(h_*\pm r_*)/\sqrt{\Tr(h_*)\pm2r_*}$. This follows from the quadratic equation for $h_*$, and is used with a precision margin. At each place above eleven, $L/K$ is ramified and both branch quadratics split over $L_w$; use the direct evaluation. The orientation of the crossing is fixed at both places by writing $f=x^2+f_{\rm lin}x+f_{\rm const}$ and $g=x^2+g_{\rm lin}x+g_{\rm const}$ for the monic branch quadratics of the translated pairs and requiring
\begin{equation}\label{l11:eq:orientation}
 (2x_1+f_{\rm lin})(2x_3+g_{\rm lin})=(5-35\vp)\pi/16.
\end{equation}
Here $x_1,x_3$ are the translated branch abscissas and the product of the discriminants of $f,g$ is $-11((5-35\vp)/16)^2$. For translated evaluations $x(B_i-A_0)$ is a linear polynomial in the original root modulo its branch quadratic, so the product of the two slopes multiplies the right side of \eqref{l11:eq:orientation}. Conjugating the orientation permutes all the Shapiro coordinates together. At the two ramified places over eleven, changing the choice separately would not define a global descent.

\subsection{Seven independent local equations}\label{l11:subsec:masks}
Let $S$ consist of places over $2,5,11$. Certified class and unit calculations in $K$, the degree-six field obtained by adjoining the abscissa of a nonzero point of $E[2]$ to $K$, and $L$ give class numbers $1,1,2$, with trivial $S$-class groups and square-class dimensions $6,10,8$ respectively for classes of even valuation outside $S$. For $L$ use the primitive element $\xi=\sqrt5+\pi$ with equation $\xi^4+12\xi^2+256=0$ and $\sigma_L\xi=16/\xi$. A basis for the eight-dimensional space is given in Appendix~\ref{l11:app:cert}. At good odd places the Kummer subgroup is unramified; the real conditions are trivial since $L$ is complex there. Encode a square class with coordinates $(c_i)_{i=0}^7$ in the given basis by the integer $c=\sum_i c_i2^i$. The row with coordinates $(r_i)_{i=0}^7$ and integer encoding $r=\sum_i r_i2^i$ imposes the equation $\sum_i r_ic_i=0$ in $\F_2$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{p{0.18\linewidth}p{0.58\linewidth}r}
\toprule
Place & Witness for the local functional & Row $r$\\
\midrule
$2$ & $A_0=O,k_0=0$ & 240\\
$2$ & $A_0=O,k_0=1$ & 8\\
$2$ & zeros $-12G,-6G$; pole $2(-9G)$ & 5\\
$2$ & $A_0=-3G,k_0=0$ & 187\\
$\sqrt5$ & $A_0=O,k_0=0$ & 240\\
$\sqrt5$ & zeros $-12G,-4G$; pole $2(-8G)$ & 48\\
$\p_1$ & $A_0=O,k_0=16$; line of $\pi$ & 31\\
$\p_2$ & $x(A_0)=4,y(A_0)\equiv27\pmod{121}, k_0=3$; line of nonsquare unit times $\pi$ & 217\\
\bottomrule
\end{tabular}
\caption{Local rows for the complementary isogeny, in the fixed global basis.}\label{l11:tab:masks}
\end{table}
The local witnesses and Hilbert symbol computations in Table~\ref{l11:tab:masks} are described in Appendix~\ref{l11:app:basis}. At the split dyadic and $5$-adic places the rows are obtained from \eqref{l11:eq:pairing} against actual Kummer images; at the ramified $11$-adic places they test membership of the corresponding one-dimensional square-class subspace. The local Kummer dimensions are $4,2,1,1$, by self-duality and local square-class dimensions. The ranks of the restricted functionals are four and two at the split places, detecting independent witnesses of the required dimensions. At the ramified places one nonzero witness spans the line. These facts prove that the rows give the full local conditions, rather than merely selected necessary tests.

The combined matrix has rank seven over $\F_2$, with kernel consisting of the classes encoded by $0$ and $55$. The class $d$ is encoded by $55$. By Lemma~\ref{l11:lem:N} this is an actual nontrivial rational Kummer class, so
\begin{equation}\label{l11:eq:selmu}
 |\Sel_\mu(P^\vee/K)|=2.
\end{equation}

\begin{theorem}\label{l11:thm:selmer}
$|\Sel_2(P/K)|=2$, $\rk P(K)=1$, and $\Sha(P/K)[2]=0$.
\end{theorem}
\begin{proof}
For $\mu\lambda=[2]$ the initial Selmer sequence is
\[
 \begin{split}
 0\longrightarrow P^\vee[\mu](K)/\lambda(P[2](K))
 &\longrightarrow \Sel_\lambda(P/K)\\
 &\longrightarrow \Sel_2(P/K)\longrightarrow\Sel_\mu(P^\vee/K).
 \end{split}
\]
The first nonzero term has order two: the unique invariant nonzero partition gives a rational point of $N$, and Proposition~\ref{l11:prop:tors} gives $P[2](K)=0$. Exactness and \eqref{l11:eq:sellambda}, \eqref{l11:eq:selmu} bound $|\Sel_2(P/K)|$ by $2\cdot2/2=2$. If $D=[2]B$ with $B\in P(K)$, then $D=\mu(\lambda B)$ and its $\mu$-Kummer class would vanish, contrary to Lemma~\ref{l11:lem:N}. The Kummer sequence therefore gives equality, rank one and $\Sha(P/K)[2]=0$. In particular the entire $2$-primary torsion in this group is zero. Since $E(K)=\Z G$ and the norm kernel has no rational torsion, $J(K)$ has rank two and zero torsion. This proves the remaining rank assertions in Theorem~\ref{l11:thm:arith}.
\end{proof}

\section{Rational points on the genus-two cover}\label{l11:sec:xpoints}
We combine a Mordell--Weil sieve on the two elliptic quotients with Chabauty at the two places above 19 \cite{Siksek}. Use the sextic \eqref{l11:eq:X} and the model \eqref{l11:eq:A}, with first elliptic coordinate $U=B-4G$.
\subsection{Known points and the norm lattice}\label{l11:sub:auto351}
Direct substitution in the quadratic extension gives the six points in Theorem~\ref{l11:thm:points}. In the sextic coordinates they have $U=\pm4G,z=0$ and $U=\pm5G,z=\pm(300\vp+260)/139$. The latter give the four quadratic parameters listed in the theorem, by evaluation in \eqref{l11:eq:extensions}. They are not rational parameters. The first two are the ramified cusps; in the original elliptic coordinates they lie over $O,8G$. The second norm sends the noncuspidal points to $\pm R$ and the cusps to the origin.

Let $q'$ be the complementary elliptic quotient. The norm pair is injective on $J(X)(K)$, since its kernel is finite and $J(X)(K)$ is torsion-free. Its image contains $2E(K)\times 2A(K)$ by pullback. If the first coordinate of an image pair is even, subtract the pullback of its half; the remaining point lies in the other embedded elliptic factor and has even second norm. The converse holds by symmetry. The difference of a point above $-G$ and the cusp above $O$ has odd first norm, so gives an odd pair. Thus the norm image in the two infinite cyclic groups consists exactly of the equal-parity pairs in primitive generators. This also shows that the pullback sum has index two in $J(X)(K)$.

At both places above $19$, the reduction of $R$ has order $22$ in a group of order $22$. Therefore if $R=kR_0$ with $R_0$ a primitive generator, $\gcd(k,22)=1$. We will use only this primitivity at $2$ and $11$. For an elliptic image $j_0R_0$ define $j\equiv k^{-1}j_0\pmod{22}$.
\subsection{A finite sieve on the two elliptic coordinates}\label{l11:subsec:xsieve}
Write $U=nG$, and denote the coefficient modulo $22$ of the complementary elliptic image by $j$. The orders of $G$ at $(19,\vp-5)$ and $(19,\vp-15)$ are $22,26$, so $n\bmod 286$ fixes both first-coordinate reductions. Start with all $286\cdot22=6292$ pairs $(n\bmod 286,j\bmod22)$. For each good degree-one place used in the computation enumerate the orbit of $G$, and retain the lifts with $z^2=(x(U)-x_0)/c$ a square. At $U=O$ the leading square condition is $4c^3$ and the complementary coordinates are $X_o=0,Y_o=\pm F(x_0)\sqrt{4c^3}$. At $z=0$ the complementary point is the origin. Else use the explicit quotient and change of variables of Section~\ref{l11:sec:genus2}. Exclude places with vanishing scales, bad elliptic reduction, or singular model.

For each possible reduction impose compatibility of $n$ modulo $\gcd(286,\operatorname{ord}(\bar G))$. Put $N_v=\#A(k)$ and $h_v=N_v/(2^{v_2(N_v)}11^{v_{11}(N_v)})$. If $R=kR_0$ as above, then $h_v\bar R_0$ has order supported on $2,11$ and generates the same subgroup as $h_v\bar R$ because $\gcd(k,22)=1$. If the complementary elliptic image is $Q=j_0R_0$ and $h_v\bar Q=i h_v\bar R$, then $j\equiv i\pmod{\gcd(22,\operatorname{ord}\bar R)}$ by cancellation of $k$ modulo this gcd. Projection by $h_v$ does not change that gcd. These necessary conditions impose no primitivity of $R$ away from $2,11$. Intersect the union of compatible pairs at each place with the retained set. The resulting intersection is
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Prime cutoff & initial&19&199&1600\\\midrule
Residue pairs retained&6292&32&12&6\\\bottomrule
\end{tabular}
\end{center}
and the final six pairs in signed representatives are
\begin{equation}\label{l11:eq:xsieve}
 (4,0),\ (-4,0),\ (5,1),\ (5,-1),\ (-5,1),\ (-5,-1).
\end{equation}
Each is realized by one of the known points. At either place above $19$ the first coordinate distinguishes the elliptic image and the second distinguishes the signs at a noncuspidal fibre, since the reductions $\pm R$ are distinct. At $z=0$ the first coordinate distinguishes the cusps. Thus every $K$-point lies in the simultaneous residue discs of one of the known points. The congruences hold for every integer $n$, not just a bounded set of multiples.

\subsection{Chabauty at the two places above 19}\label{l11:subsec:xlogs}
Each rank-one elliptic quotient gives one equation relating the two local logarithms. We use these two equations jointly to isolate a point in its simultaneous residue discs. Index the two places above $19$ by $\vp\equiv5,15$, in this order. Use $dx/V$ on $E$ and $dX_o/(2Y_o)$ on $A$. Their pullbacks to \eqref{l11:eq:X} are $2cz\,dz/V$ and $-dz/V$. The vector of logarithms of the difference from a fixed known point, at the two embeddings, belongs to the one-dimensional $\Q_{19}$-span of the vector of logarithms of the chosen generator on each factor. Rank one suffices on $A$; $R$ need not be globally primitive. After dividing the logarithms of $G,R$ by $19$, their residues in the specified differential normalizations are
\begin{equation}\label{l11:eq:xlogs}
 \bar e=(10,4),\qquad \bar a_A=(1,2).
\end{equation}
To compute these residues multiply a point by its residue group order $M_0$, which is prime to $19$ here, take the formal parameter $-x/y$ (equal to the formal logarithm modulo $19^2$ on the kernel of reduction) and divide by $19M_0$. On $A$ use its minimal coordinates and multiply the resulting logarithm by $1/u_0$ to pass to the old differential. Table~\ref{l11:tab:localX} records the additional data used below.

Let $I_{E,i}$ and $I_{A,i}$ be the primitives of the two elliptic differential pullbacks centred at the known point in the $i$th disc. Writing $e,a_A$ for the exact normalized logarithm vectors, with reductions \eqref{l11:eq:xlogs}, the equations are
\[
 e_2 I_{E,1}-e_1 I_{E,2}=0,\qquad (a_A)_2 I_{A,1}-(a_A)_1 I_{A,2}=0.
\]
At a noncuspidal known point $z$ is a local coordinate and $V$ is a unit at both places. Let $z_i^*$ denote its two coordinates. Up to units the determinant of the reduced linear parts is
\begin{equation}\label{l11:eq:xdet}
 e_2(a_A)_1(cz^*)_1-e_1(a_A)_2(cz^*)_2.
\end{equation}
For $z^*=(300\vp+260)/139$ the residues of $cz^*$ are $3,5$ and \eqref{l11:eq:xdet} is $7$ modulo $19$; the negative sign reverses it. The differential coefficients are integral power series on the discs. If an increment has valuation $b\ge1$, the degree-$j$ term in the integrated series for $j\ge2$ has valuation at least $jb-\operatorname{ord}_{19}(j)>b$. A nonzero solution to the two equations would therefore give a nonzero vector in the kernel of the reduced linear matrix, after division by its minimum valuation. The invertible matrix excludes it.

At a cusp $z^*=0$ the first equation has no linear term. The complementary equation has two unit linear coefficients. A zero increment at one place forces the other to vanish, and unequal valuations cannot cancel. For nonzero increments of equal valuation reduction gives
\[
 z_2/z_1\equiv\kappa=(a_A)_2V_2/((a_A)_1V_1)\pmod {19}.
\]
At $U=4G$ the two $V$ residues are $16,9$, so $\kappa=13$. Substitution in the quadratic part of the first equation gives, after division by $z_1^2$, the coefficient
\begin{equation}\label{l11:eq:quadX}
 e_2c_1/V_1-e_1c_2\kappa^2/V_2\equiv11\pmod {19}.
\end{equation}
At $U=-4G$ both $V$ residues change sign while $\kappa$ is unchanged, reversing the coefficient. Here $V$ is an even unit power series in $z$. The first elliptic integral starts in degree two, and all higher nonzero terms (including their integration denominators) have strictly larger valuation than the quadratic term. The coefficient in \eqref{l11:eq:quadX} is a unit, contradicting a nonzero solution. This proves uniqueness throughout the two simultaneous cusp discs as well. In combination with \eqref{l11:eq:xsieve} this completes the endpoint part of Theorem~\ref{l11:thm:points}.

\section{Rational points on the genus-three cover}\label{l11:sec:ypoints}
Here the genus-three Jacobian has rank two, strictly smaller than its genus. We use the one-place Chabauty method \cite{Coleman} at a good place of degree one and compute an annihilating differential directly from the two independent cusp classes. The finite sieve will leave only discs on which this differential is nonzero. In particular, the proof does not require a bound for the index of $D$ in $P(K)$.
\subsection{Differentials and a Mordell--Weil sieve on \texorpdfstring{$E$}{E}}\label{l11:sub:auto402}
Use the quartic \eqref{l11:eq:Y} with $U=B+G$. Put $v=2y+1$. At $(19,\vp-15)$ an integral basis of regular differentials is
\begin{equation}\label{l11:eq:diffY}
 \omega_0=\frac{dx}{vz},\qquad \omega_1=x\omega_0,\qquad \eta=\frac{dx}{v}.
\end{equation}
Indeed by plane-quartic adjunction the linear forms $1,x,z$ multiply $dx$ divided by the $z$-derivative of the quartic, which is a unit constant times $zv$. The tame model has good reduction: the elliptic discriminant, $m_0$, the leading coefficient of $a$ and the branch discriminant are units at this place. The degree-four homogenization is smooth also at infinity (the derivative in the homogenizing coordinate is nonzero there). The first two forms are anti-invariant for $\tau$; the third is invariant.

Every point maps to $U=nG$ with $n\in\Z$. At each good split place of Table~\ref{l11:tab:ysieve} test whether $a(x)+m_0 y$ is a square, including zero. Above $O$ use the leading coefficient $64-16\vp$ since the local parameter gives $x$ a double pole and $y$ a triple pole. All orders of $G$ used divide $156$. Intersect the lifts of the allowed exponents in $\Z/156$ without a bound on $n$.
\begin{table}[htbp]
\centering
\begin{tabular}{rrrr}
\toprule
$p$ & $\vp\bmod p$ & $\operatorname{ord}(\bar G)$ & Classes retained\\
\midrule
29&6&12&39\\
311&253&156&19\\
191&103&13&9\\
911&844&156&4\\
2371&2210&39&3\\
2879&1500&39&2\\
\bottomrule
\end{tabular}
\caption{Successive intersections in the elliptic sieve on $Y$ (initially 156 classes).}\label{l11:tab:ysieve}
\end{table}
The result is $n\equiv1$ or $9\pmod {156}$. At $(19,\vp-15)$ the order of $G$ is $26$, so $U$ reduces to $(18,3)$ or $(4,10)$. The four remaining discs, in the affine coordinates $(x,y,z)$, are
\begin{equation}\label{l11:eq:surviveY}
 (18,3,\pm1),\qquad (4,10,\pm3).
\end{equation}
There are twenty rational residue points in all, and no rational residue point at infinity since $(64-16\vp)/121$ reduces to the nonsquare $2$. Thus the sieve treats the projective points as well. Each of the four discs contains a cusp.

\subsection{Computing the logarithm by infinitesimal divisors}\label{l11:subsec:infinitesimal}
To normalize the annihilator in \eqref{l11:eq:annY}, we need the two anti-invariant coordinates of the abelian logarithm of $D$ modulo 19, paired with regular differentials on $Y$. At $(19,\vp-15)$ the residue Prym has order $266=7\cdot38$. The degree-zero Riemann--Roch test below shows $38\bar D=0$. Set $n_0=38$ and $R_{19}=\Z/361\Z$. Since $n_0D$ belongs to the kernel of reduction, its class over $R_{19}$ gives $\log(n_0 D)/19\bmod 19$ via the canonical identification of the first formal quotient of the Picard scheme with its tangent space. Dividing by the unit $n_0/19=2$ then gives $\log D\bmod19$. We compute the first formal class by deforming the effective divisor until its difference with the fixed divisor is principal. There is no need for the residue Jacobian order to be prime to $19$.

Put $P_+=P_0$ and $P_-=P_1$ above $G$. At $P_+$ use $r=x-x(G)$, a local parameter, and lift $\vp$ to its specified root in $R_{19}$. Let $Z(r)$ be the $z$-series at $P_+$ and $S(r)$ the $z^2$-series at the opposite elliptic ordinate $-1-y$. First solve the elliptic equation at the chosen ordinate using its unit derivative. The radicand gives the $z^2$-series; at $P_+$ take its formal square root with the prescribed sign. The opposite fibre may be nonsplit, and the congruences below are over its degree-two algebra. A degree-$n_0$ plane section divided by the $n_0$th power of the line $r$ has numerator
\[
 A_0(r)+z B_0(r)+z^2 C_0(r)+z^3 L_0(r),
\]
with degrees at most $n_0,n_0-1,n_0-2,n_0-3$. This describes all sections by the plane exact sequence and the monic-in-$z$ quartic equation. At the two points over the opposite elliptic ordinate, regularity after division by $r^{n_0}$ is equivalent to
\[
 A_0+SC_0\equiv B_0+SL_0\equiv0\pmod {r^{n_0}}.
\]
After eliminating their low coefficients the columns for the numerator on the plus sheet are
\begin{equation}\label{l11:eq:jets}
 r^{n_0},\quad r^iZ^2-(r^iS\bmod r^{n_0})\ (0\le i\le n_0-2),\quad
 Z(r^iZ^2-(r^iS\bmod r^{n_0}))\ (0\le i\le n_0-3).
\end{equation}
There are $2n_0-2$ columns. Let $M_1$ denote their first $2n_0$ rows (Taylor coefficients starting in degree zero). A numerator in the special-fibre kernel of $M_1$ gives a function with divisor $n_0P_+-n_0P_-$ after division by $r^{n_0}$. The computation gives a one-dimensional kernel and its generator $v_0$ has first nonzero plus-sheet coefficient in degree $2n_0$. Denote the coefficients in degrees $2n_0,2n_0+1,2n_0+2$ by $u_0,u_1,u_2$, with $u_0\ne0$ in the residue field. This proves the asserted relation in reduction.

To deform the effective divisor $n_0P_+$ let its local polynomial over $R_{19}$ be
\[
 r^{n_0}-19\sum_{k=1}^3 b_k r^{n_0-k}.
\]
For its difference with $n_0P_-$ to remain principal, a lifted plane numerator must be divisible at $P_+$ by $r^{n_0}$ times this polynomial. Lifting the coefficient vector as $v_0+19\delta$ gives the linear system over $\F_{19}$
\begin{equation}\label{l11:eq:deform}
 M_1\delta+\sum_{k=1}^3 b_k\,[r^{2n_0-k}(u_0+u_1r+u_2r^2)]_{<2n_0}
 =-M_1v_0/19.
\end{equation}
On the right $M_1$ is calculated over $R_{19}$ before division. The bracket denotes the column of coefficients of degrees less than $2n_0$. The solver verifies existence and that every homogeneous solution has zero displacement coefficients. The lifted numerator satisfies the opposite-sheet conditions exactly. There can be no further zeros of the special-fibre numerator: the prescribed lengths already account for the degree of the plane section. The lifted effective Cartier divisors have those same flat lengths, so local divisibility and cancellation of the line section give the required principal relation over $R_{19}$.

For a regular differential $(c_0+c_1r+\cdots)dr$, the motion of this effective divisor pairs with it by $19\sum_{k=1}^3 b_k c_{k-1}$. Indeed the infinitesimal Abel map has principal part $\sum b_k r^{-k}$ with residue pairing, equivalently the Newton sums of the moved roots give the same formula. The original divisor difference has the negative of that motion because the deformed difference is principal. There is no factor of $1/n_0$. With the basis \eqref{l11:eq:diffY}, the logarithm coordinates are
\begin{center}
\begin{tabular}{lcc}
\toprule
Divisor class & $(b_1,b_2,b_3)$ & $\log(38\,\text{difference})/19\bmod19$\\
\midrule
$U=G$, $[P_0-P_1]$ & $(9,7,5)$ & $(9,1,0)$\\
$U=9G$, $[Q_1-Q_0]$ & $(14,4,6)$ & $(4,11,0)$\\
\bottomrule
\end{tabular}
\end{center}
The second reduced vector is eleven times the first in $\F_{19}^3$, in accordance with $[Q_1-Q_0]=11D$ for the chosen signs. Since $38=2\cdot19$, the anti-invariant part of $\log D$ is $(14,10)\bmod19$ and its invariant component is exactly zero.

\subsection{A second Picard computation and the annihilator}\label{l11:sub:auto474}
The independent Picard computation, detailed in Appendix~\ref{l11:app:picardcheck}, evaluates the pairing of the first formal class with a test differential $\vartheta$ by the residue of
\begin{equation}\label{l11:eq:residue}
 \frac{L_1\vartheta}{r^{2n_0}U_0},
\end{equation}
where $r^{2n_0}U_0(r)+19L_1(r)$ is the lifted numerator on the plus sheet, $\deg L_1<2n_0$, and $U_0(0)$ is a unit. It gives the same vectors $(9,1,0)$ and $(4,11,0)$, independently checking the sign of the infinitesimal calculation.

Write $\log D(\vartheta)=\langle\log(D),\vartheta\rangle$, and similarly for other divisor classes. The cusp relation gives $H-\tau H=-12D$. Thus the anti-invariant components of $\log H$ are $-6\log D$, namely $(11,16)\bmod19$. The invariant component is $\log_E(8G)$ on $dx/v$; the formal elliptic calculation at this place gives $\log_E(G)/19\equiv4\pmod{19}$, hence $\log H(\eta)\equiv247\pmod {361}$. The two logarithms are independent over $\Q_{19}$. The annihilator of the entire rational Mordell--Weil space is generated by
\begin{equation}\label{l11:eq:annY}
 \omega=\log D(\omega_1)\omega_0-\log D(\omega_0)\omega_1.
\end{equation}
It pairs to zero with the logarithms of $D,H$ and hence with those of all $J(K)$, because $D,H$ span the rational Mordell--Weil space by Theorem~\ref{l11:thm:selmer} and the cusp calculation. After scaling by a unit its reduction is $(1-9x)\omega_0$. The unit scaling is valid by the two nonzero residues of $\log D$. No saturation assumption is used in forming this annihilator.

\subsection{The four residue discs}\label{l11:sub:auto487}
In projective coordinates $[x:z:Z_0]$ the zero line is $x=17Z_0$. Its intersection points over $\F_{19}$, in affine coordinates $(x,y,z)$, are $(17,5,4)$, $(17,5,15)$, $(17,13,0)$, the last with multiplicity two. All three discs are excluded by the elliptic sieve. In each of the four discs in \eqref{l11:eq:surviveY}, $v,z,1-9x$ are units. Centre the parameter $r=x-x(C)$ at the known cusp $C$ in the disc. The primitive of the exact annihilating differential has unit linear term, and for an increment of valuation $b\ge1$ the degree-$j$ term for $j\ge2$ has valuation at least $jb-\operatorname{ord}_{19}(j)>b$. Hence its only zero in the disc is the centre. The difference of any second rational point and the centre would belong to $J(K)$, giving a zero of this primitive, a contradiction. This proves that the four cusps exhaust $Y(K)$, and completes Theorem~\ref{l11:thm:points}.

\section{The integral cusp index and a principally polarized model}\label{l11:sec:index}
\subsection{The exact index formula}\label{l11:sub:auto491}
By Proposition~\ref{l11:prop:tors} and Theorem~\ref{l11:thm:selmer}, $P(K)$ is infinite cyclic, and $D$ is primitive modulo two. The norm of $R_1+R_2-2P_0$ is $3G$, and the pullback of $G$ has norm $2G$. Their difference lifts the primitive $G$. The norm on rational points is therefore onto, with kernel $P(K)$. Since $q_*H=8G$ and $q_*D=0$, we have $C_Y\cap P(K)=\Z D$. Put $m=[P(K):\Z D]$. There is an exact sequence
\begin{equation}\label{l11:eq:indexsequence}
 0\longrightarrow P(K)/\Z D\longrightarrow J(Y)(K)/C_Y
 \longrightarrow E(K)/8\Z G\longrightarrow0.
\end{equation}
The kernel and quotient are cyclic of orders $m$ and eight, with $m$ odd. The group in the middle is abelian; coprimality of the orders gives a cyclic group of order $8m$. This proves the structural assertion of Theorem~\ref{l11:thm:index}; in particular its $2$-primary part is exactly of order eight.

For a fixed canonical height pairing on $J(Y)$, let $\operatorname{Reg}(C_Y)$ denote the determinant of the pairing on the basis $H,D$, and $\operatorname{Reg}(J(Y)(K))$ that on an integral Mordell--Weil basis. The change-of-basis matrix has determinant of absolute value $8m$ by \eqref{l11:eq:indexsequence}. Consequently
\[
 \operatorname{Reg}(C_Y)=(8m)^2\operatorname{Reg}(J(Y)(K)).
\]
This is a lattice identity, not a numerical height calculation or an application of the Birch and Swinnerton-Dyer conjecture. The odd factor $m$ is still undetermined; the point theorem below does not require $m=1$.

\subsection{Finite exclusions}\label{l11:sub:auto505}
If $D$ is $\ell$-divisible in $P(K)$ and at a good place $N_v=\#P(k_v)$ is divisible by $\ell$, then $(N_v/\ell)\bar D=0$. Nonvanishing of this cofactor multiple therefore excludes $\ell$ from $m$, even if the finite group is not cyclic. A zero result does not imply divisibility.

For a reproducible zero test on $n\bar D$, use a numerator of degree $n$ divided by the $n$th power of the line $r=x-x(G)$, as in Section~\ref{l11:subsec:infinitesimal}. At every listed place the two marked points above $G$ have $z=\pm1$, and $2y(G)+1$ is a unit. At the opposite elliptic ordinate the completed double cover is the rank-two finite free algebra
\[
 k_v[[r]][z]/(z^2-S(r)).
\]
Regularity of the quotient there is equivalent to divisibility of the numerator by $r^n$ in this algebra, or to vanishing of both coefficients in the basis $1,z$ modulo $r^n$. This imposes length $2n$ even in the ramified case $S(0)=0$. At the marked plus point require order $2n$ and at the minus point the denominator permits a pole of order at most $n$. These conditions exhaust the line section and identify the kernel of the jet matrix with the degree-zero Riemann--Roch space, of dimension one exactly when $n\bar D=0$, and zero otherwise. In particular at $(41,\vp-7)$ and $(29,\vp-24)$ the opposite fibre is ramified, with $r$ of order two upstairs. The same finite free algebra, not an assumption of an \'etale fibre, is used there. The orders $N_v$ follow from point counts as in \eqref{l11:eq:weil}. The tests of Appendix~\ref{l11:app:saturation} and the descent exclude
\begin{equation}\label{l11:eq:excluded}
 \begin{split}
 \{&2,3,5,7,11,13,17,19,23,31,61,71,109,139,157,199,\\
 &229,347,353,523,619,941,5171,7417\}.
 \end{split}
\end{equation}
For the later split-normalizer calculation we single out the place $(41,\vp-7)$: its Prym has order $2002=7\cdot286$ and $286\bar D\ne0$. At $(19,\vp-15)$ the order is 266 and $38\bar D=0$. Both cofactor computations are also verified by full plane-section matrices in Appendix~\ref{l11:app:splitcert}. There is no global upper bound for $m$ in these finite tests. The exclusion of seven is used in Section~\ref{l11:subsec:pairprym}; that of eleven gives nondivisibility of the mixed cusp difference in Corollary~\ref{l11:cor:splitcusp}. Unlike the annihilator, both deductions require integral Mordell--Weil information.

\subsection{A principally polarized genus-two model and the normalization isogeny}\label{l11:sub:auto521}
The finite exclusions just proved suffice for the point theorem in Section~\ref{l11:sec:split}. The following construction addresses the separate question of the exact index: an explicit principally polarized model in the isogeny class is helpful for future height computations. Put $Z=11z$, and use the polynomials of \eqref{l11:eq:a}. Define
\begin{align*}
 f&=x^2+(\vp/2-15/4)x-25\vp/16-3/8,\\
 g&=(a^2-m_0a-m_0^2h)/f,\qquad h_2=2a-m_0.
\end{align*}
Then the quartic is $Z^4-h_2Z^2+fg=0$. Homogenize $f,h_2,g$ as binary quadratics, and let $\mathcal T$ be the matrix of their coefficients in descending powers of $x$. Set
\begin{equation}\label{l11:eq:RR}
 (A_1(s),B_1(s),C_1(s))=(1,2s,s^2)\mathcal T^{-1},\qquad
 \mathcal C:\ v^2=B_1(B_1^2-A_1 C_1).
\end{equation}
The nonsingular genus-two model follows from the construction of Ritzenthaler and Romagny \cite[Theorem 1.1]{RR}. The coefficient prescription fixes the twist over $K$. The sextic has factor degrees two and four; the norm of its nonzero discriminant in these coordinates has valuations $-120,-80,-28,-48$ at $2,3,5,11$. Let $M=\Jac(\mathcal C)$ with principal polarization $\Theta$.

We record the directions and degrees needed for a height comparison. In the nodal cover of \cite[\S2]{RR}, on its smooth chart with homogeneous coordinates $(x_1,x_2,x_3,x,u)$, the equations are
\[
 x_1x_2=f(x,u),\qquad x_2^2+x_1x_3=h_2(x,u),\qquad x_2x_3=g(x,u).
\]
The allowable nodal Prym is $M$; normalization induces a map $\theta:M\to P$. Normalizing both nodes gives a kernel of order $2^{2-1}=2$ by the normalization kernel description of Donagi and Livn\'e \cite[Lemma 1]{DL}; it is rational, generated by the order-two line bundle with gluing factors $-1$ at both nodes. Thus $\deg\theta=2$. Under the identification $\Theta:M\simeq M^\vee$, the pullback of $\lambda$ is a positive scalar polarization since $\End^0(M_{\overline K})=\Q$ by isogeny and Proposition~\ref{l11:prop:simple}. Its degree is $2^2\cdot4=16$, so $\theta^*\lambda=2\Theta$. Consequently for $\gamma=\Theta^{-1}\theta^\vee\lambda:P\to M$ we have
\begin{equation}\label{l11:eq:mapsRR}
 \gamma\theta=[2]_M,\qquad \theta\gamma=[2]_P,\qquad
 \deg\gamma=8,\qquad \mu=\theta\Theta^{-1}\theta^\vee.
\end{equation}
The last relation follows by composing with $\lambda$. In particular $\ker\theta^\vee$ is the unique invariant order-two line of $\ker\mu$.

\begin{proposition}\label{l11:prop:height}
There is a rational lift $b\in M(K)$ of $D$ with $\theta b=D$. The map $\theta:M(K)\to P(K)$ is surjective and its kernel is $M(K)_{\tors}$ of order two. With symmetric representatives and a common normalization of the canonical heights,
\[
 m=[M(K):\Z b+M(K)_{\tors}],\qquad \widehat h_\lambda(D)=2\widehat h_\Theta(b).
\]
\end{proposition}
\begin{proof}
The four $\mu$-preimages of $D$ are represented by $P_0-R_i$ as in Lemma~\ref{l11:lem:N}. Quotienting their torsor by $\ker\theta^\vee$ partitions these lifts into the two pairs interchanged internally by $(12)(34)$. Both pairs are Galois-stable, so their images are rational $\theta$-preimages. This gives $b$, and \eqref{l11:eq:mapsRR} gives $2b=\gamma D$. Since the image of $\theta$ contains $2P(K)$ and the nonzero class of $D$ modulo two, it is all of $P(K)$. Its kernel has order two and equals the rational torsion subgroup, since $P(K)$ is torsion-free. The index formula follows. The height formula is functoriality and $\theta^*\lambda=2\Theta$.
\end{proof}

For explicit coordinates on the generalized-Prym presentation, take $a_0=6-3\vp$, $Z=\pm11$ and the marked lifts
\[
 \widetilde P_0,\widetilde P_1=(f(a_0)/Z,Z,g(a_0)/Z,a_0,1).
\]
The class $2[\widetilde P_0-\widetilde P_1]$ represents $\gamma D$ in the identity Prym: applying $1-\tau$ kills the gluing torus (the two branches of each node are preserved by the involution), factors through the normalization and has composite $[2]$ on $P$. A rational lift $b$ can also be specified on this presentation. Write $S_0=[\widetilde P_0-\widetilde P_1]$. It belongs to the other component of the allowable norm kernel. Indeed if $S_0$ were in the identity Prym, the image of $1-\tau$, subtracting a preimage of degree zero from $\widetilde P_0$ would give a $\tau$-invariant line bundle of degree one. Over the algebraic closure such a bundle can be linearized by rescaling the action. On the normalization the two inertia signs at each paired node agree since the fibres are glued equivariantly. The parity of the degree of a linearized bundle equals the parity of the number of minus signs at ramification points: twist by the negative of each such ramification point, leaving trivial stabilizer action and a bundle descending to the elliptic quotient of even pulled-back degree. Here the paired signs give even parity, a contradiction. Let $L_f$ denote the gluing class trivial on the normalization and glued by $-1$ at the $f$-node alone. It lies in the other component by the normalization kernel description (only the double flip lies in the identity). Then $b=S_0+L_f$ is a rational representative in $M(K)$; the other node gives its translate by the kernel point.

The conversion of this generalized divisor to Mumford or Kummer coordinates on \eqref{l11:eq:RR} remains to be carried out for a numerical height algorithm. Proposition~\ref{l11:prop:height} supplies an exact height comparison, not a numerical bound. For example, an upper bound $U_h$ for $\widehat h_\Theta(b)$ and a strictly positive lower bound $L_h$ for the height of a primitive generator give $m\le\sqrt{U_h/L_h}$. Since $29$ is the smallest prime not excluded by \eqref{l11:eq:excluded}, $U_h/L_h<841$ would suffice for $m=1$. The explicit height algorithms of M\"uller and Stoll \cite{MS,MSerr} provide a possible approach, requiring both real embeddings and the local constants of the chosen model. Neither this height ratio nor an alternative global index bound is established here.

\begin{question}\label{l11:q:sat}
Is $D$ a primitive generator of $P(K)$? Equivalently, is the integral cuspidal quotient $J(Y)(K)/C_Y$ of exact order eight?
\end{question}
The point determinations are independent of this question.

\section{Rational points on the split Cartan normalizer cover}\label{l11:sec:split}
Above a smooth parameter, a $K$-point of the split-normalizer curve $Y_s$ gives two distinct sheets of $Y$ with that parameter. The sheets can be rational individually or exchanged by Galois. Their sum defines a rational degree-two divisor in either case. The incidence map sends its class, measured from $2P_0$, to $J(Y)$. First we sieve its elliptic norm using $E(K)=\Z G$. A reduction condition on the Prym, using the exclusion of seven from the index of $D$, eliminates the two remaining ordinary discs. The incidence pullback of \eqref{l11:eq:annY} then isolates the four rational boundary points. The rank needed in the logarithmic step is the rank two of $J(Y)(K)$, not the rank of the full genus-21 Jacobian.

\subsection{The marked curve and its boundary}\label{l11:subsec:splitmodel}
Let $V=\mathbf P^1_K\setminus\{0,1,\infty\}$ in the TTV parameter $T$. Denote by $Y_s$ the smooth projective normalization of the parameter line in the function field of
\begin{equation}\label{l11:eq:paircover}
 ((Y_V\times_V Y_V)\setminus\Delta_V)/\mathfrak S_2,
\end{equation}
where $\Delta_V$ is the diagonal. Here $Y_V$ is the restriction of the normalized line cover of Section~\ref{l11:sec:mark}, not an affine equation before normalization. By Proposition~\ref{l11:prop:mark}, the cover parametrizes unordered pairs of distinct lines in the marked residual constituent. This is the arithmetic split-Cartan-normalizer cover of \cite[\S4.10]{T1}. Its geometric monodromy group on the lines is $\PSL_2(\F_{11})$ and its arithmetic projective group is $\PGL_2(\F_{11})$. The stabilizer of an unordered pair has order ten in the former and twenty in the latter. The geometric orbit has size $660/10=66$, giving geometric connectedness and degree 66. The construction is over $K$; the constant field of the labelled projective frame is $K(\sqrt{-11})$, which is not the field of definition of the pair cover. In particular a rational point above a smooth parameter is equivalent to a Galois-invariant unordered split pair. At the other coefficient prime conjugate all coefficients and places. The selected exceptional split marking of \cite{T3} is the conjugate of the displayed TTV marking.

For the ramification calculation label the lines by $\mathbf P^1(\F_{11})$. At each of $0,1$ the inertia generator acts by translation on the eleven moving lines, fixing the remaining line; at infinity it fixes two lines and has two orbits of length five. Let $R_j$ on $Y$ be the four points above the $B_j$ of \eqref{l11:eq:branch}. The proper symmetric square receives a map $j:Y_s\to Y^{(2)}$ extending the pair map on $V$, by properness and regularity of $Y_s$. Its values over the branch locus are the limiting pairs counted with multiplicity. Distinct branches of the normalization may have the same limiting divisor. The orbit calculation is as follows (the rows at $0,1$ apply to each fibre separately).
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lp{0.39\linewidth}rrl@{}}
\toprule
$T$ & Type of pair & Number & Ram. index & $j$\\
\midrule
$i=0,1$ & Fixed and moving & 1 & 11 & $P_i+Q_i$\\
$i=0,1$ & Two moving & 5 & 11 & $2P_i$\\
$\infty$ & Two fixed & 1 & 1 & $R_3+R_4$\\
$\infty$ & Fixed and moving & 4 & 5 & $R_j+R_k$, $j\le2<k$\\
$\infty$ & Same moving orbit & 4 & 5 & $2R_1$ or $2R_2$\\
$\infty$ & Different moving orbits & 5 & 5 & $R_1+R_2$\\
\bottomrule
\end{tabular}
\caption{Inertia orbits on unordered pairs and their limiting divisors.}\label{l11:tab:pairorbits}
\end{table}
For example, two distinct moving lines at a parabolic value are classified up to translation by their nonzero difference modulo sign. At infinity, the two moving orbits have $5\cdot5$ cross pairs, forming five orbits. Riemann--Hurwitz gives $2g(Y_s)-2=-132+60+60+52=40$; thus $g(Y_s)=21$.

\begin{proposition}\label{l11:prop:splitboundary}
The rational points of $Y_s$ over $0,1,\infty$ consist of the mixed pair over each parabolic value, the pair of fixed lines at infinity, and precisely one of the five cross-orbit branches at infinity. Their ramification indices are $11,11,1,5$, respectively.
\end{proposition}
\begin{proof}
At a parabolic value the mixed orbit is unique. Tame conjugation acts on the five nonzero gaps modulo sign by the mod-eleven cyclotomic character. They form a single orbit with field of definition $K(\zeta_{11}+\zeta_{11}^{-1})$. At infinity the two moving centres are conjugate over $K$ and split over the totally real quadratic extension $K(\sqrt{11(2+\vp)})$. The fixed centres have field $\Q(\zeta_5)$. A fixed--moving divisor or a double divisor supported on one moving centre cannot be rational. The pair of fixed centres gives a single rational branch. For the cross pairs, choose coordinates with fixed lines $0,\infty$. The involution of the split torus given by $x\mapsto -x$ is intrinsic to the torus. It interchanges the two moving orbits because $-1$ is a nonsquare modulo eleven. Its five pairs make one inertia orbit, preserved under the arithmetic normalizer of inertia.

We give a second argument which also proves uniqueness and fixes the branch for the local calculation. Write $\xi=x(B_1)$; its absolute polynomial is
\[
 \xi^4-56\xi^3+101\xi^2-16\xi-19=0,
 \qquad \vp=(40\xi-27-\xi^2)/(24\xi-17).
\]
The other abscissa is $\xi'=40-24\vp-\xi$. At the two moving centres use $r_j=x-x(B_j)$ on $E$ and write $u=c_jr_j^5+\cdots$. On the normalized pair curve the leading ratio $\kappa=r_2/r_1$ satisfies $\kappa^5=c_1/c_2$. Exact Taylor division in the elliptic equation and \eqref{l11:eq:ufn} gives
\begin{equation}\label{l11:eq:tangentk}
 \kappa=\frac{-34212\xi^3+1891399\xi^2-2105153\xi-822591}{133162},\qquad
 \kappa(\xi')\kappa(\xi)=1.
\end{equation}
The stated fifth-power relation follows by substitution. The field $K(\xi)$ is real, so the fifth root in that field is unique. After separating the centres a rational normalized branch must have its ratio in $K(\xi)$, with the exchange condition $\kappa(\xi')=1/\kappa(\xi)$. Hence exactly one branch descends; rationality of the limiting divisor alone would not suffice. The evaluation of \eqref{l11:eq:tangentk} uses both the norm formula for $u$ and Taylor division in the number field.
\end{proof}

\subsection{Incidence on the Jacobian}\label{l11:subsec:incidence}
Write $i(A)=[j(A)-2P_0]\in J(Y)$, using the rational cusp $P_0$. Let $M_s:J(Y_s)\to J(Y)$ be the homomorphism induced by $i$, with transpose $M_s^t$ for the principal polarizations. The incidence matrix on a geometric ordinary fibre has twelve rows (lines) and 66 columns (pairs); the two entries in a column equal one. This is exactly the full unordered flag of Proposition~\ref{l13:prop:gram} for $p=11$. Hence{}
\begin{equation}\label{l11:eq:MMt}
 M_s M_s^t=[10]\quad\text{on }J(Y),
\end{equation}
by Proposition~\ref{l13:prop:gram}.{} This is the unordered incidence, with no factor two. It follows that $M_s$ is onto and its pullback on invariant differentials is injective. Restricting to the curve $Y_s$, the pullback of the nonzero form \eqref{l11:eq:annY} is the sum of the two sheet forms on the ordered correspondence, descended by symmetry.

\begin{corollary}\label{l11:cor:splitcusp}
Let $C_0,C_1$ be the two rational parabolic points of $Y_s$, above $T=0,1$, respectively. The class $[C_0-C_1]$ has infinite order and is not divisible by eleven in $J(Y_s)(K)$. By contrast, the class of the difference of the two complete reduced parabolic fibres is killed by eleven.
\end{corollary}
\begin{proof}
The limiting divisors are $P_i+Q_i$, so $M_s[C_0-C_1]=-10D$, by the principal relation in Theorem~\ref{l11:thm:arith}. If $-10D$ were eleven times a rational point of $J(Y)$, its norm in the torsion-free group $E(K)$ would be zero, so the point would lie in $P(K)$. This contradicts the exclusion of eleven from $m$ in \eqref{l11:eq:excluded}. Infinite order follows from the infinite order of $D$. Each parabolic fibre on $Y_s$ has six points of width eleven; the difference of the weighted fibres is principal. The image of the complete reduced fibre difference under $M_s$ is the weighted Borel fibre difference, which is zero in $J(Y)$. In particular the five other branches at each cusp value are essential to the complete-fibre torsion relation.
\end{proof}

This distinguishes the torsion of complete uniform-width fibres, studied in \cite{T3}, from the arithmetic of individual rational branches even on the same split-normalizer curve.

Although the map to $Y^{(2)}$ is useful for the sieve, we are not determining all rational effective divisors of degree two on $Y$. The rank of $J(Y)(K)$ is two, larger than the bound $g(Y)-2=1$ in the usual symmetric-power Chabauty criterion \cite{SikSym}. The equality of the two parameters in \eqref{l11:eq:paircover} is essential: the source is a curve, not the whole symmetric square.

\subsection{Good reduction and the degree-two sieve}\label{l11:subsec:pairsieve}
At all places in Table~\ref{l11:tab:pairsieve} the following integral construction justifies reduction on the normalized cover. The elliptic equation is smooth; the disjoint pole sections $O,8G$ of $u$ retain orders eleven and one. The leading coefficient at $O$ is a unit, and at $8G$ the denominator has a simple zero with nonzero numerator. Thus the sections $1,u$ of the pole line bundle are base-point free on both fibres. The norm polynomial at zero is, after removal of the extraneous denominator, a unit times $f_1^5f_2$, with disjoint simple centres, and at one it is a square with six distinct centres. The relevant ordinate coefficients are units at the centres. These conditions, verified at each place, give the same degree and tame branch profiles in the two fibres; Riemann--Hurwitz excludes further ramification. In strict henselizations at the branch sections a tame root of a unit puts the map in power-map form. The quadratic base change and the inertia-orbit normalization on pairs consequently give smooth local charts with the indicated special fibres. This is the good model used in the following enumeration, including at $T=1/2$ and at infinity.

For $A\in Y_s(K)$ write $j(A)=L_1+L_2$, allowing multiplicities at a collision. Its norm is $q_*i(A)=q(L_1)+_E q(L_2)$ since $q(P_0)=O$. By Jaswal's integral generator theorem this is $nG$ for $n\in\Z$. In translated coordinates $U=B+G$ subtract $2G$ from the pair sum. The elliptic norm is defined over the ground field even when the two sheets are conjugate. At a good degree-one place with residue field $k=\F_p$, enumerate all normalized $k$-points of $Y_s$ before restricting their norm to $\langle\bar G\rangle$.

For ordinary parameters with $T\ne1/2$ enumerate sheets of $E$ over $k_2=\F_{p^2}$ with $u=1/(4T(1-T))$. For the polynomial method set $d_E=8000(x-49+29\vp)$ and $a'=a_E-u d_E$. The abscissas satisfy
\begin{equation}\label{l11:eq:fibrepoly}
 (a'^2-a'b_E-h b_E^2)/(x-49+29\vp)=0.
\end{equation}
Recover all ordinates and test the original equation, with a local expansion at a removable denominator. An independent enumeration traverses every $x$ over $k_2$, recovers both ordinates from square tables and tests whether $u$ is fixed by $p$-power Frobenius. Both methods include repeated abscissas with different ordinates. Each pair of distinct rational sheets and each orbit of length two under Frobenius gives one unordered rational pair. At $T=1/2$ write $u=1+cr^2+\cdots$ at each centre in an elliptic local parameter; since $(1-2T)^2=(u-1)/u$, the normalized sheets carry slope labels $\pm\sqrt c$. Apply Frobenius to both the point and its slope before forming pairs.

At a parabolic value the five collision branches are rational exactly when $p\equiv\pm1\pmod {11}$. At infinity use Table~\ref{l11:tab:pairorbits}. For two moving centres separately rational, the cross branches are counted by $\kappa^5=c_1/c_2$ in $k^\times$; for exchanged centres impose $\kappa^{p+1}=1$ in $k_2^\times$. These conditions describe Frobenius on the normalized branches, not just on their centre divisors. For a cyclic group of order $h$ the number of solutions of $\kappa^5=c$ is $\gcd(5,h)$ if $c^{h/\gcd(5,h)}=1$, zero otherwise. For two lines in a single moving orbit the gaps are indexed modulo sign. This accounts for all boundary branches, using the respective Frobenius actions on centres. For every parameter and pair type the two enumerations agree on which norms lie in $\langle\bar G\rangle$ and on the exponents of those that do.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$p$ & $\vp\bmod p$ & $\operatorname{ord}\bar G$ & $\#Y_s(k)$ & Norm exponents & Classes left\\
\midrule
19&15&26&20&10&60\\
29&6&12&40&7&32\\
191&103&13&158&5&14\\
311&253&156&270&59&8\\
599&25&78&740&37&6\\
911&844&156&876&55&5\\
1451&1169&78&1482&32&4\\
2371&2210&39&2242&14&3\\
2879&1500&39&2680&18&3\\
\bottomrule
\end{tabular}
\caption{Successive intersections for the norm sieve in $\Z/156\Z$. The fifth column counts distinct exponents in $\langle\bar G\rangle$.}\label{l11:tab:pairsieve}
\end{table}
All the residue orders of $G$ divide 156. Intersection in the full group $\Z/156\Z$ leaves
\begin{equation}\label{l11:eq:pairnorms}
 n\equiv 3,8,-7\pmod {156}.
\end{equation}
For the normalization $i(A)=[j(A)-2P_0]$, the two parabolic points have norm $8G$. The infinity point of ramification index one has norm $-7G$, and the one of index five has norm $3G$ (the branch-pair sums follow from the two quadratics \eqref{l11:eq:branch}). At $(19,\vp-15)$ there are twenty rational normalized residues; Appendix~\ref{l11:app:splitcert} gives their distribution. The retained classes leave six discs: the four boundary discs, and one each at $T=5,15\bmod 19$. Both latter residues project to the same unordered elliptic pair $B=(4,8),(5,6)$. To exclude these ordinary residues we use the anti-invariant component lost on taking the elliptic norm. The cofactor test at the place above $19$ concerns only the known subgroup $\Z D$ of the Prym; the possible obstruction to extending it to the whole rational group is seven-primary. This is why the reduction at the place above $41$ in Section~\ref{l11:sec:index} enters a point calculation at $19$.

\subsection{A finite reduction test in the Prym}\label{l11:subsec:pairprym}
For a rational pair divisor, $V_A=[j(A)-\tau j(A)]$ belongs to $P(K)$: its elliptic norm is zero, and the kernel of $q_*$ is connected because $q$ is ramified. Write $P(K)=\Z S$ for a primitive generator $S$, so $D=\pm m S$. At $v=(19,\vp-15)$ the order of the reduced Prym $P_v$ is $266=7\cdot38$, and the cofactor test gives $38\bar D=0$. At $(41,\vp-7)$ the order is 2002 and $286\bar D\ne0$ (the finite-free test of Section~\ref{l11:sec:index}, including the ramified opposite ordinate). If $7\mid m$, then $286\bar D$ at this last place would be a multiple of $2002\bar S$ and hence zero. Thus $7\nmid m$. Since $38\bar S$ is killed by both seven and $m$, it vanishes. Every rational pair must satisfy
\begin{equation}\label{l11:eq:paircondition}
 38\bar V_A=0\quad\text{in }P_v(\F_{19}).
\end{equation}
The cofactor calculations also follow from the full plane jet matrices of sizes $152\times150$ and $1144\times1142$, with nullities one and zero, respectively. In particular no assertion of full saturation is needed.

In the translated model \eqref{l11:eq:Y} the two ordinary centres have elliptic coordinates $(13,1),(16,16)$ and possible ordinates $z_1=\pm8$, $z_2=\pm6$. Applying $\tau$ to both points negates $V_A$, so it suffices to test $(8,6)$ and $(8,-6)$. Put $N=38$, and denote the chosen points by $A_1,A_2$. To test whether $N(A_1+A_2-\tau A_1-\tau A_2)$ is principal, write a function as a plane numerator of degree $2N$ divided by the homogeneous section $((x-13)(x-16))^N$ (using the affine notation for the linear forms). Neither vertical line meets the quartic at infinity: its point at infinity has a nonzero $z^4$ term. At each abscissa $x_i$ the selected and reflected points have unit $z$ and $x-x_i$ is a local parameter. Require order $2N$ at the selected point and divisibility by $(x-x_i)^N$ at the opposite elliptic ordinate in the free algebra with basis $1,z$. This latter requirement accounts for length $2N$. No condition is needed at the reflected point, where the denominator permits pole order $N$. These conditions exhaust the intersections with the two lines. The numerator divisor has degree $4(2N)=304$, and the prescribed zeros have that total degree. Existence of a nonzero numerator is therefore equivalent to the degree-zero principality test.

The plane-section exact sequence and monic quartic give the basis $x^iz^j$ for $0\le j\le3$, $0\le i\le76-j$, with 302 columns. The two sets of conditions give 304 rows. Computing the jets by Newton lifting on the elliptic equation and square root equation, then reducing modulo 19, gives the following full-rank certificates:
\[
\begin{array}{c|cc}
 (z_1,z_2)&\text{rank}&\text{determinant of a }302\times302\text{ minor}\\\hline
 (8,6)&302&14\\
 (8,-6)&302&17
\end{array}
\]
The indicated minors use the first 302 rows, in the row ordering specified in the computational data. Independent series constructions give these same determinants. Both kernels are zero, contradicting \eqref{l11:eq:paircondition}. Thus the two ordinary discs cannot contain rational points.

\subsection{The abelian logarithm on the four boundary discs}\label{l11:subsec:pairlogs}
Take the exact primitive integral annihilator $\omega$ from \eqref{l11:eq:annY}, scaled so that its reduction is $(1-9x)dx/(vz)$, $v=2y+1$. The scalar is a unit by the Picard calculation of Section~\ref{l11:sec:ypoints}. For $A\in Y_s(K_v)$ put $\Phi(A)=\langle\log i(A),\omega\rangle$. Every $K$-point satisfies $\Phi(A)=0$, and at each of the four rational centres this constant is exactly zero, not a numerical approximation. The derivative is the trace of the sheet differentials, with no division by two. It is integral on the smooth local model, since the incidence divisor extends there and the target Jacobian has good reduction. We check that its first coefficient is a unit on each of the four discs.

At a mixed cusp the width-eleven sheet gives a local isomorphism (both widths over $T$ are eleven). The width-one projection has local degree eleven, so its differential has order at least ten. Use $r=x(U_{\rm long})-x(G)$ on the first sheet. Substitution of $x=18$, $v=7$, $z=1,-1$ gives reduced derivatives $15,4$ respectively.

At infinity first separate the two centres by an unramified extension. Write $r_j=x(B)-x(B_j)$, $H_j=(d/dr_j)h_0(B+G)|_{B_j}$, and $v_j=2y(B_j)+1$. All $H_j,v_j$ are units. The equation is $z_j^2=H_jr_j+\cdots$ and $z_j$ is a uniformizer on each Borel branch. Translation invariance of $dx/(2y+1)$ gives the coefficient of $dz_j$ in the reduced form:
\begin{equation}\label{l11:eq:Cj}
 d_j=2(1-9x(B_j+G))/(v_jH_j).
\end{equation}
For equal ramification index $e=1$ or $5$, write $u=c_jr_j^e+\cdots$. The relation $u=(1/T)^2/[4(1/T-1)]$ gives $\kappa^e=c_1/c_2$ for the leading ratio $\kappa=r_2/r_1$. Consequently the leading ratio $\ell=dz_2/dz_1$ satisfies $\ell^2=\kappa H_2/H_1$. The trace coefficient is $d_1+d_2\ell$. We test its product with $d_1-d_2\ell$ to avoid choosing the relative square-root sign. The exact reduction data, with $\nu^2+\nu+2=0$ over $\F_{19}$, are
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rllll@{}}
\toprule
$e$&$\kappa$&$\ell^2$&$(d_1,d_2)$&$d_1^2-d_2^2\ell^2$\\
\midrule
1&$9\nu+18$&$15\nu+5$&$(17\nu+4,2\nu+6)$&$7\nu+12$\\
5&$9$&$4$&$(9,0)$&$5$\\
\bottomrule
\end{tabular}
\caption{Trace coefficients at the two rational infinity branches.}\label{l11:tab:infty}
\end{table}
The two products are nonzero. At distinct centres of equal ramification index the normalized branch has local degree one over either sheet, after separating centres: in tame parameters the ratio is a simple root of a degree-$e$ equation with nonzero constant, which lifts by Hensel. For the rational branch of ramification index five both centres are rational at the chosen place and $z_1$ is a uniformizer, giving coefficient 9. Here $1/T$ has order five and is not a uniformizer. For ramification index one the $d_j$ are conjugate; their Teichm\"uller lifts $\widetilde d_j$ are also conjugate. The function $r=\widetilde d_1z_1+\widetilde d_2z_2$ descends under sheet exchange, vanishes at the centre and has unit derivative by the product test. In that coordinate the reduced trace coefficient is 1. These computations check the normalized branches rather than only their images in the symmetric square.

Thus in suitable coordinates centred at the four rational points one has throughout the residue discs
\[
 \Phi(r)=a_1r+\sum_{j\ge2}a_j r^j/j,
 \qquad a_j\in\cO_v,\qquad \bar a_1=15,4,1,9
\]
respectively. If $b=v_{19}(r)\ge1$, then $jb-v_{19}(j)>b$ for every $j\ge2$ and these valuations tend to infinity. The linear term has uniquely smallest valuation. Each disc therefore has exactly one zero, its rational centre. Together with the sieve and \eqref{l11:eq:paircondition}, this proves Theorem~\ref{l11:thm:mainsplit} for the displayed marking; conjugation proves it at the other prime.

\section{Residual Galois images and Darmon's programme}\label{l11:sec:application}
A rational point in a smooth line fibre gives a stable residual line, and one in a smooth pair fibre gives containment in a split Cartan normalizer. The three point theorems therefore give the parameter lists for these level structures on the covers considered. At the four endpoint exceptions we can determine the image itself: first the projective Borel and then the diagonal subgroup of the normalized linear image.

Let $\bar\rho$ denote the marked two-dimensional residual RM representation on the covariant eleven-torsion constituent, at either of the coefficient primes. Its determinant is the mod-eleven cyclotomic character $\chi_{11}$: self-adjointness of real multiplication makes the two summands orthogonal. The polarization pairing restricts to a nondegenerate alternating pairing on each constituent with cyclotomic similitude. This also gives the determinant after reduction. The determinant is surjective over $K$, since the quadratic subfield of $\Q(\zeta_{11})$ is imaginary and hence $K\cap\Q(\zeta_{11})=\Q$. Write $\bar\rho^{\rm proj}$ for its projectivization.

\subsection{Borel images in the endpoint family}\label{l11:subsec:endimages}
\begin{corollary}[Stable lines]\label{l11:cor:lines}
For every smooth TTV parameter $T\in K$ the marked constituent at either prime above eleven is irreducible over $\F_{11}$. At the endpoint prime $\p_1$ the only smooth parameters $t\in K$ for which the marked constituent has a $G_K$-stable line are $t_1,1-t_1,t_3,1-t_3$, where
\[
 t_1=(112\vp-151)/25,\qquad t_3=(16\vp+33)/625.
\]
At each of these there is exactly one stable line. Conjugation gives the list at $\p_2$.
\end{corollary}
\begin{proof}
The geometric points of the finite \'etale fibre are the residual lines. Its $K$-points are the lines stable under $G_K$. By Theorem~\ref{l11:thm:points} the TTV cover has only its parabolic cusps and the endpoint has precisely the four noncuspidal points in the statement. The four parameters are distinct (their reductions at $(19,\vp-15)$ are $11,9,6,14$), so each exceptional fibre has exactly one rational line. The other coefficient marking is obtained by conjugation.
\end{proof}

\begin{theorem}[Endpoint image groups]\label{l11:thm:endimages}
At each of the four parameters of Corollary~\ref{l11:cor:lines}, the projective image is the full Borel subgroup of $\PGL_2(\F_{11})$, of order $110$. For the normalized endpoint constituent of \cite[\S2]{T2}, in a basis with its stable line first, the linear image consists of all matrices
\begin{equation}\label{l11:eq:linearimage}
 \begin{pmatrix}a&b'\\0&d'\end{pmatrix},\qquad
 \begin{cases}
 (a,d')\in\F_{11}^{\times}\times\{1,-1\},&t=t_1,1-t_1,\\
 (a,d')\in\F_{11}^{\times}\times\F_{11}^{\times},&t=t_3,1-t_3,
 \end{cases}
 \qquad b'\in\F_{11}.
\end{equation}
The linear orders are respectively $220,220,1100,1100$. These are subgroup descriptions up to change of basis. At $\p_2$ the same statements hold for the conjugate parameters.
\end{theorem}
\begin{proof}
If the order of the linear image were prime to eleven, Maschke's theorem would give an invariant complement to the unique stable line. Thus Cauchy's theorem supplies an element of order eleven, which is unipotent. Its powers give the full upper-right translation subgroup in the indicated basis. In particular neither Cartan normalizer, of projective order twenty or twenty-four, contains this projective image.

To determine the multiplier, evaluate the endpoint fibre polynomial over the degree-one place $(19,\vp-15)$, now with the reciprocal Belyi value $u=4t(1-t)$ in \eqref{l11:eq:fibrepoly}. At all four reductions it is squarefree of degree twelve and coprime to the ordinate coefficient $b_E$. The ordinate is recovered by the linear equation of the fibre, with removable denominators interpreted in the local ring. The gcd degrees against $X^{19^j}-X$, for $j=1,2,5,10$, are $2,2,2,12$, giving factor degrees $1,1,10$. Frobenius has order ten in its faithful action on the lines. In the projective Borel, an affine transformation with multiplier different from one has the order of that multiplier, and with multiplier one has order one or eleven. Hence this multiplier generates $\F_{11}^{\times}$. Together with the translations this proves the projective assertion.

We next distinguish the two linear groups. For the first parameter pair, let $w$ satisfy
\begin{equation}\label{l11:eq:kummer22}
 w^{22}-5w^{11}-5=0,\qquad \vp=(w^{11}-1)/3.
\end{equation}
Eisenstein's criterion gives degree 22 over $\Q$. In the indicated embedding $w^{11}=(5+3\sqrt5)/2$, so $K(w)/K$ has degree eleven. In Appendix~\ref{l11:app:splitcert} we give the polynomial $X(w)$ of degree 21 and the exact identities identifying it as a sheet abscissa. In particular its nonzero $w^{21}$ coefficient shows $X(w)\notin K$, because $K$ is spanned by $1,w^{11}$. Thus it generates $K(w)$, and its eleven conjugates account for the nonfixed sheets. The two parameters give the same fibre polynomial. The splitting field of the twelve lines is the normal closure $K(w,\zeta_{11})$, since the line action is projectively faithful. On this splitting field the automorphism $w\mapsto\zeta_{11}w$ generates the order-eleven translation subgroup; conjugation acts on it through $\chi_{11}$. In a basis whose first vector spans the stable line, the affine coordinate $[x:1]$ is transformed by $x\mapsto (a/d')x+b'/d'$. The conjugation multiplier is therefore $a/d'$, with this orientation, not its inverse. We obtain $a/d'=ad'=\chi_{11}$, so $(d')^2=1$ for the first parameter pair.

The scalar information in the two cases is obtained by Frobenius on the endpoint model with the normalization in \cite[\S2]{T2}. The normalization matters for the linear image, since a scalar twist leaves the projective action unchanged. Here, to distinguish it from the Belyi function, use $u_c=t/(t-1)$ for the cyclic-cover parameter. The equation is
\[
 y^{10}=F_c(x):=u_c^2x\bigl((x-1)/(x-u_c)\bigr)^5.
\]
At a good degree-one place of size $q\equiv1\pmod {110}$ the two primitive inverse character pairs $\{\pm1\},\{\pm3\}$ give the two marked constituents, possibly with exchanged labels. For a primitive element $g$ in the residue field, their traces modulo eleven are represented by
\begin{equation}\label{l11:eq:endtrace}
 -\sum_{x\notin\{0,1,u_c\}} z^{\log_g F_c(x)},\qquad z=2,8\in\F_{11}^{\times}.
\end{equation}
With branch exponents $1,5,-5,-1$, each primitive character restricts nontrivially to inertia at all four branch points, so no branch stalk contributes. The involution $(x,y)\mapsto(u_c/x,1/y)$ commutes with residue Frobenius and exchanges the two members of each inverse pair; its invariant subspace identifies with either member. This is the character trace on the quotient constituent. The constant $u_c^2$ in the summand is essential for the linear normalization. Frobenius inversion at these places does not affect the resulting traces, since the residual determinant is one.

At $(1871,\vp-1200)$ the first pair has residual traces $(9,9)$; at $(2311,\vp-108)$ the last pair has residual traces $(4,8)$. These unordered traces suffice for either coefficient embedding. For an independent check using \cite[Theorems 1.1, 3.2 and \S3.3]{T2}, count points on the genus-two comparison curve $C_t$
\begin{equation}\label{l11:eq:twistedcount}
 y^2=b(1-t)\{x^5+5s_cx^3+5s_c^2x+s_c^2(2t-1)\},
 \quad s_c=t(1-t),\quad b=-(5+\sqrt5)/2.
\end{equation}
The twist is the one specified by the isogeny comparison; the two RM labels may be exchanged without changing the degree-four polynomial. Write that polynomial as $X^4-A_qX^3+B_qX^2-qA_qX+q^2$. The direct point counts over the residue fields and their quadratic extensions give Table~\ref{l11:tab:scalarcounts}. The sum and product of the two constituent traces are $A_q$ and $B_q-2q$. This recovers the same trace pairs modulo eleven, independently of the character sum.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$q$&$\vp\bmod q$&$t\bmod q$&$\#C_t(\F_q)$&$\#C_t(\F_{q^2})$&$(A_q,B_q)$\\
\midrule
1871&1200&206,1666&1755&3500979&$(117,7013)$\\
2311&108&184,2128&2355&5347939&$(-43,4533)$\\
\bottomrule
\end{tabular}
\caption{Counts on the twisted curve \eqref{l11:eq:twistedcount} for the linear image witnesses.}\label{l11:tab:scalarcounts}
\end{table}
In the first case both eigenvalues of either residual constituent are $-1$. This supplies $(-1,-1)$ in the diagonal projection, without requiring the Frobenius matrix itself to be scalar. In the second case the eigenvalues are $\{7,8\}$ or $\{2,6\}$, both inverse pairs of primitive elements of $\F_{11}^{\times}$. Thus the diagonal projection contains a generator of the determinant-one diagonal group of order ten.

In the first case the diagonal projection lies in $\F_{11}^{\times}\times\{\pm1\}$, maps onto the determinant group of order ten, and contains $(-1,-1)$ in its determinant kernel. It is the entire group of order twenty. In the second case the projection has order at least $10\cdot10=100$, so is the entire diagonal. Since the translation subgroup is already present, every upper-right entry occurs for each of these diagonal pairs. This proves \eqref{l11:eq:linearimage} and the asserted orders. The argument determines the group but does not identify the individual quadratic character $d'$ of the first pair.
\end{proof}

\subsection{The remaining TTV images}\label{l11:subsec:ttvimages}
\begin{theorem}\label{l11:thm:ttvimages}
For every smooth $T\in K$ and either marked coefficient prime above eleven, the projective image of the TTV constituent is either $\PGL_2(\F_{11})$, is contained in a conjugate of a nonsplit Cartan normalizer, or is isomorphic to $S_4$. In particular, containment in a Borel or split Cartan normalizer is impossible. If the image contains an element of order five or eleven, then it is $\PGL_2(\F_{11})$.
\end{theorem}
\begin{proof}
The Borel exclusion follows from Corollary~\ref{l11:cor:lines}. The split-normalizer exclusion is precisely the smooth-parameter part of Theorem~\ref{l11:thm:mainsplit}, by the marked interpretation of \eqref{l11:eq:paircover}. The determinant modulo squares maps onto $\F_{11}^{\times}/\F_{11}^{\times2}$.

If eleven divides the projective group order, an element of order eleven is a nonidentity projective unipotent. Its unique fixed line has a distinct conjugate by irreducibility. In a basis adapted to these two lines the powers of the unipotent and of its conjugate give the entire upper and lower elementary root groups: every nonzero element generates the additive group of $\F_{11}$. Elementary row reduction then generates $\PSL_2(\F_{11})$; the nonsquare determinant supplies the second coset.

For groups of order prime to eleven apply Dickson's classification (see \cite{Dickson}). Cyclic and dihedral subgroups preserve an eigenpair of their cyclic generator or rotation subgroup; the Klein four case can be treated using any central involution. The split possibility has been excluded, leaving the nonsplit normalizer in these cases. There are no proper coefficient subfields. Of the remaining types $A_4,S_4,A_5$, the groups $A_4$ and $A_5$ have no quotient of order two, whereas the determinant square class is onto. The group $\PSL_2(\F_{11})$ itself cannot supply this class either. The classification leaves $S_4$ as the only possible exceptional type. This argument does not establish its occurrence. Both $S_4$ and the nonsplit normalizer have order twenty-four, so neither contains an element of order five or eleven.
\end{proof}

For a useful sufficient local condition, \cite[\S4.10]{T1} gives projective order-eleven tame inertia when at a finite place away from $2,5,11$ one of $v(T)$ and $v(1-T)$ is positive and not divisible by eleven. Theorem~\ref{l11:thm:ttvimages} then gives full projective image. The theorem goes beyond this criterion by excluding split-normalizer images also at parameters where this inertia test does not apply. At $T=1/2$ the known additional endomorphism with square $-1$ gives a nonsplit pair at eleven \cite{T1}; the point theorem for $Y_s$ is consistent with this specialization.

\subsection{Relation to the geometric programme}\label{l11:subsec:darmon}
In \cite[\S4]{Dar}, Darmon proposes a uniform exceptional-image problem for the hypergeometric Frey families. Conjecture 4.3 concerns rational smooth parameters and primes of $\Q(\zeta_r)^+$ of sufficiently large norm, with a bound depending only on $r$. It asks for exclusion of Borel and Cartan-normalizer images. The three corresponding level curves are identified in that discussion, and their genera computed in Lemma 4.4. Our theorems address the Diophantine step of this strategy at the two marked primes of norm eleven, for the specified families with $r=5$. They use all parameters over $K$ rather than just rational parameters. For TTV both the Borel and split-normalizer loci have no smooth $K$-points. For the endpoint the four exceptions lie in $K\setminus\Q$; the rational smooth parameters have no stable line. The nonsplit level and uniformity in the prime remain separate problems. The existence of extra-endomorphism specializations also makes it necessary to specify carefully the scope of any uniform conjecture.

The comparison with a Frey specialization requires the precise field, sign, marking and twist. For TTV with $T=a^{11}/c^5$ retain the scalar twist by $c$. A scalar twist preserves stable lines and unordered eigenpairs, but can change the linear representation. In Jaswal's application the case $10\mid ab$ uses stable lines over $K$, whereas the normalized odd case ($2\nmid ab$, $ab\equiv-1\pmod5$) uses $\Q(\zeta_5)$ \cite[\S7.4]{Jas}. We have not determined the point sets over this latter field. In the endpoint comparison retain $b(1-t)$, $b=-(5+\sqrt5)/2$, and the exchange of the RM prime for the Kraus model. For $S=x^5+y^5$, $t_0=x^5/S$, the additional factor is $-k_0$ with $k_0=(xy)^2/S$. At a smooth specialization the product $-k_0 b(1-t_0)$ has square class $-by$, since $(xy)^2/S^2$ is a square and $y^5\equiv y\bmod K^{\times2}$. See the specialization comparisons of \cite{T2} and the modular programme of \cite{BCDF}. A new generalized Fermat elimination would require a further local and modular implication forcing an excluded image over the required field. We do not establish such an implication here.

\section{The cusp index and the nonsplit curve}\label{l11:sec:questions}
Darmon asks after Lemma 4.4 of \cite{Dar} whether, for sufficiently large primes in the plus family, there is a nonzero Jacobian quotient with finite Mordell--Weil group. The marked Borel Jacobians considered here have no such quotient. These small levels do not decide his question. For the genus-$21$ curve, incidence allows us to use a Jacobian whose rank is smaller than its dimension. Its rational Mordell--Weil span suffices to construct the Chabauty differential, whereas the finite Prym test also requires integral divisibility information.

The analogous nonsplit-normalizer curve has degree 55 and genus 18. The known smooth point at $T=1/2$ must be retained in any classification. For the matching correspondence of \cite[\S6.2]{T3}, if $R:J(Y_s)\to J(Y_{\rm ns})$ is the matching map, then $M_sR^t=0$. Indeed a nonsplit matching exhausts the twelve lines in its six split pairs, so its incidence divisor varies by a whole fibre. Thus the particular Borel logarithm used here does not give a nonzero form on the nonsplit curve by that route. The genus-five Hecke quotient $Z$ and its smaller correspondence factors provide different arithmetic targets. The invariant elliptic factor $B_{\rm ell}$ has geometric CM by $\Q(\sqrt{-11})$ and rank two over $K$, while the surface factor $B_3$ has rank two or four \cite{Hyper}. The elliptic rank alone gives no joint logarithmic annihilator by dimension; a rank-two result for $B_3$ could furnish additional constraints, subject to the necessary local evaluations.

The six-dimensional anti-invariant quotient $Q_6$ of $J(Y_{\rm ns})$ \cite[Theorem 15.1]{EisWind} retains a rational cuspidal class of exact order eleven, and its rank remains unknown. The result in \cite[Theorem 18.1]{EisWind} proves formal immersion at the reduction of the marked half-fibre point $P_*$ at the unique place $v$ above $3$. In its residue disc over $K_v$, torsion of $q_6([P-P_*])$ implies $P=P_*$. This does not exclude points with nontorsion image. Neither approach yet determines the nonsplit point set.

Part~II follows the cusp differences under the degeneracy maps. The index at level one implies that at every level the two line classes are independent modulo eleven and the mixed pair class is not divisible by eleven (Section~\ref{tow:sec:ttv}). The latter class has infinite order on the pair Jacobian and order $11^n$ modulo transpose incidence. Section~\ref{tow:sec:arithmetic} considers traces on a fixed abelian variety. These arguments do not require the exact odd index of Question~\ref{l11:q:sat}.

\clearpage
\part{Cuspidal classes in congruence towers}

\section{Individual branches and the two quotients}{}\label{tow:sec:intro}
The images of the mixed branches of Part~I on the line curve suggest which subvariety of the pair Jacobian to remove. We first work with an arbitrary marked system satisfying the hypotheses below, returning to the arithmetic of eleven in Section~\ref{tow:sec:ttv}.

For the point problem one must follow each rational branch through the tower. Forgetting level excludes new smooth points once the first level is known, but it does not decide which of the two rational branches at infinity will lift. For the divisor problem one must instead specify which subvariety of the Jacobian has been removed.

\subsection{The geometric setting and the first theorem}\label{tow:sub:auto4}
Fix a prime $p\geq5$ and put $R_n=\Z/p^n\Z$. Let a compatible marked three-branch system on the projective line have full geometric image $G_n=\PSL_2(R_n)$ at every level. The coefficient quotients are those of $\Z_p$, not higher quotients of a ramified coefficient ring of residue degree one. Denote the two primitive projective parabolic meridians by $a_0,a_1$; in a free rank-two chart each is conjugate to
\[
 u(\lambda)=\begin{pmatrix}1&\lambda\\0&1\end{pmatrix},\qquad \lambda\in R_n^\times,
\]
compatibly in $n$. Write $B_n$ for the compact line cover and $S_n$ for the compact unordered complementary-pair cover. A line is a free rank-one direct summand of $R_n^2$ and two lines are complementary when their reductions modulo $p$ differ. The covers are smooth projective normalizations of the corresponding unramified covers. In arithmetic statements they are defined by an actual compatible projective representation over a number field $F$, and the two parabolic values are individually $F$-rational. We make no descent assertion based solely on a complex dessin.

Over each of the parabolic values $i=0,1$, let $Q_{n,i}$ be the cusp corresponding to the exact integral unipotent axis, and $C_{n,i}$ the mixed pair cusp consisting of that axis and the orbit of complementary lines. Other geometric width-one line branches can occur at higher levels; the exact axis is distinguished by the nilpotent part of the integral meridian. Put
\begin{equation}\label{tow:eq:classes}
 d_n=[Q_{n,0}-Q_{n,1}],\qquad c_n=[C_{n,0}-C_{n,1}].
\end{equation}
The ordered flag cover, consisting of a complementary pair with one member selected, gives incidence $M_n:J(S_n)\to J(B_n)$ and its transpose $I_n=M_n^t$. We define two connected quotients:
\begin{equation}\label{tow:eq:quotients}
 \begin{split}
 C_n^{\rm ab}&=J(S_n)/I_nJ(B_n),\\
 A_n&=J(S_n)/(\pi^*J(S_{n-1})+I_nJ(B_n))\qquad(n\geq2),
 \end{split}
\end{equation}
where $\pi$ forgets one level on pairs. Write $y_n$ for the image of $c_n$ in $C_n^{\rm ab}$ and $x_n$ for its image in $A_n$. Throughout, images and sums of images of Jacobians in these definitions are connected abelian subvarieties. The quotient lattice is therefore the quotient by the saturation of the image on integral homology, not necessarily the image itself.

We recall the individual-order result of \cite[Proposition 9.6]{EisWind} together with the transition maps. In that reference the pair cover is denoted by $Y_n$. Here $P$ denotes pullback on the incidence quotients.
\begin{theorem}[Individual cusp order]\label{tow:thm:main-order}
In this geometric system, the following statements hold for every $n\geq1$:
\begin{enumerate}
\item $I_nd_n=p^n c_n$ and $\operatorname{ord}(y_n)=p^n$.
\item Pullback and norm on the pair covers induce maps $P:C_n^{\rm ab}\to C_{n+1}^{\rm ab}$ and $\nu:C_{n+1}^{\rm ab}\to C_n^{\rm ab}$ with $\nu P=[p^2]$ and $\nu(y_{n+1})=y_n$.
\item The norm inverse system of the cyclic subgroups generated by $y_n$ is isomorphic to the standard reduction system $\Z/p^n\Z$. In particular,
\[
 \varprojlim_\nu\langle y_n\rangle\simeq\Zp,
 \qquad 1\longmapsto (y_n)_{n\geq1}.
\]
\end{enumerate}
No restriction on the $p$-part of the third projective inertia order is needed. Under the arithmetic marking and rationality assumptions above, the distinguished branches and classes are rational over $F$ and the maps are defined over $F$.
\end{theorem}
The flag multiplicity gives the upper bound. Section~\ref{tow:sec:order} identifies the integral lattice to which the lower bound applies. We spell out the transitions in Section~\ref{tow:sec:norms} to explain why the ordinary norm need not descend to $A_n$.

\subsection{Arithmetic branches}\label{tow:sub:auto39}
At a primitive parabolic value, let $G_m^{\rm cyc}$ denote the image of $\Gal(\bar F/F)$ on $\mu_{p^m}$. In a chart with axis $[1:0]$, the nonzero near-axis line labels are described by slopes $y$ of valuation $k$ modulo $p^{\min(2k,n)}$. The pair labels are the unit affine gaps modulo sign and the normalized mixed slopes $z\in pR_n$. These are labels for normalized branches, not just their images on a singular fibre product.
\begin{theorem}[Arithmetic parabolic distribution]\label{tow:thm:dist-intro}
With the arithmetic hypotheses above, the affine line orbit and the exact fixed line are rational, of widths $p^n$ and $1$. At depth $1\leq k<n$ the other line branches have width $p^{\max(n-2k,0)}$ and field $F(\zeta_{p^{\min(k,n-k)}})$. Every pair branch has width $p^n$. The gap branches have field $F(\zeta_{p^n}+\zeta_{p^n}^{-1})$; the zero mixed branch is rational; and a nonzero mixed branch of depth $k$ has field $F(\zeta_{p^{n-k}})$. The action on slopes is inverse cyclotomic scaling and on gaps is cyclotomic scaling modulo sign.

Above a pair branch there are $p$ branches at the next level, each of relative ramification $p$. Under full cyclotomic image, for a lower difference of two nonzero mixed labels of the same depth, or of two gap labels, the arithmetic trace of a matched difference of branches above them equals the reduced lift of the lower difference. For the zero mixed difference $c_n$, if $r_{n+1}$ matches branches with nonzero mixed labels above the two branches with $z=0$, then on the upper Jacobian
\begin{equation}\label{tow:eq:trace-intro}
 \Tr_{F(\zeta_p)/F}(r_{n+1})=\widehat c_n-c_{n+1}.
\end{equation}
Here a hat denotes the class obtained by summing the geometric points above the specified divisor, without ramification multiplicity. For restricted cyclotomic image the full reduced lift is the sum over the corresponding relative orbits, with one field trace from each orbit.
\end{theorem}
The exact label counts, line transitions and the interpretation of the restricted images are given in Section~\ref{tow:sec:distribution}. The term $\widehat c_n$ in \eqref{tow:eq:trace-intro} refers to the indicated marked divisor, not an operation on arbitrary line bundles.

\subsection{The two minus towers at eleven}\label{tow:sub:auto52}
Put
\begin{equation}\label{tow:eq:marking}
 K=\Q(\sqrt5),\qquad \alpha=(\sqrt5-1)/2,\qquad
 \p_1=(11,\alpha-3),\quad \p_2=(11,\alpha-7).
\end{equation}
The family is
\begin{equation}\label{tow:eq:family}
 \mathcal D_T:\quad Y^2=X^5-5X^3+5X+2-4T.
\end{equation}
The two markings of this \emph{minus} family are conjugate. The other sign family and the faithful endpoint construction in \cite{T2} are not identified with either of these towers. The covers are those of the rank-two marked torsion constituents of the relative Jacobian over the complement of $0,1,\infty$.
\begin{theorem}[Uniform rational points]\label{tow:thm:points-intro}
For each of the two coefficient places in \eqref{tow:eq:marking}, the Borel cover $B_n$ has exactly four $K$-points, the affine and exact fixed-line cusps over $0,1$, for every $n\geq1$. At level one $S_1(K)$ consists of the two mixed parabolic cusps and two branches at infinity of widths $1,5$. At every level $n\geq2$ the rational points of $S_n$ are exactly the two distinguished mixed parabolic cusps and the unique width-one branch above infinity. The width-five branch at level one has no rational lift to level two.
\end{theorem}
In particular, no smooth specialization of \eqref{tow:eq:family} over $K$ yields a stable line or a stable unordered complementary pair at any of these levels. The fixed-level assertion at $n=1$ follows from Theorems~\ref{l11:thm:points}--\ref{l11:thm:mainsplit}{}; the higher-level assertion requires the determination of every branch in its inverse images. At infinity, the family acquires a good limiting curve $Y^2=X^5-4$ after a tame change of the characteristic-zero parameter. The two marked constituents each consist of opposite rotation eigenspaces. Over $\Q(\zeta_5)$ the projective ratio on each is the full $\Z_{11}^{\times}$. We prove this using the polarization and also give a finite Frobenius witness at $41$.

\subsection{Quotients by the preceding level and incidence}\label{tow:sub:auto68}
At level two of either marked minus tower, let $\delta,\eta$ be the images of reduced lifts of the level-one complete reduced fibre difference and of the affine-gap sum over $0$ minus five times its mixed cusp. They are specified precisely in Section~\ref{tow:sec:square}. At level $p^3$ with third inertia prime to $p$ let $\Delta_3$ denote the image of the \emph{complete} reduced parabolic fibre difference in $A_3$.
For the first marking at the square and for the geometric assertion at the cube we use \cite[\S10.6 and Proposition 7.3]{EisWind}. We give the passage to the other marking and the arithmetic trace assertion below.

\begin{theorem}[Individual classes after removing old level]\label{tow:thm:new-intro}
The following hold.
\begin{enumerate}
\item For both markings in \eqref{tow:eq:marking}, $x_2$ has order $121$ in $A_2(K)$, and $11x_2,\delta,\eta$ are independent over $\F_{11}$. Hence
\[
 \langle x_2,\delta,\eta\rangle\simeq\Z/121\Z\oplus(\Z/11\Z)^2.
\]
\item In the general geometric system of Theorem~\ref{tow:thm:main-order}, suppose the third projective meridian has order prime to $p$ at level three. Then $x_3$ has exact order $p^3$, $p^2x_3$ and $\Delta_3$ are independent, and
\[
 \langle x_3,\Delta_3\rangle\simeq\Z/p^3\Z\oplus\Z/p\Z.
\]
Under the arithmetic descent hypotheses these points are rational. If the mod-$p$ cyclotomic image is full, let $r_3$ be the difference, in the order $0$ minus $1$, of any two mixed branches with labels $z_i=p^2u_i$, $u_i\in\F_p^\times$, above $C_{2,i}$. The image of $\Tr_{F(\zeta_p)/F}(r_3)$ in $A_3$ has exact order $p^3$.
\end{enumerate}
\end{theorem}
These subgroups give lower bounds on rational torsion. Membership in an augmentation kernel is a further restriction. At the cube the two kernels meet the displayed subgroup differently, as recalled in Section~\ref{tow:subsec:cube-arith}.

\subsection{Mathematical background and organization}\label{tow:sub:auto86}
The relation of these results to the classical Manin--Drinfeld theorem is one of contrast as well as analogy. Complete-fibre classes of uniform width and individual cusps of mixed width have different arithmetic. The line-cusp field formula is the same as the familiar denominator formula for $X_0(p^n)$, and the proof below explains its dependence on the local unipotent action. The earlier boundary and compact comparison of \cite{T3} supplies the geometric framework, including prime-square reduced-lift relations. The compact saturation and complete-fibre survival results used at the cube are due to \cite[Theorems 6.1 and 7.1]{EisWind}. The reduced-lift Galois module also occurs in \cite[Theorem 4.3]{EisWind}. We give its elementary descent from the geometric presentation and describe the arithmetic action on that presentation.

Section~\ref{tow:sec:geometry} fixes the marked covers and cellular and incidence conventions. Section~\ref{tow:sec:distribution} computes the local arithmetic branches. Sections~\ref{tow:sec:order} and \ref{tow:sec:norms} relate the geometric order to the transition maps. Section~\ref{tow:sec:ttv} determines the rational points in the two minus towers and describes their independent classes of infinite order. Sections~\ref{tow:sec:square} and \ref{tow:sec:cube} give the results for $A_2$ and $A_3$, including the arithmetic module at the square and the arithmetic trace at level $p^3$. Finally, Section~\ref{tow:sec:arithmetic} compares the resulting geometric distributions with fixed-target arithmetic norms and describes two different CM fibres of the family. The appendices describe the finite calculations. The rational-point argument uses the independent fixed-level arithmetic of Part~I{}; the questions of constrained Eisenstein division and winding support remain open.

\section{Marked covers and relative periods}\label{tow:sec:geometry}
\subsection{The three-branch system}\label{tow:sub:auto92}
We first work over an algebraically closed field of characteristic zero, choosing a complex embedding for the description of the period lattice. The arithmetic applications use projective torsion representations over number fields. In the general setting of Section~\ref{tow:sec:intro}, let $\cU_n$ be the set of free lines in $R_n^2$ and $\cX_n$ the set of unordered pairs of complementary lines. These are the geometric fibres of $B_n$ and $S_n$ over the unramified locus. Write $m=p^n$. In a chart with distinguished line at infinity,
\begin{equation}\label{tow:eq:sheets}
 \cU_n=\{[x:1]:x\in R_n\}\amalg\{[1:y]:y\in pR_n\}.
\end{equation}
There are $(p+1)p^{n-1}$ line sheets and $p^n$ complements to each line, so
\begin{equation}\label{tow:eq:degrees}
 |\cX_n|=\frac{p^{2n-1}(p+1)}{2}.
\end{equation}
The geometric group acts transitively on both sets: a pair of complementary lines admits generators forming a basis, and rescaling one generator adjusts the determinant to one. Reduction gives the compatible maps $b:B_{n+1}\to B_n$ and $\pi:S_{n+1}\to S_n$ of degrees $p$ and $p^2$.

Choose an oriented arc between the two parabolic values, directed from $1$ to $0$ (after the choice of their base coordinates). Let $t=a_1a_0$, so that the inverse cyclically ordered product of the two meridians represents the third inertia up to conjugacy. For a permutation sheet module $E$ over $\Z$ or $\Zp$ the compact oriented cellular presentation is
\begin{equation}\label{tow:eq:cell}
 E^t\xrightarrow{\,1-a_0\,} E
 \xrightarrow{\partial}E_{a_0}\oplus E_{a_1},
 \qquad \partial e=([e]_{a_0},-[e]_{a_1}).
\end{equation}
Here subscripts denote coinvariants and the first term is spanned by orbit sums of $t$. Lift the arc to get the edges, and attach the disks above the complement of the two branch values and the arc, one for each third-meridian orbit. Their oriented boundaries are $(1-a_0)$ times the orbit sums. This is the compact cellular complex of the normalized covering curve, as in \cite{T3}. Thus $H_1$ is $\ker\partial/\im(1-a_0)$. In particular every absolute class has a closed edge representative and every degree-zero vertex chain admits an integral relative edge representative by connectedness. We use the same sign convention at all levels. Since the vertices are free on the orbits, this convention distinguishes even coincident limiting divisors on the unnormalized pair locus. The integral invariants in the leftmost term are generated by orbit sums regardless of the lengths of those orbits; reduction of a particular integral face sum never requires an averaging operation.

\subsection{Normalized incidence and vertex multiplicities}\label{tow:sub:auto111}
Let $Z_n$ be the normalized flag cover with maps $s:Z_n\to S_n$ forgetting the chosen member and $b_0:Z_n\to B_n$ retaining it. On Jacobians
\[
 M_n=(b_0)_*s^*,\qquad I_n=s_*(b_0)^*=M_n^t.
\]
The degrees of $s$ and $b_0$ are two and $p^n$. On oriented edges, pullback of a line edge is the sum of its flag lifts, and forgetting the choice of member gives the formula
\begin{equation}\label{tow:eq:Iedge}
 (I_n g)_{\{l,m\}}=g_l+g_m.
\end{equation}
For the opposite map the coefficient on a line is the sum over incident pairs. The flag pullback and pushforward induce chain maps with the vertex multiplicities specified by ramification and residue degree. These are ordinary normalized correspondences of curves, so they act on principal divisors and induce the indicated homomorphisms. On geometric divisor points the pushforward has coefficient one.

At a primitive parabolic put its exact axis at $[1:0]$ and the meridian equal to $u(\lambda)$. It acts on $[x:1]$ by translation by the unit $\lambda$. The $p^n$ complements to the exact axis are the affine lines; they form a single free parabolic orbit, giving a line cusp $P_{n,i}$ of width $p^n$. The axis cusp $Q_{n,i}$ has width one. Each unordered complementary pair containing the exact axis lies in the single mixed orbit defining $C_{n,i}$. In fact all pair orbits are free (Section~\ref{tow:sec:distribution}). The order of parabolic inertia is odd, so it cannot exchange the two members while fixing a pair. Thus each geometric pair branch has two flags of the same width as the branch, and $M_n$ sends a branch to the sum of its two line endpoints, counting twice when they coincide. In particular,
\begin{equation}\label{tow:eq:flag0}
 M_n C_{n,i}=P_{n,i}+Q_{n,i},\qquad I_n Q_{n,i}=p^n C_{n,i}.
\end{equation}
The second identity follows because the flags above the exact axis form one orbit of width $p^n$, and the relative ramification over the line cusp is $p^n$; its pushforward to the pair cusp is a single geometric point. Subtracting the two values gives $I_nd_n=p^n c_n$. The identity is first one of divisors, so it also holds on Jacobians. It is important that $Q_{n,i}$ denotes the exact axis, not an arbitrary geometric width-one branch.

\subsection{Period lattices of connected quotients}\label{tow:sub:auto128}
Write
\[
 H_n=H_1(S_n,\Zp),\quad V_n=H_1(B_n,\Zp),\quad
 R_n^{\rm sat}=\sat_{H_n}(I_nV_n),\quad
 \Lambda_n=H_n/R_n^{\rm sat}.
\]
For a submodule $L\subset H$ of a free $\Zp$-module, $\sat_H(L)$ means $(L\otimes\Qp)\cap H$. The lattice of a connected image abelian subvariety is the intersection of its rational period image with the ambient period lattice. Indeed the analytic image is the connected subtorus determined by the image tangent space, with full lattice in that space. Quotient by a connected subvariety gives the surjection of integral homology onto the lattice of the quotient. It follows that $\Lambda_n$ is the $p$-adic completion of the integral lattice of $C_n^{\rm ab}$. Similarly put
\begin{equation}\label{tow:eq:sat}
 F_n=(\pi^!,I_n),\qquad S_n^{\rm lat}=\im(F_n:H_{n-1}\oplus V_n\to H_n),
 \quad N_n=\sat_{H_n}(S_n^{\rm lat}),\quad L_n=H_n/N_n.
\end{equation}
The notation $\pi^!$ denotes homological transfer, which induces $\pi^*$ on the Jacobian. Then $L_n$ is the completed period lattice of $A_n$. There is no assertion here that either image on integral homology is saturated. The saturation result at level $p^2$ of \cite[Theorem 15.1]{T3} and the saturation theorem at level $p^3$ of \cite[Theorem 6.1]{EisWind} will be used only in the particular sections where they are needed.

Let $\beta_n$ be an integral pair edge chain with boundary $C_{n,0}-C_{n,1}$ and $\gamma_n$ an integral line edge chain with boundary $Q_{n,0}-Q_{n,1}$. The chain
\begin{equation}\label{tow:eq:numerator}
 v_n=p^n\beta_n-I_n\gamma_n
\end{equation}
is closed over $\Z$ by \eqref{tow:eq:flag0}. Let $q$ denote projection from $J(S_n)$ to either quotient in \eqref{tow:eq:quotients}. If $\omega$ is a holomorphic differential on the quotient, the trace of $q^*\omega$ along the normalized flags to the line cover is zero: this trace is the pullback on invariant differentials by $qI_n=0$. Integrating the trace over $\gamma_n$ and comparing with integration on its flag lifts gives
\[
 \int_{I_n\gamma_n}q^*\omega=0.
\]
One may integrate first on the open arcs and then extend to their endpoints by continuity. Thus the projected Abel--Jacobi class of $\beta_n$ is represented by $q_*v_n/p^n$ modulo the quotient's integral periods. Changing the two paths by closed cycles changes $v_n$ by $p^n h-I_ng$, with $h,g$ integral absolute cycles. This changes the projected representative by an integral period after division by $p^n$. The torsion point is independent of the relative paths. In particular,
\begin{equation}\label{tow:eq:criterion}
 \begin{split}
 \operatorname{ord}(y_n)=p^n&\ \Longleftrightarrow\ [v_n]\notin R_n^{\rm sat}+pH_n,\\
 \operatorname{ord}(x_n)=p^n&\ \Longleftrightarrow\ [v_n]\notin N_n+pH_n.
 \end{split}
\end{equation}
To see this, for any integral period lattice $\Lambda$ the map $\Lambda/p^n\Lambda\to A[p^n](\mathbf C)$ given by $v\mapsto v/p^n$ is an isomorphism. The source and target have the same order under completion at $p$, and the image has exact order $p^n$ precisely when the numerator is nonzero modulo $p$. This use of Betti homology does not impose a Galois action on the choice of paths; arithmetic descent of the point follows from its divisor and quotient.

\section{Arithmetic parabolic branches and distributions}\label{tow:sec:distribution}
\subsection{The cyclotomic action on inertia orbits}\label{tow:sub:auto160}
We prove Theorem~\ref{tow:thm:dist-intro}, keeping track of the exact local hypotheses. Let $F$ be a number field and suppose the compatible system comes from an arithmetic projective representation on the actual marked rank-two lattice over the smooth parameter locus, with the parabolic value individually $F$-rational. Choose compatible local coordinates in which the geometric meridian is $u(1)$; a unit parameter in $u(\lambda)$ is removed by a change of projective basis. On a punctured characteristic-zero disk the tame generator is conjugated by a lift of $g\in\Gal(\bar F/F)$ to its cyclotomic power. This follows from its action on compatible roots of the local parameter. Replacing a lift by geometric inertia has no effect on the resulting permutation of inertia orbits. These orbits are the geometric points of the normalized fibre, and their stabilizers determine their residue fields.

Let $s$ be the reduction of the cyclotomic character modulo $p^n$. If an arithmetic representative $A\in\GL_2(R_n)$ conjugates $u(1)$ projectively to $u(s)$, comparison of the two traces gives scalar one, because $2$ is a unit. The relation $AE_{12}=sE_{12}A$ gives an upper triangular matrix with diagonal ratio $s$. Conversely any such triangular representative has the stated conjugacy. On the affine chart the action is therefore $x\mapsto sx+b$, with $b\in R_n$. Since here $R_n=\Z/p^n\Z$, the primitive unipotent generates all translations of the affine chart. Consequently only $s$ remains on orbit labels. The action on the near-infinity chart is
\begin{equation}\label{tow:eq:slopes}
 y\longmapsto \frac{y}{s+by}.
\end{equation}
These computations also describe an intrinsically projective normalizer, since changing a matrix representative by a scalar changes neither formula. No arbitrary semilinear twist is allowed. Inverting the convention for the character inverts the displayed scalings, without changing residue fields.

For $m\geq1$ put $G_m^{\rm cyc}=\im(\chi_{p^m}:G_F\to(\Z/p^m\Z)^\times)$ and set $G_0^{\rm cyc}=1$. This is the group of the cyclotomic compositum $F(\zeta_{p^m})/F$. We retain the actual image, rather than replacing it by the full unit group if the base field contains a cyclotomic subfield.

\subsection{Line branches}\label{tow:sub:auto171}
The affine chart in \eqref{tow:eq:sheets} is one inertia orbit, of width $p^n$. The zero slope is fixed. Both orbits are arithmetic-invariant. A nonzero near-axis slope $y\in pR_n$ has valuation $k$, $1\leq k<n$. Translation by $a$ acts by $y\mapsto y/(1+ay)$. The stabilizer is determined by $ay^2=0$, so its orbit length is
\begin{equation}\label{tow:eq:line-width}
 w(y)=p^{\max(n-2k,0)}.
\end{equation}
All elements in the orbit differ by elements of $y^2R_n$; that coset has exactly the same cardinality as the orbit. Thus the full label is $y$ modulo $p^{\min(2k,n)}$, or equivalently the unit $y/p^k$ modulo $p^m$ where $m=\min(k,n-k)$. By \eqref{tow:eq:slopes} the arithmetic action is $s^{-1}$ on this unit label. Its field of definition is exactly $F(\zeta_{p^m})$. There are $\varphi(p^m)$ geometric branches at depth $k$, and they partition into $\varphi(p^m)/|G_m^{\rm cyc}|$ orbits of size $|G_m^{\rm cyc}|$. The number of geometric line branches over one parabolic value is
\begin{equation}\label{tow:eq:line-count}
 2+\sum_{k=1}^{n-1}\varphi(p^{\min(k,n-k)}).
\end{equation}
In particular, at level two there are $p$ geometric width-one branches at each value, but only the zero slope is the exact integral axis. All nonzero strata with trivial cyclotomic image at their specified precision give rational branches, and there are no other rational branches. Under full mod-$p$ cyclotomic image this leaves precisely $P_{n,i}$ and $Q_{n,i}$. The field formula agrees with the denominator formula for classical cusps on $X_0(p^n)$; here it has been deduced from the actual local action rather than a modular interpretation.

\subsection{Pair branches}\label{tow:sub:auto182}
Two near-infinity lines cannot be complementary, because their residual lines agree. A complementary pair with both lines affine is classified up to translation by its unit gap $d=x_2-x_1$, with $d$ identified with $-d$. The orbit is free: a translation fixing both points must be zero, and a translation interchanging two distinct points would have order two on the pair, which cannot occur for odd $p$.

For a mixed pair, write $\{[x:1],[1:y]\}$, with $y\in pR_n$. Translating by $-x$ gives the normalized label
\begin{equation}\label{tow:eq:mixed-label}
 z=\frac{y}{1-xy}\in pR_n,
\end{equation}
and every such label has the unique normalized representative $\{[0:1],[1:z]\}$. A translation fixing the pair must fix its affine member, so again the orbit length is $p^n$. Under $x\mapsto sx+b$, $y\mapsto y/(s+by)$ the label $z$ changes to $s^{-1}z$. The affine gap changes to $sd$ modulo sign. This proves the claimed field and orbit formulas; we record them in Table~\ref{tow:tab:branches}. The total number of branches over one parabolic value is
\[
 p^{n-1}+\frac{\varphi(p^n)}2=\frac{p^{n-1}(p+1)}2.
\]
The zero mixed label is precisely the distinguished branch $C_{n,i}$. For $n\geq2$ it is the unique rational mixed label if and only if $G_1^{\rm cyc}\ne1$; for uniqueness of the rational branch of the whole pair fibre one also needs $G_n^{\rm cyc}\not\subseteq\{1,-1\}$. At $n=1$ there are no nonzero mixed labels.

\begin{table}[htbp]
\centering\small
\begin{tabular}{llll}
\toprule
Label & Count & Field of a branch & Orbit size\\
\midrule
Affine gap $d/\pm$ & $\varphi(p^n)/2$ & $F(\zeta_{p^n}+\zeta_{p^n}^{-1})$ & $|G_n^{\rm cyc}|/|G_n^{\rm cyc}\cap\{\pm1\}|$\\
Mixed $z=0$ & $1$ & $F$ & $1$\\
Mixed, $v_p(z)=k$ & $\varphi(p^{n-k})$ & $F(\zeta_{p^{n-k}})$ & $|G_{n-k}^{\rm cyc}|$\\
\bottomrule
\end{tabular}
\caption{Pair branches over a primitive parabolic value; $1\leq k<n$. All have width $p^n$.}\label{tow:tab:branches}
\end{table}
Dividing the geometric count by the orbit size gives the number of closed points in each stratum. This is a formula over $F$, including cases of a restricted cyclotomic image.

\subsection{Degeneracy maps and arithmetic traces}\label{tow:sub:auto210}
We describe the matrices on free geometric divisor groups. The pushforward of a geometric branch under the level map is its reduced label, with coefficient one. Pullback is the sum of the branches above it with their relative ramification indices. For a closed point, the coefficient in the pushforward is the degree of the residue field extension. All these maps preserve principal divisors; the unweighted lift used below is defined on the specified parabolic divisors, not on general Jacobian classes.

On the line cover, the affine branch has one branch above it with relative ramification $p$. Above the exact axis are the branch of slope zero and the $p-1$ slopes $p^nt$ with $t\ne0$ modulo $p$, all with relative ramification one. For a nonzero lower-level label of valuation $k$, if $2k\leq n$ there is a single branch above it and the relative ramification is $p$. If $2k>n$, there are $p$ branches extending the label modulo $p^{n+1}$, of relative ramification one. Indeed, in the former case the modulus of the orbit label is unchanged and the width in \eqref{tow:eq:line-width} increases by a factor of $p$; in the latter case the modulus increases and the width stays one. The sum of the relative indices is $p$, the degree of $b$. The fields of the branches at the next level follow from their depth formula. Under full cyclotomic image a nonzero unit-label precision that grows by one has relative field degree $p$, and the branches above it form one relative orbit. Above the zero slope the branches of nonzero slope form one orbit with field $F(\zeta_p)$.

On the pair cover, both kinds of label reduce modulo $p^n$ (gap labels modulo sign). There are $p$ branches above each label; all have relative ramification $p$. For gaps, lifting a chosen signed representative gives $p$ different classes, and replacing its sign merely permutes these classes. The degree is $p^2$. For a nonzero mixed label of depth $k$ the conductor exponent grows from $n-k$ to $n+1-k$, and for a gap the real cyclotomic precision grows from $n$ to $n+1$. Under full cyclotomic image the branches of either type form a single relative Galois orbit over the lower branch field, of degree $p$.

For a matched difference $r$ of two nonzero mixed labels of the same depth over the two rational parabolic values, or a difference of two gap labels, let $F_r$ be their common field of definition and $F_{r'}$ the field of the corresponding branches $r'$ at the next level. Under full cyclotomic image both endpoints have trivial stabilizer in the relative Galois group. Consequently, as a divisor and hence as a class,
\begin{equation}\label{tow:eq:nonzero-trace}
 \Tr_{F_{r'}/F_r}(r')=\widehat r.
\end{equation}
The same rule at the zero mixed label has a different trace degree. The branches above $C_{n,i}$ have labels $z=p^nt$, $t\in\F_p$. The branch of slope zero is rational, and the branches of nonzero slope have exact field $F(\zeta_p)$ and form a single orbit under full mod-$p$ cyclotomic image. If $r_{n+1}$ matches a branch of nonzero mixed slope at each value,
\begin{equation}\label{tow:eq:zero-trace}
 \Tr_{F(\zeta_p)/F}(r_{n+1})=\widehat c_n-c_{n+1},\qquad
 \pi^* c_n=p\widehat c_n.
\end{equation}
Here and below the unweighted lift is always formed from the displayed marked divisor. The identity is independent of which two nonzero labels were chosen. Under restricted image the trace over the actual field of definition of the upper branch gives precisely the orbit sum; summing one representative trace from each relative orbit recovers the indicated reduced lift. For matched differences at distinct values one sums the endpoint traces with their indicated signs; the common stabilizers in the matched strata give the difference formulation above. Tracing over a larger field repeats each conjugate with its multiplicity. This proves Theorem~\ref{tow:thm:dist-intro}. As a check, geometric pushforward of the full-image relations \eqref{tow:eq:nonzero-trace} and \eqref{tow:eq:zero-trace} gives $pr=pr$ and $(p-1)c_n=(p-1)c_n$.

\subsection{Incidence and the weighted parabolic relation}\label{tow:sub:auto228}
Let $B_{i,[y]}$ be the near-axis branch at value $i$ with label $[y]$, including $Q_{n,i}$ at zero. Since the two flag lifts of a pair branch have the same width as that branch, the opposite incidence of a nonzero mixed branch is $P_{n,i}+B_{i,[z]}$ and that of a gap branch is $2P_{n,i}$. These equalities hold also at the exact mixed branch by \eqref{tow:eq:flag0}. Set $D_n=[P_{n,0}-P_{n,1}]$. The difference of the weighted line fibres is principal, the divisor of the parameter ratio $T/(T-1)$, after normalizing the two values to $0,1$. Therefore
\begin{equation}\label{tow:eq:Mcn}
 \begin{split}
 M_nc_n={}&(1-p^n)D_n\\
 &-\sum_{k=1}^{n-1}p^{\max(n-2k,0)}
 \left[\sum_{[y]:v_p(y)=k} B_{0,[y]}-\sum_{[y]:v_p(y)=k} B_{1,[y]}\right].
 \end{split}
\end{equation}
At level one the sum is empty. Each entire depth stratum is used, so the equation is arithmetic as well as geometric. Its compatibility with pushforward to level one can be seen from the sum of the widths of the intermediate near-axis branches: it is $p^{n-1}-1$, the number of nonzero elements of $pR_n$. The formula at level one gives $M_1c_1=(1-p)D_1$, in agreement with the fixed-level result in Corollary~\ref{l11:cor:splitcusp}{}. We have not used a scalar Gram formula at higher levels.

\section{The exact order of an individual cusp class}\label{tow:sec:order}
The incidence identity $I_nd_n=p^nc_n$ bounds the order of $y_n$ from above. For the opposite bound, put $H=H_1(S_n,\Z_p)$ and let $V$ be the image of $H_1(B_n,\Q_p)$ under incidence. The period lattice of the connected quotient is $H/(H\cap V)$. The intersection here includes every integral period in the rational image.

With the paths of \eqref{tow:eq:numerator}, the numerator $p^n\beta_n-I_n\gamma_n$ represents $p^{n-1}y_n$ after division by $p$. Its image in $H/(H\cap V)$ is primitive by \cite[Proposition 9.6]{EisWind}. Indeed, the parabolic vertices used there are precisely the exact axes and their mixed branches in \eqref{tow:eq:classes}. The proof tests a possible relation modulo $p^{m+1}$ after clearing a saturation denominator $p^m$. At this precision the line endpoint is still visible. The fixed-line obstruction applies without averaging over the third inertia group. Thus \eqref{tow:eq:criterion} gives order $p^n$.

For the arithmetic assertion, the local normalizer in Section~\ref{tow:sec:distribution} preserves the exact axis of each primitive meridian. Its complementary lines form a single parabolic orbit. Consequently the distinguished line and mixed pair branches are rational when both parabolic values are individually rational under the marking hypotheses. The maps on the corresponding Jacobians descend with the flags.

\section{Compatible classes and geometric norms}\label{tow:sec:norms}
\subsection{The tower of incidence quotients}\label{tow:sub:auto301}
For the maps $\pi:S_{n+1}\to S_n$ and $b:B_{n+1}\to B_n$, the normalized correspondences satisfy
\begin{equation}\label{tow:eq:norm-identity}
 \pi^* I_n=I_{n+1}b^*,\qquad \pi_* I_{n+1}=pI_n b_*.
\end{equation}
These identities occur in \cite[\S9.2]{EisWind} and can be checked on unramified sheets. For the first, the pullback of a lower pair incidence column selects exactly the upper pairs with a member above the lower line. For the second, fixing an upper endpoint leaves $p$ choices for the other line over its lower complementary partner. Thus both sides agree as correspondences on the dense unramified locus and hence induce the same maps on Jacobians. Vertex multiplicities agree with the usual pullback and pushforward on the normalized curves. It follows that pullback and norm descend to $P:C_n^{\rm ab}\to C_{n+1}^{\rm ab}$ and $\nu:C_{n+1}^{\rm ab}\to C_n^{\rm ab}$ with $\nu P=[p^2]$ (the degree of $\pi$). They preserve the completed period lattices after saturation: an integral map preserving the rational incidence spaces preserves their intersections with the integral lattices. This is not a claim that pullback or norm preserves every particular generating set for an unsaturated source.

The two zero mixed branches reduce to their counterparts. As geometric points their pushforward has coefficient one; in the arithmetic model their residue degree is one as well. Thus $\nu(y_{n+1})=y_n$. The isomorphism $\Z/p^n\Z\to\langle y_n\rangle$ sending $1$ to $y_n$, recalled in Section~\ref{tow:sec:order}, identifies the norm with reduction. This proves the remaining assertions of Theorem~\ref{tow:thm:main-order}. The inverse limit is a copy of $\Zp$ topologically generated by the specified compatible point. No transition between larger bounded-exponent subgroups of rational torsion is asserted by this calculation. The result concerns the cyclic subgroups and the actual geometric norm maps on varying abelian varieties.

Under the arithmetic hypotheses of Theorem~\ref{tow:thm:main-order}, put
\(\mathcal S_n=\varprojlim_k\Sel_{p^k}(C_n^{\rm ab}/F)\), with transition maps induced by multiplication by $p$ on the torsion coefficients. The finite Kummer injections are compatible with reduction on the point quotients, giving $C_n^{\rm ab}(F)\otimes\Zp\hookrightarrow\mathcal S_n$. Indeed the Mordell--Weil group is finitely generated, so its $p$-adic completion is its tensor product with $\Zp$ and contains its finite $p$-primary torsion. The finite Kummer maps commute with the $F$-defined homomorphisms $\nu$, which also preserve the local Kummer images. Taking the compatible coordinates therefore gives the injection
\[
 \Zp\simeq\varprojlim_{\nu}\langle y_n\rangle
   \lhook\joinrel\longrightarrow\varprojlim_{\nu_*}\mathcal S_n.
\]
The abelian variety varies with $n$ over the fixed number field $F$.

Combining \eqref{tow:eq:zero-trace} with pullback on the connected incidence quotients gives the additional identity
\begin{equation}\label{tow:eq:trace-transfer}
 P y_n=p\bigl(y_{n+1}+\Tr_{F(\zeta_p)/F}\bar r_{n+1}\bigr),
\end{equation}
where $\bar r_{n+1}$ is the projection of the difference of the two specified mixed branches with nonzero labels at level $n+1$. Here full mod-$p$ cyclotomic image suffices. Under restricted image the trace is replaced by the sum of the orbit traces at the actual residue fields, as in Section~\ref{tow:sec:distribution}. The field trace in this equation takes place on one upper abelian variety. It is not the geometric norm $\nu$.

\subsection{The complete reduced fibres}\label{tow:sub:auto324}
Let $E_n^{\rm par}$ be the difference of the complete reduced parabolic fibres on $S_n$, and let $e_n=[E_n^{\rm par}]$. The uniform-width torsion theorem \cite[Theorem 10.5]{T3} gives order $p^n$ for this class under its full-image primitive-parabolic hypotheses. We recall the transition calculation because it is different from that for the individual class. Above each pair branch there are $p$ branches of relative ramification $p$, so
\begin{equation}\label{tow:eq:complete-norm}
 \pi^*e_n=p e_{n+1},\qquad \pi_*e_{n+1}=p e_n.
\end{equation}
A composite norm from $n+k$ to $n$ kills the indicated cyclic subgroup when $k\geq n$. Therefore
\[
 \varprojlim_{\pi_*}\langle e_n\rangle=0,
 \qquad \varinjlim_{\pi^*}\langle e_n\rangle\simeq\Qp/\Zp.
\]
The second assertion follows by identifying $e_n$ with $p^{-n}\bmod\Zp$, and uses exact order at each stage. The norm inverse limit also vanishes for the images of these complete-fibre cyclic groups in the connected incidence quotients. This is not a statement about every cuspidal class. The general unramified residue-degree-$f$ principal or Cartan result of \cite[Theorem 10.5]{T3}, in its stated cases, has transition scalar $p^{jf-1}$ for norm, with $j=3$ for the principal cover and $j=2$ for Cartan levels, since the step degree is $p^{jf}$ and the common ramification index is $p$. Its complete-fibre limits are obtained in the same way. We use only the degree-one split-pair case for the individual classes of this article.

\subsection{Removing old level}\label{tow:sub:auto336}
Let $q'_n:C_n^{\rm ab}\to A_n$ denote the projection. The old subvariety killed in $A_{n+1}$ is the image of $P$. On it the composite $q'_n\nu P=[p^2]q'_n$ is nonzero when $A_n$ has positive dimension. Hence the ordinary norm on the incidence quotient cannot descend to a map $A_{n+1}\to A_n$ compatible with projection in that case. One may compare the new quotient up to isogeny with the connected kernel of the norm, using $[p^2]-P\nu$. The integral correction sequences are given in \cite[Proposition 9.4 and \S9.5]{EisWind}. That comparison has finite integral corrections and does not replace the connected quotient lattice by an arbitrary rational direct summand. In particular, our all-level theorem on $C_n^{\rm ab}$ does not alone give an exact-order result on $A_n$. Sections~\ref{tow:sec:square} and~\ref{tow:sec:cube} treat the first two instances of this additional quotient.

\section{The marked eleven-power towers}\label{tow:sec:ttv}
\subsection{Arithmetic markings and geometric image}\label{tow:subsec:mark}
We now use the family \eqref{tow:eq:family} over $K=\Q(\sqrt5)$. The symmetric rotation correspondence on the auxiliary cyclic cover of \cite[\S2]{T1} induces integral self-adjoint real multiplication by $\cO_K$ on the relative genus-two Jacobian. The order-five rotation $r$ and its inverse are conjugate by the covering involution, and the symmetric sum descends to the quotient; it is fixed over $K$. The eigenvalues of the real generator satisfy $X^2+X-1=0$. Its adjoint under the polarization is itself, since rotation is a polarized automorphism and its adjoint is its inverse. The integral RM basis in \cite[Proposition 1.2]{T1}, comparison with the Tate modules and the two idempotents of $\cO_K\otimes\Z_{11}$ give compatible arithmetic free rank-two constituents over $\Z_{11}$. Thus the line and pair schemes, their normalizations and the flag and level maps are the actual marked torsion constructions.

Use the two embeddings of $\alpha$ in $\Z_{11}$ corresponding to \eqref{tow:eq:marking}. In the ordered integral monodromy charts of \cite{T1,T3}, the minus meridians at $0,1$ are
\begin{equation}\label{tow:eq:meridians}
 a_0=u(1),\qquad a_1=\ell(-(2+\alpha)),\qquad
 \ell(c)=\begin{pmatrix}1&0\\c&1\end{pmatrix}.
\end{equation}
Here the third projective meridian has order five. Both lower parameters are units, so their powers and those of $u(1)$ give the two full elementary root subgroups over $\Z/11^n\Z$. Elementary row reduction over the local ring proves that these subgroups generate $\SL_2$; hence the geometric projective image is full at every $n$. This argument uses the actual integral matrices, not just an abstract isomorphism of residual projective groups. The Hensel lifts at the square and the corresponding lower entries are
\begin{equation}\label{tow:eq:hensel}
 \begin{array}{c|cc}
 &\p_1&\p_2\\\hline
 \alpha\pmod{121}&36&84\\
 -(2+\alpha)\pmod{121}&83&35 .
 \end{array}
\end{equation}
Indeed $36^2+36-1=11\cdot121$ and $84^2+84-1=59\cdot121$. The two roots are simple modulo eleven. The independent plus system has lower entry $34$ at its own marking, and it is not used here.

The fixed-level comparison in Section~\ref{l11:sec:mark}{} identifies the displayed elliptic-source Borel model for the minus family with $\p_2$, and its conjugate with $\p_1$. It uses the ordered inertia and the marked good specialization at $41$ (at parameter $T=3$, the discriminants $4$ and $2$ modulo eleven distinguish two and zero stable residual lines). The equivariant automorphism group of the transitive residual line cover is trivial, because the line stabilizer fixes only its own line. Thus the marked identification descends. The split pair model is constructed from this very line cover by deleting the diagonal over the unramified locus and taking the normalized unordered quotient as in Section~\ref{l11:sec:split}{}. We do not extend an arbitrary unmarked identification of complex dessins to higher levels.

We will also use arithmetic conjugation to transport the exact square-level computation. For clarity, let $r(z,w)=(\zeta_5 z,\zeta_5^3 w)$ on the auxiliary curve of \cite[\S2.1, equations (18)--(22)]{T1}, and let $\phi$ be its rational double quotient $(z+z^{-1},w/z^3)$ to \eqref{tow:eq:family}. The involution conjugates $r$ to $r^{-1}$. The integral operator $\theta=\phi_*r_*\phi^*$ acts under pullback by $r_*+r_*^{-1}$ on the invariant summand. Its two real eigenvalues are $\alpha$ and $-1-\alpha$. A lift of conjugation on $K$ sending $\zeta_5$ to $\zeta_5^2$ gives
\[
 \theta^\sigma=\phi_*(r^2)_*\phi^*=\theta^2-2=-1-\theta.
\]
This equality can be checked after pullback to the invariant summand, where the symmetric rotation identity holds; faithfulness of differentials in characteristic zero then gives the equality of endomorphisms. It exchanges the coefficient idempotents and all the corresponding arithmetic schemes, flag and level maps. It fixes the two rational parameter values and carries the exact axis and mixed branches to their conjugates. In particular the results below at $\p_1$ transport to $\p_2$ with their specified signs and labels.

\subsection{The parabolic fibres at every level}\label{tow:sub:auto366}
The intersection $K\cap\Q(\zeta_{11^m})$ is $\Q$ for every $m\geq1$: the quadratic field $K$ is ramified at five, whereas the cyclotomic extension is unramified there. Thus the cyclotomic image is full at all precisions. The line and pair fields of Section~\ref{tow:sec:distribution} prove that the rational branches over each parabolic value are exactly $P_{n,i},Q_{n,i}$ and $C_{n,i}$, respectively. The classification in Theorems~\ref{l11:thm:points}--\ref{l11:thm:mainsplit}{} shows that $B_1$ has no other rational points. Every rational point on a higher Borel curve maps to a rational point of $B_1$, so $B_n(K)$ consists precisely of the four points at the two parabolic fibres. At the pair level one there are also two rational points above infinity. It remains to study their inverse images.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrl}
\toprule
$n$ & $|\cU_n|$ & Line branches & Pair branches & Pair residue degrees\\
\midrule
1&12&2&6&$1,5$\\
2&132&12&66&$1,10,55$\\
3&1452&22&726&$1,10,110,605$\\
\bottomrule
\end{tabular}
\caption{The parabolic branch counts at one value for the minus eleven-power tower. The last column lists the degrees of its closed pair points.}\label{tow:tab:counts11}
\end{table}
Table~\ref{tow:tab:counts11} illustrates the formulas at the first three levels. At each higher level the extra near-axis lines have cyclotomic residue fields and are not $K$-rational. This argument by itself would not determine the rationality of branches at infinity, whose inertia is of order five rather than a primitive translation.

\subsection{The limiting Jacobian at infinity}\label{tow:subsec:infty}
Write $t=1/T$ and make the parameter change $t=s^{10}$. Substituting $X=s^{-2}X_0$, $Y=s^{-5}Y_0$ into \eqref{tow:eq:family} gives
\begin{equation}\label{tow:eq:disk}
 Y_0^2=X_0^5-5s^4X_0^3+5s^8X_0+2s^{10}-4.
\end{equation}
The chart $v=1/X_0$, $Z=v^3Y_0$ has equation
\[
 Z^2=v-5s^4v^3+5s^8v^5+(2s^{10}-4)v^6.
\]
The two charts glue to a double cover of the projective line over the characteristic-zero formal disk. It is proper and smooth: the polynomial at $s=0$ has five simple roots and the odd-degree chart is smooth at infinity, where the derivative with respect to $v$ is one. Its special Jacobian is
\[
 J_0=\Jac(Y_0^2=X_0^5-4).
\]
The $11$-power torsion is finite \'etale over this characteristic-zero parameter disk. Henselian specialization identifies it with the torsion of $J_0$, compatibly with endomorphisms and the RM projectors. The use of good reduction in this statement concerns the parameter disk; it is not yet a mixed-characteristic reduction at eleven.

Choose the constant-field section of the decomposition group by fixing compatible roots of $t$ in the tame extension. It fixes $s$ and acts on the special coordinates in \eqref{tow:eq:disk} by ordinary coefficient action. A generator of the parameter deck group $s\mapsto\xi s$ for a primitive tenth root $\xi$ acts in the changed coordinates by $(X_0,Y_0)\mapsto(\xi^2X_0,\xi^5Y_0)$ (or the inverse under the inverse pullback convention). Thus projective geometric inertia acts by a fifth-root rotation
\[
 \rho:(X_0,Y_0)\longmapsto(\zeta_5 X_0,Y_0)
\]
up to generator, since the hyperelliptic sign is scalar. In a strictly Henselian disk the geometric branches of a normalized covering correspond to inertia orbits of sheets. Changing the constant-field lift multiplies the representative by inertia and leaves its action on these orbits unchanged. This describes the residual Galois action on the actual branches at infinity, not just the inertia passport.

On the two holomorphic differentials $dX_0/Y_0$ and $X_0dX_0/Y_0$ the rotation eigenvalues are $\zeta_5,\zeta_5^2$. Their conjugates have exponents $-1,-2$. On $H_1$ all four characters occur exactly once and the minimal polynomial of $\rho$ is $\Phi_5$. At eleven the four roots are in $\Z_{11}$ and unit-separated, so the four rank-one character idempotents are integral. The specialized real multiplication projectors commute with $\rho$ and are self-adjoint under the polarization. Their rank-two summands are orthogonal and symplectically nondegenerate. Rotation preserves the pairing, and a pair of characters can have a nonzero pairing only when they are opposite. Hence the two constituents consist of the pairs $\{1,4\}$ and $\{2,3\}$. This rules out a different pairing of the four Frobenius eigenvalues. More explicitly, choosing the primitive character value $w=3\pmod{121}$, the squared traces on these pairs modulo eleven are $5$ and $9$. The trace of the product of the ordered meridians \eqref{tow:eq:meridians} is $-\alpha$, whose squared reductions at $\p_1,\p_2$ are respectively $9,5$. This identifies the constituents in this labelling. Inverting the meridian inverts the character exponents, without altering the pairs.

\subsection{Full diagonal ratio over the rotation field}\label{tow:sub:auto407}
\begin{proposition}\label{tow:prop:ratio}
Put $L=\Q(\zeta_5)$. On either of the two marked constituents of the limiting Jacobian, the projective diagonal-character ratio of $G_L$ has image $\Z_{11}^{\times}$. Over $K$ the two exact rotation axes are exchanged by the nontrivial element of $\Gal(L/K)$; the unordered pair of axes is therefore rational.
\end{proposition}
\begin{proof}
Over $L$ all rotation endomorphisms are defined, so Galois acts by rank-one characters on the four integral eigenspaces. Take a place of $L$ above eleven. Since eleven splits completely in $L$, the completion is $\Q_{11}$. The constant limiting curve has good reduction there: $X_0^5-4$ is separable modulo eleven and its odd-degree chart is smooth. Rotation extends to its polarized Jacobian over the valuation ring. The integral idempotents decompose the $11$-divisible group into height-one groups, as is seen from their generic Tate ranks. Cartier duality identifies opposite factors using the principal polarization, so the dimensions of opposite factors sum to one. The dimension-zero factor is \'etale, including its finite layers over the valuation ring. Its Tate character is unramified. Its dual line has local inertia character $\chi_{11}$ by the cyclotomic polarization pairing. Consequently the ratio on each opposite pair restricts to $\chi_{11}$ or its inverse on local inertia. The cyclotomic extensions of $\Q_{11}$ are totally ramified with full local degree, which gives the full image $\Z_{11}^{\times}$. Finally the nontrivial automorphism of $L/K$ conjugates $\rho$ to $\rho^{-1}$ and hence exchanges opposite eigenspaces. The unordered exact eigenpair is stable under the whole arithmetic action. This proves the proposition.
\end{proof}

We give an independent check of the diagonal image using only a finite Frobenius calculation at a prime away from eleven. Besides verifying the arithmetic input, the calculation fixes the constituent labels in the integral precision used below. Let $q=41$, $g=6$ a generator of $\F_q^\times$, and choose a degree-one place of $L$ where $\zeta_5$ reduces to $g^{(q-1)/5}$. A point fixed by $\rho^a\mathrm{Fr}_q$, with arithmetic $q$-Frobenius on geometric points, has $X_0=b u$ with $u\in\F_q$, where $b^5=g^{-a}$. Indeed $b^{q-1}=g^{-a(q-1)/5}$, and the ordinate is fixed. The count is the ordinary smooth projective count for $Y^2=g^{-a}u^5-4$. The unique point at infinity contributes one and the fixed points are simple because the derivative of Frobenius is zero. By the curve trace formula the trace on degree one is
\begin{equation}\label{tow:eq:twist-trace}
 t_a=-\sum_{u\in\F_q}\left(\frac{g^{-a}u^5-4}{q}\right),\qquad 0\leq a\leq4.
\end{equation}
Over the rotation eigenspaces the Frobenius eigenvalues $\lambda_j$ satisfy $t_a=\sum_{j=1}^4 w^{aj}\lambda_j$ modulo $121$, with $w=3$ at this precision. Equivalently,
\[
 \lambda_j=5^{-1}\sum_{a=0}^4 t_aw^{-aj}\pmod{121}.
\]
The inverse and dual conventions can invert the ratios or exchange the labels, but do not change their orders. The data are shown in Table~\ref{tow:tab:frob}; at $31$ we use $g=3$. A direct check of $w^5=1$ modulo $121$ and its reduction shows that it is primitive.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rllrr@{}}
\toprule
$q$ & $t_0,\ldots,t_4$ & $\lambda_1,\ldots,\lambda_4\bmod121$ & Ratios & Orders\\
\midrule
41&$-11,9,19,-16,-1$&$120,63,89,80$&$62,85$&$110,110$\\
31&$1,11,-4,-19,11$&$105,108,100,51$&$59,64$&$55,55$\\
\bottomrule
\end{tabular}
\caption{Twisted traces and opposite-character ratios of the limiting Jacobian.}\label{tow:tab:frob}
\end{table}
Each opposite-character product equals $q$ modulo $121$. At $41$ the ratios reduce to generators $7,8$ modulo eleven. Their tenth powers are $67,111$ modulo $121$, so the valuation of the tenth power minus one is one. By the binomial theorem, for a corresponding $11$-adic ratio $r$,
\[
 v_{11}(r^{10\cdot 11^k}-1)=1+k\qquad(k\geq0).
\]
Thus the actual element at $41$ generates the units at every finite precision. The calculation at $31$ has tenth powers $67,89$ and detects the principal-unit direction, but its residual order is only five. It cannot alone prove the full diagonal image. The independent quadratic-extension counts at the two primes are $1783$ and $883$; their formula and a second character-sum verification are in Appendix~\ref{tow:app:finite}. These finite computations check the same arithmetic image as Proposition~\ref{tow:prop:ratio}; they are not a substitute for descent on the characteristic-zero parameter disk.

\subsection{Rational lifts of the two infinity branches}\label{tow:sub:auto443}
At level one, Proposition~\ref{l11:prop:splitboundary}{} identifies the two rational infinity branches: the unordered exact eigenpair, of width one, and the orbit of an antipodal pair $\{x,-x\}$ of unit slopes, of width five. Write $J=\langle\rho\rangle$ for the projective inertia group on the sheets. A geometric pair defines a rational normalized branch precisely when each arithmetic representative preserves its $J$-orbit.

First consider a lift of the residual eigenpair. The exact eigenpair is stable at every level by Proposition~\ref{tow:prop:ratio}. A rational lift must in particular have an orbit stable under a diagonal element $r$ whose ratio reduces to a generator of $\F_{11}^{\times}$. Thus, after composing by some element of $J$, the pair is fixed. The adjusted ratio still differs from one by a unit: an element of order ten modulo eleven cannot be cancelled by a fifth root. The two residual axes are distinct and cannot be exchanged by this diagonal map. A free line reducing to one axis and fixed by the map must be that exact axis, because the slope displacement is annihilated by the unit difference of eigenvalues. Thus the only rational lift is the exact eigenpair, of width one. This argument also excludes possible width-five branches above the residual width-one branch.

Now consider the residual width-five orbit, with trivial inertia stabilizer. At precision $121$, the tenth power of the Frobenius ratio at $41$ is a nontrivial principal unit, congruent to one modulo eleven. If it preserves the lifted orbit, the compensating inertia element must reduce to an element stabilizing the lower pair. This element is the identity: the lower orbit has trivial stabilizer and reduction is injective on the order-five inertia. Hence the principal unit would have to fix the lifted pair itself. It cannot exchange the two distinct residual lines. Each lifted line has unit slope, so it cannot be fixed by a nonidentity principal multiplier modulo $121$. This contradiction proves that no rational branch lifts the width-five point to level two. Every higher rational lift would project to one at level two. The two markings are separately covered by the two diagonal ratios and the two exact eigenspace pairs.

Together with the parabolic analysis this proves Theorem~\ref{tow:thm:points-intro}. The proof uses the full fixed-level rational-point classification, not merely the list of known rational points; it needs no rank statement about higher Jacobians. For a smooth parameter a stable line or unordered complementary pair at a higher level would reduce to a corresponding level-one point, which does not exist by Theorems~\ref{l11:thm:points}--\ref{l11:thm:mainsplit}{}.

\subsection{Primitive nontorsion classes in the full Jacobians}\label{tow:subsec:primitive}
At either marking define
\[
 D_n=[P_{n,0}-P_{n,1}],\qquad H_n^{\rm cusp}=[Q_{n,0}-P_{n,0}],
 \qquad c_n=[C_{n,0}-C_{n,1}].
\]
The superscript on $H_n^{\rm cusp}$ distinguishes this divisor from the homology lattice $H_n$. All three sequences are rational and compatible under the geometric pushforward. Indeed each of their distinguished branches reduces to the corresponding branch, with residue degree one.

The level-one arithmetic of Theorems~\ref{l11:thm:arith}--\ref{l11:thm:index}{} gives a torsion-free group $J(B_1)(K)$ of rank two in which $\Z D_1+\Z H_1^{\rm cusp}$ has index $8m$, with $m$ odd and $11\nmid m$. Also $M_1c_1=-10D_1$ by Corollary~\ref{l11:cor:splitcusp}{} (and by \eqref{tow:eq:Mcn}). Thus the two Borel classes are independent over $\Z$, are independent modulo eleven in the rational Mordell--Weil group, and $c_1$ is nontorsion and not eleven-divisible in $J(S_1)(K)$. Applying pushforward to level one proves these same statements at every level. More precisely, if an integral linear combination of $D_n,H_n^{\rm cusp}$ belongs to $11^e J(B_n)(K)$, both coefficients are divisible by $11^e$. No analogous full-rank assertion about the higher-level groups is needed.

\begin{proposition}\label{tow:prop:splitting}
The compatible Borel and pair classes give split embeddings, respectively,
\[
 \Z_{11}^2\hookrightarrow\varprojlim_{b_*}(J(B_n)(K)\otimes\Z_{11}),
 \qquad
 \Z_{11}\hookrightarrow\varprojlim_{\pi_*}(J(S_n)(K)\otimes\Z_{11}).
\]
\end{proposition}
\begin{proof}
Finite generation allows the indicated completed rational Mordell--Weil groups, including finite eleven-primary torsion. Evaluation at level one and taking the integral coordinates in the basis $D_1,H_1^{\rm cusp}$ of its completion gives the left inverse on the Borel inverse limit. On the pair inverse limit evaluate at level one, apply $M_1$, and take the $D_1$ coordinate multiplied by $(-10)^{-1}\in\Z_{11}$. This retracts the embedding $1\mapsto(c_n)_n$. The maps are continuous and send every torsion element of their domains to zero. Their compositions with the specified compatible systems are identity maps, proving the splittings.
\end{proof}

The same mixed difference is nontorsion in the full Jacobian, but has image of exact order $11^n$ in $C_n^{\rm ab}(K)$ by Theorem~\ref{tow:thm:main-order}. These two conclusions are consistent because incidence removes a nontrivial connected subvariety. Together with \eqref{tow:eq:complete-norm}, they display three distinct behaviours under geometric pushforward: the complete-fibre cyclic groups have zero inverse limit, the full-Jacobian individual classes give split completed free directions, and the individual torsion images give the exact cyclic system of Theorem~\ref{tow:thm:main-order}.

\section{The quotient at prime square}\label{tow:sec:square}
\subsection{The arithmetic reduced-lift module}\label{tow:subsec:reduced}
We return temporarily to the general prime-field tower setting at $p^2$. For a degree-zero geometric divisor supported on the two lower parabolic fibres of $S_1$, its reduced lift is the divisor obtained by replacing each point by the unweighted sum of its upper branches. The image of the reduced lift in $A_2$ is killed by $p$, since $p\widehat d=\pi^*d$ on divisors. Let $U$ be the subgroup generated by these images. We use the geometric reduced-lift presentation of \cite[Proposition 15.8]{T3}, including the two alternatives for the relation space. The arithmetic module also appears in \cite[Theorem 4.3]{EisWind}; the following proposition gives its descent and explicit rational generators, including restricted cyclotomic image. It is a consequence of that geometric presentation, not a new compact saturation theorem.

Put $H=\im(\bar\chi_p\bmod\{\pm1\})$, $h=|H|$, $a=(p-1)/(2h)$ and $k=\F_p$. Let $r=2$ if the third projective inertia has nonidentity unipotent residue and its fixed residual line has no invariant free-line lift at level two; put $r=1$ otherwise. This is the extra pure face-relation alternative of \cite[Proposition 15.8]{T3}. Divisibility of the third inertia order by $p$ alone does not decide it.
\begin{proposition}\label{tow:prop:module}
Under the arithmetic marking hypotheses of Theorem~\ref{tow:thm:dist-intro} and the geometric hypotheses of \cite[Theorem 15.1 and Proposition 15.8]{T3}, the reduced-lift module satisfies
\[
 U\simeq k^{1+2a-r}\oplus\aug(k[H])^{2a},
 \qquad \dim_k U(F)=1+2a-r.
\]
Here $\aug(k[H])$ denotes the kernel of the coefficient-sum map. The geometric dimensions are $p-1$ when $r=1$, and $p-2$ when $r=2$. For $r=1$, the module is $k[H]^{2a}$.
\end{proposition}
\begin{proof}
At each lower parabolic fibre the rational mixed branch $C_i=C_{1,i}$ and the affine-gap branches $R_{i,d}$ with $d\in k^\times/\{\pm1\}$ form the complete list. By Section~\ref{tow:sec:distribution} the latter decompose into $a$ regular $H$-orbits. Thus the permutation module on the two fibres is $W=k^2\oplus k[H]^{2a}$. The integral degree map splits by choosing $C_0$; consequently reduction of the degree-zero lattice is exactly $V=\ker(W\to k)$, including reductions whose total degree before reduction is a multiple of $p$. One must retain within-fibre differences as well as differences across the two values.

Put $\sigma_i=C_i+2\sum_d R_{i,d}$ in $W$. Its degree before reduction is $p$, so it is in $V$. The geometric presentation of \cite[Proposition 15.8]{T3} identifies $U=V/R$, where
\[
 R=\begin{cases} k(\sigma_0-\sigma_1),&r=1,\\
 k\sigma_0+k\sigma_1,&r=2.
 \end{cases}
\]
The diagonal moving-line vertices give the difference relation, and the extra pure face relation removes the sum-zero constraint when $r=2$. The single-fibre vectors have disjoint supports. Reduced lifting and the quotient descend, so the presentation is equivariant under the actual branch action. The order of $H$ is prime to $p$. Averaging splits each regular module as $k\oplus\aug(k[H])$; imposing degree removes one trivial summand and quotienting by the relation space removes $r$ further trivial lines. This proves the module and its invariant dimension.
\end{proof}
For explicit invariants, let $O_j$ run through the $a$ gap orbits, and set
\[
 E_{ij}=\sum_{d\in O_j}R_{i,d}-hC_i,\qquad i=0,1.
\]
Together with $C_1-C_0$ these form a basis of $V^H$: compare gap coefficients first, and the two remaining mixed coefficients subject to degree zero. In characteristic $p$ one has $\sigma_i=2\sum_j E_{ij}$ since $1+2ah=p$. One imposes the difference of these sums for $r=1$, or both sums separately for $r=2$. Their reduced lifts give actual rational classes in the abelian quotient. This presentation does not describe the whole $p$-torsion of $A_2$.

In the minus eleven-power towers, $h=5$, $a=1$ and $r=1$, as the third inertia has order five. Hence $U$ has dimension ten, and $U(K)$ has dimension two. Write $S_i^{\rm aff}=\sum_d R_{i,d}$, and use the notation
\begin{equation}\label{tow:eq:deltaeta}
 \delta=\widehat{C_0+S_0^{\rm aff}-C_1-S_1^{\rm aff}},\qquad
 \eta=\widehat{S_0^{\rm aff}-5C_0}
 \quad\text{in }A_2.
\end{equation}
These are the rational reduced-lift generators of the arithmetic Eisenstein calculation \cite[\S10.2, (10.4)]{EisWind}. The first is the image of the complete reduced upper parabolic fibre difference. In the presentation, $E_{01}$ gives the second, and the first has nonzero difference of fibre degrees modulo eleven. They form a basis of $U(K)$. Write $q_2:J(S_2)\to A_2$ for the quotient map. The relation $\sigma_0-\sigma_1=0$ gives
\begin{equation}\label{tow:eq:hat-c}
 q_2(\widehat c_1)=2\delta,
 \qquad x_2+\Tr_{K(\zeta_{11})/K} q_2(r_2)=2\delta.
\end{equation}
The second equality uses \eqref{tow:eq:zero-trace}. The reduced-lift module does not determine $x_2$ individually; in fact its order will be greater than the exponent of that module.

\subsection{The two markings at the square}\label{tow:subsec:121}
At $\p_1$ the generators $a_0=u(1)$ and $a_1=\ell(83)$ of \eqref{tow:eq:hensel} identify $x_2$ with the marked mixed class of \cite[\S10.6]{EisWind}. We give the path conventions to specify this identification.

For $m=11,121$ the line labels $0\leq j<m$ mean $[j:1]$ and the labels $m+j$ mean $[1:11j]$, $0\leq j<m/11$. Complementary unordered pairs have distinct residual lines; sort their two labels and enumerate the pairs in lexicographic order with indexing starting at zero. In the upper line chart the exact axes of the two meridians are $121$ and $0$. In the upper pair chart the pair $\{0,121\}$ has index $110$ and reduces to $\{0,11\}$ of index $10$ at level one. Its endpoints are precisely the two mixed cusps. On the oriented graph take the paths
\begin{equation}\label{tow:eq:paths121}
 \beta=e_{\{0,121\}},\qquad \gamma=e_{121}+e_0-e_1.
\end{equation}
The line edges $0,1$ share the head vertex by translation, and $121,1$ share the tail vertex by lower unipotent translation in the reciprocal chart. Therefore $\partial\gamma=Q_{2,0}-Q_{2,1}$, and $\partial\beta=C_{2,0}-C_{2,1}$. The numerator
\begin{equation}\label{tow:eq:v121}
 v_{\{l,m\}}=121\,\mathbf1_{\{l,m\}=\{0,121\}}-\gamma_l-\gamma_m
\end{equation}
is the relative period numerator of \eqref{tow:eq:numerator}. It has $358$ nonzero integral entries and zero boundary, by direct substitution. The construction in Section~\ref{tow:sec:geometry} proves that $v/121$ projected to the quotient period lattice represents $x_2$.

For clarity, the compact homology dimensions used in the computation are in Table~\ref{tow:tab:compact}. The graph vertices are orbits of the two primitive meridians and the faces are orbits of $a_1a_0$. A primal tree gives integral cycle representatives; a disjoint dual tree eliminates face boundaries by integral face potentials. The remaining edges give integral compact coordinates. The old transfer copies each lower pair coefficient along reduction; the upper incidence transfer uses \eqref{tow:eq:Iedge}. The overlap theorem \cite[Theorem 15.1]{T3} identifies the rational source kernel as the lower line diagonal, of rank six, so the image rank is $42+82-6=118$. Parts (2) and (4) of that theorem identify the image with the saturated $11$-adic period lattice of the removed subvariety. Its hypotheses apply by the full marked image and primitive meridians of Section~\ref{tow:subsec:mark}. Thus $A_2$ has dimension $3070$ and completed period lattice of rank $6258-118=6140$. The $118$ unit pivots in the integral calculation agree with the theorem; the geometric use of the quotient is based on the saturation theorem, not on a numerical rank assumption.
\begin{table}[htbp]
\centering
\begin{tabular}{lrrrr}
\toprule
Curve & Edges & Vertices & Faces & Compact rank\\
\midrule
$S_1$ & 66 & 12 & 14 & 42\\
$S_2$ & 7986 & 132 & 1598 & 6258\\
$B_1$ & 12 & 4 & 4 & 6\\
$B_2$ & 132 & 24 & 28 & 82\\
\bottomrule
\end{tabular}
\caption{The compact cellular ranks at the marked square.}\label{tow:tab:compact}
\end{table}

In the notation of \cite[\S10.6, immediately before Theorem 10.6]{EisWind}, $x_{\rm mix}$ is represented by the image of $v/121$ with $v$ as in \eqref{tow:eq:v121}. The classes $\delta,\eta$ are the complete and affine-gap lifts specified above. The independence calculation there gives $\operatorname{ord}(x_2)=121$ and independence of $11x_2,\delta,\eta$ over $\F_{11}$ in $A_2[11]$. Thus
\[
 \langle x_2,\delta,\eta\rangle\simeq\Z/121\Z\oplus(\Z/11\Z)^2.
\]
All generators are rational over $K$, since the branch differences and the reduced-lift orbit sums descend. By the arithmetic conjugation of Section~\ref{tow:subsec:mark}, the same statements hold at $\p_2$. This proves Theorem~\ref{tow:thm:new-intro}(1). The order of the subgroup is $11^4=14641$.

\subsection{Consequences and the Eisenstein comparison}\label{tow:subsec:eis}
Equation \eqref{tow:eq:hat-c} gives the trace class $2\delta-x_2$, which also has order $121$, since its elevenfold multiple is $-11x_2\ne0$. Inside the displayed subgroup the image of multiplication by eleven is $\langle11x_2\rangle$, disjoint from $\langle\delta,\eta\rangle$. In particular the point $x_2$ divides $11x_2$ over $K$, but neither reduced-lift generator is divisible by eleven within this subgroup. The ambient division problem in $A_2(K)$ is different. For $\eta$ this problem is considered in \cite{CT}.

Division inside the common kernel of a correspondence ideal imposes a further condition on the division point. We refer to \cite[\S\S10--11]{EisWind} for that question. Neither the trace identity nor the passage to the other marking uses the elementary divisors of those kernels.

\section{Exact order at level \texorpdfstring{$p^3$}{p cubed}}\label{tow:sec:cube}
Assume that the third projective meridian $a_1a_0$ has order prime to $p$ at level three. Write $E_i^{\rm par}$ for the complete reduced fibre difference on $S_i$ and $\Delta_3$ for the image of $E_3^{\rm par}$ in $A_3$. We recall the integral input for the trace computation. The two groups to distinguish are the kernel in the source of the isogeny and the torsion subgroup in the quotient $A_3$.

\subsection{The extra periods at the cube}\label{tow:subsec:cube-inputs}
Retain $F_3,S_3^{\rm lat},N_3,L_3$ as in \eqref{tow:eq:sat} and put $D_3^{\rm lat}=N_3/S_3^{\rm lat}$. The saturation theorem at level $p^3$ \cite[Theorem 6.1 and \S6.3]{EisWind} identifies
\begin{equation}\label{tow:eq:defect}
 D_3^{\rm lat}\simeq(\Z/p\Z)^{2p-3}.
\end{equation}
We need both the abstract group and its integral generators. Over $k=\F_p$, put
\begin{equation}\label{tow:eq:ABC}
 A=k[\cU_2],\quad B=k[\cX_2]\oplus k[\cU_3],\quad C=k[\cX_3],
 \qquad D=(-I_2,b^!),\quad F=(\pi^!,I_3).
\end{equation}
The symbols $A,B,C$ in this local calculation denote edge modules; $F$ here is a map of modules, not the number field. Use the same symbols for the integral lifts when the coefficient ring is specified. For upper pair $\{a,b'\}$ with lower pair $\{i,j\}$, the value of $F(f,g)$ is $f_{\{i,j\}}+g_a+g_{b'}$. On unramified edges $FD=0$ by the overlap identity \eqref{tow:eq:norm-identity}; it induces the corresponding identities on the vertices, with the ramification multiplicities.

At each parabolic choose the chart of the exact axis. The $p-1$ lower-level line vertices with nonzero slope have slopes $pa$ modulo $p^2$ for $a\in k^\times$. Let $\cH$ consist of these two sets of vertices, at the two parabolic values. In the proof of \eqref{tow:eq:defect} an integral degree-zero divisor $d$ on $\cH$ gives a divided source boundary $D_0d/p$, where $D_0$ is the integral vertex map induced by $D$. This division is integral on each coefficient. In fact $I_2$ contributes with multiplicity $p^2$ to each mixed cusp meeting the corresponding fixed line, and $b^*$ has a single upper branch of multiplicity $p$ over a lower-level vertex with nonzero slope. Choose a source path $\beta_d$ with
\begin{equation}\label{tow:eq:divided-path}
 \partial\beta_d=D_0d/p.
\end{equation}
Both source components have degree zero. The entire saturation $N_3$ is generated by the image on compact integral homology and the classes $-F\beta_d$ as $d$ ranges over integral lifts of the degree-zero space $\ker(k[\cH]\to k)$. For an integral lower line chain $u$ with boundary $d$, $Du-p\beta_d$ is closed and $F(Du-p\beta_d)=-pF\beta_d$; this verifies why the divided path defines an upper compact period and a class in the saturation. The isomorphism in \eqref{tow:eq:defect} asserts that these supply the entire defect, not only a lower bound. The saturation theorem is used only at level $p^3$.

\subsection{Boundary coefficients at the fixed vertices}\label{tow:subsec:profile}
The following criterion of \cite[Lemma 7.2]{EisWind} tests a possible relation after including the extra periods. At the parabolic value indexed by $0$, put $a_0=u(\lambda)$, with $\lambda$ a unit, and the exact lower axis at $[1:0]$. The $p$ upper lines
\[
 l_u=[1:p^2u]\qquad(u\in k)
\]
all reduce to the exact lower line and are individually fixed by $a_0$. Each is a separate head vertex. We will compare all of them, rather than only two vertex coordinates.
\begin{lemma}\label{tow:lem:profile}
If a source edge chain $(f,g)\in B$ over $k$ has $F(f,g)=(1-a_0)c$ for some $c\in C^t$, $t=a_1a_0$, then its line boundary satisfies
\begin{equation}\label{tow:eq:profile}
 (\partial g)(l_u)=(\partial g)(l_0)+\kappa\bar\lambda u
 \qquad (u\in k)
\end{equation}
for some $\kappa\in k$. The line boundary of each divided path $\beta_d$ in \eqref{tow:eq:divided-path} has zero coefficients at all the vertices $l_u$.
\end{lemma}
Thus an individual cusp, supported at just one of the $p$ fixed vertices, can be distinguished from an affine-linear boundary profile. The assertion about the divided paths is essential for this test in the connected quotient.

\subsection{Order of the individual class and independence}\label{tow:subsec:cube-order}
The complete reduced fibre difference in the actual saturated quotient $A_3$ has order $p$ by \cite[Theorem 7.1]{EisWind}. More precisely, choose pair paths $\xi_i$ to $E_i^{\rm par}$ for $i=2,3$. Since $\pi^*E_2^{\rm par}=pE_3^{\rm par}$ on divisors,
\begin{equation}\label{tow:eq:zcube}
 z_3=p\xi_3-\pi^!\xi_2
\end{equation}
is closed and represents $\Delta_3$ as $z_3/p$ in the quotient period torus. The survival theorem proves $z_3\notin N_3+pH_3$. Its proof in \cite[Theorem 7.1]{EisWind} uses two vertex contrasts after imposing the divided generators in \eqref{tow:eq:divided-path}. This is the complete-fibre input; it does not determine the individual class.

Take $v_3=p^3\beta_3-I_3\gamma_3$ as in \eqref{tow:eq:numerator}. The relative period calculation represents $x_3$ by $v_3/p^3$ in the same lattice. Thus the classes $p^2x_3$ and $\Delta_3$ correspond to the images of $v_3,z_3$ in $L_3/pL_3$.
\begin{theorem}\label{tow:thm:cube}
By \cite[Proposition 7.3]{EisWind}, under the hypotheses of this section the images of $v_3,z_3$ in $L_3/pL_3$ are independent. Consequently $x_3$ has exact order $p^3$, and $\langle x_3,\Delta_3\rangle\simeq\Z/p^3\Z\oplus\Z/p\Z$.
\end{theorem}
The two numerators use the same combined transfer and incidence map as in \cite[\S7.3]{EisWind}. The complete class survives by \cite[Theorem 7.1]{EisWind}, and Lemma~\ref{tow:lem:profile} separates the individual direction from it. Appendix~\ref{tow:app:cube-check} illustrates the distinction at $p=5$.

\subsection{Arithmetic consequences of the cube theorem}\label{tow:subsec:cube-arith}
When the parabolic values are individually rational and the marking descends to $F$, the distinguished branches defining $c_3$, the complete-fibre difference and the quotient are defined over $F$. Thus $x_3$ and $\Delta_3$ generate the subgroup of $A_3(F)$ described in Theorem~\ref{tow:thm:cube}. With full mod-$p$ cyclotomic image, let $t_3$ denote the image in $A_3$ of $\Tr_{F(\zeta_p)/F}(r_3)$ for $r_3$ as in Theorem~\ref{tow:thm:new-intro}(2). Since $\pi^*c_2=p(\widehat c_2)$ and the old image is zero in $A_3$, \eqref{tow:eq:zero-trace} gives
\[
 pt_3=-p x_3.
\]
The right-hand side has order $p^2$, and multiplying by $p^2$ also gives $p^3t_3=0$. Thus $t_3$ has exact order $p^3$. This is not an assertion that $t_3$ supplies a further independent torsion generator.

At either marked minus prime above eleven the third order is five, and the cyclotomic image is full. Consequently the connected quotient of the level-$1331$ Jacobian by the old and upper incidence images contains the rational group
\begin{equation}\label{tow:eq:cube11}
 \Z/1331\Z\oplus\Z/11\Z.
\end{equation}
At either marking, $x_3$ and the trace class $t_3$ both have order $1331$ in $A_3$. This completes the proof of Theorem~\ref{tow:thm:new-intro}. For comparison, \eqref{tow:eq:defect} specializes to $D_3^{\rm lat}\simeq(\Z/11\Z)^{19}$; it is a defect in the removed subvariety, not a subgroup of $A_3[11]$.

The augmentation kernels at the cube are defined using the integral normalized orbital stabilizer of the rational sum of the old and incidence sheet spaces. Write $F_{3,\rm d}$ for the common kernel on geometric points of the compact augmented operators $\rho(T)-\epsilon(T)1$ from its determinant-invariant suborder, and $F_{3,\rm g}$ for the corresponding kernel for the full geometric order. Here $\rho(T)$ is the induced action on $A_3$ and $\epsilon(T)$ is the boundary valency. When the third inertia group at level $p^3$ has order prime to $p$, \cite[Theorem 8.6]{EisWind} gives, with $H_{\rm cusp}=\langle x_3,\Delta_3\rangle$,
\[
 F_{3,\rm d}\cap H_{\rm cusp}
    =H_{\rm cusp}[p]=\langle p^2x_3,\Delta_3\rangle,
 \qquad F_{3,\rm g}\cap H_{\rm cusp}=\langle\Delta_3\rangle.
\]
Thus $x_3$ and $px_3$ lie outside both kernels, $p^2x_3$ belongs to $F_{3,\rm d}$ alone, and $\Delta_3$ belongs to both. For both marked minus towers the geometric projective image is full, the determinant on each polarized rank-two constituent is cyclotomic, and its square class is surjective over $K$. Hence the determinant-invariant order is the descended order in these two cases, and the displayed generators in the intersections are $K$-rational \cite[\S8.4]{EisWind}.

The factorization in \cite[Lemmas 8.2--8.3]{EisWind} also shows that, at each compatible prime-field step $n\geq2$ with full geometric image and two primitive parabolics, every determinant-invariant augmented stabilizing correspondence kills $p^{n-1}x_n$ in $A_n$. Its content concerns the action of correspondences. To deduce the order of $x_n$ one must separately prove that this multiple survives.

For completeness we recall the arithmetic identification of the source defect from \cite[Theorem 9.1]{EisWind}, which is another way the branch-field theorem enters the integral tower theory. Consider the isogeny from the product of the two source Jacobians modulo the connected diagonal to the removed subvariety; let $D_3^{\rm ab}$ be its $p$-primary kernel. By the divided path construction it has the arithmetic module
\begin{equation}\label{tow:eq:arith-defect}
 D_3^{\rm ab}(\bar F)\simeq\ker(k[\cH]\xrightarrow{\deg}k).
\end{equation}
To see the descent explicitly, lift a residue divisor of degree zero to an integral degree-zero divisor $d$ on the vertices in $\cH$, by adjusting a coefficient by a multiple of $p$. Form $D^{\rm div}d/p$ on the source product, with $D^{\rm div}=(-I_2,b^*)$. The multiplicities recalled above make the division integral. Its class in the source quotient is independent of the lift because adding $pe$ changes it by the diagonal image of $e$. It is killed by the combined isogeny, by the incidence overlap identity. Integration along an integral path to this divided boundary identifies it with the defect element of \eqref{tow:eq:defect}, via the usual kernel description for an isogeny of complex tori. This proves geometric bijectivity, and the coefficientwise divisor construction is Galois-equivariant. No action on Betti paths or implicit Tate twist is used. By the slope formula of Section~\ref{tow:sec:distribution}, the action on each nonzero slope parameter on $\cH$ is inverse mod-$p$ cyclotomic scaling. If $h_0=|\im\bar\chi_p|$, the invariant dimension in \eqref{tow:eq:arith-defect} is $2(p-1)/h_0-1$. If the mod-$p$ image is full, each set of $p-1$ nonzero slope labels in $\cH$ is a regular orbit. The two regular modules split over $k=\F_p$ into one copy of each cyclotomic character per orbit. The degree map removes one trivial summand, so
\[
 D_3^{\rm ab}(\bar F)\simeq
    \F_p\oplus\bigoplus_{j=1}^{p-2}\F_p(\bar\chi_p^j)^{\oplus2}
\]
as $\F_p[G_F]$-modules. Inverse scaling permutes the nontrivial characters by inversion. The dimension is $1+2(p-2)=2p-3$. At both marked minus primes above eleven there is one trivial character and two copies of each of the nine nontrivial characters. The difference of the two orbit sums on $\cH$ generates the rational kernel of order eleven. At a good place $v\nmid p$ where the identified kernel and the two marked parabolics have good reduction, with the parabolics individually defined, Lang's theorem identifies the $p$-primary cokernel on finite-field points of that isogeny with the Frobenius coinvariants of \eqref{tow:eq:arith-defect}. Its dimension is $2(p-1)/\operatorname{ord}_{\F_p^\times}(|k_v|)-1$, where $k_v$ is the residue field. This describes lifting through the isogeny defined above. It gives no bound on the Mordell--Weil rank or the torsion of the new quotient. The order statement of Theorem~\ref{tow:thm:cube} uses the geometric generators of the saturation and does not require this additional arithmetic identification.

\section{Arithmetic norms and special fibres}\label{tow:sec:arithmetic}
The cyclic norm system of Theorem~\ref{tow:thm:main-order} is on a tower of different abelian varieties, all over the same field in the arithmetic applications. One might ask whether the cyclotomic branch fields of Section~\ref{tow:sec:distribution} and a fixed algebraic correspondence give an arithmetic norm system on one abelian variety instead. We give a precise obstruction to the simplest such construction. We then distinguish the smooth CM half fibre of the minus family from its limiting CM Jacobian at infinity.

\subsection{A bounded-field obstruction}\label{tow:sub:auto707}
\begin{proposition}\label{tow:prop:bounded}
Let $A$ be an abelian variety over a number field $F$, and $F_\infty/F$ a $\Zp$-extension with successive layers $F_n$ of relative degree $p$. Suppose $a_n\in A(F_n)$ all belong to a single finitely generated group $M\subset A(E)$, for a fixed finite extension $E/F$, and satisfy $\Tr_{F_{n+1}/F_n}a_{n+1}=a_n$. Then every $a_n$ is prime-to-$p$ torsion. On the eventual tail such a compatible sequence is a backwards multiplication-by-$p$ chain in the common prime-to-$p$ torsion group. In the $p$-adic completions, the corresponding fixed-group inverse limit is zero.
\end{proposition}
\begin{proof}
The intersections $E\cap F_n$ stabilize at a field $E_0$, since they form an increasing chain of bounded degree. A geometric point rational over both fields is rational over their intersection, by its coordinate field or ordinary Galois descent. For all sufficiently large $n$, therefore, $a_{n+1}\in A(E_0)\subset A(F_n)$. The $p$ summands in its trace agree, so $a_n=pa_{n+1}$. Every tail point lies in $\bigcap_{r\geq1}p^rM$, which is the finite prime-to-$p$ torsion subgroup of $M$ by the structure theorem for finitely generated abelian groups. Earlier points are traces of prime-to-$p$ torsion and have the same property. Multiplication by $p$ is invertible on the common prime-to-$p$ torsion available on the tail, giving precisely the indicated chains there; earlier traces must satisfy any separately imposed membership condition in $M$.

For completed groups, the intersection of $M$ and $A(F_n)$ inside $A(EF_n)$ is identified by the kernel of the difference map from $M\oplus A(F_n)$. Tensoring its kernel sequence with the flat module $\Zp$ gives the corresponding intersection of completed groups. All the groups involved are finitely generated. The completed terms on the eventual tail lie in $(M\cap A(E_0))\otimes\Zp$, where the intersection of all $p^r$-multiples is zero, including on finite $p$-primary torsion. Hence every compatible term is zero.
\end{proof}
The finite-level Kummer connecting maps commute with trace and cohomological corestriction. Passing to the inverse limit gives the usual injection $A(F_n)\otimes\Zp\hookrightarrow H^1(F_n,T_pA)$. Consequently a corestriction-compatible Kummer system from the completed bounded images in Proposition~\ref{tow:prop:bounded} is zero. This is not a vanishing theorem for the whole cohomology group or for points over an unbounded field tower. It uses neither an ordinarity condition nor a Selmer hypothesis.

\subsection{The projections furnished by the marked minus tower}\label{tow:sub:auto718}
We can identify the fixed-target images that arise from forgetting level. At level one the quadratic map $q:B_1\to E$ of Section~\ref{l11:sec:genus3}{} has elliptic target and involution $\tau$. Use the notation $D=D_1$, $H=H_1^{\rm cusp}$, and let $G$ be the generator of $E(K)$ specified in Section~\ref{l11:sub:auto4}{}. The two $P_i$ map to the origin, and the two $Q_i$ to $8G$. The involution exchanges the two points in each pair across the parabolic values. The weighted relation gives $[Q_0-Q_1]=-11D$. Hence
\begin{equation}\label{tow:eq:fixed-borel}
 q_*D=0,\quad q_*H=8G,\qquad (1-\tau)D=2D,\quad (1-\tau)H=-12D.
\end{equation}
Here $1-\tau$ has image in the connected Prym. By Theorem~\ref{l11:thm:arith}{} that surface has rank one over $K$ and geometric endomorphism ring $\Z$. In particular it is not being treated as a surface with a quadratic RM endomorphism field.

For a matched mixed difference at any level, pushforward to $S_1$ gives $c_1$. For a matched gap difference it gives the difference of the corresponding residual gap branches. Applying incidence $M_1$ and then either of the two quotient maps yields Table~\ref{tow:tab:fixed-target}. The entries follow from the endpoint sum: mixed pairs contribute $P_i+Q_i$, gaps contribute $2P_i$.
\begin{table}[htbp]
\centering
\begin{tabular}{lrrr}
\toprule
Matched upper difference & $M_1$ after forgetting & Prym $(1-\tau)$ & Elliptic $q_*$\\
\midrule
Mixed & $-10D$ & $-20D$ & $0$\\
Affine gap & $2D$ & $4D$ & $0$\\
\bottomrule
\end{tabular}
\caption{Fixed-level incidence and quotient images for differences across the two parabolic values.}\label{tow:tab:fixed-target}
\end{table}
After these maps, the zero-label arithmetic trace has image $(p-1)(-10D)$ on the Borel side for $p=11$, the one-step relative traces of \eqref{tow:eq:nonzero-trace} have images $p(-10D)$ for nonzero mixed labels and $p(2D)$ for gap labels. The images before applying incidence can depend on the residual gap labels, but lie in a fixed finite set of branch differences over $K(\zeta_{11}+\zeta_{11}^{-1})$. Thus any fixed algebraic correspondence after forgetting to level one produces a finitely generated group of points over a single finite extension. The same conclusion holds after forgetting to any one fixed finite level: the finite set of normalized branches at that level has bounded fields of definition. Proposition~\ref{tow:prop:bounded} therefore applies to any proposed arithmetic norm-compatible sequence in these bounded images. The geometric norm relations of Section~\ref{tow:sec:norms} and the arithmetic traces on one upper Jacobian in \eqref{tow:eq:zero-trace} are unaffected by the obstruction.

For comparison, an actual varying-order CM construction on a classical modular curve has different inputs. On $X_0(11)$ take the imaginary quadratic field $\Q(\sqrt{-7})$, in which eleven splits and three is inert. A choice of split ideal above eleven gives a cyclic eleven-isogeny between the CM lattices of orders $\Z+3^m\cO_{\Q(\sqrt{-7})}$. At positive conductor exponent, one of the four neighbours at three decreases the conductor and three increase it. The three outward neighbours are one orbit under the relative ring class field group; the local unit quotient has index three, and the orders have units $\{\pm1\}$. For a compatible sequence of these points, denote the degree-zero divisor class against the rational cusp by $P_m$. CM reciprocity, together with the degree-four Hecke correspondence, gives
\[
 \Tr_{H_{3^{m+1}}/H_{3^m}}P_{m+1}=T_3P_m-P_{m-1}\qquad(m\geq1).
\]
Here $H_{3^m}$ is the ring class field and the reference cusp is sent by $T_3$ to four times itself. This is the familiar conductor distribution on a fixed modular Jacobian; compare \cite[\S1.2]{Howard}. Our branch construction instead has varying geometric levels, and the branches with nonzero mixed labels above the branch with $z=0$ have the same cyclotomic field at every step. Neither the classical trace formula nor a nonzero arithmetic Euler system on a fixed target follows from this geometric distribution.

\subsection{The smooth half fibre and its nonsplit level structures}\label{tow:sub:auto746}
At the smooth parameter $T=1/2$, the genus-two curve in \eqref{tow:eq:family} becomes
\[
 Y^2=X^5-5X^3+5X.
\]
This fibre is distinct from the limiting curve $Y_0^2=X_0^5-4$ at infinity. By \cite{Hyper}, the Jacobian of this smooth fibre is geometrically isogenous to the square of the elliptic curve
\[
 E_0:\quad v^2=(u+2)(u^2-2-\sqrt5).
\]
Its singular modulus $632000+282880\sqrt5$ has discriminant $-20$. Thus the rational endomorphism algebra of the geometric half fibre is $M_2(k_0)$, $k_0=\Q(\sqrt{-5})$. We use this established geometric calculation to describe the marked integral nonsplit levels. We do not need the full integral order of this matrix algebra.

The automorphism $h:(X,Y)\mapsto(-X,iY)$ preserves the curve and its principal Jacobian polarization, commutes with RM and has square $[-1]$. Its Galois conjugate is $h$ or $-h$ according to the character of $K(i)/K$. The commutative field $M=K[h]\simeq K(i)$ lies in $M_2(k_0)$. The copy of $K$ in the latter algebra is noncentral; its centralizer is $k_0 K$ of degree four over $\Q$. Thus $M=k_0K$. The integral suborder generated by $\cO_K$ and $h$ is $\cO_M=\cO_K[i]$, since the two quadratic discriminants $5$ and $-4$ are coprime. The Rosati involution fixes $K$ and sends $h$ to its inverse, hence acts as CM conjugation on $M$.

Under the geometric isogeny to $E_0^2$, the centre $k_0$ acts on both cotangent directions by the same embedding of $k_0$. The two cotangent eigenvalues of $h$ are $i,-i$. Consequently the quartic CM type on $M$ is the pair of embeddings extending this embedding of $k_0$, up to complex conjugation. Its stabilizer in the biquadratic Galois group fixes $k_0$ exactly; the reflex field is $k_0$. An explicit sufficient field for the isogeny and all rational endomorphisms follows from the reciprocal-involution construction in \cite{Hyper}: choose $b^4=5$, $b^2=\sqrt5$, $c^2=b^5$. After $X=bu$, $Y=cv$, the reciprocal involution $(u,v)\mapsto(1/u,v/u^3)$ gives the two elliptic quotients over $K(b,c)$. The automorphism $h$ exchanges their factors over $K(b,c,i)$, giving the square isogeny there. The CM field $k_0$ is contained in this extension, and the elliptic CM endomorphisms are defined over it, so this is a sufficient field for the rational endomorphism algebra after conjugating through the isogeny. Neither the minimal such field nor the full geometric integral endomorphism order is asserted here.

At either marked coefficient place above eleven the Tate module has rank two over $\Z_{11}$. Since $-1$ is nonsquare modulo eleven, $\Z_{11}[h]$ is the ring of integers in the unramified quadratic coefficient extension. The marked Tate module is free of rank one over it (it is torsion-free of the required rank over this discrete valuation ring). Arithmetic Galois action normalizes this order. On extension of the coefficient ring to split $h$, its two eigenspaces are free lines with distinct reductions. Their unordered pair is preserved by Galois at every level, whereas ordering the two lines kills exactly the sign of $K(i)/K$. Thus the actual nonsplit-normalizer level covers have a canonical point over $K$ at $T=1/2$ at all eleven-power levels, with exact ordering field $K(i)$, using fixed auxiliary splitting coefficient labels. A torsion frame would require further character conditions. This gives no enumeration of the full nonsplit point sets or the full torsion division fields. The ordering field at this smooth parameter, the centre and reflex field $k_0$, the determinant-square field $K(\sqrt{-11})$, and the rotation field $\Q(\zeta_5)$ at infinity must not be identified with one another.

\subsection{The moduli image is not a special curve}\label{tow:sub:auto763}
The relative principally polarized Jacobian with its self-adjoint integral RM defines an algebraic map from the smooth parameter locus to the appropriate Hilbert moduli stack. The Hilbert determinant condition follows from the rank-two real constituents and the weight-one polarization: each real constituent has one holomorphic and one antiholomorphic dimension. Passing to an auxiliary finite-level cover of the base gives a fine moduli interpretation without changing connected algebraic monodromy. The image is nonconstant, since constant polarized moduli would give finite monodromy and the two primitive unipotents have infinite order in the integral monodromy.

We claim the connected algebraic monodromy over $\Q$ is $\Res_{K/\Q}\SL_2$. In the two real factors write $e=E_{12}$, $f=E_{21}$ and let $c=-(2+\alpha)$, $c'$ its conjugate. The logarithms of the primitive upper and lower unipotents in \eqref{tow:eq:meridians} are $(e,e)$ and $(cf,c'f)$; their powers are Zariski dense in the corresponding one-parameter unipotent subgroups. Their bracket gives $(ch_0,c'h_0)$, $h_0=[e,f]$, and the bracket of this with $(e,e)$ separates the two upper directions because $c\ne c'$. Bracketing each separately with the lower logarithm produces each diagonal and then each lower direction. Thus the Lie algebra contains both $\mathfrak{sl}_2$ factors. The upper bound is the polarization-preserving RM group, namely $\Res_{K/\Q}\SL_2$. Projective signs have no effect on the connected calculation. Equivalently the two adjoint traces of the product are $(2+c)^2-1$ and $(2+c')^2-1$, which are distinct; a proper connected subdirect product of the two simple adjoint groups would identify those traces by a graph isomorphism.

The theorem relating connected algebraic monodromy to the derived generic Mumford--Tate group (Andr\'e; see \cite[Theorem 2.6]{BT}) now shows that the derived generic group contains the whole Hilbert derived group. By the matching RM upper bound they are equal. The two real weight-one constituents give two noncompact upper-half-plane factors of its symmetric domain, so its domain has dimension two. The generic datum cannot be contained in a one-dimensional special subdatum. Hence the irreducible algebraic moduli image is a nonspecial curve. The Andr\'e--Oort theorem \cite{AO} implies that its ambient special points are finite, since an infinite subset of an irreducible algebraic curve is Zariski dense. Nonconstancy of the classifying map gives finitely many smooth CM parameters. This is a finiteness assertion, not an enumeration or a height bound; it is compatible with arbitrary depth of level structures on one of the finitely many fibres. In particular the marked half-fibre sequence above is not a sequence of varying CM isogeny classes on a fixed modular Jacobian.

\subsection{Survival and period support}\label{tow:sub:auto770}
The quotient by incidence alone leaves $y_n$ of order $p^n$. What survives when we also remove the preceding level? A treatment of the individual class for all $n\geq2$, including the case of wild third inertia, is given in the work in preparation \cite{CT}. We use no result from that work here. Two questions should be distinguished. One asks whether an individual class retains its order modulo the subgroup of reduced lifts. The other asks which of the reduced lifts themselves survive. For the complete difference at the tame cube the latter input is \cite[Theorem 7.1]{EisWind}. More generally, one would like to describe all relations among boundary classes and the action of correspondences on them, as in \cite[Questions 19.3 and 19.6]{EisWind}.

The class $y_n$ also gives a rational period of exact denominator $p^n$ modulo integral homology. A choice of relative path gives a representative. On which factors can one choose it to be supported? The nonsplit curve in \cite[\S15]{EisWind} illustrates this question. The denominator alone supplies no rank bound on such a factor.

\clearpage
\part{Arithmetic at level thirteen}

\section{The folded curve and its double cover}{}\label{l13:sec:intro}
Theorem~\ref{tow:thm:main-order} requires two parabolic values. The endpoint family at thirteen has only one. Nevertheless the incidence method of Part~I applies to its folded line and pair covers. The lower Jacobian is now a geometrically simple surface of rank three, so the single-place Chabauty rank inequality fails. At the three places above the completely split prime $43$, the six logarithmic coordinates share the same three global Mordell--Weil coefficients. The resulting three annihilating equations on a product of three discs isolate the known points. Further arithmetic information is needed to determine the entire global point sets.

\subsection{The marked system}\label{l13:sub:auto4}
Put
\begin{equation}\label{l13:eq:field}
 F=K_7=\Q(\lambda),\qquad \lambda=2\cos(\pi/7),\qquad
 \lambda^3-\lambda^2-2\lambda+1=0,
 \qquad \mathfrak l=(13,\lambda-3).
\end{equation}
The other coefficient places over thirteen have $\lambda=5,6$ in the residue field. We work only at $\mathfrak l$; auxiliary places of $F$ are denoted by $v$ or by $(q,\lambda-m)$. The polynomial
\[
 D_7(x,b)=x^7-7bx^5+14b^2x^3-7b^3x
\]
is the Dickson polynomial, characterized by $D_7(z+b/z,b)=z^7+(b/z)^7$. In the endpoint convention of \cite{T3} and \cite{BCDF}, the genus-three family is
\begin{equation}\label{l13:eq:endpoint-family}
 C_t:\quad y_c^2=D_7(x_c,-a)+a^3(2t-1),\qquad a=t(1-t).
\end{equation}
The subscripts on these two coordinates distinguish them from the canonical coordinates on the fixed level curve. The order-seven values are $t=0,1$ and the parabolic value is $t=\infty$. Over the complement of these values the marked summand of the thirteen-torsion has rank two over $\Fp$. We denote its compact line cover by $X=X_{13}$ and its compact unordered-pair cover by $S=S_{13}$.

The folding parameter is
\begin{equation}\label{l13:eq:fold}
 s=\frac{1}{4t(1-t)},\qquad w=1-2t,\qquad w^2=1-\frac1s.
\end{equation}
The genus-three family on the folded parameter, given in Section~\ref{l13:sec:marking}, determines the line cover $H=H_{13}$ and the unordered-pair cover $R=R_{13}$. The degrees over their respective parameter lines are fourteen for $H,X$ and ninety-one for $R,S$. There are two quadratic maps $\pi:X\to H$ and $\pi_R:S\to R$, obtained by normalizing the pullback in \eqref{l13:eq:fold}. The genera are
\begin{equation}\label{l13:eq:genera}
 g(H)=2,\qquad g(X)=5,\qquad g(R)=12,\qquad g(S)=30.
\end{equation}
Here and throughout, a pair curve is the normalization of the locus of unordered distinct sheets over the unramified parameter locus; its boundary points retain the individual inertia-orbit labels. In particular several points can specialize to the same degree-two divisor on the line curve.

\subsection{Statements of the main results}\label{l13:sub:auto31}
Our first theorem gives the arithmetic source for all subsequent computations. The polynomials $N,U,V,H_0$ are specified in Table~\ref{l13:tab:coefficients}. The notation $H_0$ is used for a polynomial, not for a second curve.
\begin{theorem}\label{l13:thm:model}
Let
\begin{equation}\label{l13:eq:model}
 D=(x^2-13)^7,\qquad K=D+N-U^2V,\qquad
 f=\frac{K^2-4DN}{H_0^2}.
\end{equation}
Then $f\in F[x]$ is a separable sextic, and the smooth projective curve with function field $F(x,y)$, $y^2=f(x)$, and map
\begin{equation}\label{l13:eq:belyi}
 s=\frac{K+H_0y}{2D}
\end{equation}
is the marked curve $H/F$ at $\mathfrak l$. Its ordered ramification partitions at $0,1,\infty$ are $(13,1),(2^6,1^2),(7^2)$. Its geometric and arithmetic permutation groups in the natural line action are $\PSL_2(\Fp)$ and $\PGL_2(\Fp)$, respectively. The squared trace of the determinant-one order-seven generator is $9$. The two pole centres are conjugate over $F$, as are the two simple centres above $1$. Their respective splitting fields are $F(\sqrt{13})$ and $F(i)$. The equation
\begin{equation}\label{l13:eq:endpoint-quartic}
 Nw^4+(K-2N)w^2+U^2 V=0
\end{equation}
gives the function field of $X/F$ with the comparison \eqref{l13:eq:fold}. The normalized incidence covers and quadratic maps have the genera in \eqref{l13:eq:genera}.
\end{theorem}
Let $A,B_0$ be the points of $H$ above zero of widths $13,1$; write $C_1,C_2$ for the two points above infinity and $E_+,E_-$ for the simple points above one. We use $C=C_1+C_2$ and $E_0=E_++E_-$ for the corresponding divisors. Let $\iota$ be the hyperelliptic involution of $H$ and put $K_H=A+\iota A$. In the model \eqref{l13:eq:belyi}, $A$ is one of the two rational points at canonical infinity. We write $B=J(H)$ and $P=\ker(\pi_*:J(X)\to B)$; the latter kernel is connected.

\begin{theorem}\label{l13:thm:rank}
The abelian variety $B$ is geometrically simple and
\begin{equation}\label{l13:eq:rank-theorem}
 \rk B(F)=3,\qquad \Sel^{(2)}(B/F)\simeq\F_2^3,
 \qquad \Sha(B/F)[2]=0,\qquad |B(F)_{\tors}|\mid 3.
\end{equation}
There are explicit classes $G,I,Q\in B(F)$, defined in \eqref{l13:eq:gens} and \eqref{l13:eq:Q}, such that $14G=[B_0-A]$, $I=[\iota A-A]$. Their images form a basis of $B(F)/2B(F)$ and of the true $2$-Selmer group. Their subgroup has finite index modulo torsion prime to $2,3,11,19,43$.
\end{theorem}
In particular the cusp difference is nontorsion. The conclusion about the Selmer group uses the true even-degree descent, including the kernel of the map to square classes modulo scalars; a calculation in the latter group alone would not give the rank in \eqref{l13:eq:rank-theorem}.

\begin{theorem}\label{l13:thm:prym}
The threefold $P$ is geometrically simple, and the restricted polarization $\lambda_P:P\to P^\vee$ has type $(1,2,2)$. The complementary isogeny $\mu_P:P^\vee\to P$, characterized by $\mu_P\lambda_P=[2]$, has degree four. With the polynomials of \eqref{l13:eq:model}, let
\begin{equation}\label{l13:eq:bigonal}
 \mathcal E:\ v^2=NV,\qquad
 Z:\ z_1^2=(N+Uv)^2-ND .
\end{equation}
The smooth normalizations give a genus-four curve $Z$ double covering the elliptic curve $\mathcal E$; the Prym of this cover is $F$-isomorphic to $P^\vee$, and its induced polarization realizes $\mu_P$. Moreover
\[
 \ker\mu_P\simeq\Res_{F(i)/F}\mu_2,
 \qquad \rk P(F)\le 8,
\]
and $P(F)_{\tors}$ is cyclic of order $14,28,56$ or $112$. It contains explicit classes of exact orders two and seven.
\end{theorem}

\begin{theorem}\label{l13:thm:special}
On the specified fibres $s=0,1,\infty$ of $R$ there are precisely three rational points, denoted $R_0,R_1,R_\infty$, respectively. On the corresponding fibres of $S$ there are precisely four rational points, one over each of $t=\infty,1/2,0,1$. At the smooth parameter $t=1/2$, the marked projective representation has image the full split Cartan normalizer of order $24$, and its unique invariant unordered pair has ordering field $F(i)$.
\end{theorem}

The arithmetic of the lower Jacobian gives a further point theorem at a completely split auxiliary prime. Let $v_1,v_2,v_3$ be the places over $43$ with $\lambda=24,28,35$ in the residue field. For a rational point of $R$, its product residue disc is the product of its three residue discs in $R(F_{v_j})$. Write $\calD$ for the union of the product discs containing $R_0,R_1,R_\infty$, and interpret $R(F)\cap\calD$ via the diagonal inclusion in this product. For the incidence map $i_R:R\to H^{(2)}$ use
\begin{equation}\label{l13:eq:aj}
 j(r)=[i_R(r)-(A+B_0)]\in B.
\end{equation}

\begin{theorem}\label{l13:thm:points}
The following assertions hold.
\begin{enumerate}
\item $j(R_0)=0$, $j(R_1)=-32G-2I$, and $j(R_\infty)=-12G$.
\item $R(F)\cap\calD=\{R_0,R_1,R_\infty\}$. The only rational points of $S$ above $\calD$ are the four points of Theorem~\ref{l13:thm:special}.
\item Of the $57\cdot38\cdot64=138624$ normalized product residue tuples of $R$ at the three places over $43$, the joint finite and analytic tests of Sections~\ref{l13:sec:sieve}--\ref{l13:sec:local} exclude $6274$. Among the remaining tuples there are the three known tuples and $132347$ other tuples. Necessary quadratic-lifting conditions reduce the possible image tuples for $S(F)$ to $20444$, including the three known tuples.
\end{enumerate}
\end{theorem}
The last assertion is a finite restriction, not a global determination. In fact many of the remaining tuples have an isolated local zero which is not yet identified with a global point. The joint logarithmic span has dimension three in an ambient space of dimension six. Its codimension equals the dimension of the product of the three local curve discs. An invertible tangent matrix can thus isolate a local zero, but cannot by itself establish its rationality.

The proofs use two kinds of explicit computation. The first determines the marked model by finite-field reconstruction, exact equations and tame specialization, rather than recognition of a passport alone. The second works on the lower Jacobian and the complementary polarized Prym and its dual. We give the algebraic constructions, the local charts, selected finite matrices and the interpretation of the computations in the text. Appendix~\ref{l13:app:coeff} records the coefficients, and Appendix~\ref{l13:app:verification} summarizes the finite calculations. The finite computations use PARI/GP \cite{PARI} and exact polynomial and integer arithmetic. No assumption on the Birch and Swinnerton-Dyer conjecture is used.

\section{Arithmetic marking and normalized boundary fibres}\label{l13:sec:marking}
\subsection{The folded genus-three family}\label{l13:sub:auto97}
Let $\theta=\zeta_7+\zeta_7^{-1}=\lambda^2-2$, with the positive cyclotomic convention for the complex root $\zeta_7$. Then $\theta^3+\theta^2-2\theta-1=0$ and $\theta=7$ at $\mathfrak l$. Define
\begin{equation}\label{l13:eq:folded-family}
 \mathcal F_s:\quad V_c^2=D_7(X_c,b)+b^3,
 \qquad b=-\frac1{4(s-1)}.
\end{equation}
Indeed $b=-a/w^2$. Substituting $x_c=wX_c$, $Y_c=y_c/w^3$ into \eqref{l13:eq:endpoint-family} and using the homogeneity of $D_7$ gives
\[
 Y_c^2=w\{D_7(X_c,b)+b^3\}.
\]
Thus the endpoint family over the quadratic base change is the scalar twist of \eqref{l13:eq:folded-family} by $w$ (the twist convention multiplies the right side by $w$). This comparison is on the actual rank-two constituent, so the scalar twist disappears after projectivization.

Here is an explicit real multiplication correspondence for this comparison. For the equation $V_c^2=D_7(X_c,b)+c$, the auxiliary cyclic construction is
\begin{equation}\label{l13:eq:cyclic}
 \widetilde C:\quad V_c^2=z^7+(b/z)^7+c,
 \qquad X_c=z+b/z,
 \qquad \eta:z\mapsto b/z,\quad \rho:z\mapsto\zeta_7 z.
\end{equation}
The last two maps fix $V_c$. The quotient by $\eta$ is the genus-three curve; let $\varpi$ be the degree-two map. The endomorphism $\varpi_*\rho^*\varpi^*$ of its Jacobian, pulled back by $\varpi^*$, is the restriction of $\rho^*+(\rho^*)^{-1}$, since $\eta\rho\eta=\rho^{-1}$. Its transpose is itself. The rotation-invariant factor of the auxiliary genus-seven Jacobian is the Jacobian of $V_c^2=z_0+b^7/z_0+c$, $z_0=z^7$, an elliptic curve. Its $\eta$-invariants are zero because the further quotient is the $V_c$-line. The remaining inverse pairs of rotation characters give the three roots of the real cyclotomic cubic. Direct elimination of $z$ gives the correspondence on the dense open set
\begin{equation}\label{l13:eq:rm}
 V_c'=V_c,\qquad (X_c')^2-\theta X_cX_c'+X_c^2=(4-\theta^2)b.
\end{equation}
It realizes the order $\Z[\theta]=\cO_F$. The two roots correspond to $\zeta_7$ and its inverse. Thus the correspondence, and the marked torsion summand defined by $\theta-7$ modulo thirteen, descend over $F$.

For clarity about the identification with the real multiplication in \cite{BCDF,T3}, the two cubic actions commute with geometric monodromy. In the marked system the three rank-two factors have full prime-field geometric image and distinct ordered finite-product squared traces (see below). Their complex representations are irreducible and pairwise inequivalent, as is also seen on the integral monodromy in \cite{T3}. The geometric commutant has dimension three. Both cubic actions therefore give the same endomorphism field and its maximal order; the embedding is fixed by the ordered squared-trace test below. The use of \eqref{l13:eq:rm} gives explicit integral operators for the later Frobenius calculations.

The change $t\mapsto1-t$ lifts over $F(i)$ by $(x_c,y_c)\mapsto(-x_c,iy_c)$. It preserves \eqref{l13:eq:rm}, its square is the hyperelliptic involution, and conjugation over $F$ changes it only by that involution. Hence it induces an $F$-defined projective involution. In the folded coordinates its effect on the untwisted ordinate $Y_c/\sqrt w$ is a scalar sign, by choosing $\sqrt{-w}=i\sqrt w$. This identifies the arithmetic line scheme and the arithmetic pair scheme with the pullbacks from \eqref{l13:eq:folded-family}. In particular $F(H)$ is the fixed field of a line stabilizer in the projective frame field of \eqref{l13:eq:folded-family}; $F(R)$ uses the stabilizer of an unordered pair. It is not necessary to choose a frame defined over $F$.

\subsection{Monodromy and rigidity of the ordered triple}\label{l13:sub:auto125}
In the positive peripheral convention of \cite{T3}, the folded generators at $0,1,\infty$ are
\begin{equation}\label{l13:eq:hecke-triple}
 U(3)=\begin{pmatrix}1&3\\0&1\end{pmatrix},\quad
 S_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 (U(3)S_0)^{-1}
\end{equation}
modulo thirteen. At the other two coefficient places replace $3$ by $5,6$. Powers of the first matrix and conjugation by the second give the two elementary root groups, which generate $\PSL_2(\Fp)$. The order-seven squared traces at the three coefficient places are $9,12,10$. They distinguish the triples in the actual permutation action, not just their abstract orders.

\begin{lemma}\label{l13:lem:rigidity}
For the natural fourteen-line action of $\PSL_2(\Fp)$, a generating ordered triple of projective orders $(13,2,7)$ is determined up to simultaneous $\PGL_2(\Fp)$-conjugacy by the squared trace of its order-seven element (using determinant-one lifts). The three values in the preceding paragraph are distinct permutation-conjugacy classes. A geometric isomorphism over the ordered parameter line between two arithmetic models of the same marked line cover is unique and descends to their common ground field.
\end{lemma}
\begin{proof}
Normalize the parabolic by projective conjugation to $U(1)$ and take a trace-zero determinant-one lift $\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$ of the involution. If $c=0$ the two generators fix the same line. Otherwise conjugation by $U(-a/c)$ kills $a$; the determinant condition gives upper-right entry $-1/c$. The trace of the product is $c$, so its square determines $c$ up to the sign of the involution lift, and the third element is then determined. The normalizer of the natural $\PSL_2$ in the permutation group is $\PGL_2$: after a projective change fixing infinity, a normalizing permutation fixing infinity normalizes the unique order-thirteen Sylow subgroup of its stabilizer. The action on the other thirteen points is regular translation, whose normalizer consists of affine maps. This proves the assertion about permutation classes. Finally the centralizer of the transitive action is trivial since the stabilizer of a point fixes only that point. Thus any geometric isomorphism over the ordered base is unique and Galois invariant.
\end{proof}
The alternating pairing on the marked constituent, from the self-adjoint real multiplication idempotent and the polarization, gives cyclotomic determinant. Since $F=\Q(\zeta_7)^+$ is disjoint from $\Q(\zeta_{13})$, the determinant modulo squares is surjective. The arithmetic group is $\PGL_2(\Fp)$; the constant field of the projective frame cover is $F(\sqrt{13})$. These statements concern the regular frame cover and do not change the field of definition of $H$ or $R$.

The marked line partitions are obtained from \eqref{l13:eq:hecke-triple}; the corresponding pair partitions and the quadratic pullbacks are displayed in Table~\ref{l13:tab:partitions}. The natural action is 2-transitive, and hence the pair curves are geometrically connected. The two endpoint generators at $0,1$ and the parabolic at infinity in \cite{T3} generate the same projective group; in the indicated convention they are represented by $\left(\begin{smallmatrix}0&12\\1&10\end{smallmatrix}\right)$, $\left(\begin{smallmatrix}10&6\\12&6\end{smallmatrix}\right)$, $\left(\begin{smallmatrix}1&6\\0&1\end{smallmatrix}\right)$. Equivalently the connectedness of the two quadratic base changes follows from the odd widths over $s=0$. The partition calculation is also checked by enumerating the finite permutation actions on lines and pairs.
\begin{table}[htbp]
\centering
\begin{tabular}{lccc}
\toprule
Cover & First value & Second value & Third value\\
\midrule
$H\ (s=0,1,\infty)$ & $13,1$ & $2^6,1^2$ & $7^2$\\
$R\ (s=0,1,\infty)$ & $13^7$ & $2^{42},1^7$ & $7^{13}$\\
$X\ (t=0,1,\infty)$ & $7^2$ & $7^2$ & $13,1$\\
$S\ (t=0,1,\infty)$ & $7^{13}$ & $7^{13}$ & $13^7$\\
\bottomrule
\end{tabular}
\caption{Ordered partitions in the marked line and pair actions.}\label{l13:tab:partitions}
\end{table}
On $H$, the cover $\pi$ ramifies at $A,B_0,E_+,E_-$; on $R$, $\pi_R$ ramifies at the seven branches over zero and the seven width-one branches over one. Riemann--Hurwitz gives \eqref{l13:eq:genera}. For example $2g(R)-2=-182+84+42+78=22$, and $2g(S)-2=2\cdot22+14=58$.

\subsection{The parabolic fibre and the order-seven fibres}\label{l13:sec:boundary}
At a primitive parabolic fibre the translation action on the thirteen moving lines has one fixed line outside that orbit. Thus the two line centres over $s=0$ are individually rational. There is a single mixed pair branch with centre divisor $A+B_0$. The six moving--moving branches are indexed by the nonzero gaps modulo sign. Arithmetic acts through the thirteenth cyclotomic character modulo sign, so the six form one orbit with field $F(\zeta_{13}+\zeta_{13}^{-1})$. This uses the disjointness of cyclotomic fields of conductors seven and thirteen. The same description holds over $t=\infty$ on the endpoint. These are statements about normalized branches; their collision divisor on $H$ is $2A$.

To obtain the arithmetic action at the two order-seven values, use the tame parameter change $u^{14}=a$ near either $t=0$ or $1$. Substituting $x_c=u^6X_0$, $y_c=u^{21}Y_0$ gives
\begin{equation}\label{l13:eq:special-model}
 Y_0^2=X_0^7+7u^2X_0^5+14u^4X_0^3+7u^6X_0+(2t-1).
\end{equation}
The two limiting curves $Y_0^2=X_0^7\mp1$ are smooth and have genus three. The usual odd-degree chart at infinity is smooth as well. The characteristic-zero parameter disc after this change has a smooth proper model. Projective inertia acts by the rotation $X_0\mapsto\zeta_7^{-3}X_0$ up to inversion and a hyperelliptic scalar. The specialized correspondence \eqref{l13:eq:rm} has $b=0$ and is the sum of the two rotation graphs on the dense open $X_0\ne0$. This identifies its action on the Jacobian, since differences of points of the open generate it. Its eigenspaces are the inverse character pairs of the order-seven rotation. On the pair indexed by $j$, the squared trace of the meridian is
\[
 (\zeta_7^{3j}+\zeta_7^{-3j})^2=2+\zeta_7^j+\zeta_7^{-j}.
\]
The value $9$ selects $\theta=7$ modulo thirteen, in agreement with \eqref{l13:eq:field}. For arithmetic descent, a constant-field section is obtained by fixing the chosen root of the formal parameter in the above change; the special model has its displayed constant-field action. Smooth proper specialization identifies the marked torsion after the change with the torsion of the limiting Jacobian. Another section changes the action by inertia, which does not change the inertia-orbit labels.

\begin{proposition}\label{l13:prop:elliptic-fields}
At either order-seven value the two line centres are conjugate over $F$ and become rational over $F(\sqrt{13})$. The pair fibre has one rational point (the antipodal branch) and six other closed points of degree two: three with residue field $F(\sqrt{13})$ and three with residue field $F(\sqrt{-91})$. The same assertion holds at $s=\infty$ of the folded covers.
\end{proposition}
\begin{proof}
Write the fourteen lines as $\FpTwo^\times/\Fp^\times$, with their regular cyclic torus action of order fourteen, and label them by $j\pmod {14}$. Inertia is the order-seven subgroup acting by translation by two. The arithmetic action normalizes it and is affine on the labels, $j\mapsto a+j$ or $a-j$. The inversion character is that of $F(\zeta_7)=F(\sqrt{-7})$. Translation by an odd integer has nonsquare determinant: in the nonsplit torus the determinant is the quadratic-field norm and a generator has nonsquare norm. Conjugation in that field has determinant $-1$, a square modulo thirteen. Thus the parity of $a$ is exactly the cyclotomic determinant square class, the character of $F(\sqrt{13})$. This exchanges the even and odd line orbits.

Use representatives $d=1,\ldots,7$ for the unordered gap of two distinct labels. For $d<7$, the pair is $\{j,j+d\}$ with two orbit labels, the parity of $j$. Translation switches them with character $(-1)^a$. Inversion with shift $a$ changes the starting label to $a-j-d$. The switch character is therefore the determinant square class for even gaps, and its product with the inversion character for odd gaps. For $d=7$, reversing the pair adds seven to the starting label, and there is just one inertia orbit; it is rational. This gives the stated fields. At $s=\infty$ the two base lifts $t=0,1$ are unramified and rational, so the local branches are the same.
\end{proof}

\subsection{The smooth half-fibre}\label{l13:sec:half}
At $t=1/2$ the polynomial in \eqref{l13:eq:endpoint-family} is odd. The automorphism $J:(x_c,y_c)\mapsto(-x_c,iy_c)$ is defined over $F(i)$ and commutes with \eqref{l13:eq:rm}; on the auxiliary construction it is $(z,V_c)\mapsto(-z,iV_c)$, commuting with both maps of \eqref{l13:eq:cyclic}. On the marked constituent $J^2=-1$. This endomorphism is not scalar: conjugation over $F$ sends it to $-J$, which cannot be the conjugate of a nonzero scalar in characteristic thirteen. It consequently has the two distinct eigenvalues $5,-5$ and two eigenspaces. All of $G_{F(i)}$ preserves these lines individually and the other coset exchanges them. The eigenpair is therefore rational, with ordering field exactly $F(i)$.

\begin{proposition}\label{l13:prop:half-image}
At the half-fibre the projective image is the full split Cartan normalizer of order twenty-four. Its eigenpair is the unique invariant unordered pair, and no line is rational over $F$.
\end{proposition}
\begin{proof}
The change $X=2x_c$, $Y=16y_c$ gives the curve over $\Q$
\[
 Y^2=2(X^7+7X^5+14X^3+7X).
\]
At $41$ it has good reduction. Direct finite-field counts on the first three extensions are $58,1768,68554$. Equivalently the characteristic polynomial of its covariant Frobenius is
\begin{equation}\label{l13:eq:half-poly}
 Z^6+16Z^5+171Z^4+1248Z^3+7011Z^2+26896Z+68921.
\end{equation}
These counts and the polynomial are computed independently by finite-field enumeration and by hyperelliptic polynomial arithmetic. Modulo thirteen the six roots are $4,6,7,9,11,12$. The pairing in each rank-two summand has determinant $41\equiv2\pmod {13}$. This forces the pairs $(4,7),(6,9),(11,12)$; their projective orders are $4,4,12$. The prime $41$ splits in $F(i)$, and the three arithmetic places permute the real multiplication constituents (the underlying half-fibre is over $\Q$). Thus at some place the chosen constituent has projective order twelve. The character computation in Section~\ref{l13:sec:frob} labels it specifically as $(41,\lambda-27)$: the three marked traces of squared Frobenius at $\lambda=4,11,27$ are $0,0,5$ modulo thirteen. Consequently the image contains the whole split torus and a line-exchanging element. The torus acts transitively on the other twelve lines. The only two-element set stable under that torus, and hence under the normalizer, is the eigenpair; the normalizer fixes no line.
\end{proof}

The automorphism also has a characteristic-zero interpretation on the moving Jacobian $\Jac(C_{1/2})$. Its square on the curve is the hyperelliptic involution, so its induced endomorphism satisfies $J^2=[-1]$. It commutes with the prescribed real multiplication by \eqref{l13:eq:rm}. Since $F$ is totally real, $X^2+1$ is irreducible over $F$, and the algebra generated by these endomorphisms is
\[
 F[J]\simeq F(i)\ \subset\ \End^0_{\overline F}(\Jac(C_{1/2})).
\]
This CM field has degree six, twice the dimension of the Jacobian. Thus the smooth half-fibre is of CM type. The observation does not determine its full geometric endomorphism algebra, the integral endomorphism order, the precise CM type or its reflex field. It distinguishes this specialization from the generic real multiplication locus; the full residual normalizer assertion in Proposition~\ref{l13:prop:half-image} is proved by the independent Frobenius calculation above.

The ordering field here is the quadratic field defined by the sign of the permutation of the two eigenlines. This is the same kind of character studied for Cartan normalizers in \cite{Hyper}. The uniform ramification bound there concerns the minus Dickson pencil and uses $\ell>2r+1$. Neither that family nor the numerical hypothesis ($r=7$, $\ell=13$ here) applies to the present endpoint computation. The split pair in Proposition~\ref{l13:prop:half-image} should also be distinguished from the nonsplit pair at the half-fibre of the quintic minus pencil at eleven \cite{Hyper}, where $-1$ is not a square in the coefficient field.

Let $L/F$ be the projective frame field of this half-fibre. Its group is the dihedral group $\langle r,h\rangle$ of order $24$, where in an eigenbasis $r:z\mapsto uz$ for a generator $u$ of $\Fp^\times$, and $h:z\mapsto1/z$. The folding inertia at $s=1$ is the projective involution $r^6$. The two width-one line centres have ordering field $L^{\langle r\rangle}=F(i)$; the six double centres form one orbit with field $L^{\langle r^6,h\rangle}$ (up to conjugation). On pairs, the width-one eigenpair is rational and the six other width-one branches $\{z,-z\}$ form a degree-six orbit. The width-two branches containing one eigenline form a degree-twelve orbit with field $L^{\langle r^6\rangle}$. The remaining nonantipodal pairs among the nonzero slopes have five gap types modulo sign, giving five degree-six orbits with fields $L^{\langle r^6,r^dh\rangle}$, $d=1,\ldots,5$. These fields are specified as fixed fields in the actual torsion extension; no absolute polynomial for $L$ is needed. Table~\ref{l13:tab:boundary} summarizes the rationality data. These calculations prove the assertions over $s=0,1,\infty$ in Theorem~\ref{l13:thm:special}.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{lll}
\toprule
Value and cover & Rational branches & Other residue degrees\\
\midrule
$s=0$, $H$ & $A,B_0$ & none\\
$s=0$, $R$ & mixed pair & $6$\\
$s=1$, $H$ & none & $2,6$\\
$s=1$, $R$ & eigenpair & $6$, $6^5$, $12$\\
$s=\infty$, $H$ & none & $2$\\
$s=\infty$, $R$ & antipodal pair & $2^3,2^3$\\
\bottomrule
\end{tabular}
\caption{Normalized arithmetic fibres of the folded covers. In the last row the two sets of three quadratic points have the fields of Proposition~\ref{l13:prop:elliptic-fields}.}\label{l13:tab:boundary}
\end{table}

\subsection{Good normalized reduction}\label{l13:sec:good}
\begin{lemma}\label{l13:lem:good}
At every finite place of residue characteristic $q\notin\{2,7,13\}$ the marked covers $H,R,X,S$ have good normalized reduction, with the indicated tame charts over the three disjoint branch values. Incidence and the quadratic maps extend to these models.
\end{lemma}
\begin{proof}
On the complement of $0,1,\infty$ in the integral $s$-line, the quantities $b,c=b^3$ and $c^2-4b^7=b^6s/(s-1)$ are units. A critical point of the Dickson polynomial away from $X_c=\pm2\sqrt b$ corresponds under $X_c=z+b/z$ to $z^{14}=b^7$ and has critical value $\pm2b^{7/2}$. At $z^2=b$ the derivative quotient has a nonzero limit since $q\nmid7$. Thus $D_7(X_c,b)+c$ has no repeated root. Its odd-degree infinity chart is smooth. The auxiliary model $v'^2=z(z^{14}+cz^7+b^7)$ is smooth for the same reason. The finite correspondence giving real multiplication extends after an \'etale extension adjoining $\zeta_7$ and descends over the coefficient ring. The thirteen-torsion summands and their projective line and pair schemes are finite \'etale over the integral punctured base.

At a horizontal boundary section the respective inertia orders are $13,2,7$, prime to $q$. In a strict henselian chart, take the tame root of the base parameter of order a common multiple of the local ramification indices. It kills horizontal inertia by the tame ramification lemma. Away from the section the normalization is already \'etale, in particular at vertical codimension-one points. Purity on the regular chart gives an \'etale normalization, split after strict henselization. Descent by each cyclic stabilizer gives the smooth power-map chart with its original indices. Only the actual inertia orders need to be invertible; the full frame group order need not be prime to $q$. This includes residue characteristic three. The quadratic base change in \eqref{l13:eq:fold} is tame as well, with the odd-width branches distinct. Its normalized charts and the ordinary \'etale locus yield the two endpoint models. On the ordered flag chart the sum of the two sheets extends the incidence divisor, and hence so does the unordered incidence map. The arguments prove good reduction for the normalized covers, independently of possible singularities of their plane equations.
\end{proof}

\section{Marked Frobenius and reconstruction of the Belyi map}\label{l13:sec:model}
We first count points on the marked line cover at primes of good reduction without using an equation for the cover. These counts identify the reduction used in the reconstruction and provide an independent check on the arithmetic of the resulting Jacobians.

\subsection{Character traces in the marked constituent}\label{l13:sec:frob}
Let $k$ be a finite residue field of cardinality $Q_0$ at an ordinary parameter of \eqref{l13:eq:folded-family}, and initially suppose $7\mid Q_0-1$. Choose $\xi\in k$ of order seven with $\xi+\xi^{-1}=\lambda_v^2-2$, where $\lambda_v$ is the image of the ground-field generator. In the coefficient extension choose $\rho_0$ of order seven with $\rho_0+\rho_0^{-1}=\theta$, using the embedding $\theta=7\pmod {13}$. For $h\in k^\times$ put $h^{(Q_0-1)/7}=\xi^{m(h)}$, with $m(h)\in\Z/7\Z$. If $\chi_2$ is the quadratic character, extended by zero at zero, the marked trace is
\begin{equation}\label{l13:eq:trace-sum}
 T=-\sum_{h\in k^\times}\rho_0^{m(h)}\chi_2(h+b^7/h+b^3).
\end{equation}
This is an algebraic integer in the real cubic field. In the case of a scalar twist, multiply the argument of $\chi_2$ by that scalar.

To prove the formula, apply the fixed-point trace formula on \eqref{l13:eq:cyclic} to Frobenius composed with each of the seven rotations. Above $h=z^7\ne0,\infty$, the $z$-coordinates satisfy the twisted Frobenius condition precisely for the compensating rotation. The ordinate contributes $1+\chi_2(h+b^7/h+b^3)$. The constant term disappears in a nontrivial rotation projection; the unique geometric points over $h=0,\infty$ and the degree-zero and degree-two cohomology also disappear. The degree-one trace accounts for the minus sign. The involution $\eta$ exchanges inverse character spaces, and when Frobenius preserves them, the $\eta$-invariant subspace of their sum projects isomorphically onto either character space. The substitution $h\mapsto b^7/h$ shows that the trace is unchanged on replacing $\xi$ by $\xi^{-1}$. If $a_j$ is the negative of the sum of the quadratic characters over the terms with $m(h)=j$, then $a_j=a_{-j}$, and \eqref{l13:eq:trace-sum} becomes
\begin{equation}\label{l13:eq:trace-real}
 (a_0-2a_2+a_3)+(a_1-a_3)\theta+(a_2-a_3)\theta^2.
\end{equation}
This formula fixes the marked coefficient embedding and allows its reduction modulo powers of thirteen. When $q=41\equiv-1\pmod 7$, Frobenius exchanges the two rotation characters. Compute the trace $T_2$ of its square in the quadratic residue field. On the marked rank-two constituent the determinant is $q$, so Cayley--Hamilton gives $T_1^2=T_2+2q$. This is sufficient to determine the projective trace invariant. For the half-fibre in Proposition~\ref{l13:prop:half-image}, the auxiliary character argument is $2(h-h^{-1})$. Formula \eqref{l13:eq:trace-sum} over $\F_{41^2}$ gives the traces $0,0,5$ of squared Frobenius modulo thirteen at the three embeddings $4,11,27$, as used there.

\subsection{The repeated-eigenvalue cases}\label{l13:sub:auto252}
A trace and determinant with distinct roots modulo thirteen determine the number of fixed lines (two in the split case, zero in the nonsplit case). The number of fixed unordered pairs equals the number of pairs of distinct fixed lines plus the number of two-cycles. For a nonscalar semisimple element, the cycles away from fixed lines have its projective order; two-cycles occur precisely at projective order two, equivalently at trace zero. A nontrivial unipotent fixes one line and no pair. A scalar fixes all fourteen lines and all ninety-one pairs. Thus one cannot count the discriminant-zero fibres by semisimplifying Frobenius.

The following exact lattice test resolves these cases. If the discriminant of integral Frobenius has valuation one at $\mathfrak l$, it is not scalar modulo $\mathfrak l$, since the discriminant of $aI+13B'$ is divisible by $13^2$. If the characteristic-zero eigenvalues coincide, semisimplicity of Frobenius on the Tate module of an abelian variety over a finite field makes the matrix scalar. For a parameter in the first field viewed over its quadratic extension, the projective action is the square of the first action. In the remaining repeated-root cases, let $\alpha$ be the nonzero residual eigenvalue and $e$ its multiplicative order. Since $13\nmid e$, the dimension of the fixed thirteen-torsion for the $e$-th power of Frobenius is two for a scalar and one for a Jordan block. Compute the marked order of the $13$-primary group in the extension of degree $e$ by the valuation of
\[
 1+Q_0^e-T_e,\qquad T_0=2,\quad T_1=T,\quad
 T_j=TT_{j-1}-Q_0T_{j-2}.
\]
The full Jacobian order is the cubic norm of this element. Write that order as $13^h c_0$, with $13\nmid c_0$, and let $r_0$ be the lift of $\theta=7\pmod {13}$ modulo $13^{h+1}$. Apply the endomorphism
\begin{equation}\label{l13:eq:projection-rm}
 \theta^2+(1+r_0)\theta+r_0^2+r_0-2
\end{equation}
and multiply by $c_0$ on the Jacobian over that finite field. The expression is the quotient of the real multiplication cubic by $X-r_0$ modulo $13^{h+1}$, so it kills the other two primary parts and is a unit on the marked one. The cofactor kills the prime-to-thirteen group. On a point difference $[P_c-\infty]$ the correspondence \eqref{l13:eq:rm} has Mumford polynomial $Z^2-\theta x(P_c)Z+x(P_c)^2-(4-\theta^2)b$ and constant ordinate. The exponent-two rotation supplies the square of the operator after adding twice the original class. These formulas implement \eqref{l13:eq:projection-rm} by exact divisor arithmetic.

An element of order equal to the marked primary group order certifies cyclicity, hence Jordan reduction. Two independent elements of order thirteen certify scalar reduction. Independence is checked against all twelve nonzero multiples of one element. Sampling serves only to find witnesses. Failure to find one proves neither cyclicity nor scalar reduction. In the enumeration over the finite fields the witnesses settle $15,31,38$ tests at $29,41,43$ respectively. In particular the conjugate pair of quadratic parameters with representative $310$ at $(41,\lambda-27)$ is scalar, and changes both counts over the quadratic extension; the coding is $a+qb$ for $a+b\sqrt d$ with $d$ the least positive nonsquare of $\F_q$. There are four other scalar orbits among the tests at $43$. The individual witnesses are specified in the computational data.

At $s=0$, the normalized line contribution is two and the pair contribution is $1+6[Q_0\equiv\pm1\pmod {13}]$. At $s=\infty$, these contributions are $2[13\text{ square}]$ and $1+6[13\text{ square}]+6[-91\text{ square}]$, respectively. At $s=1$, count Frobenius-fixed inertia orbits of the dihedral half-fibre action. In an eigenbasis label the twelve slopes by $j\pmod {12}$, with two extra eigenlines, and let inertia translate by six. At $29,41$ the Frobenius is a translation by $a$ where its ratio $r=2^a$ satisfies $Q_0(r+1)^2=rT^2$ in $\Fp$ (the inverse gives the same counts). At $43$, first Frobenius exchanges the eigenlines, acts by $j\mapsto a-j$, and the parity of $a$ is its determinant square class. Its square is projectively trivial. This gives the normalized counts, rather than the counts on a singular affine fibre product.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rr|rrrr|rrr}
\toprule
$q$ & $m$ & $N_1(H)$ & $N_2(H)$ & $N_1(R)$ & $N_2(R)$ & $a_1$ & $b_2$ & $|B(k)|$\\
\midrule
29&11&38&876&79&923&$-8$&49&1131\\
29&22&38&894&53&1189&$-8$&58&1140\\
29&26&36&868&35&891&$-6$&31&1053\\
41&4&42&1720&70&2050&0&19&1701\\
41&11&46&1788&44&1976&$-4$&61&1911\\
41&27&42&1750&42&1772&0&34&1716\\
43&24&48&1886&57&2251&$-4$&26&2052\\
43&28&45&1823&38&2040&$-1$&$-13$&1881\\
43&35&49&1843&64&2160&$-5$&9&2079\\
\bottomrule
\end{tabular}
\caption{Independent marked counts at $(q,\lambda-m)$. Here $N_i$ counts points over the degree-$i$ residue extension. The coefficient mark at thirteen is fixed in all rows.}\label{l13:tab:counts}
\end{table}
For Table~\ref{l13:tab:counts}, if $a_i=q^i+1-N_i(H)$, then $b_2=(a_1^2-a_2)/2$, and the polynomial is $Z^4-a_1Z^3+b_2Z^2-qa_1Z+q^2$. Its value at one is the last column. The exact checks include integrality and the Weil bounds, equivalently that both roots of $u^2-a_1u+b_2-2q$ lie in $[-2\sqrt q,2\sqrt q]$. The genus-two model constructed below gives the same line counts at every ordinary parameter over the first and second fields in all nine rows, and the same Jacobian polynomials. This comparison is independent of the finite seed used in reconstruction.

\subsection{The algebraic reconstruction equations}\label{l13:sub:auto291}
We describe the reduction in the number of unknowns used to find the model. The divisor of the Belyi function must be
\begin{equation}\label{l13:eq:sdiv}
 \divi(s)=13A+B_0-7C.
\end{equation}
On the canonical double cover of the genus-two curve, the two pole centres may have the same projection or distinct projections. In the first case put their canonical fibre at infinity and $x(A)=0$, use a sextic $f$ with leading square class thirteen, and write $s=P_0+Q_1y$ with degrees at most seven and four. The centre $A$ cannot be a Weierstrass point: order thirteen at a finite Weierstrass point would require $x^6\mid Q_1$, by the odd order of the first nonzero term, and the invariant part cannot give an odd order. Put $u=1/x$. The pushed-forward divisors of the two norm functions give
\[
 x^{-14}\Nm_x(s)=a(1+Lu),\qquad
 x^{-14}\Nm_x(s-1)=a U_0(u)^2(1+vu+wu^2).
\]
Here $U_0(0)=1$, $\deg U_0\le6$ and $a\ne0$. Their difference is $2P_0-1$ of degree at most seven, so $U_0$ is the degree-six truncation of $\sqrt{(1+Lu)/(1+vu+wu^2)}$. The odd-multiplicity part of $P_0^2-\Nm_x(s)$ must have degree six. This gives a short finite test of the canonical alternative: at $29$ the two simple centres over one are rational, so $v^2-4w$ must be a square or zero. Normalize $L=0$ or $1$ by scaling $u$. For the $24360$ choices of $(L,v,w,a)$ satisfying these constraints, direct enumeration finds none with the required odd-multiplicity part. This also excludes a canonical pole pair in characteristic zero: canonical linear equivalence specializes, the centres remain distinct by the good normalized model, and the canonical projection has good reduction in odd characteristic.

In the noncanonical case, the pushed-forward divisors specify homogeneous forms of degree fourteen. Keep their factors before cancellation: the numerator of $\Nm_x(s)$ has support $13x(A)+x(B_0)$, the numerator of $\Nm_x(s-1)$ is a square of degree six times a quadratic, and the common pole form is supported at $7x(C_1)+7x(C_2)$. This description allows projection coincidences and even Weierstrass centres. Normalize $x(A)=\infty$ and $x(C_1),x(C_2)=\sqrt{13},-\sqrt{13}$, which is a ground-field coordinate since the last two centres are conjugate. In this coordinate the forms dehomogenize to $N,U^2V,D$, with degrees $1,12+2,14$ in the recovered solution and $D=(x^2-13)^7$. The two norm identities become
\begin{equation}\label{l13:eq:norm-identities}
 s\bar s=N/D,\qquad (s-1)(\bar s-1)=U^2V/D,
\end{equation}
where the bar is hyperelliptic conjugation. Subtracting them gives $Ds^2-Ks+N=0$ with $K=D+N-U^2V$. Its discriminant has the form $H_0^2f$ with $H_0$ monic of degree eleven. There are twenty-two variables, the coefficients of $N,V$ and the nonleading coefficients of the monic $U,H_0$. Require the remainder of $K^2-4DN$ modulo $H_0^2$ to be zero. This eliminates the sextic from the unknowns. Projected multiplicities by themselves do not certify the individual ramification orders; the separate smooth-curve checks below are needed.

\subsection{Finite reconstruction and the marked lift}\label{l13:sec:finite-seed}
We use the place $(43,\lambda-28)$, where Table~\ref{l13:tab:counts} gives $45,1823$ line points in the first two residue fields. The two pole centres are rational there. The odd first count implies that a rational Weierstrass point exists, by pairing points under the hyperelliptic involution. With that point at infinity, use a monic quintic model, translate to remove its quartic term, and enumerate its four remaining coefficients. Scaling the abscissa acts on them by the weights $2,3,4,5$ of a square. This enumeration includes every curve with a rational Weierstrass point: a quintic of leading coefficient $a$ can be made monic by scaling the abscissa and ordinate by $a,a^3$. Retaining orbit representatives and testing the two known point counts leaves $72$ quintics before testing smoothness.

For each smooth candidate, enumerate every possible ordered distinct pair $A,B_0$ and unordered pair of distinct rational pole centres disjoint from them. Test $13A+B_0\sim7C$ in the reduced Jacobian. For every match, choose an affine chart $x=1/(x_{\rm old}-d)$ with the quintic taking a nonsquare value at $d$, so all the rational points occur at finite abscissae. With denominator $D_0=((x-x(C_1))(x-x(C_2)))^7$, a numerator $P_0+Q_1y$ of degrees at most fourteen and eleven must vanish as a section of fourteen times a canonical fibre along
\[
 13A+B_0+7\iota C_1+7\iota C_2.
\]
This remains valid for projection coincidences. Use the ordinate expansion at an ordinary point; at a Weierstrass centre of requested order $h$ the invariant and anti-invariant parts have respective vanishing orders at least $\lceil h/2\rceil$ and $\lfloor h/2\rfloor$ in the abscissa parameter. These twenty-eight linear conditions have a one-dimensional solution space when the divisor relation holds. Test every nonzero scalar for the resulting function against the independently determined marked fibre counts. A point with vanishing denominator may be omitted in this rejection test, which only weakens it. The enumeration has exactly two remaining maps, exchanged by $y\mapsto-y$, with underlying quintic
\begin{equation}\label{l13:eq:seed}
 y_0^2=x_0^5+2x_0^3+25x_0^2+9x_0+31\quad\pmod {43}.
\end{equation}
For $d=4$ the four marked abscissae in the reciprocal chart are $19,38,12,34$. In this order the ordinates of the two surviving configurations are
\[
 (30,5,29,5)\quad\text{and}\quad(13,38,14,38).
\]
Negating the ordinate interchanges the configurations and carries one map to the other over the ordered base. The reciprocal coordinate in terms of the normalized abscissa $x$ below is
\[
 j(x)=\frac{19x+2}{x+19}\quad\text{over }\F_{43}.
\]
Indeed $j(\infty)=19$, $j(20)=12$ and $j(-20)=34$. Substituting $j$ and clearing the pole divisor gives $N=21x+15$ in the special fibre. The full coefficient comparison is made below. The marked reduction belongs to this exhaustive list, so it is the uniqueness of the surviving isomorphism class that identifies the cover.

For uniqueness it suffices to know the second count modulo $13$. A repeated eigenvalue gives either one or fourteen invariant lines, so the distinction between scalar and nonsemisimple Frobenius does not affect this congruence. Requiring $45$ points over $\F_{43}$ and a count congruent to $3$ modulo $13$ over $\F_{43^2}$ leaves $754$ smooth quintic representatives. For each choice of $A$ and the unordered pole pair, imposing vanishing along $13A+7\iota C_1+7\iota C_2$ leaves a residual divisor of degree one. A nonzero section thus determines $B_0$. Testing all nonzero scalings against the ordered fibre counts over $\F_{43}$ gives the same two maps.

To obtain the coefficients in characteristic zero, normalize the finite solution to $x(A)=\infty$, $x(C_1),x(C_2)=20,-20$, since $20^2=13$ modulo $43$. The Jacobian of the twenty-two norm equations has rank twenty-one. At the common root $u=18$ of $U,H_0,f$ in this special fibre a doubled zero of $s-1$ lies at a Weierstrass point. Impose that zero on the smooth curve, using the two extra unknowns $u,Y$:
\begin{align*}
 U(u)&=0,& Y^2&=f(u),\\
 K(u)+H_0(u)Y&=2D(u),&
 2Y(K'-2D'+H_0'Y)(u)+H_0(u)f'(u)&=0.
\end{align*}
In this system $f$ means the quotient of the polynomial division; the remainder equations impose the equality. The last condition is the tangent derivative of the fibre equation in direction $(2Y,f')$. The augmented matrix has rank twenty-four in its twenty-four unknowns. Using a unit minor, lift one digit at a time and check the remaining equations at each step. Recognition in the cubic field from $160$ digits gives the coefficients of Table~\ref{l13:tab:coefficients}. The numerical or $43$-adic recognition is only a means of finding the polynomials; the following exact certification does not depend on its success criterion. For background on Belyi reconstruction methods see \cite{SV,KMSS,MSSV}.

\subsection{Certification of the equation and the arithmetic form}\label{l13:sub:auto330}
\begin{proof}[Proof of Theorem~\ref{l13:thm:model}]
The exact coefficient calculation gives the polynomial division in \eqref{l13:eq:model}, a square-free sextic with square leading coefficient, and the identities \eqref{l13:eq:norm-identities}. The polynomial $U$ is square-free and coprime to $V,H_0,f,D$; $V$ is separable and prime to $H_0,D$, with discriminant of square class $-1$. Also $K$ is prime to $D$. These are polynomial computations in $F[x]$.

At a root of $D$, the binary quadratic $Ds^2-Ks+N=0$ has a finite branch and a branch with exact pole order seven, since $K$ is a unit there. The two pole centres lie over $\pm\sqrt{13}$ and have ordinates $K/H_0$. At canonical infinity one value of $s$ is zero and the other is the nonzero leading coefficient of $K$; the norm has zero of order thirteen there, giving order thirteen at $A$. The remaining zero is simple. At a root of $U$ the two values of $s$ are distinct, since $H_0 f\ne0$ there; the order two is on a single sheet. At a root of $V$ the pushed-forward zero of $s-1$ is simple and its centre is defined over the projection field $F(i)$. The listed orders account for all ramification by Riemann--Hurwitz: $12+6+12=30=2g(H)-2+2\deg(s)$. This proves the passport and the branch fields in characteristic zero.

Reduction of the exact polynomials at $(43,\lambda-28)$ gives a representative of the unique isomorphism class over the ordered base found in Section~\ref{l13:sec:finite-seed}. At $x=18$ in the special fibre the fibre of the hyperelliptic projection consists of one ramification point of residue degree one. Since $U$ has a simple zero and $VD$ is a unit there, the norm of $s-1$ has order two. Hence $s-1$ has order two at the point itself.

The binary quadratic has no entire vertical fibre over a canonical abscissa (at roots of $D$ the constant $N$ is a unit, and the leading coefficient of $D$ is a unit in the reciprocal chart). The smooth sextic and the binary equation give the extended map across these charts by normalization. On the complement of the three branch sections the morphism is finite \'etale: the degree is the same and both special and generic maps are unramified. We use prime-to-$43$ specialization for the geometric fundamental group of a projective line with three disjoint sections over a strictly henselian trait, \cite[Exp. XIII, Cor. 2.9, \S2.10 and Cor. 2.12]{SGA1}. Both degree-fourteen actions have Galois closures of order prime to $43$ (their groups embed in $S_{14}$). Isomorphism of the special covers therefore identifies the geometric generic covers over the ordered base. This identifies the actual natural $\PSL_2(\Fp)$ representation and ordered trace-square class $9$, not simply a triple of the correct passport. The isomorphism over an algebraic closure descends by Lemma~\ref{l13:lem:rigidity}. It is thus the correct marked arithmetic cover of \eqref{l13:eq:folded-family}.

Substituting $s=1/(1-w^2)$ in the binary quadratic gives \eqref{l13:eq:endpoint-quartic}; conversely $y=(2Ds-K)/H_0$ recovers the original function field. By the scalar-twist comparison, normalization gives the actual marked endpoint line cover. Formation of the ordinary off-diagonal unordered pair scheme commutes with the base change. The odd-width branch sections described in Section~\ref{l13:sec:marking} and their normalizations give the connected quadratic pair cover. The genera follow from Table~\ref{l13:tab:partitions}.
\end{proof}

\section{Distinguished divisors and the lower Jacobian}\label{l13:sec:lower}
\subsection{Torsion and geometric simplicity}\label{l13:sub:auto342}
The nine orders in Table~\ref{l13:tab:counts} have greatest common divisor three. For a rational prime $\ell$ the $\ell$-primary rational torsion injects in reduction at a good place of residue characteristic different from $\ell$. The exceptional residue-characteristic primary parts at $29,41,43$ are excluded using other rows (for example $1701$ for $29$ and $1131$ for $41,43$). Thus $|B(F)_{\tors}|\mid3$. We do not determine the remaining possible rational $3$-torsion.

\begin{lemma}\label{l13:lem:simple}
The lower Jacobian $B$ and the threefold Prym $P$ are geometrically simple.
\end{lemma}
\begin{proof}
The two characteristic polynomials used are
\begin{align*}
 F_B(Z)&=Z^4+Z^3-13Z^2+43Z+1849 &&\text{at }(43,\lambda-28),\\
 F_P(Z)&=Z^6-6Z^5-5Z^4+68Z^3-205Z^2-10086Z+68921
 &&\text{at }(41,\lambda-27).
\end{align*}
The first follows from Table~\ref{l13:tab:counts}; the second is obtained in Section~\ref{l13:sec:prym-tors}. For each polynomial $F_0$ of degree $n$ exact factorization over $\Q$ verifies irreducibility. Form the ratio polynomial
\[
 \frac{\Res_Z(F_0(Z),t^nF_0(Z/t))}{(t-1)^n}.
\]
Its roots are the ordered ratios of distinct roots of $F_0$; the distinct irreducible factors have degrees $4,4$ and $6,12$, respectively, and all four are noncyclotomic. Here we list each factor only once, since reciprocal pairs of roots can give repeated ratios. Thus distinct roots remain distinct under every common positive power. Their powers are still a transitive Galois set, so the Frobenius polynomial remains irreducible over every finite extension of the residue field. A proper geometric abelian subvariety would be defined over some such extension, contradicting irreducibility. Good reduction then gives geometric simplicity in characteristic zero by specialization of abelian subvarieties, or of rational idempotents. The exact factors and cyclotomic tests are specified in the computational data.
\end{proof}

\subsection{A rational fourteenth part of the cusp difference}\label{l13:sub:auto362}
The nonzero class $Z_0=[B_0-A]$ satisfies $Z_0=7L_1$, where $L_1=[C-2A]$, by \eqref{l13:eq:sdiv}. If $Z_0$ were torsion then $L_1$ would be torsion of order dividing three; hence $Z_0=L_1$. This would give $A+B_0\sim C$. Two distinct equivalent effective degree-two divisors on a genus-two curve belong to its canonical pencil, by Riemann--Roch. The two pole centres have distinct canonical projections, a contradiction. Thus both classes are nontorsion. This proves nontorsion without using a canonical height computation.

There is a further rational division, arising from an ordinary point. Put $b_0=x(B_0)=-N(0)/[x]N$, $y_b=-K(b_0)/H_0(b_0)$ and $y_A=-\lc K$. The point
\begin{equation}\label{l13:eq:T}
 T=\left(6\lambda-5,\frac{-57347689\lambda^2-45574214\lambda+32343136}{17576}\right)
\end{equation}
lies on $H$ by direct substitution, and its parameter is
\[
 s(T)=\frac{310023\lambda^2-204869\lambda-648613}{1827904}.
\]
The parameter is ordinary, and $1-1/s(T)$ is nonsquare in $F$, as the exact number-field square test verifies. Hence this particular point has no rational endpoint lift.

\begin{proposition}\label{l13:prop:half-cusp}
Let $M=[T-\iota A]$. Then $2M=Z_0$. The classes
\begin{equation}\label{l13:eq:gens}
 G=M-3L_1,\qquad I=[\iota A-A]
\end{equation}
satisfy $2G=L_1$, $7G=M$, $14G=Z_0$.
\end{proposition}
\begin{proof}
Consider the function
\[
 g_T=\frac{y+y_b}{x-b_0}-y_A x^2+a_Tx+c_T
\]
with pole allowance $2K_H+B_0$. The sign cancels the top pole term at $A$. Put $g=y_b+(x-b_0)(-y_Ax^2+a_Tx+c_T)$; the polynomial $(g^2-f)/(x-b_0)$ has degree at most four. Choose $a_T$ to annul its quartic coefficient and $c_T$ to annul its cubic coefficient. These are two successive linear equations (the next terms in the expansion at $A$). With these exact coefficients, the remaining quadratic has nonzero leading coefficient and a repeated root $x(T)\ne b_0$; $-g(x(T))=y(T)\ne0$. At $\iota B_0$ the apparent pole is removable and the polynomial has nonzero value at $b_0$; at $B_0$ the pole is simple. The order-two pole at $\iota A$ remains. Thus as a section of $2K_H+B_0$ the effective zero divisor is $3A+2T$, by degree and the verified double zero at $T$. This proves $2(A+T-K_H)=B_0-A$ in the Jacobian. The other identities follow from $2M=7L_1$ and \eqref{l13:eq:gens}. The polynomial-square identity follows by substitution; the exact coefficients are in Appendix~\ref{l13:app:coeff}.
\end{proof}

The independence of a second and third direction will be useful both in descent and in saturation. Write $k_0=\lc K$, $y_0=y/k_0$, $f_0=f/k_0^2$, so $f_0$ is monic and the limits of $y_0/x^3$ at $A,\iota A$ are $-1,1$. In this chart put
\begin{align}
 u_Q(x)&=x^2+(-2\lambda^2-2\lambda+4)x+2\lambda^2+6\lambda+3,\notag\\
 v_Q(x)&=(80\lambda^2-184\lambda+60)x+8\lambda^2-24\lambda+52,\notag\\[-2pt]
 D_Q&:\ u_Q=0,\quad y_0=v_Q(x),\qquad Q=[D_Q-K_H].\label{l13:eq:Q}
\end{align}
The polynomial $u_Q$ divides $f_0-v_Q^2$ exactly. It is irreducible by reduction at $(41,\lambda-27)$, and prime to $f_0$; thus it gives an effective rational divisor of degree two, not two assumed rational points. The monic sextic used for this check is recorded in Appendix~\ref{l13:app:coeff}.

\subsection{Independent reduction witnesses}\label{l13:sec:independence}
The following calculation is independent of the true descent upper bound. At each of the three places in Table~\ref{l13:tab:independent}, the reduction order has the form $11c_v$, with $11\nmid c_v$. Multiplication by $c_v$ projects onto the order-eleven subgroup up to a unit. Use the good odd-degree chart $z=1/(x-r),Y=z^3y$ with a simple rational Weierstrass abscissa $r$ in the residue field. The reference is the Weierstrass point at the infinity of this chart. The pole ordinates are selected by $K/H_0$ and the cusp by $y_A=-\lc K$. The reduced Mumford computations give the projected values, using the projected $G$ as generator in the first and third rows and $I$ in the second.
\begin{table}[htbp]
\centering
\begin{tabular}{lrrrrrr}
\toprule
Place & $r$ & $|B(k)|$ & $c_v$ & $G$ & $I$ & $Q$\\
\midrule
$(41,\lambda-27)$ & 19 & 1716 & 156 &1&2&4\\
$(43,\lambda-35)$ & 42 & 2079 & 189 &0&1&5\\
$(97,\lambda-67)$ & 0 & 8448 & 768 &1&3&1\\
\bottomrule
\end{tabular}
\caption{Order-eleven projection coordinates of the three classes.}\label{l13:tab:independent}
\end{table}
The determinant of the last three columns is $3\pmod {11}$. A dependence modulo torsion could be written with relatively prime integer coefficients; projecting to these three groups would force all coefficients divisible by eleven. Possible rational torsion is killed because its order divides three. This proves independence and $\rk B(F)\ge3$. It proves also that the three classes inject modulo eleven into the quotient of the Mordell--Weil group by eleven, modulo torsion. Once the rank upper bound is established in Section~\ref{l13:sec:descent}, the subgroup $\Gamma=\langle G,I,Q\rangle$ is consequently of index prime to eleven modulo torsion. The reduction of the three classes uses the exact quadratic divisor in \eqref{l13:eq:Q}; the reductions of $G,I$ are also checked by independent polynomial arithmetic.

\section{The true two-descent and the rank theorem}\label{l13:sec:descent}
For this even-degree model a computation of the $x-\vartheta$ image modulo ground-field scalars gives only a two-dimensional space. The distinction between that image and the true $2$-Selmer group is essential: the class $I$ maps to the identity in the former. We give the local and global calculations with the kernel term retained. The same number-field arithmetic will also bound the polarization Selmer group of the Prym.

\subsection{The Weierstrass algebra and the supported square classes}\label{l13:sub:auto418}
Put $A_f=F[\vartheta]=F[x]/(f)$ and let $\Delta$ be its six embeddings over $F$. The sextic is irreducible, and the absolute field has degree eighteen, signature $(6,6)$, and absolute discriminant $2^{24}7^{12}13^{11}$. An absolute polynomial and the coordinate conventions are in Appendix~\ref{l13:app:descent}. Use the modules
\[
 M_f=\mu_2^\Delta,\qquad M_f^0=\ker(N:M_f\to\mu_2),\qquad
 W=B[2]=M_f^0/\mu_2
\]
with the diagonal sign group in the denominator. In terms of the six geometric Weierstrass points the last module is the even subsets modulo complementation. Its Weil pairing on subsets $D_1,D_2$ is $(-1)^{|D_1\cap D_2|}$. We use the even-degree explicit descent of \cite{PS} (see also \cite{Stoll}). The exact sequences
\begin{equation}\label{l13:eq:coho-sequences}
 0\to M_f^0\to M_f\xrightarrow{N}\mu_2\to0,
 \qquad 0\to\mu_2\to M_f^0\to W\to0
\end{equation}
will account for both the square-norm condition and the possible kernel of the map from true to fake descent classes.

Let $\Sigma$ be the set of finite places above $2,7,13$. It has five elements. Lemma~\ref{l13:lem:good} supplies good reduction outside $\Sigma$. At a good odd place the true Kummer image is unramified, by the finite \'etale multiplication-by-two map on the abelian scheme and Lang's theorem. A global true Selmer class lifts to $H^1(F,M_f^0)$: the obstruction lies in $\operatorname{Br}(F)[2]$ by \eqref{l13:eq:coho-sequences}. Locally the class is a Jacobian Kummer class, so its obstruction is zero by the explicit descent with rational reference $A$. The local--global theorem for the Brauer group makes the global obstruction zero. A lift gives a square class of square norm in $A_f^\times/A_f^{\times2}$, considered modulo scalars. Its image in that quotient is independent of the lift. The kernel of this passage on liftable true classes has dimension at most one. Indeed, if the $A_f$ coordinate is scalar, remove that scalar via the second sequence in \eqref{l13:eq:coho-sequences}. The remaining lift is in the image of $\mu_2(F)/N\mu_2(A_f)(F)$, by the first sequence.

At an odd good place an unramified true class has an unramified lift in the corresponding unramified cohomology groups (the residue Galois group has cohomological dimension one). Comparing with the chosen global lift shows that its local valuations are even modulo a scalar. The algebra is unramified there. Class number one for $F$ permits a single global scalar adjustment to make the valuations even away from $\Sigma$. Conversely two such representatives differing by a scalar can be compared by a scalar supported on $\Sigma$, modulo squares. This is because the ramification indices away from $\Sigma$ are one. We may therefore use the supported square-class spaces of the two fields.

The exact number-field computation gives class number one for both $F$ and $A_f$. In the degree-eighteen field there are twelve independent unit square classes (including the torsion unit) and twelve distinct primes over $\Sigma$. In $F$ there are three unit square classes and five primes over $\Sigma$. We use principal generators of these primes. The class group calculation uses \texttt{bnfcertify} with the class number one calculation; the actual class group is a quotient of the certified group, so this suffices unconditionally for triviality. Unit square-class independence is certified by quadratic residue characters at small good primes and gives spanning by Dirichlet's unit theorem. For the ordered generators $u_1,\ldots,u_{24}$ of Appendix~\ref{l13:app:descent}, number the supported primes by $\mathfrak P_j=(u_{12+j})$ for $1\le j\le12$. Then $v_{\mathfrak P_i}(u_{12+j})=\delta_{ij}$. This yields spaces of dimensions $24$ and $8$, respectively. Restriction of the eight scalar classes has rank eight, checked by a separate residue-character calculation. The norm matrix from the degree-eighteen field to the cubic field has rank six. Thus its kernel has dimension eighteen; the scalar space is contained in that kernel.

\subsection{Local Kummer images}\label{l13:sec:local-descent}
The relative factor degrees, invariant dimensions and required local Kummer dimensions are as follows. In this table $W=B[2]$; the local cohomology groups have their local Tate pairings induced by the Weil pairing. The Kummer images are maximal isotropic.
\begin{table}[htbp]
\centering
\begin{tabular}{lcrrr}
\toprule
Place & Factor degrees & $\dim W(F_v)$ & $\dim H^1(F_v,W)$ & Kummer dim.\\
\midrule
$2$ & $2,4$ &1&14&7\\
$7$ & $1,1,4$ &1&2&1\\
$(13,\lambda-3)$ & $2,2,2$ &2&4&2\\
$(13,\lambda-5)$ & $1,1,4$ &1&2&1\\
$(13,\lambda-6)$ & $6$ &0&0&0\\
Each real place & $1,1,2,2$ &2&0&0\\
\bottomrule
\end{tabular}
\caption{True local $2$-cohomology and Kummer dimensions.}\label{l13:tab:local-kummer}
\end{table}
A nonzero element of $W$ has a unique two-element representative, so rational nonzero elements correspond to invariant pairs of the six roots. This gives the invariant dimensions. Local Euler characteristic and self-duality give the finite-place cohomology dimensions; at the dyadic place $[F_v:\Q_2]=3$ contributes twelve to the Euler characteristic calculation. At each real place a signed Sturm calculation gives exactly two real roots, and $\dim H^1(\mathbf R,W)=2\dim W(\mathbf R)-4=0$. The local Kummer dimensions follow by local duality, or by the index of multiplication by two on the local group.

Use point differences $[P_b-A]$ on $H$, with abscissae
\begin{equation}\label{l13:eq:local-witnesses}
\begin{array}{c|l}
 v&b\\ \hline
 2&-39,-38,-37,-35,-33,-11\lambda^2+5\lambda+4\\
 7&-38\\
 (13,\lambda-3)&-39,-37\\
 (13,\lambda-5)&-38.
\end{array}
\end{equation}
For each witness the appropriate local square test verifies $f(b)$ is a square. The square-class tests use valuation parity and the unit group modulo $\p^{2v(2)+1}$, with the normalization $v(\p)=1$. At dyadic places all six indicated rows are independent in the square-class quotient modulo scalars. The seventh true row is $I$. Indeed the dyadic algebra has factors of degrees two and four, and the restriction of base square classes to the product has full rank five. Thus there is no common quadratic subextension of the two factors. By the even-degree kernel criterion of \cite[Theorem 11.3]{PS}, $I$ gives the nonzero true kernel direction. The six rows and $I$ attain the full dimension seven. At the odd places in \eqref{l13:eq:local-witnesses} the indicated rows attain the true dimension, so the local fake coordinate is injective on the Kummer image there. The other exceptional and real places in Table~\ref{l13:tab:local-kummer} have zero cohomology. This proves the needed local Kummer containment (in fact equality) for the genus-two descent.

\subsection{The global upper bound}\label{l13:sub:auto469}
For the global supported square classes, at each finite place in Table~\ref{l13:tab:local-kummer} impose that their localization lies in the span of the local scalar columns and the Kummer rows of \eqref{l13:eq:local-witnesses}. The local maps are calculated in the relative factor algebras by valuation parity and unit coordinates. More explicitly, let $A_v$ be the matrix of local scalar columns, $C_v$ the matrix of local point evaluations, and $D_v$ the localization matrix of the twenty-four global generators. If $N_f$ denotes the norm matrix, the conditions are
\begin{equation}\label{l13:eq:fake-matrix}
 N_f x=0,\qquad L_v D_v x=0,
 \quad\text{where the rows of }L_v\text{ span }
 \ker([A_v\ C_v]^{\mathsf t})^{\mathsf t}.
\end{equation}
The norm equations on $\F_2^{24}$ have rank six. Adjoining the local equations at $2$ raises the rank to twelve, and adjoining those at $(13,\lambda-3)$ raises it to fourteen. The other local equations do not increase the rank. Thus the local conditions impose eight independent equations on the eighteen-dimensional norm kernel. The resulting space has dimension ten and contains the eight independent scalar columns. Its quotient by these columns has dimension two and contains the fake Selmer image. Omitting the condition at seven leaves the same space, whose image at seven modulo scalars has dimension one. Appendix~\ref{l13:app:descent} records the ranks and a row basis. The ordered supported generators and local square-class evaluations specifying the matrix are given in the computational data. For this upper bound, one need not show that every class in this space lifts to a true Selmer class.

By the at-most-one-dimensional kernel of the passage from true to fake classes, this proves $\dim\Sel^{(2)}(B/F)\le3$. As $B(F)[2]=0$ by the torsion bound, we obtain $\rk B(F)\le3$. In conjunction with Table~\ref{l13:tab:independent} this already proves the exact rank and the vanishing of $\Sha(B/F)[2]$. We next identify the true basis explicitly, which gives the integral information used below.

\subsection{The signed descent and the three true classes}\label{l13:sub:auto480}
On the monic even-degree chart $y_0^2=f_0$ the signed coordinates of a lift can be taken as pairs $(a,m)$ with $N(a)=m^2$, modulo
\begin{equation}\label{l13:eq:signed}
 (a,m)\longmapsto(acb^2,mc^3N(b)),\qquad
 c\in F^\times,\quad b\in A_f^\times .
\end{equation}
They describe the liftable true classes in the explicit descent, with the first coordinate modulo scalars being the fake class. For a degree-zero divisor use evaluation of $x-\vartheta$ and $y_0$, with the leading values at infinity. To see the signed formula, choose a geometric half represented by $D'$ of the class represented by $D_1$, and a function with divisor $2D'-D_1$, after moving away from the Weierstrass support. Reciprocity for $x-\vartheta_i$, whose divisor is $2W_i-K_H$, expresses square roots of the adjusted first evaluations in terms of its evaluation at $D'$ and the function's evaluation at $W_i$. Their product is the adjusted evaluation of $y_0$, by its divisor $\sum_i W_i-3K_H$. Modulo the common sign the resulting cocycle is the even-subset Weil-pairing description of the $2$-Kummer class. Moving across infinity gives the same coordinates via the tame-symbol formula, with scalar corrections of powers one and three as in \eqref{l13:eq:signed}. In the monic chart the leading values of $x-\vartheta$ at the two infinities are one, and those of $y_0$ are their respective signs. This is the true descent of \cite[\S11]{PS}, applied with the rational divisor reference used here.

Put $t_0=x(T)=6\lambda-5$, and $m_C=y_0(C_1)y_0(C_2)$ at the selected pole centres. In the signed coordinates the following representatives are obtained:
\begin{equation}\label{l13:eq:true-reps}
\begin{array}{c|cc}
 &a&m\\ \hline
 G&(t_0-\vartheta)(\vartheta^2-13)&y_0(T)m_C\\
 I&1&-1\\
 Q&u_Q(\vartheta)&-\Res(u_Q,v_Q).
\end{array}
\end{equation}
For $G$, evaluate $M-3[C-2A]$ and multiply the first coordinate by the square $(\vartheta^2-13)^4$; the signed norm transforms as in \eqref{l13:eq:signed}. For $Q$ the norm expression is the product of the ordinates on the quadratic divisor divided by the two leading values at infinity. The three signed norm identities are exact; the signed coordinates $m$ are also listed in Appendix~\ref{l13:app:descent}.

The global kernel is nonzero: it is generated by the true class of $(1,-1)$. To check this independently of the dyadic witness, the irreducible sextic field $A_f$ has no quadratic $F$-subfield. Such a subfield would be unramified outside $\Sigma$ and give a nontrivial supported scalar class becoming square in $A_f$, contrary to the injective scalar restriction just verified. For an irreducible sextic, splitting into two conjugate cubics over a quadratic extension is equivalent to containing this quadratic subfield. The even-degree kernel criterion \cite[Theorem 11.3]{PS} now makes $I=K_H-2A$ nonzero in true cohomology. Thus the kernel on the relevant classes has dimension one.

In the ordered twenty-four-element supported basis, the nonzero indices of the fake vector of $G$ are $2,8,9,10,12$. A lift of the other quotient generator has indices $4,5,6,8$. The localization calculation and the eight scalar columns verify that these two vectors are independent modulo the scalar space. Substitution of the exact polynomial $u_Q$ gives the latter generator modulo scalars and squares (a nonzero component in that direction is the needed test). Hence $\delta_2(G),\delta_2(I),\delta_2(Q)$ are independent in the true group. They attain the upper bound three. The Kummer exact sequence
\[
 0\longrightarrow B(F)/2B(F)\longrightarrow \Sel^{(2)}(B/F)
 \longrightarrow \Sha(B/F)[2]\longrightarrow0
\]
gives the asserted true basis and vanishing without a finiteness hypothesis on $\Sha$. It also proves that $\Gamma$ is $2$-saturated modulo torsion. The torsion order is odd, so this is precisely the index statement at two. Together with Lemma~\ref{l13:lem:simple} and Section~\ref{l13:sec:independence}, this proves all assertions of Theorem~\ref{l13:thm:rank} except the three further saturation primes, proved in Section~\ref{l13:sec:saturation}.

For completeness, the true local restrictions of the basis are in Table~\ref{l13:tab:true-local}. At two the basis consists of the six rows of \eqref{l13:eq:local-witnesses} in their displayed order followed by $I$. To specify the dyadic ordinates, write $f_0(b)=2^v u$ with $u$ a unit. Among the roots $a_0+a_1\lambda+a_2\lambda^2$ of $u$ modulo eight, with $0\le a_j<8$, choose the one minimizing $i=a_0+8a_1+64a_2$. Take the square root of $u$ congruent to this choice modulo four and multiply by $2^{v/2}$. In the order of \eqref{l13:eq:local-witnesses} the pairs $(v,i)$ are
\[
 (6,129),\ (0,17),\ (6,88),\ (6,1),\ (6,72),\ (0,137).
\]
 At the odd places the indicated order of abscissae specifies the basis and ordinate sign is immaterial because $I$ restricts to zero there. To obtain the final dyadic coordinate, express the fake evaluation in the six rows modulo a scalar, divide by that representative, and solve the square equations in both dyadic factors. Compare the relative norm of the root with the signed coordinate modulo four. The error is controlled by the local valuations, and changing either square-root sign has no effect on its norm because both factors have even degree. This verifies the signed true class, not just its fake evaluation.
\begin{table}[htbp]
\centering
\begin{tabular}{lccc}
\toprule
Place & $G$ & $I$ & $Q$\\
\midrule
$2$ & $0100100$ & $0000001$ & $0001011$\\
$7$ & $1$ & $0$ & $1$\\
$(13,\lambda-3)$ & $10$ & $00$ & $11$\\
$(13,\lambda-5)$ & $1$ & $0$ & $0$\\
$(13,\lambda-6)$ and real places & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\caption{Coordinates of the three true Kummer classes in the verified local bases.}\label{l13:tab:true-local}
\end{table}
At the remaining good odd places these restrictions are unramified. The formula \eqref{l13:eq:true-reps} gives their specialization there. This calculation concerns the lower Jacobian; it does not determine all local images of the two Prym isogenies.

\section{The connected Prym and its dual tower}\label{l13:sec:prym}
\subsection{Polarizations and their kernels}\label{l13:sub:auto527}
The double cover $\pi:X\to H$ ramifies at four geometric points. Pullback $\pi^*:B\to J(X)$ is injective: its kernel is killed by two, and any nontrivial class in that kernel over an algebraic closure would give an \'etale quadratic extension of the function field of $H$ becoming split in the ramified quadratic extension defining $X$. This is impossible. The dual map $\pi_*$ consequently has connected kernel $P$ of dimension three. Under the principal polarization of $J(X)$ the orthogonal complement of $P$ is $\pi^*B$, and their scheme-theoretic intersection is $\pi^*B[2]$. Thus the restricted polarization satisfies
\begin{equation}\label{l13:eq:prym-pol}
 \ker\lambda_P=\pi^*B[2],\qquad \deg\lambda_P=16,
 \qquad \operatorname{type}(\lambda_P)=(1,2,2).
\end{equation}
Here the elementary divisors divide two and the product of their squares is sixteen. The map $1-\tau$ for the deck involution $\tau$ factors through the quotient $J(X)/\pi^*B=P^\vee$ and acts by two on $P$. The resulting complementary isogeny $\mu_P$ satisfies $\mu_P\lambda_P=[2]$, and has degree $2^6/16=4$.

Let $W_X$ be the four ramification points of $\pi$, written $r_A,r_{B_0},r_+,r_-$. The complementary kernel is the module of even subsets of $W_X$ modulo the full set. Indeed, an even subset $D$ maps to the class of $\sum_{r\in D}r-\pi^*D_0$ in $J(X)/\pi^*B$ for a divisor $D_0$ of degree $|D|/2$ on $H$ over an algebraic closure. Changing $D_0$ changes it by a pullback. The group law is symmetric difference since $2r=\pi^*(\pi(r))$. The total ramification divisor is the pullback of the line bundle defining the double cover, so complementation has the same image. To see injectivity, consider the signs of a $\tau$-linearization of an invariant line bundle at its four fixed points, defined up to simultaneous change of sign. A pullback has all signs equal in its natural linearization. The line bundle of a fixed point changes the sign exactly at that point, by the local coordinate on which the involution acts by minus one. Thus only the empty or full subset can map to a pullback. The two groups have order four, so the map identifies the kernel. The Galois action fixes $r_A,r_{B_0}$ and permutes $r_+,r_-$ through the nontrivial quadratic character of $F(i)/F$. It fixes one nonzero partition and exchanges the other two. These two exchanged vectors give an induced basis, proving
\begin{equation}\label{l13:eq:mu-kernel}
 \ker\mu_P\simeq\Res_{F(i)/F}\mu_2,
 \qquad H^1(F,\ker\mu_P)\simeq F(i)^\times/F(i)^{\times2}.
\end{equation}
In particular $P^\vee(F)[\mu_P]$ has dimension one over $\F_2$.

\subsection{The explicit bigonal construction}\label{l13:sec:bigonal}
The dual Prym has a particularly useful geometric model. Apply the bigonal construction to the two double covers $X\to H\to\mathbf P^1_x$. The construction and polarized duality go back to Pantazis \cite{Pan}; cf. \cite[\S3.4]{Laga} for an explicit arithmetic application in dimension two. In the present case both the equations and the isomorphism over $F$ follow from the marked tower.

Let $w_1,w_2$ be square roots of $d=1-1/s$ on the two hyperelliptic sheets. The quartic \eqref{l13:eq:endpoint-quartic} gives
\[
 w_1^2+w_2^2=(2N-K)/N,\qquad w_1^2w_2^2=U^2V/N.
\]
Record the product by $v^2=NV$ with $w_1w_2=Uv/N$, and the sum by $z_1=N(w_1+w_2)$. Its square is $(N+Uv)^2-ND$, giving \eqref{l13:eq:bigonal}. The cubic $NV$ is separable, so $\mathcal E$ is elliptic with its unique point at infinity as origin. The six Weierstrass abscissae of $H$ are disjoint from the four projected branch abscissae of $X/H$ (the root of $N$, the two roots of $V$, and infinity). At a Weierstrass abscissa the inertia exchanges the two $H$-sheets, fixes two of the four choices of one lift above each sheet, and exchanges the other two choices. The product label is preserved. Hence exactly one point of $\mathcal E$ there ramifies in $Z$. At one of the four branch projections of $X/H$, inertia changes one choice and exchanges the product labels. Each orbit of choices has the same width as its product orbit. These four projections are the branch locus of $\mathcal E\to\mathbf P^1_x$ and give no extra branch of $Z/\mathcal E$. Thus $Z\to\mathcal E$ has six geometric ramification points, $g(Z)=4$, and its connected Prym $P'$ has dimension three. This calculation uses the normalized covers, not the zeros of a possibly singular plane radicand.

\begin{proposition}\label{l13:prop:dual}
The bigonal incidence induces an isomorphism $\bar\Phi:P^\vee\to P'$ over $F$. Under the dual identifications its restricted polarization is $\mu_P$.
\end{proposition}
\begin{proof}
Write $J_X=J(X)$, $J_Z=J(Z)$, and let $\Phi:J_X\to J_Z$ send an endpoint sheet to the sum of the two choices containing it. Its transpose selects the two endpoint sheets of a choice. Summing over both endpoint lifts of an $H$-sheet gives the complete $Z$-fibre, and the norm of the image of any sheet to $\mathcal E$ is a full fibre over $x$. Thus $\Phi$ kills $\pi^*B$ and has image in $P'$. The transpose kills the pullback of $J(\mathcal E)$ and has image in $P$. The composite on one endpoint sheet is twice that sheet plus the two lifts of its opposite hyperelliptic sheet. On Jacobians the latter term factors through $\pi_*$, so the composite is $[2]$ on $P$. These identities, proved off the branch locus, hold on compact Jacobians by moving degree-zero divisors.

Write $j,j'$ for the Prym inclusions and $q,q'$ for their dual quotients under the principal polarizations. Factor $\Phi=j'\bar\Phi q$. The composite identity restricted to $P$ gives
\begin{equation}\label{l13:eq:dual-equality}
 \bar\Phi^\vee\lambda_{P'}\bar\Phi\lambda_P=[2].
\end{equation}
As in \eqref{l13:eq:prym-pol}, the restricted polarization kernel for $P'$ is the pullback of $\mathcal E[2]$. Thus $\lambda_{P'}$ has degree four and type $(1,1,2)$. Equation \eqref{l13:eq:dual-equality} makes $\bar\Phi$ an isogeny, of degree whose square is $2^6/(16\cdot4)=1$. It is therefore an isomorphism, defined by the correspondence over $F$, and \eqref{l13:eq:dual-equality} identifies the complementary polarization. This proves the assertion without having to choose a geometric identification and descend it separately.
\end{proof}
The elliptic kernel is described by the roots of $NV$: one is rational over $F$ and the other two form a conjugate pair with splitting field $F(i)$. It gives the same module \eqref{l13:eq:mu-kernel}. This second realization is important for descent, since evaluating the norm of an actual rational lift to $J_Z$ gives an elliptic square-class calculation instead of a degree-eighteen algebra calculation.

\subsection{Rational torsion in the threefold}\label{l13:sec:prym-tors}
On $X$ write $D_0,D_1$ for the complete reduced fibres above $t=0,1$. Then
\begin{equation}\label{l13:eq:delta7}
 \divi(t/(t-1))=7(D_0-D_1),\qquad \delta_X=[D_0-D_1]\in P(F).
\end{equation}
The class is nonzero even geometrically. If it were principal, $t/(t-1)$ would be a seventh power up to a constant in $\overline F(X)$. The resulting cyclic degree-seven intermediate field would give a quotient of the geometric projective frame group $\PSL_2(\Fp)$, contradicting simplicity. Both reduced fibres push forward to $C$, so the class belongs to the connected norm kernel. This proves its exact order seven. The same argument gives exact order seven for the difference of reduced pair fibres on $S$; its incidence image on $X$ is $13\delta_X$, since each of the two line centres occurs six times from same-orbit branches counted with multiplicity and seven times from cross-orbit branches. This is a distinguished-fibre torsion identity, not an assertion that all degree-zero boundary classes are torsion.

There is also a rational class of order two:
\begin{equation}\label{l13:eq:epsilon}
 \eps=[r_{B_0}-r_A]-\pi^*M.
\end{equation}
Its norm is $Z_0-2M=0$ by Proposition~\ref{l13:prop:half-cusp}. Doubling gives zero by ramification. It is nonzero, because the signs of the involution-linearized line bundle of $r_{B_0}-r_A$ are minus exactly at those two points, up to a common change of sign. It cannot be a pullback. The two classes give a cyclic subgroup of order fourteen.

For the upper bound on torsion, use the isogeny $J(X)\sim B\times P$ and good reduction. The counts on $X$ are obtained from the sextic and \eqref{l13:eq:fold}: at ordinary parameters each line point contributes $1+\chi_2(1-1/s)$, using the normalized boundary branches separately. At $D=0$ with $K\ne0$ the binary quadratic distinguishes the finite value $N/K$ from the pole. If $D=K=0$ and $N\ne0$ at a Weierstrass centre, use the unique pole sheet. The two rational parabolic centres, the two order-seven line fibres and the actual half-fibre line counts give the other contributions. This yields Table~\ref{l13:tab:prym-counts}, using the exact normalized model at each place.
\begin{table}[htbp]
\centering
\begin{tabular}{rrrrrr}
\toprule
$q$ & $m$ & $N_1(X)$ & $N_2(X)$ & $N_3(X)$ & $|P(k)|$\\
\midrule
29&11&48&948&24192&35840\\
29&22&38&996&24062&25872\\
29&26&38&900&24260&26544\\
41&4&40&1784&68080&66640\\
41&11&56&1744&68888&86912\\
41&27&36&1704&68820&58688\\
43&24&46&1924&80194&76832\\
43&28&38&1806&80156&67424\\
43&35&54&1906&81030&91168\\
\bottomrule
\end{tabular}
\caption{Endpoint counts and finite Prym orders at $(q,\lambda-m)$.}\label{l13:tab:prym-counts}
\end{table}
Put $t_i=N_i(H)-N_i(X)$, and $b=(t_1^2-t_2)/2$, $c=(t_1^3-3t_1t_2+2t_3)/6$. The Prym polynomial is
\[
 Z^6-t_1Z^5+bZ^4-cZ^3+qbZ^2-q^2t_1Z+q^3.
\]
The exact tests verify the integrality and all roots of $u^3-t_1u^2+(b-3q)u+2qt_1-c$ in the real interval $[-2\sqrt q,2\sqrt q]$. Evaluating the degree-six Prym polynomial at one gives $|P(k)|$. This also gives the polynomial used for $P$ in Lemma~\ref{l13:lem:simple}. The gcd of the nine orders is $112$, and the possible residue-characteristic primary parts are excluded at the other characteristics. Therefore $|P(F)_{\tors}|\mid112$. In the sequence $P[2]\xrightarrow{\lambda_P}\ker\mu_P$ the rational kernel is zero because $B(F)[2]=0$, and the target has just one rational nonzero point by \eqref{l13:eq:mu-kernel}. Consequently $P(F)[2]=\langle\eps\rangle$ and its $2$-primary torsion is cyclic. The known order-seven class and the finite upper bound give exactly the four possibilities in Theorem~\ref{l13:thm:prym}. We do not assert which one occurs.

\subsection{Descent through the two isogenies}\label{l13:sec:prym-descent}
We explain the descent bounds in Theorem~\ref{l13:thm:prym}. The first isogeny uses the same genus-two Weierstrass algebra as in Section~\ref{l13:sec:descent}, while the complementary isogeny uses the elliptic base of \eqref{l13:eq:bigonal}. The following norm calculation is useful in both directions; the arithmetic image of the norm must be distinguished from the geometric quotient.

\begin{lemma}\label{l13:lem:norm-lift}
Let $Y\to Y_0$ be a ramified double cover over a field $k$ of characteristic different from two, with connected Prym $A$ and polarization $\lambda_A$. Under the natural identification of $\ker\lambda_A$ with $J(Y_0)[2]$, the $\lambda_A$-Kummer class of a point of $A^\vee(k)$ which is the image of $D\in J(Y)(k)$ equals the true two-Kummer class of $\Nm D\in J(Y_0)(k)$.
\end{lemma}
\begin{proof}
Over a separable closure choose $e$ with $2e=\Nm D$. Then $D-\pi^*e$ has zero norm and maps to the given quotient point. Its connecting cocycle is the pullback of the cocycle of $e$, up to sign. The sign is immaterial at exponent two. A different rational lift changes the norm by a double. Conversely if such a lift has norm in $2J(Y_0)(k)$ it can be adjusted to a rational preimage in the Prym. No surjectivity on rational points of $J(Y)\to A^\vee$ is required.
\end{proof}
For an arbitrary quotient point the obstruction to having a rational Jacobian lift is in $H^1(k,J(Y_0))$. In the local calculations we use only rows arising from actual lifts. A full image is asserted only when those rows attain the dimension given by local duality. Partial spans give necessary orthogonality conditions, which can also give useful global Selmer upper bounds.

For $\lambda_P$ the kernel pairing is the $B[2]$ Weil pairing under $\pi^*$ (the inverse pairing from gluing in $J(X)$ is the same at exponent two). At the exceptional places, the cohomology dimensions in Table~\ref{l13:tab:local-kummer} also apply to this polarization kernel. At two the six abscissae of \eqref{l13:eq:local-witnesses} have endpoint lifts: for the chosen Hensel ordinate the quotient $(K+H_0y-2D)/(K+H_0y)$ is square. The square tests are made with termwise error of valuation greater than the leading valuation plus $2v(2)$; the unit square class is then fixed. The seventh true row is $I$, also a norm because $\iota A$ has a local endpoint lift. At $(13,\lambda-3)$ the two point differences at $-39,-37$ lift, and at $(13,\lambda-5)$ the one at $-38$ lifts. By Lemma~\ref{l13:lem:norm-lift} these rows give the true Kummer images of the polarization at these places. They attain the full dimensions. At $(13,\lambda-6)$ and at the real places cohomology vanishes. Good odd places have the unramified image for both isogenies and for multiplication by two on $B$. Thus the $\lambda_P$-Kummer images agree with the genus-two images everywhere except possibly at the prime over seven, where both have dimension one but the actual line for $P$ is not yet determined.

A true $\lambda_P$-Selmer class has a lifting obstruction in $\operatorname{Br}(F)[2]$ from \eqref{l13:eq:coho-sequences}. It vanishes wherever the class belongs to the genus-two Kummer image. Only the place over seven could remain; by Brauer reciprocity its invariant also vanishes. Hence the global lift exists. The global square-class bound of Section~\ref{l13:sec:descent}, with the local condition at seven omitted, applies. The norm kernel still has dimension eighteen, the equations from the remaining places have rank eight by the separate calculation in Appendix~\ref{l13:app:descent}, and the eight scalar columns and at-most-one-dimensional true kernel give
\begin{equation}\label{l13:eq:lambda-bound}
 \dim_{\F_2}\Sel^{\lambda_P}(P/F)\le18-8-8+1=3.
\end{equation}
This bound does not require determining the polarization Kummer line at seven. It uses the actual equality at the other places, not an assumption that a local fake image is the full true image.

For $\mu_P$, identify $P^\vee$ with $P'$ by Proposition~\ref{l13:prop:dual}, and use $L_i=F(i)$. Its signature is $(0,3)$, its absolute discriminant is $153664$, and it has class number one, as certified by the number-field calculation. There is one prime above two, one above seven and six above thirteen. The supported square-class space in $L_i$ has dimension eleven, with basis $i$, two fundamental units and eight prime generators. This is the subspace of \eqref{l13:eq:mu-kernel} unramified outside the places over $2,7,13$, before imposing the local Kummer conditions there. Appendix~\ref{l13:app:shapiro} records the basis. At the dyadic place the quadratic Shapiro algebra is a degree-six local field over $\Q_2$; over seven it is an odd-residue quadratic field, and at each place over thirteen it splits into two copies of $\Q_{13}$. The local ambient dimensions are therefore $8,2,4,4,4$, with respective Kummer dimensions $4,1,2,2,2$ by local duality for the polarization. At real places the cohomology is zero. In the induced basis of \eqref{l13:eq:mu-kernel} the cohomology pairing is
\begin{equation}\label{l13:eq:hilbert}
 (a,b)\longmapsto\prod_{u\mid v}(a,\sigma b)_u,
\end{equation}
where $\sigma$ is the nontrivial quadratic automorphism, interchanging the factors at a split place, and $(\ ,\ )_u$ is the local Hilbert symbol. Indeed the elliptic Weil pairing pairs the two induced basis vectors crosswise, and cup product and corestriction give \eqref{l13:eq:hilbert}.

In the elliptic base of \eqref{l13:eq:bigonal}, put $a_0=\lc(NV)$ and use monic coordinates $(\xi,\eta)=(a_0x,a_0v)$. Let $\beta$ be a root of $V$ in $L_i$. The quadratic coordinate of the elliptic Kummer class of a finite point away from its two-torsion is $\xi-a_0\beta$ modulo squares. The linear coordinate is determined by the norm. For a degree-zero divisor take the product with the divisor multiplicities, with leading evaluation one at the elliptic origin. Lemma~\ref{l13:lem:norm-lift} applies this evaluator to the norm of an actual rational divisor on $Z$. To use a point $Q_0\in Z(k)$ over the origin, check its existence first. At the origin $x$ has pole order two and the leading square class of the radicand of $Z$ is $\lc(V)(\lc(V)-1)$. A finite local lift can be certified as follows. At abscissa $b$ let $v_0$ approximate a chosen local square root of $N(b)V(b)$, put $h=N(b)+U(b)v_0$ and $c=h^2-N(b)D(b)$. At the places under consideration $v(2)\le1$. Take an integral valuation bound $e_0$ with $v(U(b)(v-v_0))\ge e_0>v(h)$. If
\[
 e_0+v(h)+v(2)>v(c)+2v(2),
\]
the actual radicand and $c$ have the same square class. Indeed, the terms in $2hU(b)(v-v_0)+(U(b)(v-v_0))^2$ have valuations at least $e_0+v(h)+v(2)$ and $2e_0$, respectively. Since $e_0\ge v(h)+v(2)$, the square test for principal units applies. Thus the norm evaluator and the local point tests need only certified finite local precision.

\begin{table}[htbp]
\centering\small
\begin{tabular}{l p{0.43\textwidth} rr}
\toprule
Place & Abscissae of verified witnesses & Rank & Required rank\\
\midrule
$2$ & $-335,-441\lambda^2/2-60\lambda+332$ &2&4\\
$7$ & none &0&1\\
$(13,\lambda-3)$ & no nontrivial row &0&2\\
$(13,\lambda-5)$ & $-346,-331$ &2&2\\
$(13,\lambda-6)$ & $-344$ &1&2\\
\bottomrule
\end{tabular}
\caption{Complementary-isogeny Kummer witnesses. A lower rank than the required one gives only necessary tests.}\label{l13:tab:mu-witness}
\end{table}
Table~\ref{l13:tab:mu-witness} uses degree-zero differences from an actual lift of the elliptic origin when it splits; at $(13,\lambda-3)$ a lift at $-350$ is used as a reference instead. The tested closed Weierstrass divisors at that place and at $(13,\lambda-6)$ give trivial classes. In those tests the normalized ramification point over a root of $f$ has $v=(D-N-U^2V)/(2U)$ and $z_1=0$. Taking the norm of the linear evaluator and dividing by the appropriate power of the reference evaluation implements the degree-zero condition for each even-degree divisor. These tests do not supply additional independent rows.

For every supported global class, local orthogonality to the witness rows is necessary. Using the basis of Appendix~\ref{l13:app:shapiro} and the pairing \eqref{l13:eq:hilbert}, the matrix of five equations is
\begin{equation}\label{l13:eq:mu-matrix}
 \begin{pmatrix}
 1&0&1&0&1&1&1&1&0&1&1\\
 0&0&0&1&0&0&0&0&0&0&0\\
 0&0&0&0&0&0&0&0&0&1&0\\
 1&1&0&1&1&0&1&0&1&0&0\\
 0&0&0&0&0&0&0&1&0&0&0
 \end{pmatrix}.
\end{equation}
The computational data give the square tests and Hilbert pairings used to check the local witnesses and the isotropy of their spans. At $(13,\lambda-5)$ the full rank proves maximality; the other exceptional places give necessary conditions only. The matrix has rank five, so
\begin{equation}\label{l13:eq:mu-bound}
 \dim_{\F_2}\Sel^{\mu_P}(P^\vee/F)\le6.
\end{equation}
No assertion that every local quotient point has a rational Jacobian lift is used in this bound.

Finally write $c_\lambda,c_\mu$ for the dimensions of the two rational isogeny cokernels. From $\mu_P\lambda_P=[2]$ the sequence
\begin{align*}
0\longrightarrow &P^\vee(F)[\mu_P]/\lambda_P(P(F)[2])\longrightarrow
 P^\vee(F)/\lambda_P P(F)\\
 \longrightarrow &P(F)/2P(F)\longrightarrow P(F)/\mu_P P^\vee(F)
 \longrightarrow0
\end{align*}
is exact. Here $B(F)[2]=0$ and both $P(F)[2]$ and $P^\vee(F)[\mu_P]$ have dimension one, so the first term is zero. Taking dimensions gives
\[
 \rk P(F)=c_\lambda+c_\mu-1\le3+6-1=8.
\]
This completes the proof of Theorem~\ref{l13:thm:prym}. The bound is not strong enough to give an annihilating form on the threefold at a single completion. The two known torsion classes contribute zero to its abelian logarithms.

\subsection{Anti-invariant differentials on the endpoint curve}\label{l13:sub:auto681}
For later use one can nevertheless describe the entire three-dimensional space of Prym differentials explicitly. Let $Z_1$ be the sum of the six width-two points of $H$ above $s=1$. The anti-invariant regular differentials on $X$ are
\begin{equation}\label{l13:eq:anti}
 \omega=\pi^*\eta/w,\qquad
 \eta\in H^0(H,\Omega_H^1(7A+B_0-Z_1)).
\end{equation}
If $d=(s-1)/s$ has odd order $r$ at a point, the order of this form upstairs is $2\operatorname{ord}\eta+1-r$; at an unramified point of order $2m$ it is $\operatorname{ord}\eta-m$. The divisor in \eqref{l13:eq:anti} follows, including the possible poles at $A,B_0$. It has total degree four after adding the canonical divisor, giving dimension three by Riemann--Roch. A convenient basis calculation uses
\[
 \eta=\frac{g(x)+h(x)y}{x-b_0}\frac{dx}{y},\qquad \deg g\le9,\quad\deg h\le6 .
\]
At $\iota A$ the coefficients of degrees nine through three must cancel in the numerator, since $dx/y$ and $1/(x-b_0)$ together have order two there. At $\iota B_0$ impose $g(b_0)-y_bh(b_0)=0$. At the six points of $Z_1$ impose
\[
 g+h(2D-K)/H_0\equiv0\pmod U.
\]
These fourteen linear equations in seventeen coefficients are precisely the pole and zero conditions; conversely multiplication by $(x-b_0)y/dx$ gives the indicated polynomial representation of any such section. The first fourteen columns, in the order $g_0,\ldots,g_9,h_0,\ldots,h_6$, form an invertible matrix. Set $h_4,h_5,h_6$ successively to the three unit vectors and solve. The coefficient matrices used in this rank calculation are specified in the computational data. Evaluation at the moving parabolic centre is a nonzero functional on the resulting space (it is nonzero when the pole order seven of $\eta$ at $A$ is attained). This supplies a basis for future arithmetic of the endpoint curve but not a proved Prym annihilator. In this article the point calculations will instead use the lower factor $B$ over all three completions.

\section{Incidence correspondences and local equations}\label{l13:sec:incidence}
We develop the local statements for a general line cover, to separate the normalized incidence calculation from the particular equations above. The flag correspondence and its Gram identity extend the correspondence calculations of \cite[Proposition 6.1 and \S6.2]{T3}; the local differential formula is the trace on the normalized charts. The usual symmetric-power Chabauty method \cite{SikSym} involves sums of sheet integrals; in our situation the equal-parameter curve is one-dimensional and its normalized branches must be retained individually.

\subsection{The incidence morphism and the Gram identity}\label{l13:sub:auto700}
We use the normalized flag and Abel sum of Section~\ref{common:geometry}, in particular Proposition~\ref{l13:prop:gram}. In its notation $Y$ denotes either of the two line curves below.

For the marked level-thirteen system denote the two incidence homomorphisms by $M_H:J(R)\to B$ and $M_X:J(S)\to J(X)$. Thus $M_H M_H^{\mathsf t}=[12]$. Compatibility with the quadratic fold is expressed by
\[
 \pi_* M_X=M_H(\pi_R)_*,\qquad M_X\pi_R^*=\pi^*M_H.
\]
The identities hold on ordinary divisor classes by selecting the sheets; moving divisors proves them on compact Jacobians. In particular, an annihilator on the lower Jacobian pulls back nontrivially to $R$, and no calculation of the rank of $J(R)$ is required.

\subsection{Normalized local trace formula}\label{l13:sec:trace}
\begin{proposition}\label{l13:prop:trace}
At a branch value with base parameter $t_1$, choose tame coordinates $x_1,x_2$ on two sheets with $t_1=x_1^{e_1}=x_2^{e_2}$. Put $L=\operatorname{lcm}(e_1,e_2)$, $u=L/e_1$, $v=L/e_2$. After splitting constants, a normalized ordered chart is
\[
 x_1=A_1 z^u,\quad x_2=A_2 z^v,\quad A_j^{e_j}=1,
 \qquad t_1=z^L.
\]
If the local expansions of a differential are $\sum c_k x_1^kdx_1$ and $\sum d_k x_2^kdx_2$, the trace coefficient of $z^{h-1}dz$ on the chart is
\begin{equation}\label{l13:eq:trace-coeff}
 \mathbf1_{u\mid h}\,u c_{h/u-1}A_1^{h/u}
 +\mathbf1_{v\mid h}\,v d_{h/v-1}A_2^{h/v},\qquad h\ge1.
\end{equation}
In \eqref{l13:eq:trace-coeff} a term is omitted when its indicator is zero. At one centre of index $e$ the non-diagonal ordered branches are $x_1=z,x_2=\xi z$, with $\xi\in\mu_e\setminus\{1\}$. The switch fixes an ordered branch exactly when $\xi=-1$. For that branch the quotient coordinate is $z_0=z^2$, with $t_1=z_0^{e/2}$, and the trace on the quotient is
\begin{equation}\label{l13:eq:exchange}
 j_s^*\omega=\sum_{j\ge0}c_{2j+1}z_0^j\,dz_0.
\end{equation}
At distinct centres the switch exchanges two ordered descriptions; an arithmetic automorphism exchanging the centres does not shorten the geometric ramification index. The formulas hold integrally in smooth tame charts after unramified splitting, when the leading coefficients of the power maps are units.
\end{proposition}
\begin{proof}
Write the power map at a centre as $t_1=a x_0^{e}(1+x_0 f_1(x_0))$. Adjoin an $e$-th root of $a$ and take the formal root of the principal unit to obtain $x_1$. At an odd or even auxiliary characteristic prime to $e$, with unit leading coefficient, this is possible after unramified splitting of the constant data and by formal Hensel lifting. Separate the two centres and factor $x_1^{e_1}-x_2^{e_2}$ into the $\gcd(e_1,e_2)$ binomial branches of coprime exponents $u,v$. On each factor the indicated substitution has image generated by $z^u,z^v$ up to units. The formal ring in $z$ is finite and normal over it and has the same fraction field by Bezout, giving the normalized chart. At a single centre the factor with $\xi=1$ is the diagonal, and the switch sends $\xi$ to its inverse. When $\xi=-1$ its invariant ring is the ring in $z^2$.

The differential of the Abel sum on the ordinary locus is the sum of the sheet differentials, by translation invariance. This equality extends by regularity on the normalization. Substitution gives \eqref{l13:eq:trace-coeff}. On the exchange branch the ordered differential is $\sum c_k(1+(-1)^{k+1})z^kdz$, and $dz_0=2z\,dz$ gives exactly \eqref{l13:eq:exchange}. In particular there is no residual factor of two in that formula. A change of uniformizer $z=\gamma z'+O(z'^2)$ multiplies a leading coefficient of order $m$ by $\gamma^{m+1}$. At a rational normalized branch a split tame parameter and a descended parameter differ by a unit change after the appropriate unramified extension, so the order and unit property descend. Arithmetic exchange of distinct centres is semilinear on the ordered chart and does not give a geometric quotient by $z\mapsto-z$.
\end{proof}
When the first sheet exponents are $m_1,m_2$, compare $u(m_1+1)$ and $v(m_2+1)$. The lower one controls the trace unless they are equal; at equality the sum in \eqref{l13:eq:trace-coeff} must be tested. A cancellation is followed by the first nonzero coefficient of that formula. At a connected pair cover a nonzero global form has a nonzero trace series in characteristic zero by Proposition~\ref{l13:prop:gram}. A proof of good reduction for the Jacobian alone is not enough to justify reduction of the trace formula: the normalized branch charts and unit changes must be available. Lemma~\ref{l13:lem:good} gives these for our example.

\subsection{Primitive parabolic branches and local root bounds}\label{l13:sub:auto738}
Suppose a primitive parabolic fibre has moving centre $P_m$ of index $p$ and fixed centre $P_f$ of index one. For the mixed branch use $x_1=z,x_2=z^p$. If the form has orders $m,s$ at the two centres, the first terms have integral exponents $m+1,p(s+1)$ with derivative weights $c_m,pd_s$. In particular the moving term controls if $m\le p-2$. The $(p-1)/2$ other branches are moving--moving collisions, of gap $a\in(\Z/p)^\times/\{\pm1\}$ and divisor $2P_m$. For each such branch the leading term is
\begin{equation}\label{l13:eq:parabolic-trace}
 c_m(1+\zeta_p^{a(m+1)})z^m dz.
\end{equation}
The multiplier is nonzero in characteristic zero and a unit at any odd tame residue characteristic $q\ne p$, since the root has odd order. At $q=2$ it is a unit exactly if $p\nmid m+1$ (in the other case it equals two). This concerns the multiplier; if $c_m$ is not a unit one must find the first nonzero coefficient of the reduced form. At a rational base value the mixed branch is rational and arithmetic acts on the gaps through the cyclotomic character modulo sign, as in Section~\ref{l13:sec:boundary}. At a distinct-centre pair of two equal odd widths, formula \eqref{l13:eq:parabolic-trace} does not apply: cancellation of the two separate form values is possible.

Here is a useful bound for one-dimensional local integrals. In an integral residue disc over a finite extension of $\Q_q$ with uniformizer $\varpi$, $v_\varpi(q)=e$, let
\begin{equation}\label{l13:eq:integral-series}
 \Phi(z)=b+\sum_{j\ge1}a_{j-1}z^j/j,\qquad a_i\in\cO_v.
\end{equation}
On $z\in\varpi^s\cO_v$, $s\ge1$, the coefficient valuations after scaling are at least $js-e v_q(j)$ for the nonconstant terms. They tend to infinity. Strassmann's theorem bounds the number of roots by the largest index of minimal valuation of a nonzero series. One can bound the tail beyond a finite cutoff using $js-e\log_q j$, which is increasing for $j>e/(s\log q)$.
\begin{lemma}\label{l13:lem:local-root}
Suppose $a_{d-1}$ in \eqref{l13:eq:integral-series} is a unit, $1\le d<q$, and $s(q-d)>e$. There are at most $d$ roots in $\varpi^s\cO_v$. If the centre is a root and the term of degree $d$ is the first nonzero term in characteristic zero, the centre is the only root in that disc. In particular, when $s(q-1)>e$, a unit linear coefficient isolates a known root.
\end{lemma}
\begin{proof}
The degree-$d$ coefficient after scaling has valuation $ds$. For $j>d$ with $q\nmid j$ the lower bound is strictly larger. If $k=v_q(j)\ge1$, use $j-d\ge q^k-d\ge k(q-d)$ to obtain $js-ek>ds$. Strassmann gives the bound regardless of the constant and lower coefficients. If the constant and all the lower terms vanish exactly, apply the same inequality with $s$ replaced by the valuation of any nonzero argument in the disc: the leading term has strictly least valuation, precluding a zero.\end{proof}
Thus higher reduced vanishing alone is not a uniqueness proof. If $Y$ has genus $g\ge1$, $p>2g-1$, and an integral form has nonzero reduction, the reduced order at every primitive parabolic pair branch equals the order $m$ at the moving centre for odd tame $q\ne p$. Indeed $m\le2g-2<p-1$, so the mixed branch is controlled by that centre and \eqref{l13:eq:parabolic-trace} has unit multiplier. For $q>(2g-1)+e$ Lemma~\ref{l13:lem:local-root} bounds the number of roots in each rational disc by $m+1\le2g-1$, with uniqueness at a known centre if $m=0$. These bounds apply also to \eqref{l13:eq:anti} on the endpoint curve if a verified annihilator is available. They explain the parabolic tangent simplification used below, but do not assert a rank bound for the Prym.

\subsection{Selective saturation and finite constraints}\label{l13:sec:finite-criterion}
\begin{lemma}\label{l13:lem:sat}
Let $\Gamma_0$ have finite index in a finitely generated abelian group $G_0$, and $\rho:G_0\to A_0$ be a homomorphism into a finite abelian group. Put $H_0'=\rho(\Gamma_0)$. The index $[\rho(G_0):H_0']$ divides $[G_0:\Gamma_0]$. If $c$ kills $G_0/\Gamma_0$, then $\rho(G_0)$ is contained in $\{a\in A_0:ca\in H_0'\}$. At a prime $\ell$ prime to the index, the $\ell$-primary images of $G_0$ and $\Gamma_0$ coincide, including for a joint product of finite groups.
\end{lemma}
\begin{proof}
The natural map $G_0/\Gamma_0\to\rho(G_0)/H_0'$ is onto. The inclusions and primary conclusions follow.\end{proof}
If only $v_\ell([G_0:\Gamma_0])\le a$ is known, a projected image must satisfy $\ell^a\rho(g)_\ell\in (H_0')_\ell$. Unknown primary components can be kept in full, or bounded independently. All torsion must be included in $\Gamma_0$ unless the projection kills it. The arithmetic use of this elementary lemma is that a single useful primary saturation test may suffice for exclusion without determining the whole Mordell--Weil index. For example, in the level-eleven Prym calculation of Section~\ref{l11:sec:split}{}, the order of the reduction at the place over nineteen is $266=7\cdot38$, $38\bar D=0$, and $[P(K):\Z D]$ is prime to seven. It follows that the image of the whole rational Prym group is killed by $38$. This proof of containment does not require full saturation.

For a norm homomorphism $n:J\to A$ and connected component $P_0=(\ker n)^0$, the rational norm group is $n(J(F_0))$, not in general all of $A(F_0)$. If $a=n(x)$ for $x\in J(F_0)$, the $F_0$-points of the fibre over $a$ form the coset $x+(\ker n)(F_0)$. When $\ker n$ is connected this is $x+P_0(F_0)$. Otherwise one must account for all components containing an $F_0$-point and their rational lifts. For a necessary condition one may use a larger set containing all such lifts. For a ramified double cover the anti-invariant projection $1-\tau$ takes $J(F_0)$ into $P_0(F_0)$ without a choice of lift. More generally, for a surjective $n$ one may use a homomorphism $s:A\to J$ with $ns=[d]$, by reducibility, and the projection $[d]-sn$. This yields necessary finite conditions on the Prym component, possibly losing information at primes dividing $d$. These observations follow directly from the homomorphisms and Lemma~\ref{l13:lem:sat}; they guard against replacing an unknown rational norm image by a merely local one.

\section{The simultaneous logarithmic condition}\label{l13:sec:joint}
\subsection{A local criterion over a number field}\label{l13:sub:auto768}
Over a number field, ordinary Chabauty at each place separately may be insufficient even when one uses the correct lower Jacobian. The joint logarithms keep one common global Mordell--Weil vector at every completion. We use the restriction-of-scalars framework of \cite{Siksek}, with the normalized incidence map in place of an ordinary Abel embedding.
\begin{proposition}\label{l13:prop:joint}
Let $F_0$ have degree $d$ over $\Q$, let the odd rational prime $q$ split completely, and let $j_s:C_s\to A_s$ be a morphism from a smooth projective curve to a $g$-dimensional abelian variety over $F_0$, defined using a rational Picard reference in the incidence case. Assume good reduction of the curves and abelian varieties and integral extension of the morphism at all $d$ places over $q$. Let
\[
 L_q=\operatorname{span}_{\Q_q}\{(\log_{v_1}a,\ldots,\log_{v_d}a):a\in A_s(F_0)\}
 \subset\Q_q^{dg}
\]
using integral invariant bases, and put $r=\dim L_q$. If $r\le d(g-1)$ there are at least $d$ joint annihilating linear forms. Choose $d$ integral annihilators and integral parameters on a product residue disc. If the matrix of their first derivatives has unit determinant and their constants at the origins are in $q\Z_q$, the $d$ joint equations have exactly one zero in the entire product residue disc. In particular a known rational point at its centre is isolated. An inconsistent system modulo $q$ after division by $q$ for any integral annihilators excludes the whole disc.
\end{proposition}
\begin{proof}
The dimension count gives the forms. Pair the joint logarithm of the image under $j_s$ with each form. These functions vanish on global rational points. Their differentials are sums of integral power series in the separate local parameters $z_i$. At $z_i=q u_i$, divide the equations by $q$. For each term of degree $n\ge2$ the coefficient is divisible by $q^{n-1}/n$ in $\Z_q$; its valuation is at least one and tends to infinity. This uses odd $q$ and gives a convergent, strictly contracting nonlinear remainder on $\Z_q^d$. The constant hypothesis makes the normalized equations integral. Multiplication by the inverse integral derivative matrix gives a contraction equation, with unique fixed point. If a constant is not divisible by $q$ in the original system no solution can occur in the disc. Any contradiction modulo $q$ in the normalized equations also rules out a solution, including in the case of a singular derivative matrix. If the chosen number of forms is larger, further equations may reject a solution of the selected subsystem.
\end{proof}
The characteristic-zero tangent condition behind this statement is that the tangent image of the product maps injectively to $\Q_q^{dg}/L_q$. If each component has nonzero incidence derivative, this is equivalent to trivial intersection of the joint tangent space with $L_q$. It permits choosing $d$ independent restricted linear forms over $\Q_q$, though a unit determinant over the integral ring is the stronger certificate used in Proposition~\ref{l13:prop:joint}. The dimension inequality by itself proves neither transversality nor global finiteness of the intersection. The local parameters vary independently. If one knows in advance that the base parameter must lie in $\Q$, the appropriate domain instead imposes the same parameter in every completion (a fibre product with the diagonal parameter line). We do not impose that additional condition here.

The following completeness criterion summarizes the arithmetic requirements for using these local results. At a finite set of good places enumerate all normalized residue points on the incidence curve, including pairs of distinct rational sheets, degree-two orbits, and normalized branches at the marked values. Choose a finite list of verified rational points. Require that the reduction tuples of all rational points are contained in a specified set of residue tuples, by exact joint finite group containment (with norm components and any torsion accounted for), and that for every retained tuple a local certificate using annihilating forms exhausts the possible points in that tuple by the verified list. Such a certificate may be at one place or in a product of completions. Then the verified list is the entire rational point set: properness supplies the reduction tuple, rationality gives the common Mordell--Weil logarithmic equations, and the certified local exhaustion identifies the point in at least one completion. The inclusion of rational points into local points is injective. This argument has no height cutoff. If the local certificate gives only a parameter, and the listed parameters have verified global lifts, it instead determines the parameter image. An isolated local zero not identified with a global point must be retained. This is the precise limit of the method in the computation below.

\subsection{Incidence classes of the distinguished points}\label{l13:sec:classes}
By the choice of reference in \eqref{l13:eq:aj}, the mixed point has $j(R_0)=0$. The divisor of $s$ gives $[C-2A]=2G$ and hence $j(R_\infty)=-12G$. The simple centres $E_+,E_-$ over one satisfy a further exact relation:
\begin{proposition}\label{l13:prop:relation}
There is a principal relation $E_0+2T+2C\sim8A$, and consequently
\begin{equation}\label{l13:eq:incidence-classes}
 j(R_0)=0,\qquad j(R_1)=-32G-2I,\qquad j(R_\infty)=-12G.
\end{equation}
\end{proposition}
\begin{proof}
Take a function $a(x)+b(x)y$ with $\deg a\le8$ and $\deg b\le5$. At $\iota A$ cancel the eight negative powers of the local parameter $1/x$ on the sheet with $y/x^3\to k_0$. Impose vanishing along $E_0$ by reducing modulo $V$ with $y=(2D-K)/H_0$, and double vanishing at $C$ by reducing modulo $x^2-13$ with $y=K/H_0$ and derivative $dy/dx=f'/(2y)$. Finally impose a double zero at $T$ of \eqref{l13:eq:T}. These are sixteen scalar conditions of rank fourteen on fifteen coefficients. A generator of the one-dimensional kernel has nonzero leading coefficients in degrees eight and five. Thus the function has a pole of exact order eight at $A$ and no other pole. The imposed zeros exhaust its degree. The coefficients of the function are given in Appendix~\ref{l13:app:relation}. Since $[T-A]=7G+I$, $[B_0-A]=14G$ and $[C-2A]=2G$, the relation yields \eqref{l13:eq:incidence-classes} without a torsion ambiguity.
\end{proof}
The equal-parameter condition on incidence divisors is essential. For example, the rational divisor $D_Q$ of \eqref{l13:eq:Q} does not give an ordinary point of $R$. Substituting $y=k_0v_Q(x)$ into \eqref{l13:eq:belyi} and reducing modulo $u_Q(x)$ gives a nonzero linear term. Thus the two sheet parameters are unequal. The exact values of $s$ at $A,B_0,\iota A,\iota B_0,T,\iota T$ are distinct except for the two parabolic centres.

\subsection{The three joint logarithms at forty-three}\label{l13:sec:logs}
The rank of $B(F)$ is three, with rational span $G,I,Q$ modulo torsion. We use the three completions over forty-three, ordered by $\lambda=24,28,35$. In each factor the invariant differential basis is $\omega_0=dx/y,\ \omega_1=x\,dx/y$, integral in the good sextic chart. The joint logarithmic space is the span over $\Q_{43}$ of the three joint columns. A finite-index subgroup suffices for this characteristic-zero span, whether or not its index at other primes is known. As in Section~\ref{l11:sec:index}, the integral index is a separate matter when one imposes primary conditions in finite reduction groups.{} Define $A_{43},V_{43}$ to be respectively the three $\omega_0$ rows and the three $\omega_1$ rows of the logarithm matrix divided by $43$. Table~\ref{l13:tab:logs} records the entries modulo $43^2$.
\begin{table}[htbp]
\centering
\begin{tabular}{rccc}
\toprule
$\lambda\bmod43$ & $G$ & $I$ & $Q$\\
\midrule
24 & $(414,1438)$ & $(1097,1824)$ & $(326,1588)$\\
28 & $(1340,1504)$ & $(656,336)$ & $(1718,1163)$\\
35 & $(342,1740)$ & $(72,992)$ & $(1284,231)$\\
\bottomrule
\end{tabular}
\caption{Joint logarithms divided by $43$, modulo $43^2$, in the order $(\omega_0,\omega_1)$ in each factor.}\label{l13:tab:logs}
\end{table}
We explain the precision certificate. Choose a simple rational Weierstrass abscissa $r$ in each residue field, lift it by Hensel's lemma, and use the quintic chart $z=1/(x-r)$, $Y=z^3y$. In this chart the two forms are $-z\,dz/Y$ and $-(rz+1)\,dz/Y$. Transform the exact divisor classes, reverting the monic ordinate scale for $Q$. Multiply by the verified reduced Jacobian orders $2052,1881,2079$, respectively. These integers are units at forty-three. The multiple is in the formal group. Translate it by a degree-two divisor of rational points with distinct non-Weierstrass residues in the good quintic chart. The translated divisor has the same two residues. Its two Mumford roots give the two points in the respective small ordinate discs. Integrate between the reference and translated points and divide by the finite-order multiplier. Retaining the linear and quadratic terms gives precision $43^3$ on the unnormalized logarithm: the omitted integral terms vanish at that precision by the bound $n-v_{43}(n)\ge3$ for $n\ge3$. All inversions and separations of roots in this procedure have checked valuations; the coefficient-field embedding and polynomial operations track the resulting precision. A second choice of translating divisor reproduces every entry through the same precision. Thus this is an evaluation of the exact logarithms modulo a specified power, not a numerical conjecture about their span.

Reducing the projected matrix gives
\begin{equation}\label{l13:eq:A43}
 A_{43}\equiv\begin{pmatrix}27&22&25\\7&11&41\\41&29&37\end{pmatrix}\pmod {43},
 \qquad \det A_{43}\equiv14\pmod {43}.
\end{equation}
The determinant is $702\pmod {43^2}$. Thus the joint span has dimension exactly three. In the ordering with the three $\omega_0$ coordinates followed by the three $\omega_1$ coordinates, the exact annihilator matrix is
\begin{equation}\label{l13:eq:annihilator}
 \mathcal A=[-V_{43}A_{43}^{-1}\mid I_3],\qquad
 V_{43}A_{43}^{-1}\equiv
 \begin{pmatrix}40&23&9\\31&29&26\\16&34&24\end{pmatrix}\pmod {43}.
\end{equation}
It is integral because the determinant in \eqref{l13:eq:A43} is a unit. Throughout the following calculations the forms mean the exact forms defined by the logarithms; the reduced matrix is used only for tests modulo $43$. They vanish on the joint global Mordell--Weil image. The six-dimensional ambient space and the three-dimensional logarithmic space are at equality in the dimension inequality of Proposition~\ref{l13:prop:joint}.

\subsection{Additional saturation primes}\label{l13:sec:saturation}
The group $\Gamma$ is already saturated at two and eleven modulo torsion. The joint logarithmic matrix yields a third useful prime without a global index bound.
\begin{proposition}\label{l13:prop:sat43}
The subgroup $\Gamma=\langle G,I,Q\rangle$ has index modulo torsion prime to $3,19,43$ as well as $2,11$.
\end{proposition}
\begin{proof}
At forty-three the reduction orders are prime to forty-three. Multiplying any $B(F_v)$ point by its reduction order gives a formal point, whose logarithm in the integral basis lies in $43\cO_v^2$. Dividing by that unit gives $\log/43$ integral on $B(F_v)$, in particular on $B(F)$. If $43P=n_1G+n_2I+n_3Q$ modulo torsion, project to the three $\omega_0$ coordinates of the joint normalized logarithm and reduce modulo forty-three. The left side vanishes and \eqref{l13:eq:A43} forces all $n_i$ divisible by forty-three. Torsion has zero logarithm. This proves the desired saturation modulo torsion.

At nineteen use the cofactor projections to order-nineteen subgroups at $(43,\lambda-24),(43,\lambda-28),(29,\lambda-22)$. With the projected $G$ as generator in each row the coordinates are
\[
 \begin{pmatrix}1&0&3\\1&13&16\\1&6&12\end{pmatrix},\qquad
 \det\equiv1\pmod {19}.
\]
All possible rational torsion is killed by these projections. The determinant proves the assertion at nineteen, as in the proof at eleven.

At three one must not discard possible rational $3$-torsion without justification. At the three places over forty-three the $3$-primary orders are $27,9,27$. The finite divisor arithmetic verifies the full $3$-primary subgroups (by their orders), and the subgroups obtained by multiplication by three have order three. Use the projections to the $3$-primary parts followed by multiplication by three. They kill possible rational $3$-torsion and kill three times arbitrary local points because the resulting group is killed by three. In the chosen bases of the projected groups the three projected rows are
\[
 \begin{pmatrix}0&2&0\\1&2&1\\0&0&1\end{pmatrix},\qquad \det\equiv1\pmod3.
\]
This proves independence modulo three in the torsion-free quotient, and hence saturation there. Whenever a $3$-primary projection is used at a further place for the sieve, it is first multiplied by three to kill the rational torsion. This argument gives no assertion about whether that torsion actually exists.
\end{proof}
This completes the index assertion of Theorem~\ref{l13:thm:rank}. Notice that at the three places with order-eleven projections in Table~\ref{l13:tab:independent} the projection of $\Gamma$ fills their product. These three projections alone impose no restriction on the product tuples. Further constraints must involve additional places or different primary components.

\section{Finite constraints on the pair curve}\label{l13:sec:sieve}
We apply Lemma~\ref{l13:lem:sat} to the incidence class in \eqref{l13:eq:aj}. The aim is a set of normalized product residue tuples containing the reductions of all rational points, without imposing a height bound. For each primary projection we retain one common vector of global Mordell--Weil coefficients in $\Gamma\otimes\Z_\ell$ (modulo torsion or after killing it), as justified by the corresponding saturation prime. Coefficients for distinct primes may be combined by the Chinese remainder theorem. A congruence in a primary quotient is only a necessary condition, and no unknown primary index is used as if it were one.

\subsection{Points on the normalized special fibres and incidence arithmetic}\label{l13:sub:auto854}
The good models of Lemma~\ref{l13:lem:good} give the reduction sets. At an ordinary parameter enumerate unordered pairs of distinct rational sheets and the degree-two Frobenius orbits on the sheets. At the three special values count actual inertia-orbit branches. The parabolic and order-seven counts are those of Section~\ref{l13:sec:boundary}. At one, two distinct double centres with local leading coefficients $a,b$ give two rational branches of width two, or none, according to the square class of $a/b$ when both centres are rational. If they are conjugate, use the solutions of $\rho^2=a/b$ with norm one. At a rational double centre its same-centre collision has one unordered branch, as in \eqref{l13:eq:exchange}. The simple-centre contributions use the corresponding widths one and two. At infinity the normalized branches with both pole centres have incidence divisor $C$, but different slope labels, starting with the antipodal slope computed in Section~\ref{l13:sec:local}. If the centres are rational there are three collision branches at each, and if $-91$ is a square there are six additional cross-centre branches besides the antipodal branch. This enumeration follows the residue fields of Proposition~\ref{l13:prop:elliptic-fields}; it never identifies branches by their incidence divisor.

For the Jacobian computations we enumerate points of $H$ over the residue field and its quadratic extension using the certified sextic, with its canonical infinity chart and both finite and pole sheets at $D=0$. Pass to the good quintic chart using a rational Weierstrass point as before. A conjugate pair has a rational quadratic abscissa polynomial and a linear ordinate interpolant when the abscissae are distinct. Where the abscissae coincide use the actual divisors on the smooth curve. Reduced Mumford arithmetic then gives the incidence class relative to $A+B_0$. This also covers the cases in which distinct line centres over one reduce to a common canonical abscissa or a double centre reduces to a Weierstrass point. The finite list stores the branch label and centre divisor separately from its reduced Jacobian class.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrrr}
\toprule
$q$&$m$&$|B(k)|$&$|H(k)|$&$|R(k)|$\\
\midrule
43&24&2052&48&57\\
43&28&1881&45&38\\
43&35&2079&49&64\\
29&22&1140&38&53\\
41&27&1716&42&42\\
97&67&8448&86&85\\
139&134&18924&138&142\\
181&81&39204&214&257\\
223&12&49152&222&265\\
1289&231&1708992&1326&1315\\
\bottomrule
\end{tabular}
\caption{The ten places used for reduced-divisor sieves.}\label{l13:tab:sieve-places}
\end{table}
Table~\ref{l13:tab:sieve-places} includes the three places above $43$. At the nine places of Table~\ref{l13:tab:counts}, enumeration on the normalized model agrees with the $321$ ordinary line and pair fibre counts from the independent torsion construction and with all nine boundary triples. The four places used for the model comparison but not for the sieve are $(29,\lambda-11),(29,\lambda-26),(41,\lambda-4),(41,\lambda-11)$, with odd Jacobian orders. The five other sieve places in Table~\ref{l13:tab:sieve-places} are selected for their useful primary factors; in particular $1289$ supplies an order-forty-three factor. This is an enumeration over the indicated finite fields, not a list of global rational points.

\subsection{Kummer compatibility in finite reduction}\label{l13:sub:auto881}
The true descent basis of Section~\ref{l13:sec:descent} also gives restrictions modulo two on the reduction classes at the ten sieve places. In the odd-degree chart with a rational Weierstrass reference the finite-field Kummer group is the norm-one square-class group of the \'etale algebra of the quintic. Indeed its even-subset module is the kernel of the sum on five roots, with the scalar splitting since five is odd. For these evaluations use monic quintic coordinates: starting from $Y^2=g(z)$ in the chart $z=1/(x-r)$, $Y=z^3y$, put $a=\lc(g)$ and
\[
 Z=az,\qquad Y'=a^2Y,\qquad \widetilde g(Z)=a^4g(Z/a).
\]
Then $(Y')^2=\widetilde g(Z)$ is monic in $Z$. A monic Mumford polynomial $u$ of degree $e$ in the original chart becomes $\widetilde u(Z)=a^e u(Z/a)$. In the monic chart Kummer evaluation is evaluation of $Z-\vartheta$ by reciprocity, where $\vartheta$ is a root of $\widetilde g$. The factor evaluation is $(-1)^e\widetilde u(\vartheta)$ away from zero. When that root is in the support, use $(-1)^{e-1}\widetilde u'(\vartheta)/\widetilde g'(\vartheta)$, obtained from the local leading value of $Z-\vartheta$ in the ordinate parameter and the other points in the divisor. The norm is square. Since the formal group is two-divisible at these odd good places, the resulting coordinates give the unramified local true class. At $(43,\lambda-24)$, for instance, the rows for $G,I,Q$ in the factor order specified in the computational data are $(1,1,0),(0,0,0),(1,0,1)$. At the other two places over forty-three the local Kummer images are trivial. The exact localizations of the reduction classes at all ten places agree with the restrictions of a common global mod-two coefficient vector whenever the main joint finite test survives. They give an independent check on the primary arithmetic, though no additional exclusions here.

\subsection{The joint primary sieve}\label{l13:sec:sieve-calc}
For clarity, we specify the finite algorithm. At a sieve place $v$ and a saturated prime $\ell$, project to the $\ell$-primary part by multiplication by the prime-to-$\ell$ factor of the reduction order. For $\ell=3$ also multiply by three, as in Proposition~\ref{l13:prop:sat43}. Let $H_{v,\ell}$ be the subgroup generated by the three projected columns. An incidence class outside this subgroup is disallowed. For a coefficient modulus $m$ a power of $\ell$, use the quotient $H_{v,\ell}/mH_{v,\ell}$, enumerated by exact addition in the finite group. For each coefficient vector in $(\Z/m)^3$ compute its image in that quotient. For two primary moduli retain, at each auxiliary place, the pairs of quotient codes attained by the same normalized residue of $R$. Intersect these conditions on the joint coefficient vectors before projecting to the three places above $43$. This procedure preserves the correlation between different primary coordinates coming from a single residue; using separate images at each place would be weaker. Taking the quotients by multiples may forget higher-order constraints, so the output contains the reductions of all rational points.

The main calculation uses moduli $32,11$, giving $32^3$ and $11^3$ coefficient possibilities. As the seven auxiliary places of Table~\ref{l13:tab:sieve-places} are imposed in order, the surviving pairs of coefficient vectors number
\[
\begin{gathered}
43614208,\quad23789568,\quad4866048,\quad4866048,\\
1895424,\quad1895424,\quad1895424.
\end{gathered}
\]
Projecting to the product of the three reduction sets, of size $138624$, leaves $134592$ tuples, excluding $4032$. Separate tests with moduli $(4,19)$ and $(8,9)$, using the $19$-primary projection and the $3$-primary projection followed by multiplication by three, constrain their coefficient pairs but add no exclusions to these product tuples. The exact coset enumeration is specified in the computational data.

At a local solution with invertible derivative matrix modulo $43$, its common Mordell--Weil coefficient vector modulo $43$ can be extracted using \eqref{l13:eq:A43}. By Proposition~\ref{l13:prop:sat43} this must agree with a global coefficient vector if the point is global. We test it at $(1289,\lambda-231)$, jointly with the permitted $2$-primary coefficients and the mod-three coefficients determined by the reductions at the three places above $43$ after killing torsion. The auxiliary order-forty-three projection is taken from the same finite point as the other primary coordinates. This is an additional necessary condition on a global point, not an implication that a compatible local zero is rational. In the present finite set it adds no exclusions after the linear tests modulo $43$. The next section explains those local tests and their precise scope.

\section{Local point determination and quadratic lifting}\label{l13:sec:local}
\subsection{Isolation of the three rational tuples}\label{l13:sec:known-local}
The annihilator \eqref{l13:eq:annihilator} gives the local equations for all product discs. The known global points of Theorem~\ref{l13:thm:special} give zero constants exactly, by rationality (or by \eqref{l13:eq:incidence-classes}). We compute the projected derivative matrices for their three product discs.

At the mixed parabolic point, the tangent is the form value on the moving sheet: the fixed sheet contributes only in degree thirteen or higher to the Abel integral. With the parameter $1/x$ on that sheet, $\omega_0$ vanishes at $A$ and $\omega_1$ has value $k_0^{-1}$, a unit at the three places. The joint tangent projects to zero in the three $\omega_0$ coordinates. The unit projected logarithm determinant in \eqref{l13:eq:A43} proves transversality, and \eqref{l13:eq:annihilator} has a diagonal unit derivative on this tuple.

At $R_1$ both simple centres use $s-1$ as parameter. Differentiate $Ds^2-Ks+N=0$ on the sheet $y=(2Ds-K)/H_0$ to obtain at the roots of $V$
\[
 \frac{\omega_0}{ds}=-\frac{H_0}{U^2V'},\qquad
 \frac{\omega_1}{ds}=x\frac{\omega_0}{ds}.
\]
The derivative of the incidence is their quadratic trace, since the nontrivial element of $\Gal(F(i)/F)$ exchanges the centres. It is not twice the value on one chosen sheet.

At $R_\infty$ put $c=\sqrt{13}$ and orient the pole centres by $c,-c$. The leading terms of $1/s$ in the two abscissa parameters $x-c,x+c$ have respective coefficients $(2c)^7/K(c)$ and $(-2c)^7/K(-c)$. The slope of the second sheet coordinate relative to the first on the rational antipodal branch is the unique real root $\rho$ of
\begin{equation}\label{l13:eq:slope}
 \rho^7=-K(-c)/K(c).
\end{equation}
Indeed the rational unordered branch with distinct ordered centres has an ordered lift over the real field $F(c)$, since its two orderings have those distinct centres. That lift has slope in the same field; there is only one real root of the odd power equation. In the basis $1,c$ over $F$, direct substitution gives
\[
 58\rho=-575-106\lambda+383\lambda^2+c(-159-28\lambda+105\lambda^2).
\]
 At each place over forty-three choose $c$ reducing to the smaller of the two roots in the residue field, namely $20$. In the order $\lambda=24,28,35$ this gives $\rho=39,7,35$ modulo $43$, respectively. The two coordinates of the trace tangent are
\begin{equation}\label{l13:eq:antipodal-tangent}
 \begin{split}
 &\frac{H_0(c)}{K(c)}+\rho\frac{H_0(-c)}{K(-c)},\\
 &c\left(\frac{H_0(c)}{K(c)}-\rho\frac{H_0(-c)}{K(-c)}\right).
 \end{split}
\end{equation}
Here the two terms originate at different geometric centres; the same-centre noncancellation formula cannot replace this calculation. The verified tangent pairs for the last two tuples are given in Table~\ref{l13:tab:tangents}. Applying \eqref{l13:eq:annihilator} to the three tangent columns gives the matrices
\begin{equation}\label{l13:eq:tangent-matrices}
 \begin{pmatrix}14&21&7\\31&8&25\\16&3&25\end{pmatrix},\qquad
 \begin{pmatrix}27&17&37\\16&17&40\\36&27&22\end{pmatrix}
 \quad\pmod {43}.
\end{equation}
Their determinants are $37,41$ modulo forty-three, respectively.
Each tuple has three independent integral parameters. After substituting $z_i=43u_i$ in the annihilating integrals and dividing by forty-three, the coefficients of all higher terms are divisible by forty-three, since $n-1-v_{43}(n)\ge1$ for $n\ge2$. Proposition~\ref{l13:prop:joint} applies at all three points. The known global point is the unique zero of the joint system in its entire product residue disc. This proves the second assertion for $R$ in Theorem~\ref{l13:thm:points}, including any ordinary points that might otherwise reduce to these boundary branches.

\begin{table}[H]
\centering
\begin{tabular}{lccc}
\toprule
Point & $\lambda=24$ & $\lambda=28$ & $\lambda=35$\\
\midrule
$R_1$ & $(42,17)$ & $(29,32)$ & $(4,35)$\\
$R_\infty$ & $(30,23)$ & $(3,18)$ & $(15,38)$\\
\bottomrule
\end{tabular}
\caption{Normalized incidence tangent pairs modulo forty-three, in the $(\omega_0,\omega_1)$ order.}\label{l13:tab:tangents}
\end{table}

\subsection{Linear conditions modulo 43 on the other residue discs}\label{l13:sec:other-discs}
The same annihilator supplies finite analytic restrictions throughout the product. Constants at an arbitrary residue centre need not vanish; they are computed using the actual incidence class. We describe the charts and arithmetic needed for these calculations to distinguish local solutions from the known global ones.

For most ordinary residues take an integral lift of the base value $s$. Lift the quadratic abscissa factor of $Ds^2-Ks+N$ by Hensel lifting if it is prime to its complement. Its ordinate is $(2Ds-K)/H_0$ on the appropriate sheet. The chosen chart has unit denominators and gives a degree-two incidence divisor over the local field. The first tangent coordinate is the trace of
\[
 -\frac{H_0}{D's^2-K's+N'},
\]
and the second is its trace after multiplication by the abscissa. This follows by implicit differentiation and also applies at a Weierstrass sheet where the indicated chart is valid. Where projections coincide, or a necessary denominator is not a unit, a separate chart is needed; those not covered by this calculation are retained.

At a double-centre collision over one, if $s-1=a u^2+b u^3+\cdots$ in a local parameter on the sheet and the sheet form is $(c_0+c_1u+\cdots)\,du$, the normalized trace in parameter $s-1$ has value $c_1/a-bc_0/a^2$. To see this, invert the power map after $z^2=s-1$ to second order, obtaining $u=z/\sqrt a-bz^2/(2a^2)+\cdots$, add the two traces and descend by \eqref{l13:eq:exchange}. For two distinct double centres exchanged by Frobenius, solve the slope equation $\rho^2=a/b$ with norm one; choose a sheet derivative $h_1$ over the quadratic residue field with $h_1^{43}=\rho h_1$ (one can use $1+\rho^{-1}$ unless $\rho=-1$, when a trace-zero element suffices). This gives the descended parameter with sheet derivatives $h_1,h_1^{43}$. The pole branches with both centres use the slope \eqref{l13:eq:slope} multiplied by the corresponding seventh roots of unity. Equal-centre pole branches use the collision trace with factor $1+\zeta_7^a$. Their constants depend only on their actual incidence divisors, while the tangent records the normalized branch.

For each individual disc on which the local calculation applies, compute the logarithm of its incidence class at the chosen origin, divided by forty-three and reduced modulo forty-three. Use the good quintic and two-disc translation of Section~\ref{l13:sec:logs}, now with only the linear integral terms required. The multiplication factors are the verified reduction orders, hence units. Hensel lifts, Mumford arithmetic and the trace charts control the precision. A second translating divisor reproduces the constants and tangents for the $120$ analytically computed centres. A further $27$ discs use exact or repeated boundary incidence constants. Thus $147$ of the $159$ individual discs at the three places have certified reductions modulo $43$ of the normalized constants and tangent coefficients. The twelve residues without these charts are ordinary projected coincidences, sheets at infinity or collisions of projected factors, and are retained with their normalized labels in the enumeration.

For a product of three discs on which these charts are available, let $c_0,c_1\in\F_{43}^3$ be the two sets of constant coordinates in the joint ordering, and let $d_0,d_1\in\F_{43}^3$ be the corresponding tangent entries. Put $C_{43}=V_{43}A_{43}^{-1}\bmod43$. The linear system modulo $43$ is
\begin{equation}\label{l13:eq:affine-test}
 (\operatorname{diag}(d_1)-C_{43}\operatorname{diag}(d_0))u
       =C_{43}c_0-c_1.
\end{equation}
The normalization of constants used here is valid on every local group because its reduction order is a unit. An inconsistent system excludes the whole product disc, including when the derivative is singular. If the matrix is invertible, Proposition~\ref{l13:prop:joint} gives precisely one local zero of the three exact equations in the product. Its normalized parameter vector $u$ modulo $43$ is the solution of \eqref{l13:eq:affine-test}, and the common Mordell--Weil coefficient vector modulo $43$ is obtained by applying $A_{43}^{-1}$ to $c_0+\operatorname{diag}(d_0)u$. If the local zero were rational it must satisfy the primary test at $(1289,\lambda-231)$ described in Section~\ref{l13:sec:sieve-calc}. Consistent singular systems are not certified to have a zero. Invertibility of the derivative at a local solution does not imply that the solution is rational.

\subsection{The finite restriction and its limit}\label{l13:sec:disposition}
Table~\ref{l13:tab:disposition} classifies the product residue tuples. The joint $2$--$11$ sieve excludes $4032$, and the linear equations modulo $43$ exclude a further $2242$. The primary condition at $(1289,\lambda-231)$ gives no further exclusions among the remaining discs with invertible derivative matrix. The three known tuples are $(37,18,44)$, $(44,25,51)$, $(51,32,58)$ in the enumeration of normalized points (indexed from one) at the three places above $43$, in the order $R_0,R_1,R_\infty$. Their zero constants and unique solutions follow from \eqref{l13:eq:incidence-classes} and Section~\ref{l13:sec:known-local}. Among the tuples retained in Table~\ref{l13:tab:disposition}, each of the other $103853$ tuples with invertible derivative matrix modulo $43$ has a unique local zero. Its global status is unknown. The other tuples have a consistent singular linear system or lack a required local chart.

\begin{table}[htbp]
\centering\small
\begin{tabular}{p{0.52\textwidth}rr}
\toprule
Condition on tuples for $R$ & Number & Possible images for $S$\\
\midrule
Excluded by joint finite sieve & 4032 & 0\\
Excluded by the linear test modulo $43$ & 2242 & 0\\
Unique zero, known rational point & 3 & 3\\
Unique local zero, global status unresolved & 103853 & 14619\\
Consistent singular system & 54 & 18\\
A local chart is not available & 28440 & 5804\\
\midrule
Total & 138624 & 20444\\
\bottomrule
\end{tabular}
\caption{Classification of the product residue tuples. The last column counts image tuples, not points on $S$.}\label{l13:tab:disposition}
\end{table}
The set containing the reductions of $R(F)$ therefore has $132350$ tuples, of which $132347$ remain unresolved beyond the known ones. A full-rank derivative at an unknown tuple cannot itself prove that the tuple contains a rational point or exclude it. This is especially significant at the critical equality $\rk B(F)=3=3(g(H)-1)$: the three independent local equations on three independent local parameters can have many isolated zeros. The logarithmic equations thus isolate each of the three known points in its product residue disc, but leave open the existence of further rational points. The conditions modulo $43$ give necessary restrictions only.

\subsection{Normalized endpoint lifts}\label{l13:sec:lifts}
For an $F$-point $r$ of $R$ away from the special values, the rational lifts under $\pi_R$ are determined by the square class of $d=1-1/s$. The normalized rule also handles all special fibres. Write $d=u z^e$ in the completed local field at $r$, with $z$ a parameter, $u$ a unit, and $e$ possibly negative. For $e=2k+1$, the normalized equation $(w/z^k)^2=uz$ gives one ramified point with unchanged residue field. For $e=2k$ it is $(w/z^k)^2=u$, giving the \'etale quadratic algebra of $u(r)$ and two rational points precisely if the leading unit is a square. The leading unit changes by a square under a parameter change in the even case. In particular there is no counting by setting $w=0$ in a singular affine equation.

At $R_0$ the order of $d$ is $-13$, so there is one lift at $t=\infty$. At $R_1$ it has order one on the normalized width-one branch, giving one lift at $1/2$. At $R_\infty$ it is a unit of value one, giving two lifts at $t=0,1$. The local classification of $R$ over $\calD$ therefore gives exactly these four rational points on $S$ over that set. This proves the endpoint assertion in Theorem~\ref{l13:thm:points}.

The local square-class rule gives further exclusions from the remaining tuples in Table~\ref{l13:tab:disposition}. In an ordinary residue disc whose $s$-value is not $0,1,\infty$, the square class of the unit $d$ is determined by $(s-1)/s$ modulo forty-three. A nonsquare precludes an endpoint lift in the whole disc. In a tuple with invertible derivative matrix modulo $43$, a nonzero parameter digit $u_i$ at a mixed parabolic branch or a width-one branch over one certifies valuation one for that local parameter. The order of $d$ at such a possible local zero is respectively $-13$ or $1$, excluding a lift over that completion. A zero digit is retained. At a normalized width-two branch over one, in the descended parameter $z$, the leading coefficient in $s-1$ is $a h_1^2$, with $s-1=a h_1^2 z^2+O(z^3)$. Here $a$ is the coefficient of the power map on the first sheet and $h_1$ the unit derivative in the descended coordinate. It is rational in the residue field even in the conjugate-centre case by the slope equation and $h_1^{43}=\rho h_1$. It represents the square class of the leading unit of $d$; a nonsquare rules out the entire disc, including the normalized lift at its centre. Over infinity $d$ is a unit congruent to one. These rules use only the verified residue chart or the normalized parameter modulo $43$. All insufficiently determined cases are retained.

For example, the tuple $(37,18,58)$, with two mixed branches and one antipodal branch, satisfies the conditions imposed by $B(F)$ through the incidence map $j:R\to B$. Its unique joint local zero has mixed-branch parameter digits $35,38$ at the first two places. Either certifies an odd valuation for $d$, so this tuple cannot be the image of an $F$-point of $S$. Applying the necessary square-class tests to all retained tuples gives the last column of Table~\ref{l13:tab:disposition}, $20444$ possible image tuples including three known ones. The other $20441$ are unresolved for rational lifts. The calculation does not assert the existence of a rational lift in any of those tuples. This completes the proof of Theorem~\ref{l13:thm:points}.

\begin{corollary}\label{l13:cor:images}
For the marked endpoint family \eqref{l13:eq:endpoint-family}, at $t=1/2$ the image is the full projective split Cartan normalizer. At any other smooth parameter $t\in F$ with a $G_F$-stable unordered pair of distinct lines, its point on $S$ has image in one of the other possible product tuples of Table~\ref{l13:tab:disposition}. In particular no other such specialization can have a pair point whose image lies in $\calD$.
\end{corollary}
This uses the actual torsion moduli interpretation on the smooth parameter locus. Containment in a split Cartan normalizer means stability of an unordered pair, not equality with that subgroup; equality at the half-fibre is Proposition~\ref{l13:prop:half-image}. The finite restrictions do not exclude all other exceptional images or prove full projective image at all other parameters.

\section{Global points and the rank of the Prym}\label{l13:sec:questions}
We have determined the marked model and proved that $B=J(H)$ has rank three. Determining all points of $R(F)$ remains open. The incidence tangents give effective local conditions even though the rank of $B(F)$ exceeds the dimension of $B$. Many other product discs also contain an isolated simultaneous local zero. The quadratic lifting condition excludes many of these tuples as images of points of $S(F)$, but does not determine $S(F)$.

\begin{question}\label{l13:q:1}
Is $R(F)=\{R_0,R_1,R_\infty\}$? Is the corresponding four-point set all of $S(F)$?
\end{question}
A global affirmative answer to the first question would imply an affirmative answer to the second by the exact lift rules. The second might also be approachable directly: the quadratic condition can exclude a tuple which remains possible for $R$, as the example in Section~\ref{l13:sec:lifts} illustrates. Further information on the Mordell--Weil lattice or additional analytic conditions is needed; the finite list of locally isolated zeros is not a substitute for that information.

\begin{question}\label{l13:q:2}
What are the exact torsion subgroup and rank of the threefold $P(F)$, and what are the remaining local Kummer images of its two isogenies?
\end{question}
The bounds of Section~\ref{l13:sec:prym-descent} leave the polarization line at seven and several complementary local images unresolved. The bigonal model and the calculation of norms of local lifts specify explicit arithmetic problems at those places. The rational two-torsion class $\eps$ and the order-seven class are exact; in particular the torsion group is not merely cyclic of order seven. Determining its remaining two-primary division and finding a sufficiently small logarithmic span for $P$ would give a different approach to the endpoint point problem. No such annihilator is assumed in the proofs of this paper.

The comparisons with classical cuspidal arithmetic and the level-eleven example motivate these questions. At eleven a surface Prym of type $(1,2)$ and a complementary kernel split by $\Q(\sqrt5,\sqrt{-11})$ enter the descent in Sections~\ref{l11:sec:genus3}--\ref{l11:sec:descent}{}. The present threefold has type $(1,2,2)$ and complementary kernel split by $F(i)$. In both examples the polarization and its complementary isogeny factor multiplication by two; Kummer evaluation on rational norm lifts, local duality and the rational-kernel correction control the rank. The true even-degree descent in Section~\ref{l13:sec:descent}, rather than just its square-class image, is essential at thirteen. The genus-two factor $B$ is geometrically simple of rank three, so it has neither an elliptic factor nor a nonzero rank-zero abelian quotient. The joint logarithmic framework and the bound on $P(F)$ suggest combining the norm to $B$ with the anti-invariant Prym component of the endpoint incidence to seek further constraints on $S$. No additional independent pulled-back equation is established here. At eleven the lower rank condition and a selective primary obstruction suffice for the global point theorem; at thirteen the explicit genus-two arithmetic and simultaneous tangent criterion give the local point theorems. The integral correspondence identities follow from \cite{T3}, while ordinary number-field Chabauty, polarization descent and bigonal duality are established methods. The computations here concern the marked level-thirteen family and its normalized incidence covers. They do not assert higher-level saturation, a general arithmetic norm system, or a uniform classification of exceptional images over all triangular signatures.

\clearpage
\part{From cuspidal classes to arithmetic extensions}

\section{Iwasawa theory and further arithmetic questions}\label{common:outlook}

The incidence divisor serves two complementary purposes. At eleven its image in a Jacobian of positive rank, together with selected integral indices, gives a global point theorem on the larger curve. In the congruence tower we divide by the transpose image and find a class of exact and growing order; here the image on integral homology must be distinguished from its saturation. At thirteen the incidence sum again gives local arithmetic conditions, but the codimension of the simultaneous logarithmic span equals the dimension of the product of local curve discs. Isolated local zeros need not be global points. These examples suggest further questions about the arithmetic of the covers and of the representations from which they arise.

\subsection{Geometric towers and cyclotomic arithmetic}\label{common:outlook:towers}
The maps in Section~\ref{tow:sec:norms} send $y_{n+1}$ to $y_n$. The cyclic groups they generate therefore have inverse limit $\Z_p$. Under the rationality hypotheses, applying the Kummer map at each level gives compatible classes in the compact Selmer groups of the incidence quotients. The base field remains fixed throughout this construction.

What would be needed to vary the field instead? One possibility is to pair a marked cusp class with a dual class and study the resulting elements of a multiplicative group. The individual branch and the complete fibre have different transition laws. Thus one must first specify the dual classes and the integral lattice in which the pairing takes values. The comparison with cyclotomic units is pursued in \cite{CyclotomicCusps}. A further question is which local conditions the resulting Kummer classes satisfy at the primes dividing the level and at the primes of bad reduction.

There is a separate obstruction even before changing fields. On removing the preceding pair level, ordinary norm no longer induces the required transition between successive positive-dimensional quotients $A_n$. The survival of a torsion point in each quotient would still leave the problem of constructing compatible maps between them.

\subsection{Arithmetic congruences and local deformation conditions}\label{common:outlook:congruences}
At a smooth parameter the arithmetic object that varies in a cyclotomic extension can instead be a fixed Tate lattice of the hypergeometric fibre. The common trace order of \cite[Theorem 4.1]{Hyper} and its normalization give two lattices in the same rational representation. Their local Kummer images need not agree under an isogeny. The comparison of these local conditions and their effect on Selmer groups is studied in \cite{HyperIw}. The corresponding question for deformations with prescribed local behaviour is considered in \cite{AdjointSelmer}.

For the point problem the issue is more specific. Can a condition on the integral representation of the fibre exclude a stable line or a stable unordered pair at a given coefficient prime? Such a condition would constrain the image of a rational point under the parameter map. A rank estimate for the Jacobian of the level curve would require a further argument relating that Jacobian to the arithmetic of the fibre. We use neither comparison in the point determinations above.

\subsection{Distinguished divisors and Heegner-type questions}\label{common:outlook:heegner}
The invariant genus-five quotient $Z$ of the nonsplit curve at eleven has a CM elliptic factor $B_{\rm ell}$ of rank two over $K$, with geometric CM field $\Q(\sqrt{-11})$ \cite[Theorem 23.1]{Hyper}. Can distinguished divisors on $Z$, under a fixed projection, span $B_{\rm ell}(K)\otimes\Q$? One approach would use the known sheet correspondences on $Z\times Z$, restricting them to the diagonal and correcting the degree by means of reference divisors. For a non-diagonal component of a fibre correspondence joining distinct generic sheets, the diagonal intersection lies over the branch values. Its normalized branch centres and intersection multiplicities would give explicit divisors to project. Components containing the diagonal require the corresponding line-bundle or self-intersection calculation. The quotient and Chow--Heegner methods of \cite{DLF} motivate this question, without supplying a quadratic Chabauty theorem for the present number-field curve. The correspondence and normalization must be specified before its projection can be tested for nonvanishing. The matching relation $M_sR^t=0$ of Section~\ref{l11:sec:questions} excludes one particular line-incidence route.

There are further restrictions before asking for arithmetic trace relations. The CM field of this elliptic factor is distinct from the centre $\Q(\sqrt{-5})$ of the varying Jacobian at the smooth half fibre and from the ordering field $K(i)$. The moduli image of Section~\ref{tow:sec:arithmetic} has only finitely many smooth CM parameters. Adding deeper structure to a fixed such fibre does not vary the parameter. Moreover, Proposition~\ref{tow:prop:bounded} excludes a nonzero completed corestriction-compatible Kummer system from the specified bounded-field images on a fixed target. An ambient special-cycle construction would first have to produce a nonzero pullback of the required degree and coefficients, with its arithmetic field of definition. Only then could one ask for a conductor distribution relation or a height formula, of the kind that makes the work of Gross--Zagier and Kolyvagin \cite{GZ,Kol} effective in the classical setting. Computing the projections of specified correspondence divisors is a concrete first test.

\subsection{From these arithmetic questions to rational points}\label{common:outlook:points}
Two outstanding problems at eleven illustrate different uses of further arithmetic information. The index of the cusp lattice in the genus-three Jacobian is not fully determined (Question~\ref{l11:q:sat}); the principally polarized genus-two model of Section~\ref{l11:sec:index} gives a way to approach the remaining integral generator test. The proof for the split normalizer uses $7\nmid m$ but does not require the exact value of the index $8m$. For the nonsplit curve, the surface factor of the invariant quotient has rank two or four \cite[Theorem 24.1]{Hyper}, whereas the six-dimensional anti-invariant quotient $Q_6$ has a formal immersion at the marked half-fibre point above $3$ \cite[Theorems 15.1 and 18.1]{EisWind}. These are different targets. The formal immersion isolates the known point among points in its disc with torsion image; its application to all rational points requires arithmetic information on their images. For the invariant approach one needs the actual surface logarithms as well as its rank. The matching identity of Section~\ref{l11:sec:questions} explains why the line annihilator used for the split problem does not directly solve this nonsplit problem.

At thirteen the lower Jacobian has dimension two and rank three. The three local incidence maps at $43$ give three annihilating equations in three parameters. The remaining local zeros require further arithmetic information for global determination. Can the endpoint Prym of Section~\ref{l13:sec:prym} supply a restriction independent of the lower incidence equations? The complementary isogeny and its explicit dual model give a concrete starting point. One may compare the norm and anti-invariant components of the endpoint incidence divisor, taking account of the normalized multiplicities at branch values. At the three split places the joint Lie space of the lower Jacobian and the complementary Prym has dimension fifteen, while their rank bounds give a Mordell--Weil logarithmic span of dimension at most eleven. The space of annihilating forms therefore has dimension at least four. This numerical advantage over the lower system is useful only if the logarithmic conditions can be computed and their pullbacks give genuinely new constraints on the endpoint incidence curve. The known rank bound does not establish this independence. Further primary restrictions at auxiliary places and height or correspondence methods on the larger Jacobian are other possible approaches. The global problem for the folded pair curve and the additional quadratic lifting condition for the endpoint remain distinct (Questions~\ref{l13:q:1}--\ref{l13:q:2}).

These questions are relevant to the residual-image restrictions in Darmon's programme. Excluding rational points above a smooth parameter on a marked line or pair cover rules out the corresponding image type over the stated field. To apply it to a generalized Fermat equation requires a separate implication from the arithmetic of a primitive solution to that image type. The local and arithmetic comparisons in the cited work may help establish this implication for particular parameters. In each setting an explicit map on divisors, its arithmetic target and the integral information it retains are the starting points. This is the common reason for studying cuspidal classes and rational points together.

\subsection*{Acknowledgments and statement on AI use}
The author organized the year-long program \href{https://sites.google.com/view/bms2021/home}{\emph{Triangle Groups, Belyi Uniformization, and Modularity}} at Bhaskaracharya Pratishthana, Pune, in 2021--22. The lectures and discussions helped shape the questions pursued here. The author thanks the experts for their guidance and discussions. ChatGPT assisted with checking mathematical arguments, developing computational verifications. The author takes responsibility for the mathematical claims, computations and presentation.

\medskip
\noindent\textit{Computational data.} The appendices give selected bases, witnesses and verification procedures for the finite calculations. The underlying computational data and verification programs, including the local descent calculations and the enumeration in Sections~\ref{l13:sec:sieve}--\ref{l13:sec:local}, are available from the author upon request.

\appendix

\section*{Level eleven ---  verification data}

\section{Finite certificates for the descent and the point computations}\label{l11:app:cert}
We give the bases and finite calculations used above. The algebraic descents below certify the elliptic ranks independently. The point sieves range over full congruence groups, rather than a bounded search through rational points. They also rely on Jaswal's integral generator theorem $E(K)=\Z G$ \cite[Proposition 7.8]{Jas}, including its primitivity argument: the algebraic rank calculation alone does not establish that $G$ generates $E(K)$.
\subsection{Elliptic arithmetic and Frobenius checks}\label{l11:extra:2}
The elliptic $2$-descent is performed on the global minimal $A$ and on the source $E$, the latter in the equivalent model with $2$-division polynomial
\[
 x^3-4\vp x^2+(32-16\vp)x+64\vp+16.
\]
We apply Simon's descent algorithm \cite{Simon} with certified class and unit groups (using \texttt{bnfcertify} on the number fields used by the descent and deterministic local solubility tests). The lower and upper rank bounds for both curves are $[1,1]$ with the respective rational points $R,G$ after the coordinate change. The Selmer groups have order two, and the torsion subgroup of $A(K)$ is trivial. The good-prime torsion test for $E$ uses $\#E(\F_{19})=22$ and $\#E(\F_{31})=29$ at the places specified in Section~\ref{l11:sec:genus2}. The computational data specify the minimal change of variables used for Table~\ref{l11:tab:badA}; the point counts are in Table~\ref{l11:tab:frob}. For \eqref{l11:eq:weil}, the trace pairs $(t_1,t_2)$ are $(6,-52)$ and $(1,29)$. Their middle coefficients are $(t_1^2-t_2)/2=44,-14$. In each ratio resultant of the quartics the factor $z-1$ has multiplicity four and the remaining primitive irreducible factors have leading coefficients $p$ or $p^2$; hence none is cyclotomic. The discriminant square classes are $173,545$.

For the good-place containment in Section~\ref{l11:sec:descent}, the norms of $m_0$, the leading coefficient of $a$, and the branch discriminant have factorizations up to sign
\[
 2^6 3^2 5\,11,\qquad 2^8 11,\qquad 2^{48}3^8 5^{10}11^{24}.
\]
The absolute norm of the elliptic discriminant is $11^6$. The discriminant of the original product $f_1 f_2$ has prime factors among $2,5,11,71,251$, with respective exponents $24,6,6,2,2$ in absolute norm. This supplies the check at $3$.

\subsection{The square-class basis and row calculation}\label{l11:app:basis}
The certified fields for the descent can be presented by $x^2-x-1$, $x^6-x^5+2x^4+5x^3+4x^2+x-1$, and $x^4+3x^2+16$. Their signatures are $(2,0),(2,2),(0,2)$, and their class groups have orders $1,1,2$. The last polynomial uses $\xi/2$ for the primitive element of $L$. The sets of primes above $2,5,11$ have cardinalities $4,6,6$ respectively and trivial localized class groups. The $S$-unit square-class dimensions are $r_1+r_2+|S|$, giving $6,10,8$. For $L$ the ordered basis in terms of $\xi=\sqrt5+\sqrt{-11}$ is
\begin{equation}\label{l11:eq:globalbasis}
 \begin{split}
 b_0&=-1,\\
 b_1&=\xi^3/64-\xi/16-1/2,\\
 b_2&=\xi^3/32+3\xi/8,\qquad b_3=2,\\
 b_4&=\xi^3/64+\xi^2/8+3\xi/16+3/2,\\
 b_5&=\xi^3/64-\xi^2/8+3\xi/16-3/2,\\
 b_6&=-\xi^3/64+\xi^2/8+5\xi/16+1/2,\\
 b_7&=-\xi^3/64-\xi^2/8+5\xi/16-1/2.
 \end{split}
\end{equation}
For a local evaluation $a$ at a place $v$ of $K$ the $i$th bit of the corresponding row is determined by
\[
 (-1)^{r_i}=\prod_{w\mid v}(b_i,\sigma_L a)_{w},
\]
where $\sigma_L$ is the nontrivial automorphism of $L/K$ and conjugation acts on the entire local algebra, interchanging the factors when $v$ splits. This convention fixes both the order of the columns and the component used for the second argument.
An integer $c=\sum_i c_i2^i$, $c_i\in\{0,1\}$, encodes the class of $\prod_i b_i^{c_i}$. The class $d$ in Lemma~\ref{l11:lem:N} is represented by $55$, as confirmed by square-class arithmetic in the certified field. With the orientation \eqref{l11:eq:orientation}, local evaluation uses \eqref{l11:eq:eval} and the Hilbert pairing \eqref{l11:eq:pairing}. The witnesses with pole $O$ at the dyadic place lift because the radicand is $1$ modulo $8$ on integral elliptic points, also after extension to the relevant quadratic algebra. At $5$ the reduced radicand is $(x+2)^2$, so the indicated zeros away from $x=-2$ lift. For the translated dyadic witness with pole $-3G$ the computation tests a square norm and a square trace expression as in the formula following Lemma~\ref{l11:lem:eval}. For the final dyadic witness, normalized by $v(2)=1$, the norm and its approximate square root are units, the residual $r^2-a$ for the approximate square root $r$ of $a$ has valuation 66, and the chosen plus trace expression has valuation two. The next square-root radicand is a unit with error valuation 66, and both component evaluations have valuation two. Hensel gives $v(r-r_{\rm exact})\ge v(r^2-a)-v(2r)$ when $v(r^2-a)>2v(2r)$. A perturbation of a nonzero value $b$ of valuation greater than $v(b)+2v(2)$ preserves its square class; the factor two in the trace expression compensates the $v(2)$ in the root bound. These margins justify the stated local square classes. The two-place $11$-adic evaluations use the branch quadratics split over $L_w$ and direct products with the common orientation. They give the square-class lines generated by $\pi$ and by a nonsquare unit times $\pi$, respectively. For $\lambda$ the tests for divisibility by two at the two places are performed with the monic duplication polynomial to precision $11^3$ and $11^4$.

For clarity, the eight local row values are $(240,8,5,187)$ at $2$, $(240,48)$ at $5$, $31$ at $\p_1$ and $217$ at $\p_2$. Their independent ranks at the individual places are $4,2,1,1$. With the binary coordinates of Section~\ref{l11:subsec:masks}, the equations are
\[
 \sum_{i=0}^7 c_i r_i=0\quad\text{in }\F_2\quad\text{for every row }r.
\]
Their kernel consists of the two classes encoded by $c=0,55$. The local precision checks verify the local square witnesses, the rows in the stated basis, their ranks and the kernel. This supplies the finite part of \eqref{l11:eq:selmu}; the geometric sign lemma and self-duality are used in the mathematical proof, not inferred from the output.

\subsection{Point calculation data}\label{l11:app:picardcheck}
\begin{table}[htbp]
\centering
\begin{tabular}{lcc}
\toprule
Quantity & $\vp\equiv5$ & $\vp\equiv15$\\
\midrule
$\operatorname{ord}(\bar G)$ &22&26\\
$\operatorname{ord}(\bar R)=\#A(k)$ &22&22\\
$\log G/19\bmod19$ &10&4\\
$\log R/19\bmod19$ (differential in $(X_o,Y_o)$-coordinates) &1&2\\
$cz^*$ at positive noncuspidal $z^*$ &3&5\\
$V$ at $U=4G$ &16&9\\
\bottomrule
\end{tabular}
\caption{Endpoint data over the two places of residue characteristic nineteen.}\label{l11:tab:localX}
\end{table}
The sieve on $X$ starts from the 6292 elements of $(\Z/286\Z)\times(\Z/22\Z)$ and gives \eqref{l11:eq:xsieve}; the first-order determinant and cusp coefficient modulo nineteen are 7 and 11. The sieve on $Y$ uses $\Z/156\Z$ and Table~\ref{l11:tab:ysieve}. The two computations of $\log(38D_U)/19\bmod19$, for $D_U=[P_{U,+}-P_{U,-}]$ at $U=G,9G$ with the signs of Section~\ref{l11:sec:ypoints}, agree. The first verifies solvability and uniqueness of the displacement in \eqref{l11:eq:deform}; the second is as follows.

\medskip
\noindent\textit{Picard calculation in the full plane basis.}
We use the full plane basis without moving the divisor. Lift an arbitrary generator of the full special-fibre kernel, correcting the opposite-sheet congruences exactly over $R_{19}$. On the plus sheet the lifted numerator is $r^{2n_0}U_0(r)+19L_1(r)$ with $\deg L_1<2n_0$ and $U_0(0)$ a unit. Away from $P_+$ this lift trivializes the degree-zero line bundle after the prescribed cancellations. At $P_+$ the discrepancy from a unit times $r^{2n_0}$ is $1+19L_1/(r^{2n_0}U_0)$. Thus the first formal Picard class pairs, after division by $19$, by the residue of the expression in \eqref{l11:eq:residue} with test differential $\vartheta$. Only coefficients of the numerator through degree $4n_0-1$ are needed. This gives $(9,1,0)$ and $(4,11,0)$ respectively, reproducing the preceding computation using scalar row reduction and Serre duality rather than the reduced basis and displacement coefficients. The equality also checks the sign of the infinitesimal formula.

\section{Cofactor tests and finite exclusions}\label{l11:app:saturation}
Table~\ref{l11:tab:cofactors} records one place for each odd prime excluded from $m$. Each listed cofactor gives a jet matrix with zero kernel using the finite free algebra test of Section~\ref{l11:sec:index}, including the ramified opposite fibres. The descent proves that $2\nmid m$. A zero cofactor multiple does not prove divisibility.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrr|rrrr}
\toprule
$p$ & $\vp\bmod p$ & $N_v$ & $\ell$ & $p$ & $\vp\bmod p$ & $N_v$ & $\ell$\\
\midrule
41&35&1830&3 & 19&5&398&199\\
41&35&1830&5 & 31&13&916&229\\
41&7&2002&7 & 29&24&694&347\\
41&7&2002&11 & 29&6&706&353\\
41&7&2002&13 & 109&11&12552&523\\
131&120&14858&17 & 101&79&9904&619\\
19&15&266&19 & 79&50&5646&941\\
31&19&1012&23 & 101&23&10342&5171\\
139&76&17608&31 & 109&99&14834&7417\\
41&35&1830&61 & 79&30&6104&109\\
139&76&17608&71 & 89&80&7228&139\\
71&9&5652&157 & & & & \\
\bottomrule
\end{tabular}
\caption{Nonzero cofactor multiples excluding odd primes from the index. In each entry the tested class is $(N_v/\ell)\bar D$.}\label{l11:tab:cofactors}
\end{table}

\section{Certificates for the pair curve and endpoint images}\label{l11:app:splitcert}
We record further exact finite data used in Sections~\ref{l11:sec:split} and \ref{l11:sec:application}. The calculations use two methods to enumerate pairs (the fibre polynomial and direct traversal over the quadratic field), two series constructions of the Prym matrices, and independent counts on the twisted curve \eqref{l11:eq:twistedcount}. We give the residue counts, tangent coefficients and field identities used in these arguments.

\subsection{Points over the residue field and local coefficients}\label{l11:extra:88}
At the place $(19,\vp-15)$ the normalized pair curve has the following distribution of points. An exponent $n$ in the table means that the elliptic norm is $n\bar G$, with $n$ taken modulo 26. The counts refer to distinct normalized branches, not merely distinct effective centre divisors.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lp{0.72\linewidth}@{}}
\toprule
$T\bmod19$& Rational normalized residues\\
\midrule
$0,1$& One mixed branch of norm exponent 8 over each value\\
$5,15$& One split pair of norm exponent 19 over each value\\
$7,13$& One split pair of norm exponent 4 over each value\\
$8,12$& One split pair of norm exponent 22 over each value\\
$10$& One split pair of norm exponent 18; conjugate pairs of norm exponents 10 (one), 17 (two), 25 (two)\\
$\infty$& Fixed pair of norm exponent 19; cross-orbit branch of norm exponent 3; gaps of norm exponents 2 and 4 (two each)\\
\bottomrule
\end{tabular}
\caption{All twenty rational residues of $Y_s$ at the selected place above 19. All other fibres have no rational residue.}\label{l11:tab:pairres}
\end{table}
All residues at the nine places, including those outside $\langle\bar G\rangle$, were counted before the intersection in \eqref{l11:eq:pairnorms}. At $(19,15)$ and $(41,7)$ the respective counts $(\#E(k),\#Y(k);\#E(k_2),\#Y(k_2))$ are $(26,20;364,376)$ and $(36,42;1728,1828)$; Newton's identity gives the Prym orders 266 and 2002. The full plane-section matrices for the cofactors 38 and 286 have nullities one and zero. For the ordinary pairs at 19 the numerator basis and row construction in Section~\ref{l11:subsec:pairprym} give minor determinants 14 and 17, by independent series calculations.

For the infinity tangent calculation one may compute $H_j$ without differentiating elliptic addition formulas. In the notation of \eqref{l11:eq:a} and with $v_{U_j}=2y(B_j+G)+1$,
\[
 H_j=\frac{a'(x(B_j+G))v_{U_j}+m_0 h'(x(B_j+G))}{121v_j}.
\]
The rationalized Belyi function is a constant times $f_1^5f_2/(a_E-b_E(1+y))$. The constant is $-\operatorname{lc}(b_E)^2/8000$. This gives $c_j$ by differentiation at a simple root of $f_2$ or by taking the fifth power of the derivative of $f_1$ at a simple root of that factor. For completeness Table~\ref{l11:tab:inftyraw} gives the intermediate residue data. Entries are encoded as $a+19b$ for $a+b\nu$ in $\F_{361}$, where $0\le a,b<19$ and $\nu^2+\nu+2=0$; integers less than nineteen represent the prime field.
\begin{table}[H]
\centering\small
\begin{tabular}{@{}rllll@{}}
\toprule
Ram. index & Centres $(x,y)$ on $E$ & $(c_1,c_2)$ & $(H_1,H_2)$ & $(d_1,d_2)$\\
\midrule
1&$(89,109),(294,275)$&$(76,300)$&$(332,49)$&$(327,44)$\\
5&$(0,8),(3,14)$&$(3,18)$&$(5,17)$&$(9,0)$\\
\bottomrule
\end{tabular}
\caption{Infinity coefficients before the product test of Table~\ref{l11:tab:infty}.}\label{l11:tab:inftyraw}
\end{table}
Equation \eqref{l11:eq:tangentk} specifies the tangent ratio on the descended branch. In Table~\ref{l11:tab:infty}, the nonzero product $d_1^2-d_2^2\ell^2$ proves that either sign of $\ell$ gives a nonzero trace coefficient.

\subsection{The endpoint Kummer field}\label{l11:extra:127}
In the degree-22 field of \eqref{l11:eq:kummer22}, the coefficients of $165X(w)$, in descending powers from degree 21, are
\begin{verbatim}
68,-172,-520,-380,-760,20,-70,410,-720,-1000,-845,-380,
1000,3100,2240,4480,-170,430,-2330,4140,5860,4955.
\end{verbatim}
Set $d_E(x)=8000(x-49+29\vp)$ and
\[
 Y(w)=\frac{4t_1(1-t_1)d_E(X(w))-a_E(X(w))}{b_E(X(w))}.
\]
In the specified copy $\vp=(w^{11}-1)/3$ of the quadratic field the exact quotient-field computation gives
\[
 \vp^2-\vp-1=0,\quad b_E(X(w))d_E(X(w))\ne0,\quad Y(w)^2+Y(w)=h(X(w)).
\]
This checks the original fibre equation, not just the eliminated polynomial. The degree and the nonzero leading coefficient give the sheet-field identification used in Theorem~\ref{l11:thm:endimages}. The Frobenius-power gcd degrees in that proof and the two residual trace pairs are checked by residue-character sums computed by exponentiation and direct genus-two point counts.

\section{Verification of the finite calculations}\label{l11:app:replay}
The independent finite enumeration traverses the elliptic points over the nine quadratic residue fields. It constructs the jet matrices by truncated Newton iteration, checks \eqref{l11:eq:tangentk} for the branch of ramification index five and both infinity coefficients, tests the specified Kummer embedding and fibre root, and counts the twisted genus-two model over both residue fields and their quadratic extensions. The two methods agree on these data. The calculations use exact finite arithmetic and certified local precision. The sieves also use Jaswal's integral-generator theorem. The geometric identifications, local duality and principal-divisor tests have separate proofs. No conjectural rank or further global bound on $m$ is assumed.

\section*{Congruence towers ---  verification data}

\section{Finite parabolic and Frobenius checks}\label{tow:app:finite}
The proof of the arithmetic parabolic theorem is symbolic; finite enumeration is included to check the sheet conventions. The finite calculation forms the line and pair sets over $\Z/p^n\Z$, applies primitive translations, partitions the resulting inertia orbits, and compares the labels, widths and residue orbit degrees with the formulas of Section~\ref{tow:sec:distribution}. For $p=5,7,11$ at the first three levels it checks the counts, the reduction labels and the stated transition rules. At eleven it gives Table~\ref{tow:tab:counts11}, including the distinction between the many width-one geometric lines and the single exact-axis label at the square. It also enumerates the full pair set at level $121$ for the two ratios at $41$, and checks that exactly the pair of exact rotation axes is in a stable orbit.

An independent implementation of the arithmetic test at infinity uses the count of ordinates in \eqref{tow:eq:twist-trace}. For each $Y\in\F_q$, the equation $u^5=g^a(Y^2+4)$ has one solution if $Y^2+4=0$, five if the right side is nonzero and its discrete logarithm is divisible by five, and zero otherwise. Adding the point at infinity gives $q+1-t_a$. Solving the five moment equations for the four nontrivial rotation eigenspaces by unit elimination modulo $121$ recovers the entries in Table~\ref{tow:tab:frob}. The opposite-character products, ratio orders and tenth powers are checked by the independent finite calculation.

There is also a direct quadratic-extension count, without using the rotation eigenspace calculation. For $X\in\F_{q^2}$ let $t$ and $N$ denote its trace and norm to $\F_q$. The multiplicity of a candidate $(t,N)$ among elements of the extension is $1-\left(\frac{t^2-4N}{q}\right)$. Indeed, if the quadratic is irreducible the two conjugate roots contribute twice; a repeated root contributes once; two distinct split roots do not have the prescribed trace and norm as elements of the quadratic extension. The norm of $X^5-4$ is
\begin{equation}\label{tow:eq:quad-count}
 N^5-4(t^5-5Nt^3+5N^2t)+16.
\end{equation}
Its quadratic character over $\F_q$ equals the character of $X^5-4$ over $\F_{q^2}$. Summing this character with the displayed multiplicities, then adding $q^2+1$, gives $1783$ for $q=41$ and $883$ for $q=31$. This checks the sums of squared Frobenius roots independently of the twist decomposition. These are counts on the limiting constant curve, not the auxiliary fibre used to identify the marked Borel model in Part~I{}.

\section{A calculation at level 125}\label{tow:app:cube-check}
For this example at $p=5$ use $u(1),\ell(-1)$; the third projective meridian has order three. The upper pair set at $n=3$ has $9375$ edges. The compact homology ranks and elementary divisors are computed in \cite[\S6.4]{EisWind}: $H_3$ has rank $6102$, the source image rank is $294$ after the diagonal of rank ten is removed, and its nonzero elementary divisors are $287$ units and seven fives. The quotient $A_3$ has dimension $2904$. These are data for the geometric marking at $125$, not data for the minus marking at $1331$.

Use the orientation of Section~\ref{tow:sec:geometry}. With $m=125$ and the labels $[j:1]$, $[1:5j]$ of the cellular complex, choose the pair path through the two exact axes and the line path $e_0-e_1+e_m$, as in \eqref{tow:eq:paths121}. The individual numerator is $125\beta-I_3\gamma$; the complete-fibre numerator is $z_3$ from \eqref{tow:eq:zcube}. The integer boundary of the individual numerator is zero. At the upper fixed vertices above the lower exact axis, the differences of boundary coefficients for the invariant edge term are $(0,1,2,3,4)$ modulo five, whereas the coefficients of the individual class are $(1,0,0,0,0)$. The seven divided columns have zero boundary coefficients on all five vertices. This checks precisely the feature of Lemma~\ref{tow:lem:profile} needed in the proof, and does not replace the theorem on saturation generators at level $p^3$.

Two explicit cochains on the $9375$ edges have evaluation matrix
\[
 \begin{pmatrix}1&0\\0&2\end{pmatrix}\pmod5
\]
on the individual and complete-fibre numerators. Their face sums vanish; their restrictions to both sources are gradients of vertex potentials, and their evaluations on each divided saturation column vanish. Thus they descend to the saturated compact quotient modulo five. This is a second exact check of Theorem~\ref{tow:thm:cube} in that geometric example. Since $C_3^{\rm ab}$ surjects onto $A_3$, it also verifies the individual order $125$ in the incidence quotient for this marking. The general proof in Section~\ref{tow:sec:order} works without the tame restriction.

\section{Finite calculations and their verification}\label{tow:app:replay}
The rank and cochain calculations use exact finite-ring or integer arithmetic. Table~\ref{tow:tab:replay} summarizes the finite checks.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.32\textwidth}p{0.63\textwidth}@{}}
\toprule
Calculation & Data and tests\\
\midrule
Parabolic branches & Permutations, fields of definition, widths and reduction maps.\\
Branches at infinity & Twist counts, Frobenius ratios, quadratic-extension counts and orbit tests on pairs at the higher level.\\
Level $121$ & Integral paths and cochains, face and source cycle tests, changes of paths and independent elimination.\\
Level $125$ & Divided generators, boundary coefficients, complete-fibre and individual period numerators, and cochain evaluations.\\
Saturation at level $p^3$ & Integral generators and complete-fibre survival, as in \cite{EisWind}.\\
\bottomrule
\end{tabular}
\caption{Finite checks for the congruence towers.}\label{tow:tab:replay}
\end{table}
At level $121$ the three cochains of \cite[\S10.6]{EisWind} are evaluated on the original pair edges. They vanish on face boundaries and restrict to gradients on both source graphs. In the order $11x_2,\delta,\eta$ the determinant of the evaluation matrix is $10$ modulo $11$. Saturation at the square follows from \cite[Theorem 15.1]{T3}. At level $125$ one must also test the divided generators. These checks concern the displayed subgroups and require no computation of a full augmentation kernel. The point classification in Section~\ref{tow:sec:ttv} is independent of both calculations.

\section*{Level thirteen ---  verification data}

\section{Coefficients of the marked model}\label{l13:app:coeff}
Write $(a,b,c)/d$ for $(a+b\lambda+c\lambda^2)/d$. The polynomials in \eqref{l13:eq:model} are specified by the following coefficients in ascending powers of $x$; $U_6=H_{0,11}=1$. All computations may use this table and the identities defining $D,K,f$.
\begin{table}[H]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
Polynomial & Power & $a$ & $b$ & $c$ & $d$\\
\midrule
$N$ & 0 & 7769251840 & -47992340480 & 23799480320 & 2197\\
$N$ & 1 & 5172944896 & -6805471232 & 983449600 & 2197\\
$U$ & 0 & 379322301 & 1433148076 & -945723624 & 1421993\\
$U$ & 1 & 475658602 & -1470939932 & 570828036 & 1421993\\
$U$ & 2 & -619353153 & 648718440 & 26812704 & 1421993\\
$U$ & 3 & 215931740 & -241202936 & -64089592 & 1421993\\
$U$ & 4 & 7349467 & 54284940 & 9672328 & 1421993\\
$U$ & 5 & -13439366 & -4849420 & 65588 & 1421993\\
$V$ & 0 & 102393253 & -205287219 & -225814321 & 140608\\
$V$ & 1 & -19458149 & 42895981 & 47377115 & 70304\\
$V$ & 2 & 3505781 & -9491251 & -9775549 & 140608\\
$H_0$ & 0 & 109706835610833 & -307391720974478 & 136802185542160 & 13\\
$H_0$ & 1 & -136510921166337 & 382495102201672 & -170226334948492 & 13\\
$H_0$ & 2 & 105358120394999 & -295206897176410 & 131379429216244 & 13\\
$H_0$ & 3 & -2481236014523 & 6952268909856 & -3094050700528 & 1\\
$H_0$ & 4 & 1630688809418 & -4569086896332 & 2033433945616 & 13\\
$H_0$ & 5 & 647053238582 & -1813004160976 & 806863483032 & 13\\
$H_0$ & 6 & -74656624402 & 209183496524 & -93095700424 & 13\\
$H_0$ & 7 & 210585642 & -590044640 & 262599888 & 1\\
$H_0$ & 8 & -44667435 & 125119738 & -55693760 & 13\\
$H_0$ & 9 & 359707 & -999864 & 445844 & 13\\
$H_0$ & 10 & -1621 & 3694 & -1676 & 13\\
\bottomrule
\end{tabular}
\caption{The complete coefficient data for $N,U,V,H_0$.}\label{l13:tab:coefficients}
\end{table}
In the monic chart $y_0=y/k_0$, $k_0=\lc K$, the sextic is
\begin{align*}
f_0={}&x^6+(-48\lambda^2+100\lambda-42)x^5
 +(620\lambda^2-1292\lambda+447)x^4\\
&+(-2832\lambda^2+5880\lambda-1916)x^3
 +(5592\lambda^2-11800\lambda+4207)x^2\\
&+(-8320\lambda^2+18564\lambda-7514)x
 +14716\lambda^2-32188\lambda+10257.
\end{align*}
The coefficients of the function in Proposition~\ref{l13:prop:half-cusp} are
\begin{align*}
a_T&=(-3902899\lambda^2-3111255\lambda+2189173)/5408,\\
c_T&=(26424573\lambda^2+20223231\lambda-15871149)/10816.
\end{align*}
The point $T$ is specified in \eqref{l13:eq:T}.

\section{Data for the true descent}\label{l13:app:descent}
The absolute degree-eighteen polynomial for $A_f$ is
\begin{align*}
W(J)={}&J^{18}-8J^{17}+21J^{16}-10J^{15}-51J^{14}+92J^{13}\\
 &-245J^{12}+1718J^{11}-4983J^{10}+9012J^9-16896J^8\\
 &+33802J^7-51284J^6+41040J^5-9981J^4+1140J^3\\
 &-4004J^2+336J-7.
\end{align*}
The embeddings of the base and relative sextic fields in this absolute field satisfy the defining equations. The ordered basis of supported square classes in $A_f$ consists of twelve unit classes and twelve classes of principal generators of the supported primes. Both embeddings and the ordered basis in the absolute power basis are specified in the computational data. In the base field the eight generators, in order, are
\begin{align*}
 &-1,\ -\lambda^2+\lambda+1,\ -\lambda,\ 2,\ \lambda^2+\lambda-2,\\
 &\lambda^2-2\lambda-2,\ -2\lambda^2+\lambda+2,\ \lambda^2+\lambda-3.
\end{align*}
The norm matrix has rank six. The following row-reduced data are obtained from the norm and local condition matrix; each of the two columns contains seven binary vectors of length twenty-four in the ordered basis of supported square classes. Spaces separate blocks of four coordinates.
\begin{table}[H]
\centering\small
\begin{tabular}{cc}
\toprule
\multicolumn{2}{c}{Row basis of the norm and local conditions}\\
\midrule
\texttt{0001 0001 0001 0000 1000 1000} & \texttt{0000 0000 0000 0001 1000 0000}\\
\texttt{0000 1001 0110 0000 1000 0000} & \texttt{0000 0000 0000 0000 0100 0000}\\
\texttt{0000 0101 0001 0000 1000 1000} & \texttt{0000 0000 0000 0000 0010 1000}\\
\texttt{0000 0010 0101 0000 1000 1000} & \texttt{0000 0000 0000 0000 0001 0000}\\
\texttt{0000 0000 0000 1000 0000 0000} & \texttt{0000 0000 0000 0000 0000 0100}\\
\texttt{0000 0000 0000 0100 0000 0000} & \texttt{0000 0000 0000 0000 0000 0010}\\
\texttt{0000 0000 0000 0010 1000 0000} & \texttt{0000 0000 0000 0000 0000 0001}\\
\bottomrule
\end{tabular}
\caption{Fourteen independent equations in the supported space.}\label{l13:extra:79}
\end{table}
The eight scalar columns and the two further vectors give a basis of its ten-dimensional kernel. For the scalar columns the transposed data, again in the same order of twenty-four coordinates, are as follows.
\begin{center}\small
\begin{tabular}{lc}
\toprule
Generator number & Scalar column, transposed\\
\midrule
1 & \texttt{1000 0000 0000 0000 0000 0000}\\
2 & \texttt{1100 0000 0000 0000 0000 0000}\\
3 & \texttt{0110 0000 0000 0000 0000 0000}\\
4 & \texttt{1101 1111 0110 0000 0000 0000}\\
5 & \texttt{0011 0100 0100 0011 1000 0000}\\
6 & \texttt{0101 1111 1111 0000 0010 1000}\\
7 & \texttt{0000 0011 0011 0000 0000 0000}\\
8 & \texttt{1111 0100 0111 0000 0000 0000}\\
\midrule
$G$ & \texttt{0100 0001 1101 0000 0000 0000}\\
$Q$ modulo scalars & \texttt{0001 1101 0000 0000 0000 0000}\\
\bottomrule
\end{tabular}
\end{center}
The rank and kernel assertions of these binary matrices can be checked directly. The true signed coordinates in \eqref{l13:eq:signed} for the rational classes, in the representatives used in Section~\ref{l13:sec:descent}, have second coordinates
\begin{align*}
m_G&=118423552\lambda^2-266140160\lambda+94987776,\\
m_I&=-1,\\
m_Q&=70272\lambda^2-156992\lambda+53184.
\end{align*}
The signed norm identities and the local restrictions in the text are checked using the original square-class evaluations. In particular the row basis above does not replace the verification that the supported units, principal generators and local square classes have the required arithmetic meaning.

Here is a way to check the row space while allowing different choices of fundamental units and of local coordinates. Let $T$ have as columns the coordinates of the twenty-four specified classes in the computational basis. For each $v\in\Sigma$ write $D_v$ for localization in that basis, and put $J_v=[A_v\ C_v]$ in the notation of \eqref{l13:eq:fake-matrix}, with scalar columns first and point evaluations second. Choose a matrix $W_v$ whose rows form a basis of the left kernel of $J_v$. A supported class with coordinate vector $b$ in the printed basis satisfies the local condition precisely when
\[
 W_v D_v T b=0.
\]
In the order $2,7,(13,\lambda-3),(13,\lambda-5),(13,\lambda-6)$, the respective ranks of $J_v$ are $11,3,3,3,1$. Stacking the blocks $W_vD_vT$ beneath the norm matrix in the same basis gives rank fourteen. Omitting the block at seven and repeating the elimination gives rank fourteen again. Since the norm rank is six, the remaining local conditions still impose eight independent equations on its kernel. This is the rank used in \eqref{l13:eq:lambda-bound}.

\section{The basis for the complementary-isogeny calculation}\label{l13:app:shapiro}
Put $J_i=i-\lambda$ in $L_i=F(i)$. Its polynomial is $J_i^6+2J_i^5-2J_i^3+7J_i^2+8J_i+13$, and
\[
533\lambda=38J_i^5+61J_i^4+18J_i^3-27J_i^2-74J_i+221.
\]
The ordered basis used for the five Hilbert-symbol equations of Section~\ref{l13:sec:prym-descent} is as follows. Each row gives the coefficients of $533u_j$ in increasing powers of $J_i$.
\begin{table}[H]
\centering
\begin{tabular}{crrrrrr}
\toprule
$j$ & $1$ & $J_i$ & $J_i^2$ & $J_i^3$ & $J_i^4$ & $J_i^5$\\
\midrule
1 & 221 & 459 & -27 & 18 & 61 & 38\\
2 & -221 & 74 & 27 & -18 & -61 & -38\\
3 & -208 & -309 & 269 & 176 & -55 & -43\\
4 & 754 & 459 & -27 & 18 & 61 & 38\\
5 & -169 & -392 & 462 & 225 & -37 & -58\\
6 & 520 & 219 & -201 & 134 & 158 & 46\\
7 & 78 & -699 & -147 & 98 & 36 & -30\\
8 & 65 & -685 & 103 & 109 & -134 & -66\\
9 & -442 & -385 & 54 & -36 & -122 & -76\\
10 & 494 & 83 & -193 & -49 & -18 & 15\\
11 & 1001 & 685 & -103 & -109 & 134 & 66\\
\bottomrule
\end{tabular}
\caption{Supported square-class basis in $L_i$.}\label{l13:extra:134}
\end{table}
The first three rows are the torsion unit and two unit generators. The supported valuation matrix on the last eight classes is the identity. These data and the local norm witnesses produce a five-row orthogonality system of rank five. The complementary Selmer group is contained in the resulting six-dimensional space; this calculation does not assert that it equals that space.

\section{A function giving the half-fibre incidence class}\label{l13:app:relation}
Use the original ordinate $y$ in \eqref{l13:eq:belyi}. For the relation $E_0+2T+2C\sim8A$ the coefficients of $a(x)+b(x)y$ are listed in Table~\ref{l13:tab:relation-data}. The convention for rational triples is the same as in Appendix~\ref{l13:app:coeff}. The double zeros at $T,C_1,C_2$, the simple zeros at $E_+,E_-$ and the expansion at $\iota A$ can be checked by substitution into the linear equations of the incidence-class proof.
\begin{table}[H]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
Polynomial & Power & $a$ & $b$ & $c$ & $d$\\
\midrule
$a$ & 0 & 39968565 & -45630319 & -62307273 & 64\\
$a$ & 1 & -6457938732 & 9535464925 & 11800258694 & 2704\\
$a$ & 2 & 7838065970 & -11598154617 & -14341921083 & 2704\\
$a$ & 3 & -4885821262 & 7040315443 & 8788060526 & 2704\\
$a$ & 4 & 46262878669 & -65370282845 & -82174937607 & 70304\\
$a$ & 5 & -5040352464 & 7184042439 & 9002629370 & 35152\\
$a$ & 6 & 633378508 & -960343993 & -1177464463 & 35152\\
$a$ & 7 & -40396286 & 72168425 & 83853602 & 35152\\
$a$ & 8 & 3365173 & -9491251 & -9775549 & 140608\\
$b$ & 0 & -6469099 & 18126342 & -8067332 & 1\\
$b$ & 1 & 6325709 & -17724980 & 7888920 & 1\\
$b$ & 2 & -446446 & 1251176 & -557112 & 1\\
$b$ & 3 & 9010 & -25228 & 11288 & 1\\
$b$ & 4 & -71 & 178 & -84 & 1\\
$b$ & 5 & 1 & 0 & 0 & 1\\
\bottomrule
\end{tabular}
\caption{Coefficients of the principal-divisor function.}\label{l13:tab:relation-data}
\end{table}
For the antipodal branch one uses the slope in \eqref{l13:eq:slope} with the explicit choice of $c$ and $\rho$ in Section~\ref{l13:sec:local}. The normalized branch is specified before passing to its incidence class.

\section{Finite calculations at thirteen}\label{l13:app:verification}
The arithmetic calculations use PARI/GP \cite{PARI} and exact polynomial and integer arithmetic.
\begin{table}[H]
\centering\small
\begin{tabular}{p{0.34\textwidth}p{0.58\textwidth}}
\toprule
Calculation & Data and tests\\
\midrule
Marked covers & Incidence and ramification data.\\
Half-fibre & Frobenius and branch orbits.\\
Model & Marked character sums, scalar and Jordan witnesses, finite reconstruction, cusp division, normalized point counts and Prym orders.\\
Jacobian and dual Prym & Independent divisor classes, absolute simplicity, bigonal equations and local number-field data.\\
Descent & Supported classes, local Kummer images, kernel of the map from true to fake descent classes, complementary Hilbert-symbol system and differentials.\\
Rank and logarithms & Three divisor classes, signed descent basis, local restrictions, order-eleven projections and joint logarithms.\\
Point restrictions & Principal-divisor relation, normalized reduction sets, finite sieve, simultaneous local systems and quadratic lifting tests.\\
\bottomrule
\end{tabular}
\caption{Finite arithmetic checks at thirteen.}\label{l13:extra:185}
\end{table}
The enumeration comprises all $138624$ product tuples, classified in Table~\ref{l13:tab:disposition}. Points on normalized special fibres are indexed by place and row, with distinct branches retained even when their incidence classes coincide. The tests use the available residue classes of coefficients and local parameters; discs lacking a required local chart are distinguished in the enumeration. These calculations establish the finite necessary conditions in Theorem~\ref{l13:thm:points}, not a global point classification.

\end{document}